\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=27mm,bottom=26mm,headheight=23pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\DeclareFontFamily{T1}{drafttt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{drafttt}{m}{n}{<->s*[0.91]ec-lmtt10}{}
\DeclareFontShape{T1}{drafttt}{bx}{n}{<->s*[0.91]ec-lmtk10}{}
\DeclareFontShape{T1}{drafttt}{b}{n}{<->s*[0.91]ec-lmtk10}{}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,longtable,array,tabularx,enumitem}
\usepackage{etoolbox}
\makeatletter
\@ifpackagelater{longtable}{2026/01/28}{}{%
  \newcommand{\GoldbachTableFootSkip}{\vskip 0pt plus 1fil minus \normalbaselineskip\relax}%
  \patchcmd{\LT@output}{\vss}{\GoldbachTableFootSkip}{}{}%
  \patchcmd{\LT@output}{\vss}{\GoldbachTableFootSkip}{}{}%
}
\makeatother
\usepackage{xcolor,microtype}
\definecolor{Navy}{HTML}{142E46}
\definecolor{Teal}{HTML}{126A6D}
\definecolor{Muted}{HTML}{536A7C}
\definecolor{Rule}{HTML}{B7CDD0}
\definecolor{Paper}{HTML}{F1F7F7}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=Navy,citecolor=Teal,urlcolor=Teal,
  hypertexnames=false,bookmarksnumbered=true,unicode=true,pdfdisplaydoctitle=true,
  pdftitle={The binary Goldbach exceptional set}]{hyperref}
\makeatletter
\def\ps@draft{%
  \def\@oddhead{\vbox{\hbox to\textwidth{%
  \sffamily\fontsize{9}{11}\selectfont\color{Muted}The binary Goldbach exceptional set%
  \hfil\bfseries\color{Teal}\thepage}\vskip5pt
  \color{Rule}\hrule height 0.45pt width\textwidth}}%
  \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand\@seccntformat[1]{\textcolor{Teal}{\csname the#1\endcsname}\hspace{0.65em}}
\renewcommand{\section}{\clearpage\@startsection{section}{1}{0pt}{-0.1pt}{14pt}%
  {\sffamily\bfseries\fontsize{20}{24}\selectfont\color{Navy}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt plus -2pt minus -2pt}{5pt}%
  {\sffamily\bfseries\fontsize{14}{17}\selectfont\color{Navy}\raggedright}}
\newcommand{\needspace}[1]{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\newpage\fi}
\makeatother
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=1pt}
\allowdisplaybreaks[2]
\title{A bound of \(O(Y^{573/5000})\) for the binary Goldbach exceptional set}
\author{}
\date{22 December 2026}
\renewenvironment{abstract}{\par{\sffamily\bfseries\large\color{Navy}Abstract\par}}{\par}
\hypersetup{pdftitle={A bound of O(Y\string^(573/5000)) for the binary Goldbach exceptional set},
  pdfauthor={Michał Wroński (project initiator)},
  pdfsubject={Version 2. Classical argument at 0.1146 and formal proof at 0.1169.},
  pdfkeywords={Goldbach, exceptional set, large sieve, signed weights, Lean 4, 11P32},
  bookmarksdepth=2}
\newtheorem{mainresult}{Theorem}
\newtheorem{thm}[mainresult]{Theorem}
\newtheorem{revisionthm}{Theorem}

\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}

\newcommand{\ind}{\mathbf 1}
\newcommand{\Sset}{\mathcal S}
\newcommand{\sexponent}{0.11689998}
\newcommand{\aexponent}{0.11689999}
\newcommand{\texponent}{0.1169}
\newcommand{\kbound}{0.001260467}
\newcommand{\jointbound}{0.001264213265}

\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\color{Teal}\small ANALYTIC NUMBER THEORY \hfill VERSION 2 \enspace / \enspace 22 DECEMBER 2026\par}
{\color{Rule}\rule{\linewidth}{0.75pt}}\par
\vspace{2mm}
{\sffamily\bfseries\fontsize{24}{28}\selectfont\color{Navy}\raggedright
A bound of \(O(Y^{573/5000})\) for the\\binary Goldbach exceptional set\par}
\vspace{2mm}
{\sffamily\fontsize{13}{16}\selectfont\color{Teal}Averaging the shifts and a sixth moment over levels\par}
\vspace{2mm}
{\sffamily\setlength{\parskip}{0pt}\small\color{Muted}
Project initiated by \href{https://orcid.org/0000-0002-8679-9399}{\textbf{\color{Navy}Michał Wroński}}\textsuperscript{1,2}\par
\textsuperscript{1}\,NASK -- National Research Institute, Warsaw, Poland\par
\textsuperscript{2}\,Military University of Technology, Warsaw, Poland\par
\smallskip
\textcolor{Teal}{\textbf{AI-generated mathematics, code and text.}} See Section~1.3 for the human contribution.\par}
\vspace{2mm}
\begin{abstract}
Let \(E(Y)\) count the even integers in \([4,Y]\) that cannot be
written as a sum of two primes. This revision gives a classical
proof, including an exact finite computation, of the unconditional bound
\[
  \boxed{E(Y)\ll Y^{0.1146}},\qquad 0.1146=573/5000.
\]
The same exponent bounds the number of even
integers with few ordered representations by distinct primes,
both larger than a fixed fraction \(\rho<1/2\) of their sum.
The threshold includes the local product \(S_*(n)\).
We keep the shift distribution inside a quadratic estimate.
A second application of Kuznetsov at the complementary level
bounds a sixth moment of short sums needed in this average.
A signed sum of five symmetrized products on \(144\,123\) types
then has positive mean. We retain the proof at \(0.1169\),
including its stronger representation threshold for some choices
of parameters and its results on the number of products.
The current Lean verification of the new exponent is conditional.
\end{abstract}

\vspace{2mm}
\begingroup\setlength{\fboxsep}{10pt}
\colorbox{Paper}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\small\textsf{\textbf{\color{Teal}Scope of verification.}}\enspace
The result at \(0.1169\) has a complete Lean proof.
At \(0.1146\), AI developed and checked classical proofs of the
three hypotheses of \texttt{Port1146.Strata.integer}. This was a
self-check. The new argument has yet to be independently reviewed.
Lean has checked the conditional implication. Work on formalizing
the hypotheses continues.
}}
\endgroup

\vspace{5mm}
\small
\textsf{\textbf{\color{Teal}Reading the revision.}}\enspace
Theorem~\ref{thm:new} on page~\pageref{thm:new} gives the new bound.
Its proof uses Appendices~N--X together with parts of the earlier
argument. Appendix~Y states precisely what Lean currently proves.
Section~1 and Appendices~A--M retain the results of
\href{https://hexagonmath.org/2612.05348v1}{Hexagon 2612.05348v1}
with that version's parameters. Appendix~F also states the
range needed for the new argument.
\normalsize
\clearpage
{\sffamily\bfseries\fontsize{20}{24}\selectfont\color{Navy}Contents\par}
\vspace{2mm}
\begingroup
\setlength{\parskip}{0pt}\fontsize{10.5}{12.3}\selectfont
\makeatletter
\renewcommand*\l@section{\vspace{0.8pt}\@dottedtocline{1}{0em}{1.8em}}
\@starttoc{toc}\makeatother
\endgroup

\section{The exceptional set at \texorpdfstring{\(0.1169\)}{0.1169}}
For even \(n\ge4\), let \(R_*(n)\) count the ordered pairs of primes
\(p+q=n\) with \(p,q>n/5\), allowing equality of the two primes.
Write
\[
 \begin{aligned}
 E(Y)&=\#\{4\le n\le Y:2\mid n,\ n\notin\mathbb P+\mathbb P\},\\
 B(Y)&=\#\{4\le n\le Y:2\mid n,\ (\log n)^2R_*(n)<n/20000\}.
 \end{aligned}
\]
Every exception is counted by \(B(Y)\). Finiteness of the exceptional
set is equivalent to \(E(Y)=O(1)\).

\begin{mainresult}\label{thm:result}
For \(Y\ge4\) one has \(E(Y)\le B(Y)\ll Y^t\) with
\(t=1169/10000=\texponent\).
\end{mainresult}

The estimate has no additional logarithmic factor. Theorem~\ref{thm:moving}
in Appendix~K gives the stronger assertion of the original abstract. It locates
the smaller prime in a moving interval, with one exceptional set for all
its positions. Counting both orders gives the coefficient \(1/1125\)
for \(R^\ne_\rho(n)\), even for \(\rho=0.249999\). The implicit constant
can depend on \(\rho\).

We first construct a symmetric function of two prime factorizations
that is bounded above by the indicator of a pair of primes and has
positive integral for a product measure. We then compare the additive
convolution of the corresponding arithmetic weights with its local
model on an arbitrary set of \(X^t\) candidate exceptions. The
fourth-moment estimate \eqref{y:fourth} enters both
\eqref{appS:main} and \eqref{appL:main}. Two programs use different
subdivisions to check the geometric calculation.

\subsection{Inputs and comparison}
The proof uses the following zero theorem.
For every Dirichlet character \(\chi\) modulo every positive integer,
all zeros with \(0<\Re z<1\) have real part \(1/2\), and
\(L(z,\chi)\ne0\) for \(\Re z>1/2\) away from the pole for the
principal character. This includes the modulus one case.
See \href{https://alpo.ge/remark.pdf}{Alpöge's announcement}
and the \href{https://math.mit.edu/~drew/grh/}{precise statements
checked by Sutherland}. The Lean proof here uses the compact version
in the distribution of Droll. The multiplicative large sieve needed
below is the positive part of
\href{https://arxiv.org/pdf/2208.03358\#page=3}{Young's Theorem~1.3}.
Appendix~I proves this estimate with a logarithmic loss.

\href{https://hexagonmath.org/2611.01394v1}{Droll} obtained the
exponent \(29/225+\varepsilon\) for every fixed \(\varepsilon>0\).
\href{https://hexagonmath.org/2612.00686v1}{Wang (Theorem~1.1)}
reports \(0.12348\) with a fixed power of the logarithm, both for
\(E(Y)\) and for the count of even \(n\in [Y,2Y]\) having at most
\(b_+ n/\log^2 n\) ordered representations, for some \(b_+>0\).
The bound in this section reduces the exponent by \(0.00658\), removes the
logarithmic factor and specifies a threshold for distinct primes in
a restricted interval. Wang's Lean formalization proves the endpoint
\(29/225\) and gives a conditional reduction for \(0.12348\).
The \href{https://hexagonmath.org/2612.04011v1}{18 December draft}
gives a conditional transfer at \(0.122804995\). An earlier
unpublished version of the present project treats \(0.118\),
using the same skew matrix and a short range with only one mark.

\paragraph{What changes at \(0.1169\).}
Wang already allows sums of signed products with one controlled
slot in each term, and already uses two marked primes. The new
argument in Appendix~E concerns the \emph{size of their product}.
Write a frequency as \(b/q+\beta_q\) with \(q\asymp Q\).
Choose \(\beta_q=(Q/q)^2\beta\) before summing over \(q\).
After scaling both integer frequencies by \(Q/q\), the part of
the phase coming from the two complementary factors admits a common
differentiation rule. This permits a fourth moment with no extra
factor proportional to \(1+X|\beta|\). We can use log-size
\(y=0.27921\) in the estimate, since \(4y<1+a\), and take the
slightly smaller \(y_0=0.2792\) in the finite calculation.
For comparison, inserting \(a=0.1169\) and the window parameter \(b=0\)
in Wang's \href{https://hexagonmath.org/pdf/2612.00686v1\#page=6}{(1.10)}
gives an upper endpoint below \(0.25923\). The comparison concerns
an interval of length \(O(X)\) and unweighted complementary factors.

Appendix~A explains where the skew description fits among signed
kernels. It determines the minimum length of any positive comparison
within the span of the displayed labels. Theorems~\ref{thm:two}
and~\ref{thm:rays} address different questions. Two products cannot
give a positive comparison even if both controlled columns vary.
With three fixed columns we can increase the mean by changing the
free factors. Nonnegative decompositions extend 4005 inequalities
between generators to all 5921961 unordered pairs of types.
Appendix~M separates this binary calculation from a question about
higher tensor powers and solves the latter by an \(L^1\) distance.
The shift estimate in Appendix~F retains all differences of the
candidate exceptions. Their maximum multiplicity enters
\eqref{y:mult}.

\subsection{Proof of Theorem~\ref{thm:result}}
Fix
\[
 s=\sexponent,\qquad a=\aexponent,\qquad t=\texponent .
\]
They govern, respectively, the least prime factor, the size condition
in the two analytic estimates, and the final bound. In particular
\(s<a<t\).
Take \(X\) a sufficiently large integer and write
\(L=1+\log(2X)\). Suppose that a set \(A\) of \(m\ge X^t\)
even integers in \([X,5X/4]\) satisfies the defining inequality
for \(B\). Use probability measure on \(\mathbb T=\mathbb R/\mathbb Z\),
\(e(x)=\exp(2\pi i x)\), and let
\[
 \widehat u(\alpha)=\sum_n u(n)e(n\alpha),\qquad
 p_A=\mathbf1_A/m,\qquad
 \mathcal S_A=\{|\widehat p_A|\ge L^{-5}\}.
\]
All convolutions of sequences on \(\mathbb Z\) are additive.

Appendix~A gives a finite signed expansion
\(K=\sum_i\lambda_i D_i'\otimes V_i'\), with the slot order
reversed as needed. Its pointwise upper bound is the indicator
that both types are prime. Appendices~A and~G give
\[
 m_0=\iint K\,d\nu\,d\nu
 =\sum_i\lambda_i\mu(D_i')\mu(V_i')\ge\kbound.
\]
Use the slots \((X/4,X/2]\), \((X/2,X]\). Each physical weight
\(W_i,V_i\) is the corresponding score times \(\log X\), restricted
to squarefree products of primes at least \(\lceil(2X)^s\rceil\).
Write \(d_i=\rho_i g\) for the free-side model from Appendix~C. Put
\[
 H_X=\sum_i\lambda_i W_i*V_i,\qquad
 M_X=\sum_i\lambda_i W_i*d_i .
\]
All counted summands exceed \(n/5\) for \(X\le n\le 5X/4\).
The sign of \(K\) and the model formula \eqref{appP:B} give
\[
 \begin{aligned}
 H_X(n)&\le (\log n)^2 R_*(n),\\
 M_X(n)&=S_R(n)\{Xm_0/4+o(X)\}+o(X)\ \ge\ m_0 X/8 .
 \end{aligned}
\]
In the second line the fixed signed sum was taken before multiplying
the first error by the common factor \(S_R(n)\ge1\). This only uses a
lower bound on that factor.

For each tensor set \(F=\widehat{V_i-d_i}\) and \(G=\widehat W_i\).
Appendix~B proves
\[
 \int |F|^2+\int|G|^2\ll XL^2,\qquad
 \int_{\mathcal S_A}\min(|F|^2,|G|^2)=o(XL^{-5})
\]
uniformly in \(A\). On \(\mathcal S_A\) apply Cauchy--Schwarz to
the smaller and larger moduli. On its complement use
\(|\widehat p_A|<L^{-5}\). This yields
\(\int |FG\widehat p_A|=o(X)\).
Fourier inversion and the fixed finite number of terms now show
\[
 \frac1m\sum_{n\in A}H_X(n)
 \ge \frac1m\sum_{n\in A} M_X(n)-o(X)\ge m_0X/8-o(X).
\]
Since \(m_0\ge\kbound>1/800\), this exceeds \(X/16000\)
for large \(X\). But \(H_X(n)<n/20000\le X/16000\) on \(A\). Consequently fewer than \(X^t\) integers in each such block
are counted by \(B\). For \(x=\lfloor4Y/5\rfloor\) the integers in
\((x,Y]\) lie in the block beginning at \(x+1\). Iterate
\(B(Y)\le B(x)+Y^t\) to a fixed threshold and sum the geometric
series to conclude. \hfill\(\square\)

\subsection{Contributions and provenance}
This paper adapts
\href{https://hexagonmath.org/2612.04011v1}{preprint 2612.04011v1},
initiated by Michał Wroński and distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0},
and the unpublished \(0.118\) project manuscript. The latter is the
source of the fourth-moment and dispersion arguments, the projective
sieve, the skew correction and much of the verification framework.
Version 1 changes the short marked range, the weights, the
rational subdivision and the abundance constant. It adds results
on skew representations, minimum length, moving intervals and tensor powers.
\par
\textbf{Human contribution and level of understanding.}
Michał Wroński initiated the project, proposed studying the product
of the numbers \(n-p\) through tensor powers, and pressed for the
fullest possible use of tensor methods. He set the goal of an
unconditional bound with a Lean proof. He reports that his understanding
of the proofs is limited to their high-level ideas. For the present
revision he proposed treating the choice of the exponent above
\(1/9\) and of the kernel as a joint optimization problem, and
asked whether higher moments could be used. The specific spectral
estimates, parameters and certificates were developed by AI.
The contributor has not checked individual arguments.
\par
\textbf{Use of AI.}
OpenAI's ChatGPT (Codex) developed the mathematical arguments, wrote
the manuscript and code, and ran the checks described in Appendices~J, O and Y.
AI also checked the classical proofs of the three hypotheses in
Appendix~Y. The manuscript has not undergone independent peer review.

\subsection{Which calculation changes the bound?}
To see the numerical effect of the new range, follow a term in the
finite table with two marked primes of sizes \(X^{0.13}\) and
\(X^{0.14}\). Their product has log-size \(0.27\). It fits
Appendix~E, including the two small divisors of Appendix~B, yet
exceeds \(1/4+3(0.1169)/38\). Such terms occur on sets of positive
measure. For instance, in degree four take a neighbourhood of
\((0.13,0.14,0.30,0.43)\) inside the ordered section. The two
complements are singletons and both lie below \(e_0\). The split
of these complements contributes to \texttt{V0x0.0.0}.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Step & Role in the argument\\
\midrule
Signed products & Wang's Section~7.1 allows the class of comparisons
used here. Appendix~A gives a normal form and the exact length
of our comparison. Theorem~\ref{thm:two} allows the kernel to vary.\\[2pt]
Fourier expansion & Wang's Section~4, Steps~2--3 first reduces to
a shell near \(q=\sqrt X\) and applies two-dimensional Poisson
summation there. We use finite inversion and average over integer
translations for all \(q>X^{0.332}\) in the remaining region.\\[2pt]
Displacement & Keeping \(q^2\beta_q\) fixed gives
\eqref{tilt:identity}. The resulting estimate
\eqref{tilt:deriv} treats the coefficient and its derivative
with the same saving.\\[2pt]
Fourth moment & The two signs of the dual product \(ij\) are
handled separately. Applying \eqref{y:fourth} after telescoping
costs \(X^{1+(4y-a)/2+16\sigma+o(1)}\) per unit of \(Q\)
apart from the spectrum threshold.\\[2pt]
Finite sign test & On the same 3441 types, the coupled correction
has mean above \(\jointbound\). Theorem~\ref{thm:longpath}
bounds every length of the alternating construction by zero, even
with the terminal cost \eqref{y:guard}.\\
\bottomrule
\end{tabularx}
\end{center}

The determinant in Appendix~L detects exactly the same exceptions
and yields no analytic saving. Appendix~M varies the number of
factors in a product comparison. It gives no reduction from ternary
to binary Goldbach. We make no optimality claim for \(1169/10000\).

\section{The classical argument at \texorpdfstring{\(0.1146\)}{0.1146}}\label{sec:revision}

\subsection{Statement and scope}
This section and Appendices~N--Y are new in version~2. They
change the estimate for a long marked product and the finite
kernel to which that estimate is applied. The formal result of
version~1 remains available separately. In particular, we will
not deduce a smaller exceptional set by changing the exponent in
the conclusion of Theorem~\ref{thm:result}.

Let \(R^\ne_\rho(n)\) count \emph{ordered} representations \(p+q=n\)
with distinct primes satisfying \(\min(p,q)>\rho n\).
Use the same finite local product as in Appendix~K,
\[
 S_*(n)=\prod_{\substack{p\le n\\p\mid n}}\left(1+\frac1{p-1}\right)
        \prod_{\substack{p\le n\\p\nmid n}}\left(1-\frac1{(p-1)^2}\right),
\]
where the products are over primes. For even \(n\ge4\) it is positive.

\begin{revisionthm}[Unconditional bound, classical proof with exact computation]\label{thm:new}
Fix \(0\le\rho<1/2\) and \(0<c<(1-2\rho)\kappa_0\), where
\(\kappa_0=0.0009882\). For all \(Y\ge4\),
\[
 E(Y)\le
 \#\left\{4\le n\le Y:\ 2\mid n,\quad
  R^\ne_\rho(n)<c\,\frac{n S_*(n)}{(\log n)^2}\right\}
    \ll_{\rho,c} Y^{573/5000}.
\]
\end{revisionthm}

For instance, \(\rho=1/4\) allows any fixed \(0<c<0.0004941\).
The old estimate for \(\rho<1/4\) has exceptional-set exponent
\(0.1169\) and permits a threshold \(n/(1125\log^2 n)\) without
a local factor. We keep the two estimates separate because the
thresholds differ. Neither bound implies that the exceptional set
is finite. The new proof uses the same Dirichlet zero theorem as
Section~1, including nonvanishing on \(\Re s=1\) away from the pole.
It adds results on the spectrum of congruence groups and exact
integer computations with a new table.

\paragraph{Verification status.}
The assertion in Theorem~\ref{thm:new} is the conclusion of the
classical argument. Appendix~Y gives a conditional Lean theorem for
the exceptional set at this exponent, and classical proofs of its
three inputs. AI developed and checked these proofs, including
the finite computations for the first two. The proof of the
sixth-moment estimate \eqref{eq:m6raw} and the use of a common short
sum in \eqref{w:sixcost} should be checked as mathematical arguments.
The proof of version~1 does not certify these steps.

\subsection{Why the admissible region changes}
A short illustration explains the need for the new estimate.
On the type with four prime shares
\[
             (0.1763,\ 0.1887,\ 0.2420,\ 0.3930)
\]
mark the first three primes and set \(u=0.1763+0.1887=0.365\),
\(v=0.242\). A single short group cannot cover \(u+v=0.607\).
Nor does the split fit the fourth-moment test of Appendix~F,
since \(4u+3v=2.186>2+a\), where \(a=0.11459999\).
With the common-shift sixth moment the relevant inequalities
become
\[
 2u+v<1,\quad 96u+202v<96-13(1-a),\quad
 192u+480v<185+64a.
\]
Their left sides are \(0.972,\ 83.924,\ 186.24\), respectively.
All three now hold strictly. Appendix~N gives a linear functional
showing why, for this particular kernel, recovering the new term
by combining earlier tests on a finer subdivision would fail.

Here is the analytic mechanism. If \(A\) is a set of candidate
exceptions of cardinality at least \(X^a\), partition \(A\) into
blocks of length \(\lfloor X^{1-a+\tau}\rfloor\) and take weighted
differences \(f\) inside each block. The weights can be normalized
to have sum one, with each at most \(O(X^{-\tau})\). Estimating the
absolute contribution at each \(f\) separately would discard the
second piece of information. Instead we apply Cauchy--Schwarz,
expand a square and retain the whole distribution of \(f\).
After a second Poisson summation the arithmetic multiplier is an
average of Hecke eigenvalues over these shifts. Its mean square
allows a saving depending on \(\tau\).

To use this saving with exponent \(2/3\), we pair the mean square
with a sixth moment. The short vector must be the same at different
levels for the estimate proved here. At level \(q\asymp Z\) the
short sum has length about \(\sqrt Z\), so its formal cube can
have length about \(Z^{3/2}\). The usual large sieve at one level
is then insufficient. We sum over the levels and apply Kuznetsov
twice. The intermediate modulus \(c\) is divisible by \(q\).
Reindexing by \(d=c/q\) makes the second level substantially
smaller on the main scale. The principal part of the continuous
spectrum needs to be removed and matched on both sides. Treating
the two principal terms separately by their absolute values would
lose the desired estimate.

\paragraph{Order of proof.}
Appendices~N and O define the new kernel and verify its sign and
mean. Appendix~P proves the transfer and completes the proof of
Theorem~\ref{thm:new}, using the estimates proved subsequently.
Appendix~Q treats two complementary groups. Appendix~R establishes
the dispersion formula and the estimate for a single shift.
Appendices~S--U treat the spectral calculation, with two checks
of the normalization in the continuous spectrum. Appendices~V
and W combine this calculation with the distribution of shifts.
Appendix~X verifies parameter choices. These arguments use the
same notion of a symmetrized product as in version~1. In particular
the sixth moment does not change the order of the binary kernel.

\appendix
\section{The signed kernel}
\label{sec:geometry}

\subsection{The measure and the basic columns}
Our starting point is the construction of Droll and Wang and its
variants in the 18 December and subsequent project drafts. We specify the full finite construction.
Use one atom \(\pi=(1)\) of mass one and the ordered sections
\[
  \mathcal T_k=\{s\le x_1\le\cdots\le x_k,\ \sum_i x_i=1\},
   \qquad 2\le k<1/s,\qquad
   d\nu=\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k}.
\]
On this disjoint union put \(P=\mathbf1_{\{\pi\}}\) and
\(\mu(D)=\int D\,d\nu\).
Set \(h=(1+s)/2,\ e_0=1-h\). Use \(y_0\) from the specification,
with \(y_0=349/1250=0.2792\).
The entries of \path{numbers/certificate.json} named
\texttt{s,a,h,y,bands,caps,margin} are all in units of \(1/H\),
where \(H\) is the common denominator in that file. In particular
\texttt{y} encodes \(y_0\). The consecutive bands have indices starting
at zero, with endpoints
\[
  s,\quad 0.18,\quad 0.20,\quad 0.25,\quad y_0,\quad 1/3,\quad 0.385,\quad e_0,\quad h,\quad 1 .
\]
Ignore the walls in defining the scores. Set all composite
scores to zero on the walls if values there are needed.
This changes neither the integrals nor the squarefree realization
by Appendix~C.

The constant column, named \texttt{1}, takes the value one.
For every nonempty proper subset of the positions, call the chosen
positions marks, let \(w\) be their sum and let the suffix of the label
be the sorted list of their band indices. A column counts occurrences
with its label. In particular multiple occurrences in the same row
contribute with their multiplicity. There are no marks at the atom.

\begin{itemize}
\item For \(w<h\) use \texttt{I} on a single mark. For several marks
use \texttt{I0} when \(w<e_0\) and \texttt{I1} otherwise.
The complement is one nonempty group.
\item For \(w>h\) use a label in \texttt{caps} or \texttt{slopes}
when its additional test below holds. Its name begins with
\texttt{L}.
Again there is one complement.
\item Independently, for \(w<y_0\) and at least two unmarked
positions, split these positions into two nonempty groups in
every unordered way. If the larger sum of these groups lies below
\(e_0\), between \(e_0\) and \(h\), or above \(h\), use respectively
\texttt{V0x0}, \texttt{V0x1}, \texttt{V0x2}. Each split counts once.
Here \(2s<y_0<3s\), so each such term has one or two marks.
The auxiliary totals \texttt{J0} and \texttt{F} in the scripts have
coefficient zero.
\end{itemize}
For a one-complement label with at least three marks, append
\(\texttt{@}i.j.k\) when the switch \texttt{details} is on.
Among nonempty proper subsets of the marked positions, \(i\) counts
pairs with sum below \(y_0\), \(j\) counts pairs with sum above
\(e_0\), and \(k\) counts subsets of size at least three with sum
above \(e_0\). This only refines the label. For the cap and split
tests below use the part before the suffix. All the refinements
are invariant under permutations of the marks within equal bands.

When passing to labelled prime sums, the weight for the marks is
the reciprocal of the product of the factorials of band multiplicities.
Indeed every marked subset occurs once for each permutation within
each band. Two unordered complementary groups are counted in both
orders and divided by two. They are distinct products by squarefreeness.

\subsection{The admissible splits}

Label the two nonempty groups of a split of the marks so that
their sums are \(u,v\) in that order. Write \(w=u+v\) and
\(\epsilon_0=6075000/570000000000\). For a label listed under
\texttt{slopes} require at least one such split with
\begin{equation}
 \begin{split}
 2u+v   &< 1-2\epsilon_0,\\
 4u+3v  &< 2+a-4\epsilon_0,\\
 4u+6v  &< 3+a-4\epsilon_0 .
 \end{split}
 \tag{A.1}\label{appA:forms}
\end{equation}
Count a successful subset only once, regardless of how many splits
work. One may select the first admissible split in a fixed order,
giving a finite partition by Boolean combinations of the same
linear tests. The undecorated suffixes for these
tests, written without dots, are
\[
 \begin{gathered}
 06,\ 16,\ 25,\ 26,\ 35,\ 44,\ 45,\\
 002,\ 003,\ 004,\ 005,\ 012,\ 013,\ 014,\ 022,\ 023,\ 024,\ 111,\ 112,\ 122 .
 \end{gathered}
\]
The following additional labels have a constant cap \(w<c\).
The next two columns specify a split by band, with either ordering
of equal bands allowed. The last two give individual upper bounds.
\begin{center}
\begin{tabular}{@{}crccrr@{}}
\toprule
Suffix & \(c\) & \(u\) & \(v\) & \(u_{\max}\) & \(v_{\max}\)\\
\midrule
05  & \(113/200\)   & 0 & 5  & \(0.18\) & \(0.385\)\\
15  & \(117/200\)   & 1 & 5  & \(0.20\) & \(0.385\)\\
24  & \(7/12\)      & 2 & 4  & \(0.25\) & \(1/3\)\\
34  & \(2297/3750\) & 3 & 4  & \(y_0\)  & \(1/3\)\\
001 & \(14/25\)     & 1 & 00 & \(0.20\) & \(0.36\)\\
011 & \(29/50\)     & 1 & 01 & \(0.20\) & \(0.38\)\\
\bottomrule
\end{tabular}
\end{center}
For these rows \(c+u_{\max}\le 0.892\),
\(3c+u_{\max}\le 2.1168\) and \(4c+2v_{\max}\le3.1168\).
These three bounds imply \eqref{appA:forms} with the stated margins.

Every selected split has \(u,v\ge s\). In addition
\(4u+5v\le 3+(a-s)-4\epsilon_0<3\).
Together with \eqref{appA:forms} this puts the closures of all the
selected regions in a compact subset of \eqref{appL:eq1}. All tests
concern marked primes and the logarithm of the full product. No
condition on the individual prime factors of the unmarked group
is introduced.

\subsection{A skew-symmetric correction}

Use the three signed columns \(A,B,V\) of Table~\ref{y:weights}.
Each is a linear combination of label counts. The constant label
fixes their values at the prime atom to \(1,1,-3/10\), respectively.
Define the following auxiliary functions pointwise.
\[
 \begin{aligned}
 x&=\max\{0,P-B,5(P-A)/8\},\qquad U=\max\{0,A-P-x\},\\
 H_*&=\max\{0,5(P-A)/4,2x-3P/4-5V/2\},\quad R=x-H_*/2 .
 \end{aligned}
\]
The three auxiliary functions vanish at the prime. They are
nonnegative, and the following four inequalities hold on every row.
\begin{equation}
 \begin{aligned}
 A &\le P+U+R-3H_*/10, & B &\ge P-R-H_*/2,\\
 A &\ge P+U-4H_*/5,     & V &\ge -3P/10+U/2+4R/5 .
 \end{aligned}
 \tag{A.2}\label{y:sign}
\end{equation}
These are finite checks by integer arithmetic. The equalities
\(D_1=D_3=A,\ D_2=B,\ D_4=V\) specify the four slots used in Lean.
One can also put all scores equal to zero on composite walls.

Write \(\mathrm{Sym}\) for the average of a kernel and its transpose.
Set \(F=(U,R,H_*)^t,\ D=(B,A,V)^t,\ b=(1,1,-3/10)^t\) and
\[
 J=\begin{pmatrix}0&-1&-1/2\\1&0&-4/5\\1/2&4/5&0\end{pmatrix}.
\]
Define
\begin{equation}
 K=\mathrm{Sym}\{A\otimes P-U\otimes B-A\otimes R-H_*\otimes V\}.
 \tag{A.3}\label{appA:kernel}
\end{equation}
Since \(A\le P+b^t F\) and \(D\ge bP+JF\) componentwise, we have
\[
 A(z)P(w)-D(z)^t F(w)
 \le P(z)P(w)+ b^t F(z)P(w)-P(z)b^t F(w)-(JF(z))^t F(w).
\]
The three correction terms sum to an antisymmetric function since
\(J^t=-J\). Symmetrization gives \(K\le P\otimes P\). With
\(\mu(P)=1\) the mean is
\begin{equation}
 \kappa=\mu(A)-\mu(B)\mu(U)-\mu(A)\mu(R)-\mu(V)\mu(H_*).
 \tag{A.4}\label{y:mean}
\end{equation}
Each ordered product has a decomposed factor \(A,B\) or \(V\)
and a free factor \(P,U,R\) or \(H_*\).

\begingroup
\small
\renewcommand{\arraystretch}{1.05}
\begin{longtable}{@{}lrrr@{}}
\caption{Integer coefficients, each to be divided by \(10^{12}\).
An omitted label has coefficient zero.}\label{y:weights}\\
\toprule
\textsf{Label} & \(A\) & \(B\) & \(V\)\\
\midrule
\endfirsthead
\multicolumn{4}{@{}l}{\textsf{Table \thetable\ continued. Integer coefficients in units of \(10^{-12}\).}}\\[2pt]
\toprule
\textsf{Label} & \(A\) & \(B\) & \(V\)\\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{1} & $1000000000000$ & $1000000000000$ & $-300000000000$\\
\texttt{I.0} & $-1000000000000$ & $-1000000000000$ & $300000080000$\\
\texttt{I.1} & $-789547409913$ & $-1000000000000$ & $405226375044$\\
\texttt{I.2} & $-778194564392$ & $-1000000000000$ & $410902797804$\\
\texttt{I.3} & $-852467357511$ & $-1000000000000$ & $373766401244$\\
\texttt{I.4} & $-437181540732$ & $-1000000000000$ & $581409309634$\\
\texttt{I.5} & $136623143348$ & $-671683963277$ & $868311651674$\\
\texttt{I.6} & $140205013184$ & $-878221999014$ & $870102586592$\\
\texttt{I.7} & $-68311571674$ & $230615686595$ & $365844294163$\\
\texttt{I0.0.0} & $20635106787759$ & $21312176656606$ & $18557233810231$\\
\texttt{I0.0.0.0@0.0.0} & $29000000000000$ & $29000000000000$ & $29000000080000$\\
\texttt{I0.0.0.0@1.0.0} & $9301773454425$ & $9978843323272$ & $23362237427244$\\
\texttt{I0.0.0.0@2.0.0} & $-9849113272787$ & $-9510578338364$ & $18216668343292$\\
\texttt{I0.0.0.0@3.0.0} & $-29000000000000$ & $-29000000000000$ & $12915010931038$\\
\texttt{I0.0.0.1@1.0.0} & $-14749762704142$ & $9772145346401$ & $29000000080000$\\
\texttt{I0.0.0.2@1.0.0} & $-14912605670711$ & $13959537340248$ & $28645758017869$\\
\texttt{I0.0.1} & $-4098597772126$ & $21366741900877$ & $23775533295986$\\
\texttt{I0.0.2} & $-4320860684387$ & $25590848149375$ & $23380566984613$\\
\texttt{I0.0.3} & $29000000000000$ & $29000000000000$ & $23738048398828$\\
\texttt{I0.0.4} & $10320050739897$ & $11090772523017$ & $8899460359710$\\
\texttt{I0.1.1} & $-28832302332010$ & $21421307145149$ & $29000000080000$\\
\texttt{I0.1.2} & $-29000000000000$ & $25590848149375$ & $28642518665786$\\
\texttt{I0.1.3} & $4320860684387$ & $29000000000000$ & $29000000080000$\\
\texttt{I0.2.2} & $-29000000000000$ & $29000000000000$ & $29000000080000$\\
\texttt{I1.0.0.0.0@0.0.0} & $29000000000000$ & $29000000000000$ & $29000000080000$\\
\texttt{I1.0.0.0.0@1.0.0} & $29000000000000$ & $29000000000000$ & $29000000080000$\\
\texttt{I1.0.0.0.0@2.0.0} & $17346586627592$ & $28719041009055$ & $26570894775975$\\
\texttt{I1.0.0.0.0@3.0.0} & $5568940177986$ & $28438082018110$ & $25918593797669$\\
\texttt{I1.0.0.0.0@4.0.0} & $-5954039881342$ & $28625388012073$ & $24436224875639$\\
\texttt{I1.0.0.0.0@5.0.0} & $-17477019940671$ & $28812694006037$ & $22805977977281$\\
\texttt{I1.0.0.0.0@6.0.0} & $-29000000000000$ & $29000000000000$ & $21527755869870$\\
\texttt{I1.0.0.0.1@3.0.0} & $4574082614417$ & $13188715313033$ & $24810498391057$\\
\texttt{I1.0.0.0.2@3.0.0} & $-18032606110867$ & $7670627358086$ & $29000000080000$\\
\texttt{I1.0.0.0@0.0.0} & $28640999821727$ & $19099469105516$ & $21557197363106$\\
\texttt{I1.0.0.0@1.0.0} & $16847508100569$ & $19286775099479$ & $20360239159502$\\
\texttt{I1.0.0.1@0.0.0} & $28585862134319$ & $3066312737010$ & $21490654363847$\\
\texttt{I1.0.0.1@1.0.0} & $17057345380603$ & $3253618730974$ & $20392995196527$\\
\texttt{I1.0.0.2@0.0.0} & $4012551049202$ & $-2561917981890$ & $25562186235464$\\
\texttt{I1.0.0.2@1.0.0} & $-7510429010127$ & $-2374611987927$ & $24471786058357$\\
\texttt{I1.0.0.3@0.0.0} & $3864005462964$ & $26438082018110$ & $29000000080000$\\
\texttt{I1.0.0.3@1.0.0} & $-7658974596365$ & $26625388012073$ & $27990957617030$\\
\texttt{I1.0.0.4@0.0.0} & $19035282812519$ & $12453405785384$ & $14799062280465$\\
\texttt{I1.0.0.4@1.0.0} & $7512302753191$ & $12640711779347$ & $13692014905980$\\
\texttt{I1.0.1.1@0.0.0} & $28790162719966$ & $-12966843631495$ & $21653602931323$\\
\texttt{I1.0.1.2@0.0.0} & $4167823084965$ & $-18540509106124$ & $25657694426615$\\
\texttt{I1.0.1.3@0.0.0} & $4019277498726$ & $10459490893876$ & $29000000080000$\\
\texttt{I1.0.2.2@0.0.0} & $-20622214218026$ & $-23353785427152$ & $29000000080000$\\
\texttt{I1.0.3} & $-4198452018088$ & $21661387087406$ & $21516504689133$\\
\texttt{I1.0.4} & $10272885308481$ & $7171468635660$ & $6843129353562$\\
\texttt{I1.0.5} & $9699080624400$ & $7217763207385$ & $6542730895431$\\
\texttt{I1.0.6} & $9695498754564$ & $7424301243122$ & $6505691883126$\\
\texttt{I1.1.1.1@0.0.0} & $29000000000000$ & $-29000000000000$ & $21757481480797$\\
\texttt{I1.1.2} & $-4409519918228$ & $-23371769281099$ & $17866126738629$\\
\texttt{I1.1.3} & $-4409519918228$ & $5628230718901$ & $21385154948402$\\
\texttt{I1.1.4} & $10061817408341$ & $-8651235142758$ & $6688180859106$\\
\texttt{I1.1.5} & $9698465314347$ & $-9025845751207$ & $6480253712959$\\
\texttt{I1.2.2} & $-29000000000000$ & $-29000000000000$ & $21927736822003$\\
\texttt{I1.2.3} & $-29000000000000$ & $0$ & $25463886791098$\\
\texttt{I1.2.4} & $-14528662673431$ & $-14275099382613$ & $10720906486489$\\
\texttt{I1.2.5} & $-14887648288378$ & $-14658442949154$ & $10582671498541$\\
\texttt{I1.3.3} & $-29000000000000$ & $29000000000000$ & $29000000080000$\\
\texttt{I1.3.4} & $-14364504655069$ & $14720534138341$ & $14358341299739$\\
\texttt{I1.4.4} & $-57325346861$ & $769384313405$ & $-371401337836$\\
\texttt{L.0.0.1@0.0.0} & $231060734639$ & $-5500240483611$ & $1007370703027$\\
\texttt{L.0.0.2@0.0.0} & $-11073388773$ & $-3365281683636$ & $1397747320743$\\
\texttt{L.0.0.3@0.0.0} & $-11073388773$ & $-3365281683636$ & $1475967894125$\\
\texttt{L.0.0.3@0.1.0} & $-273669909181$ & $-2025828311432$ & $812976283011$\\
\texttt{L.0.0.3@0.2.0} & $-287901545306$ & $-686374939229$ & $274167114038$\\
\texttt{L.0.0.4@0.0.0} & $-5409862613$ & $-3406060678541$ & $1425555365090$\\
\texttt{L.0.0.4@0.1.0} & $-118948505932$ & $-1855286211103$ & $654460973041$\\
\texttt{L.0.0.4@0.2.0} & $-255326892456$ & $-206538035737$ & $69123722778$\\
\texttt{L.0.0.4@1.0.0} & $-811621490843$ & $-3247904174813$ & $1071094825274$\\
\texttt{L.0.0.4@1.1.0} & $-1017123833101$ & $-1599155999447$ & $224882041996$\\
\texttt{L.0.0.4@1.2.0} & $-1217216312745$ & $49592175920$ & $-621330741283$\\
\texttt{L.0.0.5@0.2.0} & $431398287704$ & $-627443215911$ & $717653796581$\\
\texttt{L.0.0.5@1.2.0} & $-259312239655$ & $-371313004254$ & $275178453753$\\
\texttt{L.0.1.1@0.0.0} & $-178771056762$ & $-4669503512036$ & $1102511978400$\\
\texttt{L.0.1.2@0.0.0} & $-5536694387$ & $-2949913197848$ & $961832335972$\\
\texttt{L.0.1.2@0.1.0} & $-227799606648$ & $-1665025069916$ & $335461492744$\\
\texttt{L.0.1.3@0.0.0} & $-5536694387$ & $-2949913197848$ & $1088976249957$\\
\texttt{L.0.1.3@0.1.0} & $-227799606648$ & $-1665025069916$ & $474355032155$\\
\texttt{L.0.1.4@0.1.0} & $-263204065494$ & $-1704935559674$ & $481225694702$\\
\texttt{L.0.2.2@0.0.0} & $0$ & $-469933730059$ & $120709552152$\\
\texttt{L.0.2.2@0.1.0} & $0$ & $0$ & $-130332579750$\\
\texttt{L.0.2.3@0.1.0} & $0$ & $0$ & $80000$\\
\texttt{L.0.2.4@0.1.0} & $-10986224813$ & $-104099661683$ & $-5493032406$\\
\texttt{L.0.5} & $3581869836$ & $-676471765796$ & $56140053190$\\
\texttt{L.0.6} & $0$ & $0$ & $54349118272$\\
\texttt{L.1.1.1@0.0.0} & $-106795670436$ & $-4320573718188$ & $705854945644$\\
\texttt{L.1.1.2@0.0.0} & $0$ & $-2534544712061$ & $570794168175$\\
\texttt{L.1.2.2@0.0.0} & $0$ & $-49028549885$ & $-458631784144$\\
\texttt{L.1.5} & $1790934918$ & $-204747100819$ & $-395646836300$\\
\texttt{L.1.6} & $0$ & $0$ & $-361294226371$\\
\texttt{L.2.4} & $426255938583$ & $1983448294057$ & $16862580894$\\
\texttt{L.2.5} & $101322101544$ & $1565840718077$ & $-144589024851$\\
\texttt{L.2.6} & $108485841216$ & $1761633144306$ & $-105759077627$\\
\texttt{L.3.4} & $574801524822$ & $2143027601842$ & $200514877009$\\
\texttt{L.3.5} & $0$ & $1815708405860$ & $-39516817185$\\
\texttt{L.4.4} & $-65315805286$ & $1677695872580$ & $-34020675548$\\
\texttt{L.4.5} & $-152899503907$ & $863158850397$ & $-76449671953$\\
\texttt{V0x0.0} & $-280410026369$ & $1756443998027$ & $-228540296590$\\
\texttt{V0x0.0.0} & $886755455566$ & $-256130211656$ & $466504011262$\\
\texttt{V0x0.1} & $-130059374940$ & $1395640756511$ & $282262537270$\\
\texttt{V0x0.2} & $-346506136066$ & $-269384313405$ & $3417738779$\\
\texttt{V0x0.3} & $-420778929186$ & $-269384313405$ & $-142416734324$\\
\texttt{V0x1.0} & $-9767392196075$ & $-6776694930704$ & $-6958814748845$\\
\texttt{V0x1.0.0} & $11522980059329$ & $-187305993963$ & $1095949322900$\\
\texttt{V0x1.1} & $-9766776886022$ & $9256461437802$ & $-6929076712936$\\
\texttt{V0x1.2} & $14812350350229$ & $14884692156703$ & $-10998149573288$\\
\texttt{V0x1.3} & $14886623143348$ & $-14115307843297$ & $-14503558977449$\\
\texttt{V0x2.0} & $-9817553393879$ & $-10156088328303$ & $-9428616785115$\\
\texttt{V0x2.0.0} & $19150886727213$ & $19489421661636$ & $5223613328103$\\
\texttt{V0x2.1} & $14705698575918$ & $-10210653572574$ & $-14752142565914$\\
\texttt{V0x2.2} & $14916608642658$ & $-14434759821072$ & $-14362852677302$\\
\texttt{V0x2.3} & $-18329979248609$ & $-17843911671697$ & $-14683197694957$\\
\end{longtable}
\endgroup

\subsection{Optimal auxiliaries under the four skew inequalities}

For fixed columns \(A,B,V\) the choice of \(U,R,H_*\) above
has a simple extremal property. In this subsection let
\[
 b_0=\mu(B),\qquad d_0=\mu(A),\qquad v_0=\mu(V).
\]
The only requirements on these costs are
\(0\le b_0\le d_0\le 2v_0\). Appendix~G verifies the requirements,
as does the Lean check on its own intervals.

Fix a row. Let \(u,r,h\) be any nonnegative alternative values
of \(U,R,H_*\) obeying all four inequalities in \eqref{y:sign}.
Write \(y=r+h/2\). The bounds on \(B\) and \(A\) imply
\[
 y\ge P-B,\qquad
 h\ge5(P-A)/4,\qquad y\ge 5(P-A)/8.
\]
Thus \(y\ge x\). Moreover \(A-P\le u+y-4h/5\) gives
\(U\le u+y-x\). The last inequality of \eqref{y:sign} implies
\[
 h\ge 2y-3P/4-5V/2+5u/4 \ge 2x-3P/4-5V/2,
\]
hence \(h\ge H_*\). Now
\[
 \begin{aligned}
 &(b_0u+d_0r+v_0h)-(b_0 U+d_0 R+v_0 H_*)\\
 &\quad=b_0(u+y-x-U)+(d_0-b_0)(y-x)
             +(v_0-d_0/2)(h-H_*)\ge0.
 \end{aligned}
\]
Integration proves optimality for these fixed columns. The result
uses feasibility, checked separately on every row. It does not claim
optimality over all choices of \(A,B,V\) or all skew matrices.
Theorem~\ref{thm:rays} below improves the integral by changing
the free factors while keeping these three columns fixed.
In Lean, \path{finite1169/LeastSkew.lean} proves the comparison via
the active equalities in the maxima. The declaration
\texttt{LXIV.Skew.minimum} in \path{finite1169/LeastCatalog.lean}
applies it to each of the 3441 rows.

\paragraph{Finding the coefficients.}
For a trial matrix \(J\), atom vector \(b\) and upper bounds on
the three means, the constraints on the signed coefficients and
the free values on each row are linear. We maximize the mean
of the leading column minus the sum of those upper bounds times
the corresponding means of the free columns. Those means are
nonnegative, so this gives a lower bound. We retain \(J,b\) and the repeated column of the earlier
\(0.118\) project, and determine new signed coefficients on a
refined subdivision. The verification starts afresh from
the integer coefficients in Table~\ref{y:weights}. It does not
use the performance of any optimizer.

\subsection{Comparison with earlier product constructions}\label{sec:length}

Droll's \href{https://hexagonmath.org/pdf/2611.01394v1\#page=31}{Lemma~8.1}
uses the alternating residuals \(R_0=P\), \(R_1=(D_1-P)_+\) and
\(R_j=(R_{j-2}-D_j)_+\) for \(j\ge2\).
Wang's \href{https://hexagonmath.org/pdf/2612.00686v1\#page=31}{Section~7.1}
already permits finite signed sums of products, with one controlled
factor in each term. His numerical construction uses seven stages
and a layer integral for the terminal residuals. The skew correction
in \eqref{appA:kernel} belongs to this general class. It was also
used in the earlier \(0.1180\) calculation of this project. The
following observations identify exactly what the correction achieves.

\paragraph{Finite normal form.}
On a finite type space \(I\) with prime atom \(\pi\), let
\(P=\mathbf 1_{\{\pi\}}\) and let \(\mathcal D\) be a real vector
space of controlled functions on \(I\). By exchanging the two
factors where necessary, every symmetrized signed comparison can be
written as \(\mathrm{Sym}\,M\), with \(M(\cdot,y)\in\mathcal D\)
for every \(y\). Suppose \(\mathrm{Sym}\,M\le P\otimes P\).
Then \(M\) has an exact presentation
\[
 M(x,y)=A(x)P(y)-D(x)^t F(y),\qquad
 A\le P+b^t F,\qquad D\ge bP+JF
\]
with \(F\ge0\), \(J^t=-J\) and \(A,D_u\in\mathcal D\).
Indeed, index the auxiliary coordinates by \(u,v\in I\setminus\{\pi\}\)
and put
\[
 \begin{aligned}
 A&=M(\cdot,\pi),& D_u&=-M(\cdot,u),& F_u(x)&=\mathbf1_{x=u},\\
 b_u&=-M(\pi,u),& J_{uv}&=(M(u,v)-M(v,u))/2 .
 \end{aligned}
\]
The bound on \(A\) is the comparison on pairs containing \(\pi\).
The bound on \(D_u(v)\) reads \(M(v,u)+M(u,v)\le0\), and the
bound on \(D_u(\pi)\) is an equality. The converse follows by
cancelling the skew terms as in \eqref{appA:kernel}.
Thus a skew correction with arbitrarily many coordinates gives
precisely the finite comparison condition.
The point of \eqref{y:sign} is that three auxiliary coordinates
suffice on a table with \(3440\) composite rows.

\paragraph{Exact length of this comparison.}
Define the length of a symmetric kernel to be the least number
of products of real functions whose symmetrization equals the kernel.
Our kernel has length exactly three. For the upper bound combine
the occurrences of \(A\) to obtain
\[
 K=\mathrm{Sym}\{A\otimes(P-R)-B\otimes U-V\otimes H_*\}.
\]
For the lower bound use zero-based indices within each list.
Take rows \(0,1,5\) in degree \(2\) and rows \(4,5,6\) in degree \(3\).
Let \(Z\) be the matrix of \(8\cdot10^{12}(A,B,V,U,R,H_*)\)
on these rows. To make the small rank check independent of the
large integration calculation, the six rows are given here in full.
\begin{center}
\begingroup\setlength{\tabcolsep}{3.2pt}\scriptsize
\begin{tabular}{rrrrrr}
\toprule
\(A\)&\(B\)&\(V\)&\(U\)&\(R\)&\(H_*\)\\
\midrule
0&0&640000&0&0&0\\
1683620720696&0&841811000352&1683620720696&0&0\\
9092985146784&2626528293784&4546493213392&9092985146784&0&0\\
0&$-2996884867592$&6652546308112&0&2996884867592&0\\
522526442288&$-522526442288$&418023713832&0&522526442288&0\\
$-8$&$-3759469840480$&12528112598928&0&3759469840475&10\\
\bottomrule
\end{tabular}\endgroup
\end{center}
Here \(\det Z\equiv393\pmod{1009}\).
On these rows \(2(8\cdot10^{12})^2 K=-Z\Pi Z^t\) with \(\Pi\)
the permutation matrix for \((1\,5)(2\,4)(3\,6)\) in one-based
column notation. This restriction has rank six. A symmetrized
product has rank at most two. Since \(P\) vanishes on the selected
rows, three auxiliary coordinates are necessary even if all the
controlled columns may be replaced. The Lean declaration
\path{G1169.RankWitness.exact_length} proves the assertion directly
on the table using an integer right inverse up to scale.
The conclusion concerns exact representation of this kernel.
A stage in a residual construction is a different unit of measurement.

\clearpage
\subsection{Excluding one product even after changing the kernel}
\label{sec:single}

A different question asks whether \emph{some} positive comparison on
these labels could use just one product. We give an exact criterion
in the finite setting and a certificate excluding this possibility.

\paragraph{One-product criterion.}
Write \(m_i\ge0\) for the composite masses and retain the prime atom
of mass one. Fix a controlled function \(D\) with value \(a\) at the
atom and values \(d_i\) elsewhere. There exists a free function \(F\)
such that \(\mathrm{Sym}(D\otimes F)\le P\otimes P\) and
\(\mu(D)\mu(F)>0\) if and only if
\begin{equation}
 \text{all \(d_i\) have one weak sign},\qquad
 \left|\sum_i m_i d_i\right|<|a|.
 \tag{A.5}\label{y:one}
\end{equation}
Indeed, write \(b,f_i\) for the free values and
\(x=\sum m_i d_i,\ z=\sum m_i f_i\).
The inequalities off the prime pair give \(xz\le0\) and
\(az+bx\le0\). Hence \(ab\ge(a+x)(b+z)>0\). The two numbers
\(ab+bx\) and \(ab+az\) have positive product. If both were negative,
then \(bx\) and \(az\) would both be negative, contradicting
\(abxz\le0\). Thus \(-ab<bx<ab\), giving the strict bound in
\eqref{y:one}. If \(d_i>0>d_j\), the diagonal forces
\(f_i\le0\le f_j\), and \(d_i f_j+d_j f_i\le0\) then forces
\(f_i=f_j=0\). The two inequalities against the prime would give
\(b=0\). Conversely, take \(b=a/a^2\) and \(f_i=-d_i/a^2\).
The cross terms against the prime vanish. The composite pairs have
value \(-d_i d_j/a^2\le0\) and the mean is \(1-x^2/a^2>0\).

\paragraph{A certificate on 164 rows.}
Let \(c_i\) be the vector of the 115 label multiplicities in the order
of Table~\ref{y:weights}. The first coordinate counts the constant
label, so \(c_\pi=(1,0,\ldots,0)\). For arbitrary real coefficients
\(v\), put \(a=c_\pi v,\ d_i=c_i v\). The following table specifies
signed integers \(u_i,w_i\), zero elsewhere. For \(N=3\,484\,800\,000\)
they satisfy
\begin{equation}
 \sum_i u_i c_i=N c_\pi,\qquad
 \sum_i w_i c_i=-N c_\pi,\qquad
 \max(u_i,w_i)\le \tfrac{99}{100}N m_i .
 \tag{A.6}\label{y:prices}
\end{equation}
The identities are checked with integers. The last inequalities use
only the lower mass endpoints. For \(d_i\ge0\), multiply the two
identities by \(v\) to obtain \(|a|\le0.99\sum_i m_i d_i\).
Replacing \(v\) by \(-v\) covers the other sign. This rules out
\eqref{y:one} even with a completely free second factor.
This narrows the possible minimum length to \(\{2,3\}\).
Theorem~\ref{thm:two} below resolves the two-product case separately.
The obstruction is specific to the span of the displayed labels. The declarations
\path{G1169.Single.single_criterion} and
\path{G1169.Single.one_impossible} prove both steps in Lean.

\clearpage
\noindent\textbf{Integer prices for \eqref{y:prices}.}
Number the 3440 composite types from 1, sorting
\((k,c_{i,1},\ldots,c_{i,115})\) in increasing lexicographic
order. Use the label order in Table~\ref{y:weights}.
Each triple below gives \(i,u_i,w_i\). All columns use
\(N=3\,484\,800\,000\). The program \path{audit/one.py}
converts between this order and the order of the Lean rows.

\begin{center}
\begingroup
\fontsize{8.45}{10.1}\selectfont
\renewcommand{\arraystretch}{1.01}
\setlength{\tabcolsep}{2.8pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrr@{\hspace{12pt}}rrr@{\hspace{12pt}}rrr@{}}
\toprule
\(i\)& \(u_i\)& \(w_i\)& \(i\)& \(u_i\)& \(w_i\)& \(i\)& \(u_i\)& \(w_i\)\\
\cmidrule(r){1-3}\cmidrule(lr){4-6}\cmidrule(l){7-9}
1 & $810216000$ & $-972731088$ & 99 & $1742400$ & $0$ & 273 & $0$ & $-26825040$\\
2 & $805511520$ & $-836930160$ & 105 & $3136320$ & $0$ & 278 & $2221560$ & $0$\\
3 & $775368000$ & $-733819140$ & 106 & $9060480$ & $0$ & 279 & $45650880$ & $27746712$\\
4 & $880608960$ & $-846467412$ & 108 & $3136320$ & $0$ & 286 & $33628320$ & $20720376$\\
5 & $518015520$ & $-422357760$ & 118 & $4181760$ & $0$ & 386 & $0$ & $-4942080$\\
\addlinespace[1.9pt]
6 & $992471040$ & $-869750208$ & 123 & $2962080$ & $0$ & 410 & $1219680$ & $0$\\
7 & $388168968$ & $-236582208$ & 130 & $2439360$ & $0$ & 440 & $871200$ & $0$\\
8 & $1486991748$ & $-1257324768$ & 137 & $-8770080$ & $0$ & 500 & $348480$ & $0$\\
11 & $-33284196$ & $68650560$ & 145 & $9757440$ & $0$ & 502 & $871200$ & $0$\\
14 & $0$ & $60635520$ & 147 & $4878720$ & $0$ & 504 & $-43560$ & $0$\\
\addlinespace[1.9pt]
15 & $-177722622$ & $62726400$ & 148 & $4007520$ & $0$ & 509 & $-72600$ & $0$\\
16 & $-112924944$ & $0$ & 149 & $2787840$ & $0$ & 553 & $522720$ & $0$\\
17 & $-19863360$ & $27704160$ & 150 & $2787840$ & $0$ & 554 & $1219680$ & $0$\\
18 & $-4687056$ & $48612960$ & 152 & $2439360$ & $0$ & 560 & $871200$ & $0$\\
19 & $-20197320$ & $15562368$ & 153 & $14636160$ & $-14663880$ & 561 & $1568160$ & $0$\\
\addlinespace[1.9pt]
20 & $-92869920$ & $113604480$ & 159 & $17772480$ & $0$ & 567 & $696960$ & $0$\\
21 & $-42267720$ & $17511336$ & 162 & $42863040$ & $0$ & 568 & $696960$ & $0$\\
22 & $-142789680$ & $23522400$ & 164 & $29098080$ & $0$ & 570 & $1393920$ & $0$\\
24 & $-23696640$ & $0$ & 165 & $11674080$ & $-60635520$ & 576 & $696960$ & $0$\\
25 & $0$ & $58370400$ & 166 & $9757440$ & $0$ & 578 & $871200$ & $0$\\
\addlinespace[1.9pt]
26 & $-139234095$ & $154028160$ & 169 & $8015040$ & $0$ & 580 & $-885720$ & $0$\\
28 & $-242898546$ & $259094880$ & 172 & $2265120$ & $0$ & 583 & $522720$ & $0$\\
29 & $-18117693$ & $31363200$ & 174 & $20386080$ & $0$ & 652 & $0$ & $-15842952$\\
30 & $-184708920$ & $166399200$ & 175 & $36067680$ & $0$ & 660 & $3833280$ & $0$\\
31 & $-31594068$ & $14826240$ & 176 & $7840800$ & $-27704160$ & 698 & $0$ & $-11903760$\\
\addlinespace[1.9pt]
32 & $-93132006$ & $98794080$ & 177 & $4530240$ & $0$ & 700 & $696960$ & $0$\\
33 & $-32597400$ & $9884160$ & 178 & $7492320$ & $-31363200$ & 701 & $1393920$ & $0$\\
34 & $-4536774$ & $0$ & 180 & $14113440$ & $0$ & 702 & $1742400$ & $0$\\
35 & $-68999040$ & $52025400$ & 184 & $5575680$ & $0$ & 703 & $-12806640$ & $0$\\
36 & $-32757120$ & $0$ & 188 & $11674080$ & $0$ & 724 & $522720$ & $0$\\
\addlinespace[1.9pt]
37 & $-94967334$ & $127717920$ & 189 & $6795360$ & $0$ & 726 & $-94380$ & $0$\\
39 & $-60940440$ & $64817280$ & 190 & $4181760$ & $-63162000$ & 741 & $2265120$ & $0$\\
40 & $-100177110$ & $35050968$ & 196 & $6534$ & $0$ & 829 & $-537240$ & $0$\\
42 & $-12283920$ & $0$ & 199 & $37984320$ & $-52025400$ & 876 & $1742400$ & $0$\\
43 & $-84164454$ & $220239360$ & 200 & $14287680$ & $0$ & 905 & $1916640$ & $0$\\
\addlinespace[1.9pt]
44 & $-11528880$ & $40946400$ & 201 & $7143840$ & $-3468024$ & 911 & $4181760$ & $0$\\
45 & $-11848320$ & $79453440$ & 204 & $2787840$ & $0$ & 924 & $3833280$ & $-20720376$\\
46 & $-512091360$ & $431766720$ & 205 & $20734560$ & $0$ & 934 & $-1379400$ & $0$\\
48 & $-65695014$ & $0$ & 212 & $3136320$ & $0$ & 1006 & $3659040$ & $0$\\
49 & $-328268160$ & $321472800$ & 213 & $8712000$ & $0$ & 1009 & $1742400$ & $0$\\
\addlinespace[1.9pt]
50 & $-187467720$ & $138006000$ & 215 & $21688040$ & $31685904$ & 1012 & $1742400$ & $0$\\
51 & $-12371040$ & $0$ & 220 & $2613600$ & $0$ & 1018 & $479160$ & $0$\\
52 & $-415468020$ & $222968808$ & 222 & $15536400$ & $28749600$ & 1021 & $871200$ & $0$\\
53 & $-209544654$ & $0$ & 229 & $0$ & $-109436580$ & 1085 & $2090880$ & $0$\\
54 & $-286588500$ & $92970180$ & 230 & $5749920$ & $0$ & 1286 & $-479160$ & $0$\\
\addlinespace[1.9pt]
56 & $2439360$ & $0$ & 233 & $24567840$ & $-17500500$ & 1306 & $-406560$ & $0$\\
60 & $8537760$ & $-15562368$ & 234 & $12719520$ & $0$ & 1383 & $-464640$ & $0$\\
61 & $11325600$ & $0$ & 237 & $7143840$ & $-683100$ & 1386 & $-1176120$ & $0$\\
62 & $5401440$ & $-2847456$ & 239 & $1916640$ & $0$ & 1628 & $-6656210$ & $0$\\
74 & $2270565$ & $0$ & 240 & $3659040$ & $0$ & 1642 & $-638880$ & $0$\\
\addlinespace[1.9pt]
75 & $6795360$ & $-5740752$ & 251 & $42514560$ & $0$ & 1665 & $-348480$ & $0$\\
76 & $867933$ & $0$ & 261 & $0$ & $-12901680$ & 1688 & $-566280$ & $0$\\
84 & $595320$ & $0$ & 262 & $6722760$ & $0$ & 1745 & $-1655280$ & $0$\\
91 & $3659040$ & $0$ & 270 & $43731820$ & $89907840$ & 2231 & $-1472812$ & $0$\\
95 & $18295200$ & $-52913520$ & 271 & $0$ & $-15531120$ &  & & \\
\bottomrule
\end{tabular*}
\endgroup
\end{center}

\clearpage
\subsection{Separation from three-term alternating comparisons}
\label{sec:chains}

Keep \(\mathcal D\), the 115 labels and the masses of
Section~\ref{sec:single}. We impose every row inequality also at the
prime atom. The composite masses \(m_i\) may vary independently in
the intervals of \path{YCost2.lean} through \path{YCost8.lean}.
The lower endpoints are written \(\ell_i\). All statements in this
subsection concern this finite problem.

\begin{mainresult}\label{thm:chains}
Let \(A',B',C'\in\mathcal D\) have arbitrary real coefficients.
Allow arbitrary residuals \(R',S'\ge0\) satisfying
\begin{equation}
 A'\le P+R',\qquad B'\ge P-S',\qquad C'\ge R'.
 \tag{A.7}\label{y:chain}
\end{equation}
Then \(A'\otimes P-B'\otimes R'-C'\otimes S'\) has nonpositive
integral. Interchanging the slots of any terms or symmetrizing
preserves the integral. On the same data the three coupled products
in \eqref{appA:kernel} have integral greater than \(0.001264213265\).
\end{mainresult}

The positive assertion follows from \eqref{y:corner} below. For
the other assertion write \(a,b,c,r,s\) for the integrals of
\(A',B',C',R',S'\), respectively. We exhibit five nonnegative
measures \(U_0,V_0,W_0,L_0,L_1\) which agree with \(\mu\) on
\(\mathcal D\). Their masses at the prime are respectively
\(0,0,0,1.99,2.01\), and
\[
 U_0\le 2.01\mu,\qquad V_0\le 1.79\mu+0.1W_0,\qquad
 L_0\le1.99\mu,\qquad L_1\le 2.2\mu .
\]
Integrating the first and third inequalities in \eqref{y:chain}
against \(U_0\) gives \(a\le \min(2.01r,c)\). Also
\[
 a\le V_0(R')\le1.79r+0.1W_0(R')\le1.79r+0.1c .
\]
Integration of the second inequality against \(\mu,L_0,L_1\) gives
\[
 b+s\ge1,\qquad b+1.99s\ge1.99,\qquad b+2.2s\ge2.01.
\]
We have \(c\ge r\ge0\). To see \(br+cs\ge a\), consider three ranges.
\begin{itemize}
\item For \(c\le1.99r\) and \(s\le1\), use
\(br+cs\ge1.99r(1-s)+cs\ge c\).
For \(s\ge1\) use \(br+cs\ge r+(c-r)s\ge c\).
\item For \(1.99r\le c\le2.2r\) and \(s\le0.1\), use
\(br+cs\ge2.01r+(c-2.2r)s\ge1.79r+0.1c\).
For \(s\ge0.1\) use
\(br+cs\ge1.99r+(c-1.99r)s\ge1.791r+0.1c\).
\item For \(2.2r\le c\) use \(br+cs\ge2.01r+(c-2.2r)s\ge2.01r\).
\end{itemize}
No division by a residual mass is needed.

\paragraph{Scope.}
For Droll's Lemma~8.1 on this table with both slots unrestricted,
the case \(s=2,\tau=1\) takes \(C'=\Pi\). For \(s=2,\tau=2\)
absorb \(\Pi\) into \(B'\), take \(S'=0\) and let \(C'\) be any
constant dominating \(R_1\). For \(s=3,\tau=3\) take
\(C'=D_3+\Pi\). In each case \eqref{y:chain} holds. The theorem
does not treat general longer comparisons or caps imposed only on
restricted sets. Wang's general signed-product class includes the
positive example.

\clearpage
\paragraph{Reproducing the five measures.}
For each composite type write the respective masses as
\(m_i+u_i,m_i+v_i,m_i+w_i,m_i-p_i,m_i-q_i\).
The required moment identities are
\[
 \sum_i z_i c_i=\gamma_z c_\pi,\qquad
 (\gamma_u,\gamma_v,\gamma_w,\gamma_p,\gamma_q)=(1,1,1,0.99,1.01).
\]
Here is a short rational certificate. It yields the pointwise bounds
\[
 \begin{gathered}
 -\ell_i\le u_i\le1.01\ell_i,\quad p_i=0.99u_i,\quad
 -1.2\ell_i\le q_i\le\ell_i,\\
 v_i,w_i\ge-\ell_i,\qquad v_i-0.1w_i\le0.89\ell_i .
 \end{gathered}
\]
Since \(m_i\ge\ell_i\), these imply all the asserted inequalities.

Set the five charges to zero where \(\ell_i\le10^{-9}\).
Sort the remaining 2194 records lexicographically by the number of
factors and then by the count vector, with columns in the ASCII
order of their names in Table~\ref{y:weights}. Decode the word below
as Base64, ignoring whitespace, then decompress the zlib stream.
Each byte gives four base-four digits, least significant first,
for \(u_i,q_i,v_i,w_i\) in that order.
\begingroup\fontsize{8.8}{10.6}\selectfont
\begin{verbatim}
eNrtVcFuFDEMddSElmqkJqytUdGu+IVdqau9bJVfK5+A1PmJfsVw6K0SPRD1wIFfgFNPaHh2ZpcpFAFF
4oRnNuM49vOzk2hLKXeQe3+1bSgT5T7nTPpSsz3Zbptt3jY3TT4ZMqbNu5vhZhiGRbdapCKlJ4EQtVJE
upR05j6EssK3K0UOTySvy2sph9J1UtZtkVaq5E4HyaeS5LSaNjoU+UxlkAOg41kgHnagZ6gWgVmrbupe
2ixFzYyhdFnMZ51BJCPBxyKbXO7vEXC3S1wkb7pWg6oB5Ros582rPAy53bQhyAPhOH4tXF+TIMHUEq5j
isJJ0ssUWZsQuLpzis+lE76El3bomSHHWzLImKx9+uGZqqxhkauVqEOokNnwobOqBBqpQI6rWuQaSkra
0jSTW5hiV8iJI0AvwU2W4MVf+AXzEqszi0/MREniW5CJl28ug5a6RAQfC8/ZYxYAYMmIIglJIpoRnaoV
U1JaTP38ogddKHhQjKO6KIDnpF7Uy5JoARxPBpbgrMs2uZBk4TXCyiMq4hxiUT55OhI68oaqeZnhjlSj
NPr08GqCVzrI5MVWRpeoXSCaU8+7GNm/EQ018UrhwniA3CJ/23+nVCoZxcdxV/9zoAc0+KwCSmMQY9ID
BbHi6LChTyzmYuVo5dAm+LKoF2eVUnJOs7TBnYmXfJ7P26vkRrd6v+A+PZxpNdGTTD3mS+a129f8uNQe
9f13hm/ifhE6UR6E+qkwvzcLPVn6n9D70fBgiZG0oaCpdfCC31o1wfkO3q4c64Wth1y30IOosad/Kf0f
2sdzzHuJ7V7bWeNkRn3ssQ3sa2WYVw17Y83wIrZQa9crps6iP10ddzSor/VMAzDWdhnG2DBLxmOwuVpv
+YyAOqcdyXoq9DWIHa/JwdkfmMlKMy4dkHP97zTo7zfgMamF7f8fdqI7YOWy/Jenylc+5sxM
\end{verbatim}
\endgroup
In the following array \(t\) is a separate unknown for each of the
three systems \(u\), \(q\), \((v,w)\). A digit 0 or 1 prescribes
the corresponding value. A digit 2 prescribes zero and a digit 3
gives a fresh unknown.
\[
\begin{array}{c|cc}
 &0&1\\\hline
 u_i&(-1+t)\ell_i&(1.01-t)\ell_i\\
 q_i&(-1.2+t)\ell_i&(1-t)\ell_i\\
 v_i&(-1+t)\ell_i&(0.89-t)\ell_i+0.1w_i\\
 w_i&(-1+t)\ell_i&\text{unused}
\end{array}
\]
Substitute into the moment identities and solve by rational
elimination. The three systems have unique solutions with
\(100,100,200\) unknowns, including \(t\). The respective values of
\(10^6t\) lie in \((1139,1140),(1682,1683),(3097,3098)\).
Checking all prescribed bounds, including those at the free entries,
finishes the proof. \hfill\(\square\)

The script \path{chains/compact.py} checks this reconstruction.
The proof of \path{G1169.Chain.separation} uses a second certificate
with common denominator \(216\cdot10^{16}\). It verifies all
\(5\cdot115\) moments and \(9\cdot3440\) inequalities by integer
arithmetic. The comparison uses the same real label span on both
sides, including all signs of the coefficients.

\clearpage
\subsection{Allowing a fourth alternating product}
\label{sec:fourpath}

\begin{mainresult}\label{thm:fourpath}
With the same types, masses and labels, let \(A',B',C',D'\in\mathcal D\).
Let \(R',S',T'\ge0\) satisfy
\begin{equation}
 A'\le P+R',\qquad P\le B'+S',\qquad
 R'\le C'+T',\qquad S'\le D'.
 \tag{A.8}\label{y:fourpath}
\end{equation}
Then \(A'\otimes P-B'\otimes R'-C'\otimes S'-D'\otimes T'\)
has nonpositive integral, with the same freedom of orientation as in
Theorem~\ref{thm:chains}.
\end{mainresult}

In Droll's Lemma~8.1 with the inequalities imposed on the whole
table, take the three residuals in order. For \(s=3,\tau=2\)
use \(D'=\Pi\). For \(s=4,\tau=4\) use \(D'=D_4+\Pi\).
Together with Theorem~\ref{thm:chains} this covers both endings
through step three. The case \(s=4,\tau=3\) still has five terms.

\paragraph{Proof.}
Again use lower case for integrals. Put \(L=2.068\) and define
\(f(s)=\max_j(\alpha_j-\beta_j s)\), where the pairs in order are
\[
 (2.01,2.2),\ (2.00606,2.092),\ (2.00284,2.05),\
 (2.001,2.034),\ (1.99,1.99).
\]
We have \(d\ge s,\ c+t\ge r,\ b+s\ge1\). We claim
\[
 b+d\ge L,\quad b\ge f(s),\qquad
 a\le h_i r+\sigma_i c+(L-h_i)t\quad (0\le i\le5),
\]
where \((h_i,\sigma_i)=(f(\sigma_i),\sigma_i)\) and
\[
 (\sigma_0,\ldots,\sigma_5)=(0,197/5400,23/300,23/200,1/4,1).
\]
These are the endpoints and successive intersections of the active
lines on \([0,1]\).

All auxiliary measures are nonnegative and agree with \(\mu\) on
\(\mathcal D\). Integrate \(P\le B'+D'\) against a measure with
prime mass \(L\). For the five lines integrate \(P\le B'+S'\)
against measures of prime mass \(\alpha_j\) dominated by
\(\beta_j\mu\). The first and last are \(L_1,L_0\) above.
The two endpoint bounds for \(a\) follow from
\(a\le U_0(R')\le\min(2.01r,c+2.01t)\).
For each interior vertex \((h,\sigma)\) we supply measures \(V,W\)
with zero prime mass, \(V\le h\mu+\sigma W\) and
\(\sigma W\le (L-h)\mu\). Now
\[
 a\le V(R')\le hr+\sigma W(R')
 \le hr+\sigma c+\sigma W(T')\le hr+\sigma c+(L-h)t .
\]

If \(t\ge r\), then
\[
 br+cs+dt=(b+d)r+(d-s)(t-r)+s(c+t-r)\ge Lr\ge a .
\]
Otherwise put \(x=r-t\), so \(0\le x\le c\). We have
\(br+cs+dt\ge bx+cs+Lt\). For \(0\le s\le1\) the last expression
is at least \(f(s)x+cs+Lt\), whose minimum occurs at one of
the six vertices and hence is at least \(a\). For \(s\ge1\)
use \(bx+cs\ge x+(c-x)s\ge c\) and the last vertex.

\clearpage
\paragraph{Certificate for the twelve measures.}
Use the same 2194 records, the same order and the same decoding
as in Section~\ref{sec:chains}. All omitted charges are zero.
The three successive blocks of 2194 bytes each give, in order,
\[
 (x_0,x_1,x_2,x_3),\quad (v_1,w_1,v_2,w_2),\quad
 (v_3,w_3,v_4,w_4).
\]
The composite masses are \(m_i-x_{ji}\) for the first block,
\(m_i+v_{ji},m_i+w_{ji}\) for the rest. In the first block the
prime masses are \(\alpha=L,2.00606,2.00284,2.001\) respectively.
Require \(\sum_i x_{ji}c_i=(\alpha-1)c_\pi\). For each pair require
\(\sum_i v_{ji}c_i=\sum_i w_{ji}c_i=c_\pi\).
\begingroup\fontsize{8.3}{9.4}\selectfont
\begin{verbatim}
eNrtGE2LHNfx9XyIltmgqV09J+2wWLunRJCwm0a3wPaEN3bLrEEPbVm0oTEbIsPqFAUtuihoEvYwykmjIHDrZA0heOcv5OARUW4bzCDv
IYdmCYFAbrEX4YuHTtV7r6dnVytLIU5ySGpmXterr1dV76t6EBEnT/FpcziZeJN6feIVRVEvJvXCW1v75ExxpijW6MfwCaHEYkC8coUU
0UPTapyBy/RLy84EC81S+65XQWEJE7xy+cpU2BrQxHQmU5YzygdWJb+5bRjvOAvUFE8R22VnYh5NQiam80WBTydkYf+mUeOhtgtibOfl
oBwNFh1dFJMJ/ybbeAyaHj4LzVWv4+jNjtYUZUd7WafTNmmRxPKAEGpIAJySVXjU9gziNc3TY/usQIa4a5mrnlepkB1tkDajU0N4sUKR
UmbG9nKvyfbYuLH1qI2yQ4iG1EtMFz+zxjpE9i6wq95im43/Ecg1T8NFD8CjsYD1OJsk0eaRtcdwx/OMI0zx2obUtqMxOLpx02igJXqp
i8eE75GXxrjxkcbpWKrTc8EbzQtTm6xtkkVQ92bgDDffYCFZ+kBQK9k151vTs5p19Orkxdue93ODVCoUvedd9+pPP6ummlna8C8wXrei
E6czsdo49aVGEo84IwlH6iahbJocKv3qk2dWlNY4TYBNHy3Gp3rYLmdYpyesQ+9RhXc6R1ke/gE5K/8C1F/Iq9tnfUo6UUW+5/13ABG4
WQTOIpQ7TZY7EmW5eQzbLh8JnpRuJb1cUo5QaseehD0/jbUXZLk2ZdbcSLValejpXMMUl1PMhCzdcqJ1XudzyYVFK3MmRBLjTS6bZovQ
o91u263rGEaw2SRWcyrr6GZPkYqUdnel19ttt/eJb6WsX812+5G1ui/LzXjBKjV55GaFz1IMYqQtTTq5r2MJv5xM/dlF9X/4d0Ge5wdc
Y4ih+J0K90QowpB/hAixslcXIqyPCvFlvThcOwzrPyScpEFnAPk43wHoL2ofYJxrLTOtgSCDFPZBY65lCMEhIEC6ClpqQiAZs0iqx8Qa
j9cwzMYZZBIhBwghl5iCVGmRQ/76fs7HxV8WdZhjjofpn9Y0Jp+TFNnhE6RYzdOQK5IFxL99/EumYGrKi6V7ZGwtwYMUqN6g7+KT1fcO
IBvf13lO/icFHqzi5HU+lgpbkQwGRbjwMXXCtVDrJNH8Get+QiF1u4gJJuCRyxCY7bW4e375/PAB0ZMk+/W1TGbDYOntzeHq7vBh+7eD
3V36fjhIlk4vDUhmMDAGkmzQ3/wIk7mzqk8RJOJ7j5kRDSKEQZRkycMhSYlBj6JLhBk1GMfjRKNIBPQ6uK9F0F32EQMfJclnw0QGHgLK
zSDLkCagD1evXv3+0tbW++e/o0TWnRNBpvz7d7JGb2vn4s23hll2qwf92+egfz97uLvbFVfxo0vnNzevnn/3x8NEb15riD/vDoabm39d
HuLmYOj3kmRAnos4IHOZbjRA+JkvKCu6LkBs9c5F6ifx6P2u2Op2I6VAgR9tiKFqYHJ3JIYXRPxA7fQy0dhZ/oEGGWH2m0Y0OC16H54W
FMbDxkjg4OLOzlIvTpJzotejsM8JgRQe7DWUB/5E+Fr4vxdaSHGfvuSBqKBWob8gh1YY6UFPiIiQzO8L0hJZJojHX9swDqJfIgxbQjzk
JzUDIQ7WAoDAQBYFd1SigjhWLO5T8DR+DLHqZeuie4V0lHiA/OixAZ8+ofDnxWsBxSFa3a5Y0l0ynFCzjMtCJDRAQftkTNZpNwSYaryf
mP34q85onXeCEONWn5bjweoweZOWIm8t5FWERi5JzC0KGnAboLxTk/J21bR0KawRrJAhRbMSRZFxM+5RFDED55A9VaNIxIKoDLZl6BHR
qEQutzblMVHIXsQ2VAWc7J5PVOZw9xlYAYf0ZqwZLIoj45KK7FBK+aWEr2J2zg1Bur4bz49oGozDHA77Ffs9Hj3imTEikfOsxYoL5bzb
yW9NVwCh3PIXAE7wW0THCXHsENW1AnFkshs54dik1XzJxyiKS/djVYZOWTeaKjK2/GmAgnNIKib3PZMDF7jPiaFMRS44EfscL1gwQVbo
FDNN4Pit2ShaR3rgTbeBIxDfpAqOMWZIAKsnJQyMbqlcNjBr9WuAiLJnliMvXmHzFEcuX9Hs3NllZdLIi9luhHUzZ7wtLPCii4xUxE9e
dqVsZKakq2KzuK04/AcheG7nhSBB0on7UnIE+DxJaeE4X0rHwROlp8yAVW0f+YHS1qgGQ5i+Fkj7zLkkOcgPxHClmAvFXLhXVSQrK1SD
hOHKHlUhdI8ffknlyV4xonNS7xtTKd0XkKNqA//jAAlds5rew68jVSSYpijV7TSE/QiwPuY3QL1AdQodo/xCcijp5OSKZB/ShOTTcRqO
iZSaYiP9ewp5jnp7vxgjVSTmvxIuHdbGTzQ+0RwHVUTpApNXET8ovlX9j1Is9hHDEHksqjcODjDdP8D820G6r9O0xUUKFgl+kS5UFcm7
D4onwKXZ6uHCTMHGb6W0h+xB/2n1SoW7MP9K85qlf3dId0Bfe4+DoawtNdunOq+euoaytkwvCj/jmkNsOa1rJnZ1WcGPqCc+nVvmx6kG
yxBWM93aDovOiYYxriJyQiDvZPqrh5BllhRkBzBZpmQJ4yZ1zLRDp7nR4oKtJVSjT6dYgjfuap3d+ID/Idp4F5OftjC5eRcCDc3TZPRN
fOvsfAc3vLPz8yRyj4aRrw43Om8s38MbtUFEBcIrPOAO0Nj35R5VJCKzpzkf61JAw5eNOeCLv0uHZUACCumjyPn1x+/cVDsYqZ2kQbUM
X6CxSegbsejNRyaxc1SRBFRBvNal3rwQVIjhJeZsUPBU4YC4RZXLSHyTxkdiCuQTtjx05maPKU+wVy2iQcMeQm2PDltNNQAwVwRWyt5H
nqtR6PVSmOJlemfRXZ6H1R5TkoJRG+RMy9xhZH1FqEOlGnfVutgeGW00V2h504ZsJBuzwQuiK4C5ARctgOQDzTZVJBXMLDilblDIY1AL
WSu5zcX/EG/QmrFi0i0/6V47ibixUelvbJglc+nSZW3gFqxC1HK3eKMENQsN8ztKc5ceHfn0USJyp7frqhMgio50j9wdYau6kggaMywj
OmPFEafMmcqCkJEQJw7+la60zORC1VT3qf22yu9zKpLZYPjqMuUd1SIjV5pFM35Gs+mb4Rm3ysDcDRhZRzm1XSuyfkyjaqJn43JQraFW
6xnMIrZpiUcc7kJVN8BJVcYM28EJFUlLVOXOEWgcVYXjojOMFTfsUROjr6hBZidi3eaFaGZhRqa6I1rXPLlWsU+XZTNvrv+8TLKIMK0V
snLiRWn/HwL5TzHk7FNOn7Js+PDiogS4kABXm/BJ9g/XtRHd
\end{verbatim}
\endgroup
For each of the four single columns and four pairs use a fresh
unknown \(\delta\). Digits 2 and 3 again give zero and a free
unknown respectively. Digits 0 and 1 set the lower and upper
endpoints, with \(\ell=\ell_i\) and the indices suppressed.
\[
\begin{array}{c|cc}
 &0&1\\\hline
 x&(1-\beta+\delta)\ell\ \text{(unused for \(x_0\))}&(1-\delta)\ell\\
 w&(-1+\delta)\ell&(L-h-\sigma-\delta)\ell/\sigma\\
 v&(-1+\delta)\ell&(h+\sigma-1-\delta)\ell+\sigma w
\end{array}
\]
Rational elimination gives unique solutions in \(100,100,100,100,
199,199,200,200\) unknowns. The floors of \(10^6\delta\) are
\(420,41,26,235,256,43,288,1296\) in order. Checking the bounds
with \(\delta=0\) on the resulting charges proves all the required
dominances since \(h+\sigma\in[1,L]\) at the interior vertices.
See \path{chains/compact4.py}. The Lean proof
\path{G1169.Alt4.separation_four} verifies another set of charges
by \(1380\) integer moment identities and \(79120\) inequalities.
\hfill\(\square\)

\clearpage
\subsection{Separation at every finite length}\label{sec:longpath}

We keep exactly the 3441 types, the 115 labels, and the intervals
of Section~\ref{sec:chains}. Write \(\mu F=\int F\,d\mu\) and
\(\mu_\pi=1\). Begin with \(A\otimes P\), where \(A\in\mathcal D\),
\(R\ge0\), \(A\le P+R\), and set \(S=P\). At each step choose
one of the following moves, with \(B,C\in\mathcal D\).
\[
\begin{array}{lll}
 R\le C+R',& R'\ge0 &\text{subtract }C\otimes S,\ \text{replace }R\text{ by }R',\\
 S\le B+S',& S'\ge0 &\text{subtract }B\otimes R,\ \text{replace }S\text{ by }S'.
\end{array}
\]
Every inequality holds on the whole table, including \(\pi\).
The steps need not alternate strictly. A residual may exceed the
positive part of the corresponding difference.

\begin{mainresult}\label{thm:longpath}
For every allowed \(\mu\), every finite sequence ending with
\(R=0\) or \(S=0\) has nonpositive integral. The same holds if
we stop earlier and subtract a matrix of integral at least
\eqref{y:guard} below. Any terms may be transposed, or the sum
symmetrized. On this table the three coupled products
\eqref{appA:kernel} have integral greater than \(0.001264213265\).
\end{mainresult}

A terminal constant covering either residual is a final move,
since \(1\in\mathcal D\). This includes both choices of terminal
side in Droll's Lemma~8.1 when the bounds hold on the full table.
The second assertion includes the seven clipped steps and the
level integral of Wang's Section~8.2, on the present types and
columns. The theorem leaves open changes to the space
\(\mathcal D\), bounds imposed only on subsets, and other signed
comparisons within Wang's Section~7.1. Transposition preserves the
integral. It can change the pointwise minorant property.

\paragraph{One minimum for the entire sequence.}
Write \(s=\mu S\) and let \(b\) be the sum of \(\mu B\) over
the moves so far in the second row. At each state put
\[
 t=b+s-1,\qquad \kappa=2.01,\qquad
 \xi=\min_j(b_j+\kappa s_j).
\]
Here \(t\) starts at zero and is nondecreasing. We split into
eight cases \(L\le\xi\le U\) in the table below. In each case we
use inequalities \(b+\beta s\ge\alpha\) valid at \emph{every} state.
One is immediate for \((\alpha,\beta)=(L,\kappa)\) when \(L\)
is finite. If a nonnegative measure \(\eta\) agrees with \(\mu\)
on \(\mathcal D\), has \(\eta_\pi=\alpha\) and satisfies
\(\eta\le\beta\mu\), integrate \(P\le\sum B+S\) against \(\eta\).

For finite \(U\) there is a stronger test using two states.
Take \(\gamma>0,\ \beta\ge\kappa\) and nonnegative
\(\theta,\eta\) satisfying
\[
 \left.\theta\right|_{\mathcal D}=(1+\gamma)\left.\mu\right|_{\mathcal D},
 \quad \left.\eta\right|_{\mathcal D}=\left.\mu\right|_{\mathcal D},
 \quad \theta\le\gamma\kappa\mu+\eta,\quad \eta\le\beta\mu.
\]
For \(i\le j\), integrate the bounds from \(P\) to \(S_i\)
and from \(S_i\) to \(S_j\) with \(\theta,\eta\), respectively.
Thus
\begin{equation}
 \theta_\pi\le (1+\gamma)b_i+\gamma\kappa s_i+
            (b_j-b_i)+\beta s_j
 = \gamma(b_i+\kappa s_i)+b_j+\beta s_j.
 \tag{A.9}\label{y:ordered}
\end{equation}

\clearpage
\paragraph{Extending the bound to earlier states.}
Choose \(i\) attaining \(\xi\).
If \(j<i\) and \(s_j\ge s_i\), then minimality and
\(\beta\ge\kappa\) imply \(b_j+\beta s_j\ge b_i+\beta s_i\).
Use \eqref{y:ordered} at \((i,i)\). If \(j<i\) and \(s_j\le s_i\),
then \(t_j\le t_i\) gives \(b_j+\kappa s_j\le b_i+\kappa s_i\).
Use \((j,j)\). This proves \(b+\beta s\ge\theta_\pi-\gamma U\)
at every state. The minimum over the sequence allows one pair of
measures to give an inequality even before the minimum is attained.

\paragraph{Interpolating signed measures.}
For each case we give a polygonal path
\((t,\sigma(t),W_t)\) from \((0,1,W_0)\) to \((T,0,0)\), with
\(W_0(\{\pi\})=1\), strictly increasing first coordinate and
strictly decreasing second coordinate. The signed measures \(W_t\)
annihilate \(\mathcal D\). For each segment use one of the
preceding bounds, with \(\beta>1\), and impose at its two ends
\[
 t\le\alpha-1-(\beta-1)\sigma(t),\qquad W_t\le\sigma(t)\mu .
\]
For consecutive vertices with \(t<u\), also impose
\(W_u-W_t\le(u-t)\mu\). Continue by zero for \(t\ge T\).
The last bound holds for every \(0\le t\le u\) by interpolation
and addition. At a state on the segment,
\[
 \alpha-1-(\beta-1)s\le t\le\alpha-1-(\beta-1)\sigma(t).
\]
Thus \(W_t\le s\mu\), and \(S=0\) implies \(W_t=0\).

\paragraph{Summation along the sequence.}
Put \(r=\mu R\) and
\(H=s r-W_t(R)\). Initially \(\mu-W_0\) is nonnegative, agrees
with \(\mu\) on \(\mathcal D\), and assigns zero mass to \(\pi\).
Integrating \(A\le P+R\) gives \(\mu A\le H\). On changing
\(R\), integrate \(R\le C+R'\) against \(s\mu-W_t\) to obtain
\(H-H'\le s\mu C\). On changing \(S\),
\[
 H-H'=(s-s')r+(W_{t'}-W_t)(R)
 \le(s-s'+t'-t)r=r\mu B.
\]
The right sides are exactly the integrals subtracted.
At either ordinary endpoint \(H=0\). Summing proves the first assertion.

\paragraph{Terminal layers.}
Use the distinct positive values of \(R,S\) with zero adjoined
as endpoints of intervals of widths \(\Delta u_i,\Delta v_j\).
At their left endpoints write \(a_i=\mu\{R>u_i\}\) and
\(b_j^*=\mu\{S>v_j\}\). The cost in
\href{https://hexagonmath.org/pdf/2612.00686v1\#page=36}{Wang's (8.3)}
is
\begin{equation}
 \mu(1)\sum_{i,j}\Delta u_i\,\Delta v_j \min(a_i,b_j^*).
 \tag{A.10}\label{y:guard}
\end{equation}
At the first remaining indices, if \(a_i\ge b_j^*\), subtract
the constant \(\Delta u_i\) from \(R\) and take the positive part.
The cost \(\mu(1)\Delta u_i\,\mu S\) accounts for the entire
remaining row, since \(b_{j'}^*\le b_j^*\) for \(j'\ge j\).
Otherwise remove the column by a constant move on \(S\).
One residual eventually vanishes. This realizes \eqref{y:guard}
exactly in integral. The positive assertion is \eqref{y:corner}.

\clearpage
\paragraph{Rational input for the eight paths.}
Each numbered entry gives \((a,\beta,\gamma)\). For
\(\gamma=0\) use the one-measure test with \(\eta_\pi=a\)
and \(\alpha=a\). Otherwise use \(\theta_\pi=a\) in
\eqref{y:ordered}, giving \(\alpha=a-\gamma U\).
Every decimal in these two tables denotes an exact rational.
\begingroup
\newcommand{\pathtriple}[4]{\textcolor{Teal}{#1}& #2& #3& #4}
\newcommand{\pathplan}[4]{\textcolor{Teal}{#1}&\(#2\)&\(#3\)& #4}
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}rrrr@{\hspace{4.2mm}}rrrr@{\hspace{4.2mm}}rrrr@{}}
\toprule
\(i\)& \(a\)& \(\beta\)& \(\gamma\)&
\(i\)& \(a\)& \(\beta\)& \(\gamma\)&
\(i\)& \(a\)& \(\beta\)& \(\gamma\)\\
\midrule
\pathtriple{1}{1.991610}{1.99161}{0.000} &
\pathtriple{16}{4.014337}{2.230}{1.000} &
\pathtriple{31}{12.064282}{4.000}{5.000}\\
\pathtriple{2}{1.998460}{2.020}{0.000} &
\pathtriple{17}{4.018791}{2.320}{1.000} &
\pathtriple{32}{12.078791}{7.000}{5.000}\\
\pathtriple{3}{2.001210}{2.034}{0.000} &
\pathtriple{18}{5.008366}{2.130}{1.500} &
\pathtriple{33}{18.023558}{2.500}{8.000}\\
\pathtriple{4}{2.002860}{2.050}{0.000} &
\pathtriple{19}{5.014333}{2.230}{1.500} &
\pathtriple{34}{18.040500}{2.800}{8.000}\\
\pathtriple{5}{2.006080}{2.092}{0.000} &
\pathtriple{20}{5.019066}{2.320}{1.500} &
\pathtriple{35}{18.054948}{3.300}{8.000}\\
\pathtriple{6}{2.010910}{2.180}{0.000} &
\pathtriple{21}{6.027746}{2.500}{2.000} &
\pathtriple{36}{18.066016}{4.000}{8.000}\\
\pathtriple{7}{2.017800}{2.400}{0.000} &
\pathtriple{22}{8.006535}{2.130}{3.000} &
\pathtriple{37}{18.082288}{7.000}{8.000}\\
\pathtriple{8}{2.036100}{3.200}{0.000} &
\pathtriple{23}{8.009879}{2.170}{3.000} &
\pathtriple{38}{18.095439}{12.000}{8.000}\\
\pathtriple{9}{2.044800}{4.000}{0.000} &
\pathtriple{24}{8.013669}{2.230}{3.000} &
\pathtriple{39}{26.034643}{2.800}{12.000}\\
\pathtriple{10}{2.062620}{12.000}{0.000} &
\pathtriple{25}{8.028285}{2.500}{3.000} &
\pathtriple{40}{26.050191}{3.300}{12.000}\\
\pathtriple{11}{2.671076}{2.079}{0.333} &
\pathtriple{26}{8.040363}{2.800}{3.000} &
\pathtriple{41}{26.063270}{4.000}{12.000}\\
\pathtriple{12}{2.674678}{2.130}{0.333} &
\pathtriple{27}{12.017023}{2.320}{5.000} &
\pathtriple{42}{26.084159}{7.000}{12.000}\\
\pathtriple{13}{2.679827}{2.230}{0.333} &
\pathtriple{28}{12.027306}{2.500}{5.000} &
\pathtriple{43}{26.098283}{12.000}{12.000}\\
\pathtriple{14}{3.348186}{2.230}{0.667} &
\pathtriple{29}{12.042919}{2.800}{5.000} &
\multicolumn{4}{l}{}\\
\pathtriple{15}{4.008600}{2.130}{1.000} &
\pathtriple{30}{12.055618}{3.300}{5.000} &
\multicolumn{4}{l}{}\\
\bottomrule
\end{tabular}
\end{center}

Take the indicated entries in order of \emph{increasing} \(\sigma\),
so that \(t\) runs backwards. A star means
\((\alpha,\beta)=(L,\kappa)\). Either adjoining case can be used
at a common endpoint. The last case uses no two-measure entry.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}crrl@{}}
\toprule
Case & \(L\) & \(U\) & Segment indices\\
\midrule
\pathplan{1}{-\infty}{1.99850}{43, 42, 41, 40, 39, 33, 27, 23, 22, 3, 2, 1}\\
\pathplan{2}{1.99850}{1.99915}{43, 42, 41, 35, 34, 28, 24, 23, 18, 4, *, 1}\\
\pathplan{3}{1.99915}{1.99970}{43, 42, 36, 35, 29, 25, 19, 15, 11, 4, *, 1}\\
\pathplan{4}{1.99970}{2.00020}{43, 42, 36, 30, 29, 25, 20, 16, 12, 5, *, 1}\\
\pathplan{5}{2.00020}{2.00076}{38, 37, 31, 30, 29, 21, 17, 14, 12, 5, *, 1}\\
\pathplan{6}{2.00076}{2.00140}{38, 32, 31, 30, 26, 21, 17, 13, 6, 5, *, 1}\\
\pathplan{7}{2.00140}{2.00195}{38, 32, 31, 30, 26, 21, 17, 13, 6, 5, *, 1}\\
\pathplan{8}{2.00195}{+\infty}{10, 9, 8, 7, 6, *, 1}\\
\bottomrule
\end{tabular}
\end{center}
\endgroup

For each adjacent pair of entries in one row, intersect the lines
\[
 t=\alpha-1-(\beta-1)\sigma,\qquad
 t=\alpha'-1-(\beta'-1)\sigma .
\]
Round \((\alpha-\alpha')/(\beta-\beta')\) to the nearest
multiple of \(10^{-12}\) to obtain the interior value of
\(\sigma\). There are no ties. Take the smaller ordinate there
and round it \emph{down} to a multiple of \(10^{-12}\).
Adjoin the first point at \(\sigma=0\) on the first line and the
last at \(\sigma=1\) on the last line. This specifies all 91
segments. For instance, case 1 starts with
\((\sigma,t)=(0,1.116283)\) and
\((0.0028248,1.0852102)\) in this order.

\clearpage
\paragraph{Reproducing the linear feasibility check.}
Use the integer label vector \(c_i\) of each type, with
\(c_\pi=(1,0,\ldots,0)\), and let \(\ell_\pi=1\).
For a vector \(Z\) on the types write \(Z\perp\mathcal D\)
for the 115 equations \(\sum_i Z_i c_i=0\).
The following 51 systems have rational solutions. In each, every
unknown vector annihilates \(\mathcal D\). One may fix all its
entries with \(\ell_i\le10^{-9}\) to zero. This leaves 2194
composite indices and the prime atom. Inequalities are coordinatewise.

\begin{enumerate}
\item For entries 1--10 find \(Z\) with
\[
 Z_\pi=a-1,\qquad -\ell\le Z\le(\beta-1)\ell.
\]
Use \(\eta=\mu+Z\).
\item For entries 11--43 find \(Z,Y\) with
\[
 Z_\pi=a-1-\gamma,\qquad
 -\ell\le Y\le(\beta-1)\ell,\qquad
 -(1+\gamma)\ell\le Z\le Y+\gamma(\kappa-1)\ell.
\]
Use \(\theta=(1+\gamma)\mu+Z\), \(\eta=\mu+Y\).
\item For each of the eight rows number the points
\(j=0,\ldots,m\) as printed, with \(t_j>t_{j+1}\).
Set \(V_0=0\). Find \(V_1,\ldots,V_m\) with
\[
 (V_m)_\pi=1,\qquad
 V_{j-1}-(t_{j-1}-t_j)\ell\le V_j\le\sigma_j\ell
 \qquad(1\le j\le m).
\]
Use \(W_{t_j}=V_j\).
\end{enumerate}
Replacing \(\ell\) by any allowed \(\mu\) relaxes all these
inequalities. This explains why each solution works on the whole
box. The interpolation only needs one-sided bounds, so negative
coordinates of \(V_j\) cause no difficulty.

\paragraph{Exact verification.}
One way to reproduce the calculation is to solve each displayed
system as a rational linear program with zero objective. For a
numerical search one can instead maximize the specified prime
entry, dropping the last upper bound at the prime in systems 1
and 3 for this search only. Scale every vector in a system by the
same factor to attain the target, then correct the moment equations
and restore all the bounds. On the retained composite rows the moment matrix
has rank 102. Choose a nonsingular minor on 102 rows and 102
independent columns. After rounding the other entries, solve for
the 102 remaining composite entries by exact elimination. Test
every coordinate inequality and \emph{all} columns after correction.
Only the final rational vectors enter the proof.

The supplied vectors use denominator \(216\cdot10^{21}\).
For each vector the stored pair \((p,z)\) represents the prime
numerator \(p\) and composite numerators \(-z_i\).
Check \(\sum_{i\ne\pi}z_i c_i=p c_\pi\) and the inequalities
above by clearing positive denominators, including at the prime.
This gives \(167\cdot115=19\,205\) moment equalities and
\(334\cdot3441=1\,149\,294\) scalar inequalities.
The independent check in \path{chains/pathcheck.py} also
reconstructs the segments from the two printed tables.

A separate calculation in \path{chains/recover.py} takes only
the two printed tables and the type data as inputs. It obtains
fresh solutions of all 51 systems by linear optimization followed
by rational correction. It verifies all moments and bounds exactly
without reading any of the supplied vectors.
\hfill\(\square\)

\clearpage
\subsection{Minimum length when the kernel may change}\label{sec:two}

Our earlier rank argument used six rows of a particular system
of factors. We now allow \emph{all} factors to change.

\begin{mainresult}\label{thm:two}
On the 3441 types with the indicated mass intervals, let
\(\mathcal D\) be the real span of the 115 label columns.
If both columns \(D_1,D_2\) lie in \(\mathcal D\) and
\(F_1,F_2\) are arbitrary, then
\[
  \operatorname{Sym}(D_1\otimes F_1+D_2\otimes F_2)
       \le P\otimes P
  \quad\Longrightarrow\quad
  \sum_{j=1}^2\mu D_j\,\mu F_j\le0 .
\]
Thus three is the minimum number of symmetrized products
for a positive comparison on this span.
\end{mainresult}

The upper bound follows from \eqref{appA:kernel}.
The lower bound below uses a separate exact computation.
It plays no role in the exceptional-set estimate.

\paragraph{Reducing the measure.}
Write \(\mu=P+m\) with \(m\) supported on the composite types.
A minorant has nonpositive entries off the prime pair. Decreasing
any composite mass therefore preserves positivity. Take \(m_i\)
equal to the lower endpoint if it exceeds \(10^{-9}\) and zero
otherwise. This leaves 2194 positive composite masses.
The two signed vectors in \eqref{y:prices} still obey the
upper bounds for this smaller \(m\), as is checked entry by entry.
The nonnegative measures
\(\nu_- = m-100w/(99N)\), \(\nu_+=m-100u/(99N)\) satisfy
\begin{equation}
 \nu_\pm d=\mu d-x_\pm d_\pi
 \qquad(d\in\mathcal D),\qquad x_\pm=1\pm100/99 .
 \tag{A.11}\label{two:nu}
\end{equation}

\paragraph{Normalizing an oriented matrix.}
Suppose \(M=D_1\otimes F_1+D_2\otimes F_2\) gives a positive
comparison. Its prime entry is positive. Divide by that entry,
so \(M_{\pi\pi}=1\), and write \(h=\mu M\mu^\top>0\).
Let \(A=M(\cdot,\pi)\) and \(a_0=\mu A\). Subtracting a multiple
of \(A\) from a second column generator gives
\[
 M=A\otimes(P-R)+B\otimes Y,\qquad
 B_\pi=R_\pi=Y_\pi=0,\quad A,B\in\mathcal D .
\]
We may take \(B=0\) in rank one. The inequalities involving the
prime give \(R_i\ge A_i\) off \(\pi\).
If \(\mu B=0\) then \(h=a_0(1-mR)>0\) and \(mR\ge a_0-1\).
The composite diagonal inequality integrated against \(m\otimes m\)
gives \((a_0-1)mR\ge0\), hence \(0<a_0<2\).
Consequently \(\nu_- A>0>\nu_+A\) and \(\nu_\pm B=0\).
We have \(\nu_-R>0\) and the diagonal test at \(\nu_+\)
gives \(\nu_+R\le0\), contradicting the cross test
\((\nu_-A)(\nu_+R)+(\nu_+A)(\nu_-R)\ge0\).

\clearpage
\subsection{A cone from the two columns}\label{sec:twocone}

Rescale \(B\) to \(W\) with \(\mu W=1\), adjusting \(Y\)
accordingly. Set
\[
 C=a_0W-A,\qquad V=a_0W-R,\qquad F=a_0R-Y-a_0C .
\]
Then \(W,C\in\mathcal D,\ W_\pi=0,\ C_\pi=-1\), and
\[
 mW=mC=1,\qquad mF=-h<0,\qquad V\le C\quad\text{off }\pi .
\]
Take the cone of nonnegative linear combinations of the composite
rows \((W,C,F,V)\). Every pair of states in the cone satisfies
\begin{equation}
 W F'+W'F+C V'+C'V\ge0 ,
 \tag{A.12}\label{two:cross}
\end{equation}
since this is the negative sum of the two oriented entries.
By \eqref{two:nu} the projection onto \((W,C)\) contains
\((1,x_-),(1,x_+)\), hence \((1,0)\).
It cannot contain both \((0,1)\) and \((0,-1)\).
The diagonal test at the first state gives \(V\ge0\) while
at the second \(V'\le-1\), contradicting \eqref{two:cross}.
Thus if \(W<0\) and \(C\le0\) then \(C\le x_+W\).
Otherwise adding \(-W\) times each of \((1,x_\pm)\) in turn
would give the forbidden pair after positive rescaling.

Let \(q\) be the infimum of \(F\) on the nonempty section
\(W=1,C=0\). The cross test against the state of \(m\) gives
\(F\ge h-V\ge h>0\) there. At \(W=C=0\) the test against
any point of this section gives \(F\ge0\).
There is no state with \(W<0,C=0\). Hence \(F\ge qW\) at \(C=0\).
There exists a real \(D\) with
\[
                   F\ge qW-DC .
\]
Indeed, at every row with \(C>0\) the ratio \((qW-F)/C\)
is bounded above by each such ratio at a row with \(C<0\),
by combining the rows at \(C=0\). The state of \(m\) gives
\(D\ge q+h\). Also \(F\ge -qW\) everywhere. For \(C\ge0\)
test against points on the section with \(F\) tending to \(q\).
Their \(V\) is nonpositive, so each test gives \(F+WF'\ge0\).
For \(C<0\) use the preceding bound, distinguishing \(W\ge0\)
from \(W<0\) with \(C\le x_+W\) and \(Dx_+>2q\).

Put \(a=2q/D,\ T=C-aW,\ E=C+aF/q,\ \gamma=1-a^2/q\) and
\(L=E-C+T+a^2 V/q\).
Thus \(0<a<2,\ T,C\in\mathcal D,\ T_\pi=C_\pi=-1\).
The two bounds on \(F\) and \eqref{two:cross} give
\begin{equation}
 \begin{gathered}
  mC=1,\quad mE=1-ah/q<1,\quad E\ge |T|,\quad L\le E+T-\gamma C,\\
  CL'+C'L\ge TE'+T'E .
 \end{gathered}
 \tag{A.13}\label{two:new}
\end{equation}
The difference in the last inequality is exactly \(a^2/q\)
times the left side of \eqref{two:cross}.

\clearpage
\subsection{Two supporting inequalities}\label{sec:twosupport}

At \(C=0\) the diagonal inequality in \eqref{two:new} forces
\(T\le0\). Let \(B_0\) be the maximum of \(T/C\) over individual
rows with \(C>0\). Mixing a maximizing row with any negative-\(C\)
state at \(C=0\) shows that \(T\le B_0 C\) on the whole cone.
In particular \(B_0\ge1-a/x_+>0\) by \eqref{two:nu}.

For \(C>0\) rescale \((C,T,E)\) to \((1,t,e)\).
For \(C<0\) rescale to \((-1,-z,z+s)\), where
\(z\ge B_0\ge t,\ s\ge0\). We have \(te\le L\le e+t-\gamma\)
at the former state and \(L'\le s+\gamma\) at the latter.
Consequently
\begin{equation}
 (1-t)(1-e)\le1-\gamma,\qquad
 t^2-\gamma\le(1-t)s+(z-t)(e-t).
 \tag{A.14}\label{two:pair}
\end{equation}
Let \(\mathcal S\) be the closure of the set of pairs \((t,e)\)
obtained at \(C=1\). It is convex. Define \(c\) by
\[
  c\ge0,\qquad 1-c^2=\max_{(t,e)\in\mathcal S,\ e\le1}(1-t)(1-e).
\]
The domain is compact since \(|t|\le e\le1\).
The first inequality of \eqref{two:pair} extends to \(\mathcal S\)
by continuity. The state of \(m\) gives a positive maximum
and \((1-t)(1-e)\le(1+e)(1-e)\le1\).
Thus \(0\le c<1\) and \(c^2\ge\gamma\). We may replace
\(\gamma\) by \(c^2\) in the second inequality of \eqref{two:pair}.

\paragraph{A tangent.}
At a maximizing pair \((t_*,e_*)\) put \(v=(1-e_*)/(1-t_*)\).
Then \(0<v\le1\). The derivative towards any state with \(C=1\)
is nonpositive, since \(e_*<1\). We obtain
\[
 E\ge -vT+uC,\qquad u=1+v-2\sqrt{v(1-c^2)} .
\]
For \(C\le0\) this follows directly from \(E\ge|T|\).
If \(c>0\) set \(d=c(1-v)/u\). We have \(0\le d\le1\), since
\(u-c(1-v)=(\sqrt{1-c}-\sqrt{v(1+c)})^2\).
Substituting \(w=u/(1+v)\) into
\((1-w)^2=(1-c^2)(1-w^2d^2/c^2)\) gives
\[
 w\ge H(c,d)=\frac{c^2}{1+\sqrt{(1-c^2)(1-d^2)}} .
\]
With \(Z=\sigma C,\ \sigma>0\), convex combinations of the tangent
and \(\pm T\) give \(E\ge(n-1)T+UZ\) whenever
\begin{equation}
 0\le n\le2,\qquad U\ge0,\qquad
 U\sigma d\le nc,\qquad U\sigma\le(2-n)H(c,d).
 \tag{A.15}\label{two:upper}
\end{equation}
In fact the tangent has coefficient \(U\sigma/u\), which times
\(1-v\) or \(1+v\) is bounded by \(n\) or \(2-n\), respectively.
For \(c=0\) take \(d=0\). Then \eqref{two:upper} uses only \(U=0\).

\clearpage
\subsection{Using the row of contact}\label{sec:contacts}

For \(k>0\) let \(b(k)\) be the maximum of \(t-(e-t)/k\)
over the individual rows with \(C>0\), after normalization.
The maximum is attained, continuous and nondecreasing, and at
most \(B_0\). For any \(b(k)\le\sigma\le B_0\) and \(0<k'\le k\),
\begin{equation}
 E\ge(1+k')T-k'Z,\qquad Z=\sigma C .
 \tag{A.16}\label{two:high}
\end{equation}
For \(C>0\) this follows from the definition and \(E\ge T\).
For \(C\le0\) use \(T\le B_0 C\le Z\).

Suppose \(b=b(k)>c\). At a row attaining the maximum write
\(t=br\) with \(r\ge1\), so \(e-t=kb(r-1)\).
For \(0<\lambda\le2,\ p>0\) the following two tests suffice for
\(E\ge(\lambda-1)T-pbC\).
\begin{equation}
 \begin{aligned}
 br^2-c^2/b&\ge(p-\lambda r)(1-br) &&\text{if }br<1,\\
 \lambda(r^2-(c/b)^2)&\ge k(p-\lambda r)(r-1).
 \end{aligned}
 \tag{A.17}\label{two:low}
\end{equation}
For \(C\ge0\) this is automatic. At \(C=-1\) we need
\(s+\lambda z\ge pb\). If \(p\le\lambda r\), use \(z\ge t\).
Otherwise put \(D_0=pb-\lambda t>0\). The tests bound
\(D_0(1-t)\) and \(D_0(e-t)/\lambda\) by \(t^2-c^2>0\).
Multiply the second inequality of \eqref{two:pair}, with
\(\gamma\) replaced by \(c^2\), by \(D_0\). We obtain
\(D_0\le s+\lambda(z-t)\), as required.

\paragraph{Exact interval tests.}
Use \(\delta=0.018,\ f=0.09\), and \(b_*(c)=\max(f,c+\delta)\).
Take \(c\in[c_0,c_1]\), \(r\in[r_0,r_1]\), \(k\le k_1\) and
\(b\ge\max(b_0,c+\delta)\). Assume \(b_0\ge c_0+\delta\).
The hardest first test in \eqref{two:low} with \(p>\lambda r\)
is at
\[
  r=r_0,\qquad b=b_0,\qquad c=\min(c_1,b_0-\delta).
\]
Indeed the left side increases with \(r,b\) and decreases with
\(c\). On \(b=c+\delta\) it equals
\(b(r^2-1)+2\delta-\delta^2/b\). The positive right side
decreases with \(r,b\). For the second test put
\(h_0=c_1/\max(b_0,c_1+\delta)\), an upper bound for \(c/b\).
It suffices to check
\[
 \lambda(1+k_1)r^2-k_1(p+\lambda)r+k_1p-\lambda h_0^2\ge0
\]
at its vertex clipped to the interval. This works also
for \(r_1=\infty\), and when \(p\le\lambda r\) the test always holds.

\clearpage
\subsection{Covering the parameter ranges}\label{sec:twocover}

Below a point \((x,y)\) represents the inequality \(E\ge xT+yZ\).
Include \((\pm1,0)\) throughout. The tangent supplies points
\((n-1,U)\) by \eqref{two:upper}, and \eqref{two:low} supplies
\((\lambda-1,-p)\) when \(\sigma=b\). The following cases
exhaust the parameters.

\begin{enumerate}
\item For \(c\ge0.6\), use the tangent test at \(c_0=0.6\)
with \(0\le d\le1,\ \sigma\le1\). If \(B_0\le0.6\), set
\(\sigma=B_0/0.6\) and include \((61,-36)\) by \(T\le B_0C\).
Otherwise take \(\sigma=1\) and include \((1,-1.2)\), since
\(z\ge B_0\) on the negative side.

\item For \(0\le c\le0.6\), first consider \(b(80)\le b_*(c)\).
Use \(\sigma=\min(B_0,b_*(c))\) and include \((81,-80)\)
by \eqref{two:high}. Here \(0<\sigma\le b_*(c_1)\).

\item If \(b(0.12)\le b_*(c)\le b(80)\), choose \(k\in[0.12,80]\)
with \(b(k)=b_*(c)\). Take \(\sigma=b=b_*(c)\).
On a box \(k\in[k_0,k_1]\) include \((1+k_0,-k_0)\) and
use \eqref{two:low} with \(b_0=b_*(c_0)\), \(1\le r<\infty\).

\item If \(b=b(0.12)\ge b_*(c)\) and \(b\ge c+0.6\),
use \eqref{two:low} with \(\lambda=0.046,\ p=0.88/0.6\),
\(1\le r<\infty\). The preceding interval argument applies with
gap \(0.6,\ b_0=0.6,\ h_0=1/2\).
Since \(pb\ge0.88\), we may take \(\sigma=1\) and
\((-0.954,-0.88)\). On the positive side use \(E\ge|T|\).

\item It remains to cover \(b=b(0.12)\) in
\([0.09,1.2]\) with \(b\ge c+\delta\).
Use \(\sigma=b\), include \((1.12,-0.12)\) and apply
\eqref{two:low} on boxes in \(c,d,b,1/r\).
\end{enumerate}

For a box \(d_0\le d\le d_1\) check \eqref{two:upper}
using \(d_1\) on the left and \(H(c_0,d_0)\) on the right.
In case 5 take the upper endpoint \(b_1\) for \(\sigma\).
In cases 2 and 3 use \(b_*(c_0)\) at \(c_0\).
Indeed \(c/b_*(c)\) and \(H(c,d_0)/b_*(c)\) are nondecreasing.
These tests use rational arithmetic after isolating and squaring
the nonnegative radical. In cases 2, 3 and 5, intervals for
\(c,d\) lie in \([0,0.6]\) and \([0,1]\).

For each box take a convex polygon with vertices among the valid
points. It suffices to have a linear lower bound for \(mE\) exceeding
one at both ends of the indicated scale interval.
We include \(\sigma=0\) in the endpoint test if the lower end
is open.

\clearpage
\subsection{Integer witnesses for the supporting inequalities}\label{sec:twoprices}

Let \(\mathcal V\) be the polygon for one box, and let \(c_i\)
denote the 115 label multiplicities as in \eqref{y:prices}.
Use the 2194 positive composite masses. We seek rational numbers
\(X_i,Y_i,M,p_0,q_0\) satisfying
\begin{equation}
 \begin{aligned}
 &(X_i/m_i,\ Y_i/m_i+M)\in\mathcal V,\\
 &\sum X_i c_i=-p_0 c_\pi,\qquad
   \sum Y_i c_i=-q_0 c_\pi ,\\
 &p_0+\sigma(q_0+M)>1
       \quad\text{at both scale endpoints}.
 \end{aligned}
 \tag{A.18}\label{two:money}
\end{equation}
Every point in \(\mathcal V\) gives a valid inequality by convexity.
Multiply by \(m_i\) and sum. Since \(T_\pi=C_\pi=-1\)
and \(mC=1\), the identities give
\[
 mE\ge\sum_i(X_iT_i+Y_iZ_i)+M\,mZ
     =p_0+\sigma(q_0+M)>1 .
\]
This contradicts \eqref{two:new}.

\paragraph{Finite calculation.}
Cases 1 and 4 use three polygons altogether. Cases 2, 3 and 5
use respectively 46, 270 and 821 boxes. In case 3 the endpoints
of the eight initial \(k\)-intervals are
\[
  0.12,\ 0.16,\ 0.27,\ 0.5,\ 1.3,\ 4,\ 12,\ 35,\ 80 .
\]
The case 5 intervals for \(1000b\) are specified on the next page.
Each is crossed with \(0\le c\le0.6,\ 0\le d\le1,\ 0\le1/r\le1\)
and clipped to \(b\ge c+\delta\). We check containment and pairwise
disjointness of interiors. To check volumes in the clipped case
use \(J(x)=(x-\delta)_+^2/2\). The area in \(c,b\) is
\[
 J(b_1-c_0)-J(b_1-c_1)-J(b_0-c_0)+J(b_0-c_1).
\]
The sum of volumes equals the volume of each initial region.
All subregions are closed, so coverage extends to every boundary.

The file \path{two/verify.py} checks \eqref{two:money} exactly.
With reuse across boxes there are 1016 rational solutions.
The polygon coordinates have denominator \(10^{10}\), the shift
\(M\) has denominator \(10^{14}\), and the other prices have
denominator \(216\cdot10^{22}\). Test a vertex list in its
counterclockwise order, requiring every other vertex strictly to
the left of each directed edge. For each row require the point in
\eqref{two:money} weakly to the left of every edge, clearing
denominators. The calculation checks \(10\,899\,792\) such
inequalities. Including \eqref{two:nu}, it checks
\(2\cdot115\cdot1017=233\,910\) scalar moment identities.
The least excess over one exceeds \(125010/10^{12}\).
This completes the proof of Theorem~\ref{thm:two}.
\hfill\(\square\)

\clearpage
\subsection{The complete subdivision}\label{sec:splitdigits}

Read each digit string from left to right, ignoring spaces.
A zero gives a terminal box. A digit \(1,2,3,4\) cuts the interval
of \(c,d,k\) (or \(b\)), \(r\), respectively. Read the lower
child first, then the upper child. Use the arithmetic midpoint,
with two exceptions. The cuts in \(k\) use \(0.1385641\) and
\(0.2078461\) on the first two intervals. A cut in \(r\) on
\([1,\infty)\) uses \(1.48\).

Each \texttt{vert} line encodes seven trees, starting with
\(0\le d\le1\) and consecutive \(c\)-intervals with endpoints
\[
 0,\ 0.072,\ 0.15,\ 0.225,\ 0.3,\ 0.375,\ 0.45,\ 0.6 .
\]
Line 0 treats case 2. Lines 1 through 8 treat the eight \(k\)-intervals
in case 3. Each \texttt{sk} line gives one tree for case 5, with
the two endpoints of \(1000b\) in its name. Start with \(r\ge1\).
Initially and after every cut replace \(c_1\) by
\(\min(c_1,b_1-\delta)\) and \(b_0\) by \(\max(b_0,c_0+\delta)\).
These operations preserve the entire clipped region.

\begingroup\raggedright
\newcommand{\twocuts}[2]{\par\noindent\hangindent=19mm\hangafter=1
  \makebox[19mm][l]{\color{Teal}\bfseries #1}#2\par}
\ttfamily\fontsize{8.35}{9.9}\selectfont
\setlength{\parskip}{1.8pt}
\twocuts{vert0}{0100120100 2012002010 0120120120 0200201200 2002020120 1002010020 1201200200 2012000201 20000}
\twocuts{vert1}{0100102100 1021001001 2120100201 0012130032 0001300320 0021320003 2000132000 3200022100 1203100023 0031000212
3100031000 2310003100 0123100002 3000212012 3003100020 3000121231 0003100023 0001200020 000}
\twocuts{vert2}{0010201020 0121001210 0100213003 0010022010 2002123003 0023003001 2300020021 2010001212 000100000}
\twocuts{vert3}{0010200120 1002020020 1200000}
\twocuts{vert4}{0100102010 0120120020 0202010020 1200000}
\twocuts{vert5}{0100102010 0120102002 0200201200 000}
\twocuts{vert6}{0100102010 0120120020 0202010020 1201002000 0}
\twocuts{vert7}{0100102010 0120120020 0202010020 1200000}
\twocuts{vert8}{0100102010 0120120020 0202010020 1200000}
\twocuts{sk90-120}{41000}
\twocuts{sk120-150}{104410000}
\twocuts{sk150-175}{1440004110 000}
\twocuts{sk175-200}{1414001400 4000114400 0044110000 0}
\twocuts{sk200-220}{1144000144 0004400011 1440004400 0100441100 414000000}
\twocuts{sk220-240}{1144400400 0144400004 4400001141 4400044000 0144000410 0041410410 2000041421 0021300400 2130002000 4420200000
0}
\twocuts{sk240-260}{1144400400 0144400140 0004440010 0011441400 4000014440 0004144000 4000144110 0140042020 0000414124 3000423002
3002000443 2020020000 0444202120 002000000}
\twocuts{sk260-275}{1144400400 0144400140 0004440010 0011441400 4000014440 0004414004 0000144110 0120020200 0041412024 0020044210
0210203002 1000000444 4202120002 0000000}
\twocuts{sk275-290}{1144400400 0144400140 0400044140 0400100011 4414004000 0144400004 4140020200 0014141200 2000412020 0202000041
4120241000 2004421002 1020300210 0000044442 0212000200 2000000}
\twocuts{sk290-305}{1144400400 0144400140 0400044140 0400100011 4414004000 0144410000 0441400202 0000114142 0200042020 0004142020
0042020000 1412042410 0020004421 0430002120 0240040021 0200000044 4443202002 1002110002 002000000}
\twocuts{sk305-325}{1144400400 0144400100 0144400004 4400001141 4400044100 0001444100 0004144200 0042024000 0011414202 4000020244
0002000444 1202002022 0000001412 4410400004 2412002400 4000241000 0044432102 0200210200 2100020200 0000442414
1300202000 1400002142 1430004200 0142300300 0400042000 2142140000 00000}
\twocuts{sk325-345}{1144400400 0144400001 4440000444 0000114144 0004400001 4414004000 0441400202 0000114142 0200042020 0004412020
0202400000 1441241000 2410002004 4321020200 2102002002 0000004444 4211202000 0212000000 000}
\twocuts{sk345-365}{1144400001 4440000444 0000114144 0004400001 4410000441 0000114410 2000044120 0200001442 1020421001 0430000424
3101000021 0100000044 4421202012 0000212130 000000000}
\twocuts{sk365-390}{1144000144 0004410000 1114400044 0001440004 4000114400 0441000012 4410203420 0000044421 0230010021 0000004420
20000}
\twocuts{sk390-420}{1144000144 0004400011 1001001100 2130002131 00000}
\twocuts{sk420-460}{1144000140 0011001100 200}
\twocuts{sk460-510}{1101001010 0}
\twocuts{sk510-600}{10100}
\twocuts{sk600-1200}{1031000}
\endgroup

\clearpage
\subsection{Reproducing the two-price calculation}\label{sec:reconstructtwo}

The cut strings determine all 1140 cases without the stored boxes.
Here are rules for finding vertices directly. Put \(G=10^{10}\).
Write \([x]\) for a nearest integer, breaking ties towards even.
For each box use \((\pm1,0)\), the specified point from
\eqref{two:high} if present, and the extra points in cases 1 and 4.
The other points are obtained as follows.

\paragraph{Tangent vertex.}
Omit it for case 4 and for \(c_0=0\). Put \(H=H(c_0,d_0)\),
using \(c_0=0.6,\ d_0=0,\ d_1=1\) in case 1.
Set \(s=1\) in case 1, \(s=b_*(c_0)\) in cases 2 and 3,
and \(s=b_1\) in case 5. Take \((n-1,U)\) with
\[
 n=G^{-1}\left[\frac{2GHd_1}{c_0+Hd_1}\right],\qquad
 U=G^{-1}\left\lfloor
 \frac{G}{s}\min\big((2-n)H,nc_0/d_1\big)-10^{-6}
 \right\rfloor .
\]
We choose \(n\) near the intersection of the two limiting lines
in \eqref{two:upper}.

\paragraph{Vertex from contact.}
For cases 3 and 5 put \(\widehat c=\min(c_1,b_0-\delta)\)
and take \(h_0\) as in Section~\ref{sec:contacts}. Take
\(k_1=0.12\) in case 5. Define
\[
 u=\frac{b_0r_0^2-\widehat c^{\,2}/b_0}{1-b_0r_0},
 \quad
 R=\min\left(r_1,\max\left(r_0,1+\sqrt{\frac{1-h_0^2}{1+k_1}}\right)\right),
 \quad
 z=R+\frac{R^2-h_0^2}{k_1(R-1)} .
\]
Use \(u=\infty\) for \(b_0r_0\ge1\). The choice of \(R\)
minimizes the expression for \(z\) on the given interval.
Take \((\lambda-1,-p)\) with
\[
 \lambda=G^{-1}\left[G\min(2,u/(z-r_0))\right],\qquad
 p=G^{-1}\left\lfloor G\min(u+\lambda r_0,\lambda z)-10^{-4}
       \right\rfloor .
\]
The two tests of \eqref{two:low} verify the resulting point.

\paragraph{Recovering rational solutions.}
For each polygon maximize a common lower bound for
\(p_0+\sigma(q_0+M)\) at the two endpoints, subject to the
non-strict constraints in \eqref{two:money}. This is a linear
program in \(X_i,Y_i,M,p_0,q_0\). A floating-point solution can
be moved a little towards \(X_i=Y_i=0\) with \(M\) in the interior
of the vertical section at zero. Round and correct each moment
vector on a nonsingular minor as in Section~\ref{sec:longpath}.
Test all 115 coordinates and all polygon inequalities exactly.
The search needs no computer algebra or floating-point assumption
in the proof. A polygon valid for several boxes can be reused
after checking the inequalities separately on each one.

\clearpage
\subsection{Changing the three free factors}\label{sec:rays}

Let \(G=(A,B,V)\), with exactly the coefficients of
Table~\ref{y:weights}. The factors paired with \(G\) in
\eqref{appA:kernel} can be written as \(Y^0=(P-R,-U,-H_*)\).
For a general triple of functions \(Y\) on the types, put
\[
  K_Y(i,j)=\tfrac12\big(G_i\cdot Y_j+G_j\cdot Y_i\big),
  \qquad I_w(Y)=\bigg(\sum_i w_iG_i\bigg)\cdot\bigg(\sum_i w_iY_i\bigg).
\]
Here \(w\) can be any choice of type masses in the intervals of
Appendix~J. These intervals include the true integrals.

\begin{mainresult}\label{thm:rays}
There is a rational \(Y\) with \(K_Y\le P\otimes P\) and
\(I_w(Y)>0.001347\) throughout the mass intervals. Moreover, if
\(Z=(P-r,-u,-h)\) with \(u,r,h\ge0\) satisfying \eqref{y:sign}
in place of \(U,R,H_*\), then
\[
        I_w(Y)>1.0596\,I_v(Z)
\]
for every two choices \(w,v\) in those intervals.
\end{mainresult}

The restriction on \(Z\) matters. The comparison quantifies the
gain over the four inequalities with the same \(G\) and the same
skew matrix. It gives no upper bound for Wang's general class of
signed products. The new choice uses the full pairwise sign test
on a small set of vectors. It changes the representation count
in Appendix~K while preserving the analytic range of the sieve.

\paragraph{Extending a finite sign test.}
Put \(S=10^{12}\), and use the 89 integer vectors
\((p_j,g_j,f_j)\in\mathbb Z\times\mathbb Z^3\times\mathbb Z^3\)
on the next two table pages. For each of the 4005 pairs \(j\le k\),
including the diagonal, direct multiplication gives
\begin{equation}
     g_j\cdot f_k+g_k\cdot f_j\ \le\ 2p_jp_k .
     \tag{A.19}\label{rays:pair}
\end{equation}
For each row choose nonnegative rational numbers \(\lambda_{ij}\)
such that
\begin{equation}
  S(P_i,G_i)=\sum_j\lambda_{ij}(p_j,g_j),\qquad
  SY_i=\sum_j\lambda_{ij} f_j .
  \tag{A.20}\label{rays:row}
\end{equation}
The second equality defines \(Y_i\). For any two rows \(i,l\),
multiply \eqref{rays:pair} by \(\lambda_{ij}\lambda_{lk}\), sum
over \(j,k\), and divide by \(2S^2\). This proves the required
minorization. In particular every entry off the prime pair is
nonpositive. Exactly as in \eqref{y:corner}, the minimum of
\(I_w(Y)\) is attained at the joint upper endpoints.

\paragraph{Search.}
For a fixed choice of the coefficients in \eqref{rays:row},
maximizing \(I_{\mu_+}(Y)\) subject to \eqref{rays:pair} is a
linear program in the \(f_j\). Conversely, with the generators
fixed, the best nonnegative decomposition is a linear program
in three equations for each composite row separately. Alternating
these operations, adding and removing generators, led to the
printed set. After rounding we reduced some \(f_j\) by integer
multiples of \((6,41,100)\), which pairs positively with every
\(g_k\). This only improves the sign inequalities. The proof uses
the resulting integers directly.

\clearpage
\subsection{Recovering all the free values from the generators}

Write \(Q=10^{30}\) and \(u_i=Q\mu_+(i)\). Put
\(T=\sum_i u_i(SG_i)\in\mathbb Z^3\) and \(H_j=T\cdot f_j\).
The following procedure uses integer arithmetic throughout.
At the prime use generator zero with coefficient one.
For composites use indices \(1,\ldots,88\), all with \(p_j=0\).

\begin{enumerate}
\item For each \(j<k<l\) form the matrix \(D=[g_j,g_k,g_l]\)
and skip it if singular. Put \(d=|\det D|\) and \(C=dD^{-1}\).
Retain the triple exactly when
\[
  (H_j,H_k,H_l)\, C g_a\ \ge\ d H_a
                 \qquad(1\le a\le88).
\]
There are 151 retained triples among \(\binom{88}3=109736\).
\item For each composite row \(i\), take the first retained triple
in lexicographic order for which \(C(SG_i)\ge0\) componentwise.
Use \(C(SG_i)/d\) at its three indices and zero elsewhere.
Check \eqref{rays:row} by multiplying through by \(d\).
The search succeeds on all 3440 rows and uses 134 distinct triples.
\item With these coefficients compute
\[
 B=\sum_i u_i\left\lfloor\sum_j\lambda_{ij}H_j\right\rfloor .
\]
The inner expression uses the signed values \(H_j\), so the
rounding is always toward minus infinity. The check gives
\[
 \left\lfloor B/10^{66}\right\rfloor=1347098598165930,\qquad
 I_{\mu_+}(Y)\ \ge\ \frac{B}{Q^2S^2}>0.001347 .
\]
\end{enumerate}

Indeed the first test bounds the value of every decomposition of
\(SG_i\) by \((H_j,H_k,H_l)C(SG_i)/d\), and the second attains it.
Thus this step optimizes the decomposition for the printed
generators. To verify the lower bound one only needs \eqref{rays:pair},
\eqref{rays:row} and the sum for \(B\).
The script \path{rays/fromprint.py} reconstructs these choices. A second witness in
\path{rays/FanTable.lean} uses the same generators and a different
decomposition. Its corresponding integer after division and
rounding is \(1347098552243937\). The declaration
\path{G1169.Rays.certified} proves both the sign and the strict
bound throughout the intervals. The direct calculation in
\path{rays/check.py} can also test all 5921961 original pairs.

\paragraph{Strict gain over the fixed skew constraints.}
For every allowed \(v\), Appendix~J gives
\(0\le v(B)\le v(A)\le2v(V)\). The row minimum proved above
therefore gives \(I_v(Z)\le I_v(Y^0)\). The same off-atom sign
argument now puts the maximum of \(I_v(Y^0)\) at the joint
\emph{lower} endpoints. Evaluating \eqref{y:mean} there yields
\[
  I_v(Y^0)\le\frac{N_-}{2\cdot10^{72}}<0.001271167,
\]
{\small\[
 N_-=2542333228375947644607318688589162890024765739505972148566218742601070 .
\]}
Multiplication by \(1.0596\) gives less than \(0.001347\), as
required. \hfill\(\square\)

\clearpage
{\sffamily\bfseries\large\color{Navy}Integer generators \hfill 1 of 2\par}
The entries \(g_j,f_j\) are integers. The omitted coordinate \(p_j\)
is \(10^{12}\) for \(j=0\) and zero otherwise. Divide by \(10^{12}\)
after forming the sums in \eqref{rays:row}.
\begin{center}
\fontsize{8.35}{10.6}\selectfont
\setlength{\tabcolsep}{2.2pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}*{7}{>{$}r<{$}}@{}}
\toprule
j & g_{j,1} & g_{j,2} & g_{j,3} &
f_{j,1} & f_{j,2} & f_{j,3} \\
\midrule
0 & 1000000000000 & 1000000000000 & -300000000000 & 1000000000000 & 0 & 0 \\
1 & 0 & 0 & 1202699401692 & 0 & 0 & 0 \\
2 & 0 & 4837140201882 & 54696706043 & 0 & 0 & 0 \\
3 & 1125636918536 & 0 & 562818619268 & -4 & -1125636918579 & -100 \\
4 & 1140205013184 & 121778000986 & 570102586592 & -4 & -1140205013227 & -100 \\
\addlinespace[2.5pt]
5 & 1136623143348 & 328316036723 & 568311651674 & -4 & -1136623143391 & -100 \\
6 & 863376856652 & 1461231373190 & 431688588326 & -5 & -863376856694 & -100 \\
7 & 427182681738 & 21721275160839 & 213595340869 & -5 & -427182681780 & -100 \\
8 & 22146777541 & 12269586521454 & 11077468774 & 461499605 & -23162071672 & -1845981694 \\
9 & 11073388767 & 10968915819825 & 5540774386 & 1278057370 & -13885101035 & -5112182938 \\
\addlinespace[2.5pt]
10 & 4 & 0 & 1141781075562 & -6 & -41 & -100 \\
11 & 11073388774 & 3365281683635 & 5538134389 & -6 & -11073388815 & -100 \\
12 & 265754767758 & -3294933865661 & 2635948372529 & -3294933865673 & -41 & -100 \\
13 & 3581869835 & -1819290275696 & 1669763905186 & -1819290275705 & -41 & -100 \\
14 & 248364884283 & -6730563367274 & 5508637695966 & -6730563367292 & -41 & -100 \\
\addlinespace[2.5pt]
15 & 14231636119 & -2949913197846 & 2621286847820 & -2943895484132 & 986 & -12035426312 \\
16 & -14876986425188 & -11132918095426 & 7850262756913 & -1914152558488 & 1509763 & -18437529350649 \\
17 & -487133747322 & -1200580017879 & 716900900646 & -896122620275 & 49861 & -608914738299 \\
18 & -2767374777024 & -15380704366887 & 10920887145013 & -13574053391641 & 295876 & -3613301612826 \\
19 & -405594821899 & -253496763689 & 1077596148297 & -132007 & 41515 & -506993215979 \\
\addlinespace[2.5pt]
20 & -12221624511929 & -8256134511440 & 11767677695080 & -647475325423 & 1246075 & -15217316949775 \\
21 & -2 & -4 & 1068360180270 & 0 & 0 & 0 \\
22 & -259312239657 & -371313004258 & 1343538634023 & -217806636341 & 25140 & -307012707139 \\
23 & -3528599295948 & -12538101889654 & 10867381912537 & -10591350076977 & 318780 & -3893503261600 \\
24 & -365802521580 & -1040326193023 & 673383837607 & -818114025898 & 36392 & -444424292715 \\
\addlinespace[2.5pt]
25 & 4 & -2 & 1291178980066 & -6 & -41 & -100 \\
26 & 1191909903180 & -1191909903176 & 953533362548 & -1191909903186 & -41 & -100 \\
27 & 1094679636732 & -936529969818 & 828301369316 & -936529969827 & -158149666952 & -100 \\
28 & 288073337575800 & -52859557325316 & 159894658705800 & -52859557325948 & -235213780250322 & -1000 \\
29 & 13 & -4 & 1806699474338 & -6 & -41 & -100 \\
\addlinespace[2.5pt]
30 & -49337430641122 & -308060295760 & 11859425030659 & 279981602 & 22840558717 & -61643235897124 \\
31 & -1 & 2331588546161 & 8380057052 & 0 & 0 & 0 \\
32 & -6 & 1726317700798 & 2560002 & 422699821 & -929935031 & -1690783975 \\
33 & -7163739678 & 1254886431814 & 2400002 & 3247822559 & 18565571 & -12991171772 \\
34 & -157818487158379 & 13138209140910 & 35180010145086 & 71699395998933 & 80601338372 & -286794966070192 \\
\addlinespace[2.5pt]
35 & -9 & 1262715540510 & 216864869079 & -6 & -41 & -100 \\
36 & -5 & 0 & 1124605070540 & 0 & 0 & 0 \\
37 & -5 & 4 & 2134122313316 & -6 & -41 & -100 \\
38 & -6 & 6 & 1130614640958 & -6 & -41 & -100 \\
39 & -455599213300 & -3330050139829 & 2611117287854 & -3062668391285 & 43789 & -534763447117 \\
\addlinespace[2.5pt]
40 & -509179927437 & -121445316475 & 1255620196968 & 231282119629 & 361797661 & -925120033823 \\
41 & -351263887817 & -3199418529260 & 2679655653404 & -3002618706398 & 32189 & -393599609058 \\
42 & -607932609266 & -11920475389509 & 9362758826750 & -11443600150966 & 78098 & -953750387985 \\
43 & -3025916109911 & -14041250994675 & 10947964022822 & -12313481355362 & 282917 & -3455538955812 \\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
{\sffamily\bfseries\large\color{Navy}Integer generators \hfill 2 of 2\par}
The entries \(g_j,f_j\) are integers. The omitted coordinate \(p_j\)
is \(10^{12}\) for \(j=0\) and zero otherwise. Divide by \(10^{12}\)
after forming the sums in \eqref{rays:row}.
\begin{center}
\fontsize{8.35}{10.6}\selectfont
\setlength{\tabcolsep}{2.2pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}*{7}{>{$}r<{$}}@{}}
\toprule
j & g_{j,1} & g_{j,2} & g_{j,3} &
f_{j,1} & f_{j,2} & f_{j,3} \\
\midrule
44 & -4597819334589 & -13741125344615 & 10159069929304 & -11088185891261 & 434473 & -5305878410839 \\
\addlinespace[2.5pt]
45 & -378046125694 & -1044692672066 & 702752951109 & -821872466344 & 36450 & -445640369907 \\
46 & -4154954431538 & -10093238696030 & 7925667426326 & -7701198813444 & 391705 & -4784079318173 \\
47 & -3128509007794 & -14041250994678 & 11477483096699 & -12308014379561 & 283812 & -3466472906398 \\
48 & -431398287711 & -1250778783106 & 784927642635 & -981155874276 & 44115 & -539245767375 \\
49 & 134772774202 & -1828023233788 & 1462422667034 & -1828023233797 & -41 & -100 \\
\addlinespace[2.5pt]
50 & -227799606653 & -4614938267763 & 3578055370891 & -4423903761504 & 31286 & -382068976823 \\
51 & -227799606652 & -4614938267763 & 3578055370890 & -4423903761511 & 31245 & -382068976922 \\
52 & -2417090120813 & -14053124442337 & 12328062080689 & -12750030151948 & 213409 & -2606188337237 \\
53 & 719941543155 & -12432735812821 & 9946201370282 & -12426189645568 & 828 & -13092333251 \\
54 & -248364884285 & -4051656622864 & 3117147416156 & -3857263378026 & 31795 & -388786453464 \\
\addlinespace[2.5pt]
55 & -867553128934 & -14645945896824 & 12280193523123 & -14111934704977 & 87455 & -1068022283920 \\
56 & -3302744266441 & -12701797622472 & 10965897488813 & -10888443516654 & 296933 & -3626707872819 \\
57 & -7 & -2534544712055 & 2458118292239 & -2534544712065 & -41 & -100 \\
58 & -1765199726668 & -10861629330998 & 9313313115145 & -9902582053313 & 157064 & -1918094376132 \\
59 & -5720541161515 & -11132566418173 & 7455840593635 & -7747575186668 & 554362 & -6769981830290 \\
\addlinespace[2.5pt]
60 & -1183501223400 & -13470188257440 & 12246985151135 & -12839217656473 & 103334 & -1261941084031 \\
61 & -255326892454 & -253496763691 & 1351683174035 & -98454550197 & 25391 & -310084398007 \\
62 & 70725667901 & -3579940811638 & 2863956729318 & -3546955417586 & 5402 & -65970781950 \\
63 & -557736539585 & -12388740374420 & 12782988680264 & -12097875405748 & 47635 & -581729883013 \\
64 & -4025209181683 & -11362344250269 & 10537723638643 & -9103545964693 & 369884 & -4517596149064 \\
\addlinespace[2.5pt]
65 & -5720541161512 & -10261378030878 & 7343355750260 & -6888621953645 & 552358 & -6745511524030 \\
66 & -2042027883198 & -9522175958795 & 8887687827821 & -8418760508728 & 180707 & -2206830693903 \\
67 & -340379408664 & -10220218775799 & 13142356315049 & -10044737628141 & 28698 & -350962262660 \\
68 & -3544164231335 & -11459911738594 & 11137058177551 & -9509112525106 & 319443 & -3901598062462 \\
69 & -5720541161506 & -8519001256288 & 7118386063510 & -5121838671704 & 556314 & -6794324534275 \\
\addlinespace[2.5pt]
70 & -2459622451702 & -8580639753536 & 12267054836736 & -7241273522963 & 219349 & -2678732210806 \\
71 & -2 & -5391109995069 & 4410739237267 & -5317594416214 & 11999 & -147031144098 \\
72 & -4597819334592 & -14612313731910 & 9827996019364 & -11842242833561 & 453656 & -5540141278938 \\
73 & -83123659012 & -1017435314961 & 793046059872 & -961457181433 & 9168 & -111956256596 \\
74 & -4513406585988 & -13752998792280 & 11347828904816 & -11208832166464 & 416619 & -5088332776207 \\
\addlinespace[2.5pt]
75 & 93331100918 & -4484306657192 & 3731222162286 & -4466958765777 & 2841 & -34695779603 \\
76 & -518876546114 & -4051656622864 & 3189952255312 & -3744791839430 & 50214 & -613729509631 \\
77 & -4959850505530 & -14612313731915 & 9961290349282 & -11695923911395 & 477578 & -5832779096039 \\
78 & -1 & -5391109995069 & 4312892556061 & -5302808054910 & 14461 & -176603863830 \\
79 & -3302744266438 & -11830609235177 & 11296971398753 & -10028003511107 & 295173 & -3605211111329 \\
\addlinespace[2.5pt]
80 & -5043456093293 & -11127560182730 & 10624808288730 & -8228419606998 & 474753 & -5798280609675 \\
81 & -586783290003 & -10878999493100 & 9657764916767 & -10558252096453 & 52488 & -641494733484 \\
82 & -3223535329945 & -14612313731920 & 10615066411435 & -12672721506268 & 317648 & -3879184088784 \\
83 & -2459622451704 & -9451828140831 & 11935999266892 & -8120105478015 & 218097 & -2663445076724 \\
84 & -539407770422 & 1359593794332 & 3158055694220 & 243594734440 & 3502022931 & -974370043503 \\
\addlinespace[2.5pt]
85 & -5043456093297 & -12869936957320 & 9962697149042 & -9966720126980 & 475462 & -5806433118024 \\
86 & -5043456093291 & -10256371795435 & 10955863858574 & -7340758558803 & 477492 & -5831225928281 \\
87 & -18 & 1035772978473 & 37440036 & 222168382 & -488768061 & -888665539 \\
88 & -34289496441 & -3710572422208 & 2951317429553 & -3632497403226 & 12786 & -156150023382 \\
\bottomrule
\end{tabular*}
\end{center}

\section{From columns to the large-spectrum bound}
\label{sec:transfer}

\subsection{Data and target estimate}

Fix \(s,a,t\) with \(1/9<s<a<t<1/8\) as in Section~1 and write
\[
 L=1+\log(2X),\quad \ell=\log X,\quad
 Z=\lceil(2X)^s\rceil,\quad R=\lfloor X^{1/30}\rfloor .
\]
Use any set \(A\) of \(m\ge X^t\) even integers in \([X,5X/4]\).
Set \(p=\mathbf1_A/m,\ \eta=L^{-5}\) and
\(\mathcal S=\{\alpha:|\widehat p(\alpha)|\ge\eta\}\).
Choose a measurable reduced approximation
\[
 \alpha=l/q+\beta,\qquad q\le\sqrt X,\quad q|\beta|\le X^{-1/2},
 \qquad B=q(1+X|\beta|).
\]
For example, consider the gaps between consecutive points of
\(\{j\alpha:0\le j\le\lfloor\sqrt X\rfloor\}\) on the circle, counting
multiplicity. A shortest gap gives an approximation, which may then
be reduced. We take the first permissible choice in a fixed ordering.

Use the signed products of Appendix~A and their transposes, including
the factor \(1/2\) in the symmetrization. In each tensor take \(W\) to
be the physical weight of the decomposed factor on its assigned slot
and \(V\) that of the other, free factor in the other slot, as defined
in Appendix~C. Put
\[
 F=\widehat{V-\rho g},\qquad G=\widehat W
\]
with \(\rho,g\) from Appendix~C. In this appendix \(F,G\) denote Fourier
transforms. All weights have finite support. Since \(V,W\ll L\) and
\(\sum_{1\le n\le X}|g(n)|^2\ll XL+R^2L^4\), Parseval gives
\[
 \int |G|^2+\int|F|^2\ll XL^2.
\]
We shall prove uniformly in the choice of \(A\)
\begin{equation}
 \int_{\mathcal S}\min(|F|^2,|G|^2)\,d\alpha=o(XL^{-5}) .
 \tag{M}\label{appB:mix}
\end{equation}
The free factor and its model are fixed during the entire expansion
of \(W\). The latter is a fixed linear combination of the columns
described in Appendix~A.

\subsection{Arcs of small height and small values of \texorpdfstring{\(F\)}{F}}

Appendix~C, \S6 gives $\int_{B<X^{1/60}}|F|^2\ll X^{1-\kappa}$ for
some $\kappa>0$. On $\mathcal S'=\mathcal S\cap\{B\ge X^{1/60}\}$,
the argument of Appendix~E, equation \eqref{appS:geom}, gives
\[
 |\mathcal S'|\le\eta^{-2}/m,\qquad
 \int_{\mathcal S'}(X/B)^2
 \ll\eta^{-2}X^{1+o(1)}(m^{-1}+X^{-1/60}) .
\]
In the second estimate, the decomposition into layers starts at
$X^{1/60}$ in place of $X^{1/120}$. For $1\le d\le X$ put
\[
 F_d=\widehat{V-\rho u_d},\qquad
 u_d(n)=\frac{d}{\varphi(d)}\mathbf 1_{(d,n)=1}.
\]
Appendix C gives $|F-F_d|\le C_X X/B$ simultaneously for all these
moduli, with a common $C_X=X^{o(1)}$. We may take the supremum of the
relevant ratios together with $1$. The part of $\mathcal S'$ where
$|F|\le2C_X X/B$ therefore contributes $O(X^{1-\kappa'})$ to (M) for
some $\kappa'>0$. On the remaining set $\mathcal U$ we have
\begin{equation}
 |F|\le2|F_d|\qquad(1\le d\le X).
 \tag{2}
\end{equation}

\subsection{Expansion of the column \texorpdfstring{\(W\)}{W}}

For a fixed column assign labelled primes to its marks, counting
all orders within equal bands and dividing by the product of their
multiplicity factorials. In the case of two complementary factors
we count ordered pairs with weight \(1/2\). These conventions agree
with the subset counts on squarefree products. For an oblique region
test for existence of a split without counting the splits.
Every column has
one or two nonempty complementary factors $v_i$ subject to
\[
 \Phi_Z(v_i)=\mathbf 1_{\{P^-(v_i)\ge Z\}},\qquad v_i\ge Z,
\]
where the factor $\Phi_Z(v_i)$ is required to equal one. This includes
the constant column, with one complement and an empty list of marked
primes. Dropping squarefreeness before proceeding changes the sum only
on the $O(X/Z)$ integers divisible by some $p^2$ with $p\ge Z$. All
multiplicities are $X^{o(1)}$ by the fixed degree and the divisor bound.
The squared norm of the error is $O(X^{1-s+o(1)})$.

Fix $z=L^{D_0}$ for a sufficiently large constant $D_0$. Then $z<Z$
for all sufficiently large $X$. Retain the condition $v_i\ge Z$
throughout and use
\[
 \Phi_Z(v)=\Phi_z(v)-
 \sum_{\substack{p'\mid v\\ z\le p'<Z\\ p'\ \mathrm{prime}}}\Phi_{p'}(v/p').
\]
Only the least prime divisor can contribute to the sum, provided it
lies in the indicated interval, even if it occurs with multiplicity.
For two complements use $ab-a'b'=(a-a')b+a'(b-b')$. This gives one
part with all factors $\Phi_z$ and at most two parts with a
distinguished prime $p'$. In the latter parts leave the remaining
indicators unexpanded.

In the first part, expand $\Phi_z$ by M\"obius inversion and truncate
each divisor $q_i$ at $X^{r_0}$ for fixed $r_0>0$. Let $Q(n)$ count
the omitted squarefree divisors of $n$ all of whose prime factors are
less than $z$. For each fixed integer $j\ge1$ and $B_1>0$,
\[
 \begin{aligned}
 \sum_{n\le X}Q(n)^j
 &\le X^{1-r_0/\log z}
 \prod_{p'<z}\bigl(1+(2^j-1)(p')^{-1+1/\log z}\bigr)\\
 &\ll_{D_0,r_0,j,B_1} XL^{-B_1}.
 \end{aligned}
\]
The least common multiple of a tuple exceeds $X^{r_0}$. Each prime
dividing it may occur in any of $2^j-1$ nonempty subsets of the slots.
Raising the least common multiple to the power $1/\log z$ gives the
product above, and we use $\sum_{p'<z}1/p'\ll\log\log z$. At $n$ the
error has absolute value $O(L^C\tau(n)^C Q(n))$, since any omitted
divisor also divides $n$. Cauchy--Schwarz and
$\tau(n)^j\le\tau_{2^j}(n)$ give an arbitrary logarithmic saving for
the squared norm. The moment orders depend only on the number of labels.

\subsection{The part without a distinguished prime}

Write $T_0$ for the transform of this part after truncation. We seek
$\int_{\mathcal S'}|T_0|^2\ll X^{1-\kappa_0}$ for some $\kappa_0>0$.

\paragraph{Type I and the constant column.}
After adjoining $q_1$ to the product of the marked primes, the multiplier
has length at most $O(X^{h_s+r_0})$, where $h_s=(1+s)/2$. For a fixed
choice of the marked primes, the variable left after extracting $q_1$
ranges over an interval or a union of a fixed finite number of intervals.
The multiplicities are $X^{o(1)}$. The geometric sum estimate in
Appendix E, \S3, together with \S2 above, gives
\[
 \int_{\mathcal S'}|T_0|^2\ll
 X^{o(1)}\eta^{-2}
 \left(X^{1+s+2r_0-t}+X^{1-t}+X^{1-1/60}\right).
\]
Choose $2r_0<a-s<t-s$.

\paragraph{Two complementary factors and the longer marked products.}
We reduce these to two types of rectangular sums. This reduction
also specifies the two analytic estimates used in the formalization.
In a fixed term there are at most four marked primes and at most
two complementary integers. Keep each coordinate in \([Z,X]\).
A complementary coordinate is now a multiple of \(q_i\). For each
\(q_i\le X^{r_0}\) partition each coordinate into intervals of
length at most \(X^{-\gamma}\) on the logarithmic scale, intersected
with its prime or divisibility constraint. Here \(0<\gamma<s\).
Ignore empty cells. For each of the resulting boxes let \(x\) be
the tuple of least values and \(n_0\) their product. Every product
in the box is between \(n_0\) and \(2n_0\) for large \(X\).

Evaluate the output slot and all the linear tests on \(x\), always
retaining the exact overall cutoff \(n\le X\). This replaces the
original weight by one constant per box. To justify the replacement,
any tuple on which it changes a decision lies within
\(O(X^{-\gamma})\) of a testing hyperplane in the logarithms. This
includes the two slot endpoints. For a test with nonzero normal
choose one coordinate with nonzero coefficient. On a dyadic box
where this coordinate has size \(P\), there are
\(O(1+PX^{-\gamma})\) choices for it once the others are fixed.
The product of the original coordinates is \(\asymp X\) on the
affected boxes, so there are \(O(X/P)\) choices for the others
per dyadic box. Here one counts the full complementary integers
before dividing by \(q_i\). Each \(q_i\) is a divisor of its
coordinate. Including all such choices and all labellings therefore
only costs \(X^{o(1)}\). Since \(P\gg X^s\), the total number of
affected tuples is \(O(X^{1-\gamma+o(1)})\). The squared norm of the
error has the same bound, by Parseval and the divisor bound. This
argument includes the possibility that the least tuple is on a wall.

Retain a box with nonzero weight. Then \(X/4<n_0\le X\). After
extracting the \(q_i\), each complementary integer ranges through
a full integer interval \([A,B]\) with \(1\le A\le B\le 2A\).
In the two-complement case let \(k\) be the number of marked
primes, so \(k\in\{1,2\}\). Write \(P_i\) for the least prime of
mark \(i\) in its box. With \(d=q_1q_2\) put \(Y=d\prod_{i=1}^k P_i\).
Collect tuples of the marked primes at a common integer
\(n=d\prod_{i=1}^k p_i\). Their multiplicity \(b_n\) depends only
on the prime sets and on \(d\), because the tests have been frozen.
The two full integer intervals are independent of this factorization.
Thus the transform of a retained box, up to a constant multiplier, is
\[
  \sum_{Y\le n\le2Y} b_n
  \sum_{A\le v\le B}\sum_{C\le w\le D}
       \mathbf1_{nvw\le X}\,e(nvw\alpha).
\]
Here the ratio of the maximum to minimum product of the marks is at
most two by the box length. The new integer coefficient counts
ordered tuples, including possible repetitions. It is at most two
by prime factorization. The weaker bound \(625\) also suffices,
and is the one used uniformly for products in the formalization.
Since \(\prod P_i\le n_0^{y_0}\le X^{y_0}\), we have
\[
 YAC=n_0,\qquad Y\le X^{y_0+2r_0}<X^{0.27921}
\]
by \(2r_0<a-s\). Apply \eqref{appS:main}. Equivalently, one can
write \(b_n=\sum_{j=1}^{625}\mathbf1_{b_n\ge j}\) and use only
the estimate for sets in Appendix~E.

In the one-complement case choose a valid split of the marks at
\(x\). Write \(U,V\) for the corresponding products at \(x\).
Put \(R_1=q_1 U,\ S_1=V\), so \(R_1S_1A=n_0\).
The transform is
\[
 \sum_{R_1\le i\le2R_1}b_i
 \sum_{S_1\le j\le2S_1}c_j
 \sum_{A\le k\le B}\mathbf1_{ijk\le X}\,e(ijk\alpha).
\]
Here \(b_i,c_j\) count labellings of the two groups independently.
The multiplier \(q_1\) is absorbed into the first product. The
absolute values of the coefficients are at most \(625\). Indeed
all alternatives for a prime coordinate must divide the product
of at most four primes in one witness, so even allowing a placeholder
\(1\) gives at most \(5^4\) choices of tuples. Every prime divisor
of a supported \(j\) is at least \(Z\).

By \eqref{appA:forms}, adding twice the second test to the third
gives \(12(u+v)<7+3a\), so \(u+v<5/8\). The same holds for the
six constant caps. Changing the logarithm in the denominator from
\(\log n_0\) to \(\log X\) and absorbing \(q_1\) changes each
group exponent by \(O(r_0+1/\ell)\). We first fix a slightly
larger compact subset of \eqref{appL:eq1} containing all the
admissible pairs of Appendix~A in its interior, then take \(r_0\)
sufficiently small. The interval form of Appendix~F applies with
\(R=R_1,\ S=S_1\), on using \(\rho<1/60\).

Let \(\delta_0>0\) be a common saving for these two applications.
The total number of retained boxes, including the choices of
divisors, is at most \(X^{2r_0+6\gamma+o(1)}\). By taking
\(4r_0+12\gamma<\delta_0\) in addition to the earlier requirements,
the triangle inequality in \(L^2\) gives the desired saving for
\(T_0\). All parameters are fixed independently of \(X\).

\subsection{The parts with a distinguished prime}

Dyadic subdivision gives rectangles
\[
 M\le u<2M,\qquad N\le n<2N,\qquad MN\le X,\qquad z/2<N<Z,
\]
where $n=p'$ is prime and $u$ is the product of the remaining factors.
For fixed $u$ and a fixed allocation of labels, the conditions on $n$
are interval conditions. They must include $n\le P^-(v/n)$ for the
complement $v$ under consideration, with $P^-(1)=\infty$. This allows
repeated occurrences of the least prime. Each logarithmic condition is
linear in $\log n$ once the remaining factors are fixed. Expand the
interval indicator in a discrete Fourier series modulo $2N+1$.
The geometric sum gives the bound $2/(1+\min(j,2N+1-j))$ for the
absolute values of the coefficients. The resulting sums have the form
\[
 \begin{gathered}
 \sum_j c_j T_j(\alpha),\qquad
 T_j(\alpha)=\sum_{M\le u<2M}\sum_{n\in P_N}
 a_j(u)b_j(n)e(un\alpha),\\
 P_N=[N,2N)\cap[z,Z)\cap\mathbb P.
 \end{gathered}
\]
Choose a constant $C\ge2$ large enough that
\[
 \sum_j|c_j|\le L^C,\qquad
 \|a_j\|_2\le\sqrt M L^C,\qquad
 \|b_j\|_\infty\le L^C,
\]
the number of rectangles is at most $L^C$, and the squared norms of
$F,G$ and the bound \eqref{appP:D} of Appendix~C are at most $XL^C$, with the
appropriate parenthetical factor in (D). Once the common majorant $c_j$
has been extracted, $a_j(u)$ is a sum over factorizations of $u$ with
bounded weights. The number of factorizations is bounded by a fixed
power of $\tau(u)$, so the divisor moments give the required norm.
The constant $C$ is independent of $D_0$.

For the Fej\'er kernel $K_{2M}$ with coefficients
$(1-|j|/(2M))_+$ put
\[
 \mathcal R_{M,N}(\alpha)=\int |\widehat p(\beta)|^2
 \sum_{N\le n<2N}\sum_{n'\in P_N}
 K_{2M}(n\alpha-n'\beta)\,d\beta .
\]
For every measurable $E\subseteq\mathcal U$,
\begin{equation}
 \int_E |T_j|^2\le
 4\eta^{-2}\|a_j\|_2^2\|b_j\|_\infty^2
 \sup_E\mathcal R_{M,N}.
 \tag{2a}
\end{equation}
Indeed, pair with a function of unit $L^2(E)$ norm and apply
Cauchy--Schwarz in $u$. Extend the sum of squares to all integers $u$
using the majorant
$4(1-|u-\lfloor3M/2\rfloor|/(2M))_+$. Expansion gives the Fej\'er
kernel multiplied by a phase of modulus one arising from the shift.
After taking absolute values, the kernel with both indices in $P_N$
is symmetric and nonnegative. By $2|xy|\le |x|^2+|y|^2$, the supremum
of the row integral suffices. Only at this point do we enlarge the outer
index set to all $N\le n<2N$ and use
$\mathbf 1_E(\beta)\le\eta^{-2}|\widehat p(\beta)|^2$.

Choose $A_0=20C+20$, $D_0=40C+60$ and $\nu=\eta^2 L^{-A_0}$.
For $\rho_p(h)=\sum_u p(u)p(u+h)$ we have
$\sum_h\rho_p(h)=1$ and $\rho_p(0)=1/m$. Expanding the kernel and
integrating in $\beta$ gives a zero mode in $\mathcal R_{M,N}$ of size
\[
 N|P_N|/m\le NZ/m\le \nu N/4
\]
for large $X$, since $s<t$. Hence, with
$D_N(x)=\sum_{N\le n<2N}e(nx)$, we obtain
\begin{equation}
 \tfrac34\nu N\mathbf 1_{\{\mathcal R_{M,N}\ge\nu N\}}
 \le\sum_{h\ne0}\rho_p(h)
 \sum_{\substack{n'\in P_N\\ n'\mid h}}|D_N(h\alpha/n')| .
 \tag{3}
\end{equation}
Indeed, a nonzero kernel index $j$ forces $h=jn'$ up to sign, and its
coefficient has modulus at most one.

Write $d=|h|/n'\le X/N$. By (2) and \eqref{appP:D} of Appendix~C,
\begin{equation}
 \int_{\mathcal U}|F|^2|D_N(d\alpha)|\ll
 XL^C\bigl(\log(2N)+Nd/X+NX^{-s}\bigr) .
 \tag{4}
\end{equation}
Use the bound $N$ in the first band $\|d\alpha\|\le1/N$, then
$O(N/2^j)$ in the bands with upper endpoint $2^j/N$, stopping at $1/2$.
All the widths are at least $d/X$. The terms involving $X^{-s}$ sum
geometrically. On the support of the differences, $|h|\le X/4$, each
nonzero $h$ has $O(L)$ distinct prime divisors. Multiply (3) by $|F|^2$
and integrate over $\mathcal U$. Dividing by $\nu N$ and summing over
the rectangles gives, for the union $\mathcal B\subset\mathcal U$ of
the sets on which a row is high,
\[
 \int_{\mathcal B}|F|^2\ll
 XL^{2C+2}\nu^{-1}(2L^{-D_0}+X^{-s})
 =o(XL^{-5}).
\]
The implicit constants are harmless since
$2C+2+10+A_0-D_0=-18C-28$.

On $\mathcal U\setminus\mathcal B$, inequality (2a) gives
$\|T_j\|_2\le2\sqrt X L^{2C-A_0/2}$, where the norm is restricted to
this set. Summing with $\sum_j|c_j|\le L^C$ over at most $L^C$
rectangles gives $O(\sqrt X L^{4C-A_0/2})$. Including $T_0$ and the
errors of \S3, we obtain
\[
 \int_{\mathcal U\setminus\mathcal B}|G|^2=o(XL^{-5}),
 \qquad 8C-A_0=-12C-20 .
\]
Use $|F|^2$ on the arcs of small height, on the region of small $|F|$ and on
$\mathcal B$. Use $|G|^2$ on the remainder of $\mathcal S$. This proves \eqref{appB:mix}.
The set $\mathcal B$ may depend on the tensor and on $A$. All the
bounds are uniform in $A$.

\section{Prime sums and moving windows}
\label{sec:profile}

This appendix uses the Dirichlet zero theorem cited in Section~1.
For the general setting see
\href{https://hexagonmath.org/pdf/2612.00686v1}{Wang, \S\S2 and 5.3}
and \href{https://hexagonmath.org/pdf/2611.01394v1}{Droll, Proposition~2.6}.
We give the argument for the specific weights here. In particular
the window bound below allows rational linear inequalities on all
prime shares.
\subsection{Prime sums with an arbitrary twist}

Let \(U\ge2\), let \(J\subset[1,U]\) be an interval, and let
\(\chi\) be a Dirichlet character modulo \(q\ge1\). For \(\tau\in\mathbb R\)
put
\[
  \delta=\mathbf 1_{\{\chi\ \mathrm{principal}\}},\qquad
  \mathcal L=1+\log\!\bigl(qU(2+|\tau|)\bigr).
\]
Then, with \(\Lambda\) the von Mangoldt function,
\begin{equation}
 \sum_{n\in J}\Lambda(n)\chi(n)n^{-i\tau}
   =\delta\int_J u^{-i\tau}\,du+O\!\left(\sqrt U\,\mathcal L^2\right).
 \tag{P}
\end{equation}
To retain uniformity in \(\tau\), we integrate Perron's formula once
before shifting the contour.

\paragraph{A local estimate for the logarithmic derivative.}
The function
\[
 A(z)=\left(\frac{z-1}{z+1}\right)^\delta L(z,\chi)
\]
is holomorphic in \(\Re z>0\). Indeed, periodicity gives
\[
 \sum_{n\le x}\chi(n)=\delta\frac{\varphi(q)}{q}x+E(x),
 \qquad |E(x)|\le 2q,
\]
and partial summation yields the continuation
\[
 L(z,\chi)=\delta\frac{\varphi(q)}{q}\frac{z}{z-1}
       + z\int_1^\infty E(x)x^{-1-z}\,dx .
\]
For \(z_0=2+iv\) we have \(|A(z)|\ll q(3+|v|)\) throughout the disc
\(|z-z_0|\le1.99\), while the Euler product gives \(|A(z_0)|\gg1\).
Jensen's formula at a radius between \(1.97\) and \(1.99\) bounds
the number of zeros in \(|z-z_0|\le1.93\), counted with multiplicity,
by \(O(\log(q(3+|v|)))\). The extra Euler factors that occur on
passing from a primitive character to an induced one have their zeros
on \(\Re z=0\). Hence the Dirichlet zero theorem places every zero of \(A\) in the open
right half-plane on the line \(\rho=1/2+i\gamma\). In particular,
the same counting bound holds for \(|\gamma-v|\le1/2\).

Choose \(1.90<r<1.92\) so that the circle of radius \(r\) about
\(z_0\) contains no zeros. Divide \(A(z_0+w)\) by the product, with
multiplicities, of the factors
\[
  \frac{r(w-a)}{r^2-\overline a w},
  \qquad a=\rho-z_0,\qquad |a|<r .
\]
The quotient \(H\) is zero-free in the disc, has modulus
\(|A(z_0+w)|\) on the boundary and satisfies \(|H(0)|\gg1\).
Apply the Borel--Carathéodory theorem to \(\log H-\log H(0)\)
on the disc of radius \(1.85\), then apply Cauchy's estimate on the
disc of radius \(1.80\). We obtain
\[
  H'/H\ll\log(q(3+|v|)).
\]
In the latter disc the logarithmic derivative of each factor is
\(1/(w-a)+O(1)\). We conclude, away from the poles, that
\[
 -\frac{L'}{L}(z,\chi)=\frac{\delta}{z-1}
   -\sum_{|\rho-z_0|<r}\frac{1}{z-\rho}
   +O\!\left(\log(q(3+|v|))\right).
\]
On \(\Re z=1/4\) this gives \(O(\log(q(3+|\Im z|)))\).
For each sufficiently large \(M>2+|\tau|\), we can choose
\(T\in[M,M+1]\) so that the logarithmic derivative is
\[
 \ll\log^2\!\bigl(q(3+M+|\tau|)\bigr)
 \quad\text{on both segments}\quad
 z=\sigma+i(\tau\pm T),\quad 1/4\le\sigma\le2 .
\]
Indeed, consider the zero ordinates within distance three of either
interval of heights swept out as \(T\) varies. Their number is
\(O(\log(q(3+M+|\tau|)))\). Excluding a neighbourhood of each
ordinate of radius a sufficiently small constant times the reciprocal
of this logarithm leaves an admissible \(T\).

\paragraph{The contour shift.}
Put \(K_y(w)=y^{w+1}/(w(w+1))\).
The Mellin inversion formula for \((1-v)_+\) follows by taking
residues at \(0\) and \(-1\). Thus
\[
 \begin{aligned}
 M(y)&=\sum_{n\le y}(y-n)\Lambda(n)\chi(n)n^{-i\tau}\\
     &=\frac{1}{2\pi i}\int_{(2)}
       -\frac{L'}{L}(w+i\tau,\chi)K_y(w)\,dw .
 \end{aligned}
\]
The horizontal integrals tend to zero along the heights just chosen.
Shifting to \(\Re w=1/4\) adds the residue terms
\[
 \delta K_y(1-i\tau)-\sum_\rho K_y(\rho-i\tau)
\]
to the integral on the new line. The series converges absolutely by
the local zero count. The shift does not cross \(w=0\).

For \(1\le x\le U\), the difference \(M(x+1)-M(x)\) gives the
partial sum up to \(x\) with an error \(O(\log(2x))\).
For \(w=\sigma+ib\), \(1/4\le\sigma\le1\), we have
\[
 \begin{aligned}
 |\Delta K_x(w)|
 &=|K_{x+1}(w)-K_x(w)|
   =\left|\int_x^{x+1}\frac{y^w}{w}\,dy\right|\\
 &\ll x^\sigma\min\left\{\frac{1}{1+|b|},
                         \frac{x}{(1+|b|)^2}\right\}.
 \end{aligned}
\]
The second bound follows by estimating the two endpoint values of
\(K\) separately. At \(w=1-i\tau\), the derivative of \(y^w/w\)
has modulus one. Hence
\[
 \Delta K_x(1-i\tau)=\int_1^x u^{-i\tau}\,du+O(1).
\]
For \(|b|\le x\) sum the first bound over unit intervals. After
removing \(x^\sigma\), this costs \(O(\mathcal L\log(2x))\).
For \(2^jx<|b|\le2^{j+1}x\), \(j\ge0\), the second bound costs
\(O(2^{-j}(\mathcal L+j))\) on each dyadic range. These estimates
apply both to the zeros with \(b=\gamma-\tau\) and to the integral
on \(\Re w=1/4\), using the bound for the logarithmic derivative
on that line. The total error is
\[
 O\!\left((\sqrt x+x^{1/4})\mathcal L^2\right).
\]
Subtracting two partial sums proves (P) for any convention at the
endpoints of \(J\).

Removing prime powers of exponent at least two costs
\(O(\sqrt U\log^2(2U))\), by summing over exponents up to
\(\log_2 U\). Partial summation with \(1/\log u\) on \([2,U]\)
then gives the corresponding estimate for primes, with density
\(du/\log u\) and the same order of error.

\subsection{The estimate for an integer variable}

We next prove the analogue of Wang's (2.3). For an integer \(v_0\ge1\),
either \(\lambda(u)=1\) or \(\lambda(u)=\log u\), and any \(\nu>0\),
the same theorem gives
\[
 \begin{aligned}
 \sum_{\substack{n\in J\\(n,v_0)=1}}\lambda(n)\chi(n)n^{-i\tau}
   & =\delta\frac{\varphi(qv_0)}{qv_0}
       \int_J\lambda(u)u^{-i\tau}\,du\\
   &\quad +O_\nu\!\left(\sqrt U\,
          \bigl(qv_0 U(2+|\tau|)\bigr)^\nu\right).
 \end{aligned}
\]
Fix \(0<\eta<1/8\). In \(\Re z>1/2\) take the branch of \(\log A\)
which agrees on \(\Re z=2\) with the logarithm of the Euler product
plus the logarithm of the factor removing the pole. This branch is
bounded on that line. Apply the Borel--Carathéodory theorem on
discs centred at \(2+iv\) with outer radius \(3/2-\eta/2\) and
inner radius \(3/2-\eta\). We get
\[
 |\log A(\sigma+iv)|\ll_\eta\log(q(3+|v|)),
 \qquad 1/2+\eta\le\sigma\le2 .
\]
For fixed \(v\), apply the three-lines theorem to
\(e^{(z-iv)^2}\log A(z)\) in this strip. The Gaussian factor bounds
the supremum on the left by \(O_\eta(\log(q(3+|v|)))\), and the
supremum on the right is \(O(1)\). Consequently, for some
\(c_\eta>0\),
\[
 |\log A(\sigma+iv)|
    \ll_\eta \bigl(\log(q(3+|v|))\bigr)^{1-c_\eta},
 \qquad 1/2+2\eta\le\sigma\le2 .
\]
In particular \(|A(\sigma+iv)|\ll_{\eta,\epsilon}
(q(3+|v|))^\epsilon\) there for every \(\epsilon>0\).

In the preceding contour argument with \(K_y\), replace the negative
logarithmic derivative by
\[
 L(z,\chi)\prod_{p\mid v_0}(1-\chi(p)p^{-z}),
 \qquad z=w+i\tau,
\]
and shift to \(\Re w=1/2+2\eta\). The extra product has modulus
at most \(2^{\omega(v_0)}\ll_\epsilon v_0^\epsilon\), since
\(2\le p^\epsilon\) for all but finitely many primes. The bound for
\(A\) suffices on the new line and on the distant horizontal segments,
where the inverse of the pole-removing factor is bounded. The only
possible pole has residue \(\delta\varphi(qv_0)/(qv_0)\).

For \(0<\epsilon<1\), splitting at \(|b|=x\) gives
\[
 \int_{\mathbb R}
  \min\left\{\frac{1}{1+|b|},\frac{x}{(1+|b|)^2}\right\}
  (1+|b|)^\epsilon\,db\ll_\epsilon x^\epsilon .
\]
Thus the error after taking the finite difference is
\[
 \ll_{\eta,\epsilon}
 x^{1/2+2\eta+\epsilon}\bigl(qv_0(3+|\tau|)\bigr)^\epsilon .
\]
Choosing \(2\eta+\epsilon<\nu\) leaves room for the logarithm
introduced by partial summation. This proves the assertion for both
weights with the contour strictly to the right of the critical line.

\subsection{Physical weights and their densities}

Write \(\ell=\log X,\ L=1+\log(2X)\). Take
\(1/9<s<1/8\), \(Z=\lceil(2X)^s\rceil\) and
\(R=\lfloor X^{1/30}\rfloor\). Use either slot
\(I_1=(X/4,X/2]\), \(I_2=(X/2,X]\).
A score on the type space of Appendix~A is constant on the cells of
a fixed finite arrangement of rational affine hyperplanes at each degree.
Both sides of every tensor have this property. For a score \(D\) the
physical weight \(W\) is \(\ell\) times the score on the squarefree
products \(u=p_1\cdots p_k\) of primes \(Z\le p_1<\cdots<p_k\) in
the chosen slot, zero elsewhere. Here and below it is the product
that is required to be in the slot. Its shares are \(x_i=\log p_i/\log u\),
so \(x_i>s\) and \(k<1/s\). We write \(\mu(D)\) for its integral
over types, including the prime atom. Similarly \(V\) denotes a physical
weight in the other slot and \(\mu(V)\) the integral of its score.

On the section \(\sum x_i=1\), clear denominators and use this sum
to write each genuine wall test as the sign of
\(\sum b_i\log p_i\) with a fixed nonzero integral vector \(b\).
For distinct primes this expression is nonzero by unique factorization.
Thus all decisions on walls are immaterial for the squarefree products.

\paragraph{The density on the simplex.}
For continuous variables \(p_i\), write \(y_i=\log p_i\),
\(Y=\sum_i y_i=\log u\), so that \(y_i=Yx_i\).
The absolute Jacobian from \((Y,x_1,\ldots,x_{k-1})\) to
\((y_1,\ldots,y_k)\) is \(Y^{k-1}\), giving
\[
 \prod_{i=1}^{k}\frac{dp_i}{\log p_i}
  =\frac{du}{\log u}\,
    \frac{dx_1\cdots dx_{k-1}}{\prod_i x_i}.
\]
Order the variables as above throughout. No additional factorial
occurs on the ordered section. For the free score, let \(r_X(u)\)
be the continuous density after multiplying by \(\ell\), before
the slot restriction. It is
\[
 r_X(u)=\frac{\ell}{\log u}
 \int_{\{x_1\ge \log Z/\log u\}} V_{\rm type}(x)\,d\nu(x)
 \qquad (X/8\le u\le X),
\]
where \(\nu\) is the measure in Appendix~A. In particular
\[
 r_X(u)=\mu(V)+O(1/\ell),\qquad
 |r_X(u)-r_X(w)|\ll |u-w|/(X\ell).
\]
Indeed \(\log Z/\log u=s+O(1/\ell)\) and its derivative is
\(O(1/(X\ell))\). At every degree \(k\ge2\) a strip of width \(\delta\)
in \(x_1\) has mass \(O_s(\delta)\), by eliminating \(x_k\).
The prime atom is always included.
Write \(I'\) for the free slot and set
\[
 \rho(n)=\mathbf1_{I'}(n)\int_{n-1}^n r_X(u)\,du.
\]
We integrate a whole unit cell before applying the slot cutoff.
This gives \(\rho(n)=\mathbf1_{I'}(n)\mu(V)+O(1/\ell)\) and
\(\|\rho\|_\infty+\operatorname{Var}\rho\ll1\), the variation including
the two jumps at the ends.

\paragraph{The mean on an interval.}
For the other physical weight \(W\), replace the primes successively
by the preceding continuous densities. With the other variables fixed,
the conditions on the one being replaced are a finite union of intervals
since the comparisons are linear in the logarithms. On a dyadic box for
the remaining variables, let \(V_0\ll X/Z\) be the product of their scales.
The cost from (P) is
\[
 \ll V_0\sqrt{X/V_0}\,L^C\ll XZ^{-1/2}L^C,
\]
also for mixed discrete and continuous measures. There are only
\(O(L^{\lfloor1/s\rfloor})\) boxes. Using the density calculation
also for this score, uniformly in any subinterval \(I\) of its slot
we find
\[
 \sum_{u\in I} W(u)=|I|\mu(D)+O(X/\ell).
\]
Applying the same argument to the absolute score gives
\(\sum_u|W(u)|\ll X\).

\subsection{The residue class model}

For \(d\le R<Z\) the support of \(W\) consists of units modulo
\(d\). In the character expansion of a reduced class, the
normalization \(1/\varphi(d)\) makes the contribution of the
principal character exactly the average over the units. Fixing
the product \(v\) of the other prime factors, we bound each
nonprincipal character sum by \(\ll\sqrt{X/v}\,L^C\) using (P).
For each \(v\) there are only a bounded number of labellings.
Since
\[
 \sum_{v\le X/Z}\sqrt{X/v}\ll XZ^{-1/2},
\]
we obtain, uniformly in subintervals \(I\) and reduced classes
\(b\bmod d\),
\begin{equation}
 \sum_{\substack{u\in I\\u\equiv b\pmod d}}W(u)
  =\frac{1}{\varphi(d)}\sum_{u\in I}W(u)
   +O(XZ^{-1/2}L^C).
 \tag{A}
\end{equation}

\paragraph{Divisor coefficients and the second moment.}
Let \(c_q\) be the Ramanujan sum and, for integer arguments, let
\(\mu\) be the Möbius function. Write
\[
 g(n)=\sum_{q\le R}\frac{\mu(q)c_q(n)}{\varphi(q)}
     =\sum_{d\le R} w_d\mathbf 1_{d\mid n}.
\]
Expanding \(c_q(n)=\sum_{d\mid(q,n)}d\mu(q/d)\) gives
\[
 w_d=\frac{\mu(d)d}{\varphi(d)}
       \sum_{\substack{j\le R/d\\(j,d)=1}}
              \frac{\mu^2(j)}{\varphi(j)} .
\]
We have \(|w_d|\ll L^2\). Indeed, the identity
\[
 \frac{j}{\varphi(j)}
   =\sum_{e\mid j}\frac{\mu^2(e)}{\varphi(e)}
\]
and the convergence of \(\sum_e\mu^2(e)/(e\varphi(e))\) give
\(\sum_{j\le R}1/\varphi(j)\ll L\), and hence also
\(d/\varphi(d)\ll L\) for \(d\le R\).
Orthogonality of distinct reduced fractions gives the mean square
over a full period as \(\sum_{q\le R}\mu^2(q)/\varphi(q)\).
To pass to an interval of length \(X\), expand in pairs of divisors
and count multiples of their least common multiple. The error is at
most one per pair before weighting. Thus
\[
 \sum_{n\le X}|g(n)|^2
   =X\sum_{q\le R}\frac{\mu^2(q)}{\varphi(q)}+O(R^2L^4).
\]

\paragraph{The lower bound with a sharp cutoff.}
For even \(n\) consider the coefficient
\[
 S_R(n)=\sum_{\substack{d\le R\\(d,n)=1}}
             \frac{w_d}{\varphi(d)} .
\]
For a fixed squarefree \(q\) in the expansion, the contribution is
a product over \(p\mid q\). Each factor equals \(1/(p-1)\) if
\(p\mid n\) and \(-1/(p-1)^2\) otherwise. Write \(q=ab\) with
\(a\mid n\) and \((b,n)=1\). For each admissible \(a\le R\),
remove the factor \(1/\varphi(a)\). The sum over \(b\le R/a\)
contains the term \(b=1\), and the remaining absolute values are
bounded by the nonconstant terms of the Euler product over odd
primes, since \(n\) is even. The resulting lower bound is
\[
 2-\prod_{p>2}\left(1+\frac{1}{(p-1)^2}\right)
 \ge 2-\exp\left(\frac{\pi^2}{24}-\frac{1}{64}\right)>\frac12 .
\]
To bound the exponent, sum \((m-1)^{-2}\) over the odd integers
\(m\ge3\), omitting the composite integer \(9\).
When \(R\ge2\), the contributions of \(a=1,2\) alone suffice.
Thus \(S_R(n)\ge1\) even with the sharp truncation.

\paragraph{The convolution.}
If \((n,d)>1\), the term with \(d\mid n-u\) in the convolution
against \(\rho g\) vanishes, since \(u\) is a unit modulo \(d\)
on the support of \(W\). For the other classes, apply (A) by
partial summation, using the variation bound for \(\rho\).
Summing over \(d\) gives
\[
 (W*(\rho g))(n)
  =S_R(n)\sum_u W(u)\rho(n-u)+O(RXZ^{-1/2}L^{C+2}).
\]
Only now do we substitute the mean values. For \(X\le n\le5X/4\)
the intersection of \(I_i\) with \(n-I_{3-i}\) has length \(X/4\)
in either orientation. Its integer count differs from this length
by at most one. Hence
\[
 \sum_u W(u)\rho(n-u)
   =\frac{X}{4}\mu(D)\mu(V)+O(X/\ell).
\]
The error outside \(S_R(n)\) is \(o(X)\), since \(s/2>1/30\).
Combining the last two estimates gives
\begin{equation}
 (W*(\rho g))(n)
  =S_R(n)\left(\frac{X}{4}\mu(D)\mu(V)+O(X/\ell)\right)+o(X).
 \tag{B}\label{appP:B}
\end{equation}
The error in the mean stays inside the factor \(S_R(n)\). No upper
bound on this factor is needed.

\subsection{From multiplicative windows to arithmetic progressions}

Let \(h=dH\le X\) with \(d,H\) positive integers.
We need the estimate for arbitrary rational walls, including cuts
involving two groups of marks. We separate them in logarithmic variables.
This avoids any loss in the lower bound for the kernel integral.

\paragraph{Exact separation on the prime tuples.}
At each degree use all labelled variables and impose strict increasing
order by additional linear inequalities. At degree one simply use the
atom. Split the score of higher degree into its finitely many chambers,
each described by strict inequalities \(w=\sum_i b_i\log p_i>0\).
Subdivide the ranges \(Z\le p_i\le 2X\) into disjoint dyadic intervals
of scales \(P_i\gg Z\). Keep every box whose product range can meet
a unit cell \((n-1,n]\) for \(n\in I'\), without any further restriction
on the output for now. Thus \(\prod_iP_i\asymp X\).

There is a fixed \(D>10\) so large that for distinct primes every
nonzero test has \(|w|>X^{-D}\) for all large \(X\). Indeed \(w\)
is the logarithm of a quotient of two different positive integers,
both at most \((2X)^{\sum |b_i|}\). Replace the positive half-line
by a smooth function of \(w\), zero for \(w\le0\), one from \(X^{-D}\)
to the end of the relevant range, and cut off smoothly beyond this
range within a fixed multiple of \(L\). The function can be taken
between zero and one with derivative of order \(j\ge1\) of
\(L^1\) norm \(O_j(X^{(j-1)D})\).
This gives exact equality on discrete tuples. Repetitions are killed by
the strict ordering, including after smoothing.
On a continuous box the change has total variation as a measure on
products at most \(O(X^{1-D}L^C)\) after inserting the densities and
the weight. To see this, fix all but one variable with nonzero
coefficient. The strip where the cutoff differs has length
\(O(P_iX^{-D})\) in that variable. Sum over the boxes and tests.

Fourier inversion separates each smoothed test into products
of powers \(p_i^{i\xi_i}\) with real frequencies. The integral of
the absolute coefficients is \(O(L^C)\) even after including any
fixed power of \(1+\log(2+\max_i|\xi_i|)\), with \(C\) allowed
to depend on the power. Indeed, the one-dimensional transform at
frequency \(\xi\) is
\(\ll\min(L,|\xi|^{-1},X^D|\xi|^{-2})\).
Multiply these estimates and use that the frequencies on the
individual primes are fixed linear forms in the original frequencies.

\paragraph{Windows of fixed logarithmic width.}
For a character \(\chi\bmod d\) let \(\nu_\chi\) be the difference
between the discrete measure of products on the selected boxes,
twisted by \(\chi\), and \(\delta\) times the corresponding continuous
measure, where \(\delta=\mathbf1_{\chi\ \mathrm{principal}}\).
Both measures include the score, order constraints and factor \(\ell\).
Use the exact original score for the continuous measure. Thus over
the required cells it has density \(r_X\) before the factor \(\delta\).

For \(0\le b\le1\) we claim
\begin{equation}
 \int_{\mathbb R}
    \left|\nu_\chi\bigl((e^y,e^{y+b}]\bigr)\right|^2\,dy
 \ll L^C\left(Xb+\delta\frac{X^2b^2}{Z}+X^{-1}\right).
 \tag{W}\label{appP:windows}
\end{equation}
In the variable \(\log u\), Plancherel bounds the left side by an
absolute constant times the squared \(L^2(d\tau)\) norm of
\(\int u^{-i\tau}\,d\nu_\chi(u)\) multiplied by
\(\min(b,2/|\tau|)\). The total variation \(O(XL^C)\) suffices for
\(|\tau|>X^3\), giving the final term. The smoothing change costs less
by the preceding total variation bound.

In the remaining range apply the separation just proved, using
Minkowski's integral inequality. At fixed frequencies \(\xi_i\) apply
(P) for primes with twists \(\tau-\xi_i\) to each variable. The purely
continuous product cancels. Up to powers of \(L+\log(2+\max_i|\xi_i|)\),
the term with all errors is \(O(\sqrt X)\), giving \(O(Xb)\)
in squared norm because the squared multiplier has integral \(O(b)\).
Each mixed term occurs only for a principal character, has at least one
relative error \(O(Z^{-1/2})\) up to the same powers, and contains
a continuous integral of size \(\ll P_i/(1+|\tau-\xi_i|)\) for some
\(i\), by integration by parts. Its squared norm is therefore
\(\ll X^2 b^2/Z\) up to those powers, since
\[
 \int_{\mathbb R}(1+|\tau-\xi_i|)^{-2}\,d\tau=2 .
\]
This estimate is uniform in the shift, which is essential here.
After integrating the absolute separation coefficients and summing
the boxes we obtain \eqref{appP:windows}.

\paragraph{Windows of fixed additive length.}
Suppose \(h\le X/32\), \(X/8\le Y_0\le 2X\) and \(Y_0\le u\le2Y_0\).
For \(h/Y_0\le v\le2h/Y_0\) put \(v'=(uv-h)/(u+h)\).
Then \(v'\ge0\) and the two windows
\[
 (u,u(1+v)]\quad\text{and}\quad
 (u+h,(u+h)(1+v')]
\]
have the same right endpoint. Their difference is \((u,u+h]\).
Bound the squared difference by twice the sum of the squares and
average in \(v\) over the stated range.

In the second term we first change variables from \(v\) to \(v'\)
at fixed \(u\), before applying Plancherel. The inverse Jacobian
\((u+h)/u\) is bounded, and the range lies in
\(0\le v'\ll h/X\). Enlarge to a common range and change to
\(b=\log(1+v')\) or \(b=\log(1+v)\), respectively. Replacing the
starting points \(u+h\) and \(u\) by their logarithms costs
\(O(X)\), and normalization of the average costs \(O(X/h)\).
For \(c_0=16\) we obtain
\[
 \begin{aligned}
 \int_{Y_0}^{2Y_0}|\nu_\chi((u,u+h])|^2\,du
 &\ll \frac{X^2}{h}L^C
      \int_0^{c_0h/X}
         \left(Xb+\delta\frac{X^2b^2}{Z}+X^{-1}\right)\,db\\
 &\ll L^C\left(Xh+\delta\frac{Xh^2}{Z}\right).
 \end{aligned}
\]
The same bound holds for the sum over integer starting points.
For an integer start, a shift in \([0,1)\) leaves the discrete
measure of the window unchanged, because \(h\) is an integer.
The continuous measure changes by \(O(L^C)\) per window. The
resulting sum of squared errors is absorbed by the first term
since \(h\ge1\).

\paragraph{Restoring the output cutoff.}
We impose the restriction to \(I'\) at the integer positions.
In a fixed tree obtained by successively bisecting a block of
\(h\) integers, the intersection with any interval is a union of
at most two maximal complete blocks at each depth. Cauchy--Schwarz
costs \(O(L)\). At depth \(j\) we may sum the estimates over all
at most \(2^j\) possible blocks. For each such block the shift
of the start relative to \(u\) is fixed. The sum of the lengths
is at most \(h\), and the sum of their squares is at most \(h^2\).
Consequently summing over the depths costs only powers of \(L\).

For \(h>X/32\), first split into at most \(64\) pieces of integer
length at most \(X/32\). We may discard all blocks disjoint from
the output slot. Blocks that meet the support have starting points
in \([X/8,2X]\), so the preceding estimates apply on a bounded
number of dyadic intervals. This proves the claimed logarithmic
cost of the cutoff.

\paragraph{From characters to residue classes.}
Restore the original physical weight \(V\) on the free slot. For \((a,d)=1\) set
\[
 E_a(u)=
 \sum_{\substack{u<n\le u+h\\ n\equiv a\pmod d}}V(n)
 -\frac{1}{\varphi(d)}\sum_{u<n\le u+h}\rho(n).
\]
Summing the squares over reduced classes and integer starts, character
orthogonality supplies the factor \(1/\varphi(d)\) in front of the
sum over characters. Only the principal character contributes the
second term in the window bound. Thus
\[
 \sum_{u\in\mathbb Z}
 \sum_{\substack{a\bmod d\\(a,d)=1}}|E_a(u)|^2
 \ll L^C\left(Xh+\frac{Xh^2}{Z\varphi(d)}\right).
\]

Put \(u_d(n)=(d/\varphi(d))\mathbf 1_{(n,d)=1}\). In a fixed
reduced class we replace
\[
 \frac{1}{\varphi(d)}\sum_{u<n\le u+h}\rho(n)
 \quad\text{by}\quad
 \sum_{\substack{u<n\le u+h\\n\equiv a\pmod d}}\rho(n)u_d(n).
\]
On each full block of \(d\) consecutive integers the difference is
bounded by \(d/\varphi(d)\) times the variation on that block.
Adding these local variations bounds the error per class by
\(O(d/\varphi(d))\). There are \(O(X)\) relevant starts, so
the total squared cost is
\[
 O\!\left(\frac{Xd^2}{\varphi(d)}\right)\ll XhL .
\]

Nonunit classes involve \(O(X/Z)\) integers. Indeed,
\(d\le X\) has at most \(1/s\) distinct prime divisors at least
\(Z\), and each has at most \(X/Z\) multiples up to \(X\).
The multiplicities are bounded in terms of the degree. Each integer
belongs to \(h\) windows, and Cauchy--Schwarz within one class costs
a factor of \(H\). Thus the total squared cost of including nonunit
classes is \(O(XhHL^2/Z)\).

Each progression with first term \(b\), common difference \(d\)
and \(H\) terms occurs in the class \(b\bmod d\) for precisely
the starts \(u=b-d,\ldots,b-1\). We divide the bound for all classes
and starts by \(d\), use \(h=dH\) and \(d/\varphi(d)\ll L\), and
obtain
\begin{equation}
 \sum_{b\in\mathbb Z}
 \left|\sum_{j=0}^{H-1}(V-\rho u_d)(b+dj)\right|^2
 \ll XL^C\left(H+\frac{H^2}{Z}\right).
 \tag{C}
\end{equation}

\subsection{Fourier estimates on the Farey arcs}

Use \(e(x)=\exp(2\pi i x)\), \(\widehat f(\alpha)=\sum_n f(n)e(n\alpha)\),
and let \(\|\cdot\|\) denote distance to the nearest integer. Write
\[
 F_d=\widehat{V-\rho u_d},\qquad F=\widehat{V-\rho g}.
\]
For \(d/X\le w\le1/2\) take
\(H=\max\{1,\lfloor(8w)^{-1}\rfloor\}\). Then \(dH\le X\) and
the geometric sum \(\sum_{j=0}^{H-1}e(jd\alpha)\) has modulus
\(\gg H\) on \(\|d\alpha\|\le w\). Parseval and (C) give
\begin{equation}
 \int_{\|d\alpha\|\le w}|F_d(\alpha)|^2\,d\alpha
   \ll XL^C(H^{-1}+Z^{-1})
   \ll XL^C(w+X^{-s}).
 \tag{D}\label{appP:D}
\end{equation}

Choose a reduced approximation \(\alpha=b/q+\beta\) with
\(q\le\sqrt X\), \(q|\beta|\le X^{-1/2}\), and put
\(B=q(1+X|\beta|)\le2\sqrt X\). To compare \(F\) and \(F_d\),
expand \(g\) and \(u_d\) in divisibility indicators. For a divisor
index \(m\), partial summation and bounded variation of \(\rho\)
bound the sum over multiples of \(m\) by
\[
 \left|\sum_{\substack{n\le X\\m\mid n}}\rho(n)e(n\alpha)\right|
 \ll \min\{X/m,\,\|m\alpha\|^{-1}\}.
\]
For \(m>\sqrt X/4\) the bound \(X/m\ll X/B\) suffices.
For smaller \(m\) divisible by \(q\) we get
\(\ll(q/m)X/B\). For the remaining small \(m\),
\[
 \|m\alpha\|\ge\|mb/q\|-m|\beta|
              \ge\tfrac34\|mb/q\|.
\]
The expansion of \(u_d\) has \(X^{o(1)}\) terms, with coefficients
bounded by \(d/\varphi(d)\). In the expansion of \(g\), the
multiples of \(q\) give a harmonic sum. For the other terms we
group the reciprocal distances in blocks of \(q\) consecutive
indices. Each full block contributes \(O(q\log(2q))\) before
weighting, and the total with the weights is \(O((R+q)L^3)\).
Since \(R+q\ll X/B\), we have proved
\begin{equation}
 |F(\alpha)-F_d(\alpha)|\ll X^{o(1)}X/B .
 \tag{E}\label{appP:E}
\end{equation}

\paragraph{Small heights.}
Suppose \(B<Q_0=X^{1/60}\). The means over full periods of
\(e(bn/q)u_q(n)\) and \(e(bn/q)g(n)\) both equal
\(\mu(q)/\varphi(q)\), by orthogonality and \(q\le R\).
Each divisibility indicator contributes an incomplete-period error
\(O(q)\) on its multiples. Summing the coefficients and applying
partial summation with \(\rho(n)e(\beta n)\) gives
\[
 |F(\alpha)-F_q(\alpha)|\ll RqL^2(1+X|\beta|)=RB L^2.
\]
We have \(\|q\alpha\|\le Q_0/X\) on these arcs. Use (D) with
\(d=q\) and \(w=Q_0/X\), sum over \(q\le Q_0\), and bound the
squared comparison error using the measure of the entire circle.
This yields
\[
 \int_{B<Q_0}|F(\alpha)|^2\,d\alpha
 \ll XL^C\left(\frac{Q_0^2}{X}+Q_0 X^{-s}\right)
      +R^2 Q_0^2 L^4=o(X)
\]
with a power saving.

\section{A fourth moment for fractions}
\label{sec:young}

\subsection{The large sieve input}

Write \(e_q(x)=e(x/q)\). A bar within a modular phase denotes
inversion modulo its denominator. Let \(q\) range over positive
integers and let \(\sum_b^*\) range over the invertible residue classes
modulo \(q\), including the single class for \(q=1\). If a parameter
is real, summation up to that parameter means summation up to its floor.
All lengths in this appendix are at least one and bounded by fixed
powers of \(X\). We write \(X^{o(1)}\) for losses bounded by
\(C_\epsilon X^\epsilon\) for every fixed \(\epsilon>0\).

For complex coefficients on positive coprime pairs \((n,d)\), \(nd\le N\),
we shall use
\begin{equation}
 \sum_{q\le Q}\sum_{b\bmod q}^*
  \left|\sum_{\substack{nd\le N,\ (n,d)=1\\(nd,q)=1}}
       a_{n,d}e_q(bn\bar d)\right|^2
 \ll X^{o(1)}(Q^2+N)\sum_{n,d}|a_{n,d}|^2 .
 \tag{D.1}\label{y:young}
\end{equation}
The height here is the \emph{product} of the positive numerator and
denominator after cancellation. This is the additive form of the
large sieve of M.~P.~Young,
\href{https://doi.org/10.4064/aa230213-1-1}{Acta Arith.\ \textbf{214}
(2024), 39--88}. To make the precise input unambiguous we derive
\eqref{y:young} from
\href{https://arxiv.org/pdf/2208.03358\#page=3}{Theorem~1.3, (1.7)}.
That theorem bounds the sum with \(q\le Q\) over primitive characters
modulo \(q\) and phase replaced by \(\chi(n)\overline{\chi(d)}\),
with the same right hand side. Extend by zero to the other rationals
in its definition. We give a self-contained proof for positive
rationals in Appendix~I.

For fixed \(q\), Parseval on the group of units makes the inner
second moment on the left of \eqref{y:young} equal to
\[
 \frac1{\varphi(q)}
 \sum_{\chi\bmod q}|\tau_q(\bar\chi)|^2
   \left|\sum_{n,d}a_{n,d}\chi(n)\overline{\chi(d)}\right|^2 ,
 \qquad
 \tau_q(\chi)=\sum_{b\bmod q}\chi(b)e_q(b).
\]
Write \(q=rf\) with \(r\) the conductor. For a character induced
from a primitive \(\chi^*\) modulo \(r\), the Gauss sum is
\(\mu(f)\chi^*(f)\tau_r(\chi^*)\). Indeed, insert
\(\sum_{j\mid (b,f)}\mu(j)\) and put \(b=jk\).
The \(f/j\) lifts of each \(k\bmod r\) cancel unless \(j=f\).
Primitive Gauss sums have squared modulus \(r\), by orthogonality
and vanishing at nonunit frequencies. For clarity, multiplication by
a unit congruent to \(1\bmod r/(m,r)\) on which \(\chi^*\) is
nontrivial forces vanishing at frequency \(m\) when \((m,r)>1\).
Such a unit exists by primitivity. Parseval then gives the assertion.

For fixed \(f\) the coefficients become
\(a_{n,d}\mathbf1_{(nd,f)=1}\), independently of \(r\).
For \(d\mid q\) we have \(\varphi(d)\mid\varphi(q)\), so
\(q=\sum_{d\mid q}\varphi(d)\le\tau(q)\varphi(q)\). Thus
\[
  \frac{r}{\varphi(rf)}\le \frac{\max_{q\le Q}\tau(q)}{f}.
\]
Enlarge the conductor range to \(r\le Q\) for each fixed \(f\).
Young's theorem for the masked coefficients, followed by summation
over \(f\), proves \eqref{y:young}. The exact factor in this
passage is bounded by
\(\max_{q\le Q}\tau(q)\sum_{1\le f\le Q}1/f\).

\subsection{Removing the numerator condition}

In \eqref{y:young} we can replace \((nd,q)=1\) by \((d,q)=1\).
For a given \(q\) split by \(k=(n,q)\) and use Cauchy--Schwarz,
at a cost at most \(\tau(q)\). For fixed \(k\) put \(q=kr,\ n=km\).
Then \((m,r)=1,\ (d,k)=1\), and the phase is \(e_r(bm\bar d)\).
There are at most \(k\) lifts of \(b\bmod r\). Use \eqref{y:young}
with \(Q/k,N/k\) for the coefficients \(a_{km,d}\mathbf1_{(d,k)=1}\).
We have
\[
 k\big((Q/k)^2+N/k\big)\le Q^2+N.
\]
Each original coefficient occurs at most \(\tau(n)\) times.
This proves the assertion. Positivity of \(n\) matters in this argument.

\subsection{The additive energy needed here}

For \(|b_{j,s}|\le1\) define
\[
 Z_q(b)=\sum_{\substack{1\le s\le V\\(s,q)=1}}
          \sum_{1\le j\le J} b_{j,s}\,e_q(bj\bar s).
\]
Then
\begin{equation}
 \sum_{q\le Q}\sum_{b\bmod q}^{*}|Z_q(b)|^4
 \ll X^{o(1)}(Q^2+JV^3)J^2V(V+J).
 \tag{D.2}\label{y:fourth}
\end{equation}
We first prove this for coefficients supported on \((j,s)=1\).
Square the sum, using \((j,s)\) and \((l,t)\) for its two indices.
Write
\[
 s=g u,\quad t=g v,\quad (u,v)=1,\qquad
 z=jv+lu,\qquad h=(z,g).
\]
Then \((z,uv)=1\) and
\[
 \frac js+\frac lt=\frac nd,\qquad n=z/h,\quad d=uvg/h,\quad
 (n,d)=1,\quad nd\le 2JV^3.
\]
The condition \((st,q)=1\) is exactly \((dh,q)=1\).
Let \(A(n,d,h)\) count the ordered pairs giving the specified triple.
The coefficients obtained by summing \(b_{j,s}b_{l,t}\) over its fibre
have absolute value at most \(A(n,d,h)\). Apply Cauchy--Schwarz to
the sum over \(h\) with weights \(1/h\), at cost \(1+\log V\).
For each \(h\) enlarge the outer set of moduli by dropping
\((h,q)=1\). The extension of \eqref{y:young} just proved reduces
\eqref{y:fourth} to
\begin{equation}
 \sum_{n,d,h} h A(n,d,h)^2\ll X^{o(1)}J^2V(V+J).
 \tag{D.3}\label{y:fibres}
\end{equation}

Fix \(n,d,h\). There are at most \(\tau(d)^2\) choices for \(u,v\)
since both divide \(d\), and then \(g=hd/(uv)\). From \(jv+lu=nh\),
\(j\) is fixed modulo \(u\). This gives at most \(1+J/u\) choices for
\(j\) and then at most one \(l\). Apply Cauchy--Schwarz to the sum
of counts over \(u,v\). It follows that the left side of
\eqref{y:fibres} is bounded by \(X^{o(1)}\) times
\[
 \sum_{j,l\le J}\sum_{u,v\le V}
 \Big(1+\frac Ju\Big)\!
 \sum_{g\le V/\max(u,v)}(g,jv+lu).
\]
All indices in this display are positive. As
\(\sum_{g\le T}(g,z)\le T\tau(z)\) for \(z\ge1\), the last expression
is \(\ll X^{o(1)} J^2 V(V+J)\). Indeed the double sum of
\(1/\max(u,v)\) is at most \(2V\), and that of
\(1/(u\max(u,v))\) is at most \((1+\log V)^2\).
This proves \eqref{y:fibres}.

For arbitrary coefficients split by \(k=(j,s)\) and apply the
primitive-pair result at \(J/k,V/k\), restricted to \((q,k)=1\).
In the fourth norm the bound decreases by at least a factor \(k\).
The triangle inequality and the harmonic sum prove \eqref{y:fourth}.
Either sign of \(j\) is permitted by conjugation and a further
triangle inequality. The frequency zero is excluded.

\subsection{Two forms of concentration}

For any subset \(\mathcal R\) of the primitive pairs \((q,b)\),
Cauchy--Schwarz gives
\begin{equation}
 \sum_{(q,b)\in\mathcal R}|Z_q(b)|^2
 \ll X^{o(1)}|\mathcal R|^{1/2}
 \big((Q^2+JV^3)J^2V(V+J)\big)^{1/2}.
 \tag{D.4}\label{y:sparse}
\end{equation}
For a different application let \(w_f\ge0\), \(1\le f\le X\),
\(\sum w_f\le M,\ \max w_f\le M/m\). Define
\[
 L(q,b)=\sum_{\substack{f\le X,\ r\le P\\(r,q)=1,\ br\equiv f\pmod q}}w_f
 \qquad ((b,q)=1).
\]
Subsets of the incidences in this sum are allowed.
Summing only over primitive pairs with \(q\le Q\), we have
\begin{equation}
 \sum L\le QPM,\qquad
 \sum L^2\ll X^{o(1)}M^2(QP/m+P^2).
 \tag{D.5}\label{y:mult}
\end{equation}
In the second sum each collision satisfies \(q\mid fr'-f'r\), with
\(b\) then unique. For a nonzero determinant the number of moduli
is \(X^{o(1)}\). For a zero determinant fix \(f,r'\). There are at
most \(\tau(fr')\) choices of \(f',r\), each with \(w_{f'}\le M/m\).
This proves \eqref{y:mult}. By two applications of Cauchy--Schwarz,
\[
 \left(\sum L|Z|\right)^4\le
  \left(\sum L\right)^2\sum L^2\sum|Z|^4 .
\]
In particular, when \(Q\asymp PV,\ J\le V\), this gives
\begin{equation}
 \left(\frac{\sum L|Z|}{MQPV}\right)^4
 \ll X^{o(1)} J^2\left(\frac1{Vm}+\frac1{V^2}\right)
                 \left(1+\frac{JV^3}{Q^2}\right).
 \tag{D.6}\label{y:shift}
\end{equation}
The exponent on the left is four. Both terms in each parenthesis
will be retained in Appendix~F.

\section{Two complementary factors}

\subsection{Statement of the estimate}
We adapt the dual-sum argument of
\href{https://hexagonmath.org/pdf/2612.00686v1\#page=19}{Wang, \S4}
using finite Fourier inversion.
The key choice here is to vary the displacement of the arc centre
with its denominator. This keeps both the coefficient and its
variation small on the same frequency rectangle.
Throughout this appendix write
\[
 a=\aexponent,\qquad y=0.27921,\qquad
 \sigma=10^{-8},\quad R=X^\sigma,\quad
 \epsilon=10^{-10},\quad \delta_S=\epsilon/2 .
\]
Let \(A\subseteq [X,2X]\cap\mathbb Z\), \(m=|A|\ge X^a\), and set
\[
 0<\eta\le1,\qquad e(x)=\exp(2\pi i x),\qquad
 \widehat A(\alpha)=\sum_{n\in A}e(n\alpha).
\]
Choose a rational approximation measurably, with
\[
 \alpha=l/q+\beta,\qquad (l,q)=1,\qquad q\le\sqrt X,\qquad
 q|\beta|\le X^{-1/2},\qquad B_X(\alpha)=q(1+X|\beta|).
\]
The usual approximation of order \(\lfloor\sqrt X\rfloor\)
suffices. Integrals on the circle use probability measure. Put
\[
 \mathcal E=\{\alpha:|\widehat A(\alpha)|\ge\eta m,\ B_X(\alpha)\ge X^{1/120}\}.
\]
Suppose \(YD_1D_2\asymp X\), \(Y,D_1,D_2\ge1\), and \(Y\le X^y\).
Consider the sum
\[
 T(\alpha)=\sum_{\substack{n\in I_0,\ v\in I_1,\ w\in I_2\\nvw\in I}}
 c_X(n)e(nvw\alpha).
\]
The intervals \(I_0,I_1,I_2,I\) lie respectively in
\([Y,2Y]\), \([D_1,2D_1]\), \([D_2,2D_2]\), and \([X/8,2X]\).
Assume \(|c_X(n)|\le 1\). The application needs only indicators of
sets and the endpoint \(nvw\le X\). Uniformly in these intervals, with the
constants in \(\asymp\) fixed, we claim that
\begin{equation}
 \int_{\mathcal E}|T|^2\,d\alpha\ll \eta^{-2} X^{1-\delta_S}.
 \tag{S}\label{appS:main}
\end{equation}

\subsection{Geometry of the arcs}
Parseval and orthogonality over residue classes give
\begin{equation}
 |\mathcal E|\le\eta^{-2}X^{-a},\qquad
 \int_{\mathcal E}(X/B_X)^2\,d\alpha\ll
 \eta^{-2}X^{1+o(1)}(X^{-a}+X^{-1/120}).
 \tag{E.1}\label{appS:geom}
\end{equation}
For the second bound, on \(q\asymp Q\), \(B_X\asymp B_0\), extend
the integration to \(|\beta|\ll B_0/(QX)\) and sum
\(|\widehat A(l/q+\beta)/m|^2\) over all residues and denominators
in the block. The diagonal and the divisor bound for a nonzero
difference give \(\ll Q^2/m+QX^{o(1)}\). Multiply by
\(\eta^{-2}(X/B_0)^2\) and sum over scales, using \(Q\ll B_0\).

\subsection{A geometric sum used in Appendix~B}
For \(1\le D\le X\) we have
\[
 \sum_{j\le D}\min(X/j,\|j\alpha\|^{-1})
 \ll (D+X/B_X)(1+\log X)^2 .
\]
On a block \(j\asymp U\) with \(U\le (8q|\beta|)^{-1}\), treat
multiples of \(q\) separately by \(\min(X/j,1/(j|\beta|))\).
Summing the remaining terms by residue classes modulo \(q\) costs
\(O((U+q)\log(2q))\). We have \(q\ll X/B_X\).
For larger \(U\), put \(T_1=(q|\beta|)^{-1}\ge\sqrt X\).
By separation from \(l/q\), a Dirichlet approximation of order
\(\lfloor4T_1\rfloor\) has reduced denominator
\(q'\in[3T_1/4,4T_1]\). In blocks of length \(\le q'/2\) the
points have spacing \(\gg1/q'\). The resulting cost is
\[
 O\bigl((1+U/q')(X/U+q'\log X)\bigr)\ll U\log X .
\]
For \(\beta=0\) the first case suffices.

\subsection{Reduction to rectangles}

Sum first in the longer of \(v,w\). For each fixed product \(j\)
of \(n\) and the shorter coordinate, the remaining interval has
length \(O(X/j)\). Each \(j\) occurs \(X^{o(1)}\) times. Thus
\[
 |T(\alpha)|\ll X^{o(1)}
       \bigl(Y\min(D_1,D_2)+X/B_X(\alpha)\bigr).
\]
When \(\min(D_1,D_2)\le X^{0.26}\), the square of the first term
costs at most \(\eta^{-2}X^{1.07842-a+o(1)}\) on \(\mathcal E\).
The second is covered by \eqref{appS:geom}.
For arbitrary lengths the square of the first term is at most
\(O(XY)\), before the subpower loss. The portion of \(\mathcal E\)
with \(q\le X^{0.332}\) has measure
\[
 \ll \eta^{-2}X^{-1/2+o(1)}(1+X^{0.332}/m).
\]
Indeed, use the residue-class estimate in the proof of
\eqref{appS:geom} on each dyadic block of denominators, integrating
over an interval of length \(O(1/(Q\sqrt X))\) for the shift.
Here \(1+y-1/2+0.332-a<0.995\), as required.

In the remaining region both lengths exceed \(X^{0.26}\) and
\(q>X^{0.332}\). Split \(I_1\) into \(O(X^\epsilon)\) consecutive
intervals of lengths at most \(D_1 X^{-\epsilon}\).
In each, freeze \(v\) at its first integer in the condition
\(nvw\in I\). For each \(n\) this gives an interval \(W_n\) in
the \(w\) variable. An incorrect decision can only occur within
\(O(X^{1-\epsilon})\) of either product endpoint. By the divisor
bound there are \(X^{o(1)}\) representations of each affected
integer, so Parseval bounds the squared error integral by
\(X^{1-\epsilon+o(1)}\). For the remaining sums the cost of the
partition is \(O(X^{2\epsilon})\) by Cauchy--Schwarz. Fix one of
the intervals \(V\) in the \(v\) variable.

\subsection{A finite smoothing of each interval}
For an interval on scale \(D=D_1\) or \(D_2\) take
\[
  L_D=\lfloor D/R\rfloor,\qquad r=2\cdot10^9 .
\]
Translate by \(s_1+s_2\), where each \(s_i\) is a sum of \(r\)
independent random integers uniform on \([0,L_D)\). The shifts
in the two coordinates are independent. The largest displacement
is at most \(2rD/R\le DR^{-1/2}\) for all sufficiently large \(X\).
Let \(T_*(\alpha)\) denote the average of the resulting rectangle
sum. A fixed translation changes \(O(XR^{-1/2})\) triples in the
symmetric difference, by the endpoint bounds in each coordinate.
All products are positive and \(O(X)\), and a given product \(d\)
has at most \(\tau(d)^2\) factorizations. Parseval, followed by
Jensen's inequality for the average, bounds the squared error
integral by \(X^{1+o(1)}R^{-1/2}\).

For such a translated interval \(V'\) let
\[
 S_D(\theta)=\mathbb E\sum_{v\in V'}e(v\theta),
 \qquad S_{D,1}(\theta)=\mathbb E\sum_{v\in V'}v\,e(v\theta),
 \qquad z_D(\theta)=L_D^{-1}\sum_{0\le d<L_D}e(d\theta).
\]
The unshifted sum is multiplied by \(z_D^{2r}\).
In the weighted sum split the weight into its original coordinate
and the two shifts. Each of the three contributions retains at least
one power \(z_D^r\). Thus
\[
 |S_D|\ll D|z_D|^{2r},\qquad
 |S_{D,1}|\ll D^2|z_D|^r,\qquad
 |z_D|\le\min(1,(2L_D\|\theta\|)^{-1}).
\]
For \(|\theta|\le 1/2\) it follows that
\begin{equation}
 |S_D(\theta)|+|\theta S_{D,1}(\theta)|
 \ll R^2\min(D,|\theta|^{-1}).
 \tag{E.2}\label{tilt:line}
\end{equation}
For \(|\theta|\le 1/D\) use the trivial bounds. Otherwise retain
one power of \(z_D\) for the first term and two for the second.
All sums here are finite, so the averaged sums can be differentiated.

\subsection{Integrating along arcs with a fixed scaled displacement}
On a block \(Q/2\le q\le Q\le\sqrt X\) with \(q>X^{0.332}\) put
\[
 \beta_q=(Q/q)^2\beta,\qquad
 |\beta|\le\frac{2}{Q\sqrt X},\qquad T_1=1+X|\beta|.
\]
Thus \(q^2\beta_q=Q^2\beta\) and \(QT_1\le3\sqrt X\).
This interval covers each original arc in the new parameter,
since \(|\beta_q|\le 1/(q\sqrt X)\) implies
\(|\beta|\le q/(Q^2\sqrt X)\). The Jacobian is between one and four.
For fixed \(\beta\) let \(\mathcal R_\beta\) be any set of primitive
pairs \((q,l)\) in this range with
\(|\widehat A(l/q+\beta_q)|\ge\eta m\).
Orthogonality over all residues gives
\begin{equation}
 |\mathcal R_\beta|
 \ll \eta^{-2}(Q^2/m+Q X^{o(1)})
 \ll \eta^{-2}X^{o(1)}Q^2 X^{-a}.
 \tag{E.3}\label{tilt:count}
\end{equation}
Indeed, for each fixed \(q\) the extra phase at a difference \(d\)
is \(e(\beta_q d)\), which has modulus one. The argument for
\eqref{appS:geom} therefore still applies.

We shall prove
\begin{equation}
 \sum_{(q,l)\in\mathcal R_\beta}|T_*(l/q+\beta_q)|^2
 \ll \eta^{-2}\big(Q X^{1.49999}
       +X^{1.9}\mathbf1_{|\beta|\le X^{-0.96}}\big).
 \tag{E.4}\label{tilt:cost}
\end{equation}
Integration and summation over \(O(\log X)\) blocks give
\(\ll\eta^{-2}(X^{0.99999}+X^{0.94})\log X\).
The smoothing error also saves more than \(3\epsilon\) in the
exponent. After the \(O(X^{2\epsilon})\) partition cost and the
error from the sharp product endpoints this proves \eqref{appS:main}.

\subsection{Inversion and the two axes}
For each \(n\), put \(g=(q,n)\), \(q=gh\), \(n=gs\), and \(H=Q/g\).
A bar denotes a modular inverse. With \(V',W'_n\) the translated
intervals define
\[
 P_{n,h}(i,j)=\frac{1}{h}\mathbb E
 \sum_{v\in V',\,w\in W'_n}
   e\left(\beta_q nvw-\frac{iv+jw}{h}\right).
\]
Since \((ls,h)=1\) the finite inversion identity is
\begin{equation}
 \mathbb E\sum_{v\in V',\,w\in W'_n}e(nvw(l/q+\beta_q))
 =\sum_{i,j\bmod h}P_{n,h}(i,j)e_h(-\bar l\,\bar s\,ij).
 \tag{E.5}\label{y:poisson}
\end{equation}
Indeed, summing over \(i\) forces \(j\equiv-lsv\bmod h\) and
cancels the prefactor. Take representatives \(-h/2<i,j\le h/2\),
including the upper midpoint for even \(h\).

For \(j=0\) the sum over \(i\) restricts \(v\) to multiples of
\(h\), leaving the phase \(e(\beta_q nvw)\).
There are at most \(3D_1/h\) such positive \(v\). For \(T_1\ge2\)
the frequency \(|\beta_q nv|\asymp T_1/D_2\) is less than
\(1/2\), because \(T_1\ll X^{0.168}\) and \(D_2>X^{0.26}\).
A geometric sum in \(w\) saves \(T_1\), and the trivial bound
suffices for \(T_1<2\). The other axis is symmetric.
For the origin use all \(v\) with the factor \(1/h\) and the
same geometric sum. Thus the union of the axes costs
\(O(D_1D_2/(hT_1))\), counting the origin once.
Since \(\sum_{Y\le n\le2Y}(q,n)\le2Y\tau(q)\), the bound summed
over \(n\) is \(X^{1+o(1)}/(QT_1)\). By \eqref{tilt:count}
the squared cost over the rows is
\[
 \ll\eta^{-2} X^{2-a+o(1)}/T_1^2.
\]
For \(|\beta|>X^{-0.96}\) the exponent is at most
\(1.92-a+o(1)<0.332+1.49999\).
For smaller \(|\beta|\) it is at most \(2-a+o(1)<1.9\).
This explains the second term in \eqref{tilt:cost}.

\subsection{A rectangle shared by the denominators}
Fix \(g\) and keep the mixed frequencies
\[
  1\le |i|\le I_*=\left\lfloor H T_1 R^3/D_1\right\rfloor,\qquad
  1\le |j|\le K_*=\left\lfloor H T_1 R^3/D_2\right\rfloor .
\]
This rectangle lies strictly inside the representative ranges
for every \(H/2\le h\le H\), since \(T_1 R^3=o(\min(D_1,D_2))\).
If, for example, \(|i|>I_*\), then
\[
 \|\beta_q nw-i/h\|\ge |i|/(2h)
\]
for every shifted \(w\), since \(|\beta_q nw|\ll T_1/D_1\).
Consequently \(L_{D_1}\|\beta_q nw-i/h\|\gg R^2\), so
\(|z_{D_1}|\le R^{-1}\). Independence permits averaging in the
first shift at fixed \(w\). The resulting saving is at least
\(R^{-r}=X^{-20}\), sufficient even on summing trivially over
all frequencies and \(n\). The case \(|j|>K_*\) is identical.
This discards the outer frequencies, including either midpoint,
at negligible cost in \eqref{tilt:cost}.

\subsection{The coefficient and its variation}
Extend \(h\) to a real variable on \([H/2,H]\) in the coefficient
only, using
\[
 t_1=\beta n(H/h)^2,\qquad x=-i/h,\qquad x'=-j/h,\qquad
 \phi=t_1vw+xv+x'w .
\]
The two linear frequencies \(t_1 w+x,t_1 v+x'\) have absolute
value at most \(1/2\) throughout the rectangle. The key identity is
\begin{equation}
 -h\,\partial_h\phi
    = v(t_1 w+x)+w(t_1 v+x').
 \tag{E.6}\label{tilt:identity}
\end{equation}
The derivative of the quadratic displacement supplies both copies
of \(t_1vw\). With a displacement independent of \(q\), the derivative
would supply neither. Applying \eqref{tilt:line} to the first
term of \eqref{tilt:identity} at a fixed \(w\) costs
\(O(R^2\min(D_1,|t_1w+x|^{-1}))\), as does the undifferentiated
sum over \(v\). For \(T_1\ge2\), in each nonempty translated
interval choose \(w_0\) minimizing \(|t_1w+x|\).
Then \(2|t_1w+x|\ge |t_1|\,|w-w_0|\). Summing over \(w\)
and averaging over the second shift costs
\[
 \ll R^2\big(D_1+(1+\log X)/|t_1|\big)
 \ll R^2 (1+\log X) D_1D_2/T_1,
\]
because \(|t_1|D_1D_2\asymp T_1\) and \(D_2\gg T_1\).
Use the other order of summation for the second term.
If \(T_1<2\), apply the \(O(R^2D_i)\) bounds directly.
Including the derivative of \(1/h\), we have shown
\begin{equation}
 |P_{n,h}|+H|\partial_h P_{n,h}|
 \ll M,\qquad M=\frac{R^2(1+\log X)D_1D_2}{H T_1}.
 \tag{E.7}\label{tilt:deriv}
\end{equation}
The common factor \(1/T_1\) in the two bounds is essential.

\subsection{Application of the fourth moment}
Set \(J=I_*K_*\), \(V_0=\lfloor2Y/g\rfloor\) and omit empty
ranges. For fixed \(g\) keep only rows with \(g\mid q\).
The \(g\)-part of the mixed sum at such a row is
\[
 Z_g(q,l)=\sum_{\substack{s\le V_0\\(s,h)=1}}
 c_X(gs)\sum_{\substack{0<|i|\le I_*\\0<|j|\le K_*}}
 P_{gs,h}(i,j)\,e_h(-\bar l\,ij\,\bar s),
\]
where \(c_X\) vanishes outside \(I_0\).
First freeze all coefficients at one common value of \(h\)
in their real extension. Separate the two signs of \(ij\)
and group the terms at a given \(|ij|\). At most
\(4\tau(|ij|)\) ordered choices occur. For a common coefficient
bound \(B\), equation \eqref{y:fourth} and Cauchy--Schwarz give
\begin{equation}
 \left(\sum_{\mathcal R'}|Z_g|^2\right)^2
 \ll X^{o(1)}|\mathcal R_\beta|\,g
 (H^2+2JV_0^3)J^2V_0(V_0+J)B^4 .
 \tag{E.8}\label{tilt:moment}
\end{equation}
Here \(\mathcal R'\) is any subset of the selected rows.
The factor \(g\) accounts for the at most \(g\) lifts of a
primitive residue modulo \(h=q/g\) to a residue modulo \(q\).
Only the modular phase and \((s,h)=1\) use the actual row in
the frozen sum. All lengths are polynomial in \(X\).

To recover the variable coefficients, start at
\(h_0=\lceil H/2\rceil\) and telescope by unit steps.
At step \(u\) use the differences
\(P_{gs,u+1}-P_{gs,u}\) on the rows with \(h\ge u+1\).
The starting array has bound \(O(M)\) and each difference
\(O(M/H)\) by \eqref{tilt:deriv}. The triangle inequality in
the second norm therefore proves \eqref{tilt:moment} for the
original varying arrays with \(B=M\), up to a constant.

Finally, \(QT_1\le3\sqrt X\) and \(YD_1D_2\asymp X\) give
\[
 \begin{aligned}
 JD_1D_2&\le R^6(HT_1)^2,\quad
 J\ll R^6Y/g^2,\quad V_0+J\ll R^6Y/g,\\
 H^2+2JV_0^3&\ll R^6 X^{4y}/g^2,\quad
 J^2V_0(V_0+J)M^4\ll X^{o(1)}R^{26}X^2/g^2.
 \end{aligned}
\]
In the first bound of the second line we used \(4y>1\).
Insert these estimates and \eqref{tilt:count} into
\eqref{tilt:moment} and take a square root. This gives
\[
 \sum_{\mathcal R'}|Z_g|^2
 \ll \eta^{-1}X^{o(1)} R^{16} Q X^{1+(4y-a)/2}g^{-3/2}.
\]
Apply Cauchy--Schwarz over the divisors \(g\mid q\) on each row,
at cost at most \(\tau(q)\), before summing over \(g\). Since
\[
 1+(4y-a)/2+16\sigma=1.499970165<1.49999 ,
\]
the mixed sum has the required bound. Together with the axes
and discarded frequencies this proves \eqref{tilt:cost}, and hence
\eqref{appS:main}. \hfill\(\square\)

\section{Two groups of marked primes}
\label{sec:long}

\subsection{The admissible region}
We use the dispersion idea of
\href{https://hexagonmath.org/pdf/2612.00686v1}{Wang, Lemma~5.1 and Proposition~5.2}.
Here a projection onto short rational frequencies takes care of
the main term. All coefficients in the application are nonnegative.
We therefore need just an upper bound on a lattice count. This
permits interval majorization followed by \eqref{y:shift}.

Use \(0<a<1,\ R=X^u,\ S=X^v,\ D=RS\).
In Appendix~B we take \(a=\aexponent\).
Appendix~P will use \(a=0.11459999\).
The proof uses only \(1\le DA_0\le X\) for the lower endpoint
of the product interval.
Fix a compact subset of the open region
\begin{equation}
 \begin{split}
 u,v>0,\quad &2u+v<1,\qquad 4u+3v<2+a,\\
 &4u+6v<3+a,\qquad 4u+5v<3 .
 \end{split}
 \tag{F.1}\label{appL:eq1}
\end{equation}
Write \(r\sim R\) for \(R\le r\le2R\), and similarly for the other
indices. Let \(0\le b_r,c_s\le625\), and let \(c_s=0\) unless every
prime divisor of \(s\) is at least \(X^{c_*}\), for some fixed \(c_*>0\).
Let \(1\le A_0\le B_0\le 2A_0\), \(1\le DA_0\le X\), and define
\[
 T(\alpha)=\sum_{r\sim R,\ s\sim S} b_rc_s
 \sum_{A_0\le k\le B_0}\mathbf1_{rsk\le X}\,e(rsk\alpha).
\]
Fix \(0<\rho\le1/60\). For \(A\subseteq [X,2X]\cap\mathbb Z\)
with \(m=|A|\ge X^a\) and \(0<\eta\le1\) set
\[
 \mathcal E_\rho=\{\alpha:|\widehat A(\alpha)|\ge\eta m,\
    \|q\alpha\|>X^{\rho-1}\text{ for all }1\le q\le X^\rho\}.
\]
Here \(\|\cdot\|\) denotes distance to the nearest integer. There
exists \(\delta>0\), depending only on the compact subset,
\(c_*\) and \(\rho\), such that
\begin{equation}
 \int_{\mathcal E_\rho}|T(\alpha)|^2\,d\alpha
    \ll\eta^{-2}X^{1-\delta}.
 \tag{L}\label{appL:main}
\end{equation}
For Appendix~B one may take \(\rho=1/120\).
Indeed if \(\|q\alpha\|\le X^{\rho-1}\) for some \(q\le X^\rho\),
the resulting reduced approximation has height at most \(2X^\rho\).
Any distinct chosen approximation \(l/q'\) from Appendix~B would
give \(1\le q/\sqrt X+q'X^{\rho-1}=o(1)\). Hence the set where
\(B_X\ge X^{1/60}\) meets the large spectrum is contained in
\(\mathcal E_\rho\) for large \(X\).

\subsection{Projection onto short rational frequencies}
Let \(\sigma>0\) be a common lower bound for all margins in
\eqref{appL:eq1}, decreased to be at most \(\min(c_*,1/10)\).
Then \(D\le X^{1-\sigma}\). Fix
\[
 \lambda=\sigma/1000,\qquad
 0<\nu<\min(\lambda,\rho,a)/100,\qquad
 N=\lceil X^\lambda\rceil,\quad L_0=X^\nu .
\]
Write \(\gamma_d=\sum_{rs=d}b_rc_s\) with the original ranges.
Thus \(0\le\gamma_d\le X^{o(1)}\) and \(D\le d\le4D\) on the
support. Define \(I_d=[dA_0,\min(dB_0,X)]\), possibly empty, and
\[
 C_q(n)=\sum_{j\bmod q}^*e_q(jn),\qquad
 U_d(n)=\mathbf1_{d\mid n},\qquad
 P_d(n)=\frac1d\sum_{\substack{q\mid d\\q\le L_0}} C_q(n).
\]
The Ramanujan sums are real. With integer arguments understood,
\[
 T=\sum_d\gamma_d\,\widehat{\mathbf1_{I_d} U_d},\qquad
 G=\sum_d\gamma_d\,\widehat{\mathbf1_{I_d} P_d}.
\]
Each harmonic of \(G\) on \(\mathcal E_\rho\) lies at distance
greater than \(X^{\rho-1}/q\) from its centre. An interval sum
shifted to that centre has squared integral over this set
\(O(q X^{1-\rho})\), by the geometric sum estimate and
integration of \(O(t^{-2})\) for \(t>X^{\rho-1}/q\).
Since \(\sum_d\gamma_d/d\ll X^{o(1)}\) and there are at most
\(O(L_0^2)\) harmonics for each \(d\), the triangle inequality gives
\[
 \int_{\mathcal E_\rho}|G|^2\ll X^{1-\rho+5\nu+o(1)} .
\]

Use
\[
 W(\alpha)=\frac{|\widehat A(\alpha)|^2}{\eta^2 m^2}
   =\sum_f w_f e(-f\alpha),\qquad M=\eta^{-2}.
\]
It is at least one on \(\mathcal E_\rho\), and
\[
 0\le w_f=w_{-f}\le M/m,\qquad \sum_f w_f=M,\qquad
 w_f=0\text{ for }|f|>X .
\]
It remains to estimate \(\int W|T-G|^2\). The shift \(f=0\)
costs \(O(MX^{1-a+4\nu+o(1)})\) by Parseval. In fact the coefficients
of \(T\) are \(O(X^{o(1)})\) by the divisor bound and those of
\(G\) are \(O(L_0^2X^{o(1)})\). By symmetry consider \(f>0\).

\subsection{The main term for one shift}

For \(d_1,d_2\) on the support set \(g=(d_1,d_2)\),
\(I=I_{d_1}\cap(f+I_{d_2})\), and denote its real length by \(|I|\).
The shift correlation of \(U_{d_1}\) with \(P_{d_2}\) on \(I\) is
\[
 \sum_{n\in I\cap\mathbb Z} U_{d_1}(n)P_{d_2}(n-f)
  =\frac{|I|}{d_1d_2}\sum_{\substack{q\mid g\\q\le L_0}}C_q(f)
      +O(L_0^3/d_2).
\]
For each harmonic put \(n=d_1k\). Its mean on a period in \(k\)
is zero unless \(q\mid d_1\), and the end error is \(O(q)\).
There are at most \(O(L_0^2)\) harmonics. The reversed correlation
has the same main term and error \(O(L_0^3/d_1)\). For two
\(P\)'s the main term is again the same. In the product of the
two harmonics only opposite reduced frequencies have nonzero
mean. Each pair has period at most \(L_0^2\), giving total error
\(O(L_0^6/(d_1d_2))\). These errors allow for a possible endpoint
integer when the real length is zero. Summing with weights
\(\gamma_{d_1}\gamma_{d_2}\) costs
\(O((DL_0^3+L_0^6)X^{o(1)})\).

We may extend the sum over \(q\mid g\) to all divisors at a further
cost \(O(X^{1+o(1)}/L_0)\). Indeed
\(\sum_{d:\,q\mid d}\gamma_d/d\ll X^{o(1)}/q\) for each fixed \(q\).
By Möbius inversion
\(|C_q(f)|\le\sum_{h\mid(q,f)}h\), whence
\[
 \sum_{q>L_0}\frac{|C_q(f)|}{q^2}
 \le\sum_{h\mid f}\frac1h\sum_{j>L_0/h}j^{-2}
 \ll X^{o(1)}/L_0 .
\]
Orthogonality gives \(\sum_{q\mid g}C_q(f)=g\mathbf1_{g\mid f}\).
Thus for \(T-G\) we must bound from above the weighted sum of
\begin{equation}
 \#\{n\in I\cap\mathbb Z:d_1\mid n,\ d_2\mid n-f\}
   - \frac{g|I|}{d_1d_2}\mathbf1_{g\mid f}.
 \tag{F.2}\label{appL:eq2}
\end{equation}
The weight is \(w_f\gamma_{d_1}\gamma_{d_2}\).

\subsection{Integer windows and common divisors}

Here is the finite sampling argument used for the last part of the
proof in Lean. In \eqref{appL:eq2} use the cardinality of \(I\cap
\mathbb Z\) in place of its length. This changes the weighted sum by
\(O(MX^{o(1)})\), since for each \(f\) the cost without \(w_f\) is
\[
 \ll X^{o(1)}
       \sum_{g\mid f} g\bigg(\sum_{\substack{D\le d\le 4D\\
             g\mid d}}\frac1d\bigg)^2
 \ll X^{o(1)}\sum_{g\mid f}\frac1g.
\]
We can take all the interval endpoints in the original \(k\)-sum
to be integers by rounding inwards. An empty sum needs no bound.
Write \(d=d_1\) and \(G=(d,f)\). If \(G>L_0\), use the counting term
alone in \eqref{appL:eq2}. Each point \(n\) counted satisfies
\(G\mid n,f\). There are at most \(X/G\) choices for \(n\), each
allowing \(X^{o(1)}\) choices for divisors of \(n\) and \(n-f\).
Summation over \(G\mid f\) costs \(O(MX^{1-\nu+o(1)})\).

For \(G\le L_0\) expand the second weight at \(d_2=r_0s\). Fix
\(y=(f,d,r_0)\), with \(r_0\sim R\). Put \(g=(d,r_0)\).
Only \(g\mid f\) can contribute. For these triples set
\[
 h=G/g,\qquad q=d/G,\qquad t=f/G,\qquad r=r_0/g .
\]
Then \((q,t)=1,\ (r,hq)=1\). On the support of \(c_s\) we have
\((s,G)=1\). Hence \((d,r_0s)\mid f\) is equivalent to
\((s,q)=1\). Indeed any common divisor of \(s,d\) which divides
\(f\) divides \(G\), and conversely \((s,Gq)=1\) gives
\((d,r_0s)=g\).

Translate by \(f\), so that the variable \(n\) from now on denotes
the smaller integer. Put
\begin{equation}
 \begin{split}
 \ell_s&=\max(r_0s A_0,dA_0-f),\qquad
 u_s=\min(r_0s B_0,dB_0-f,X-f),\\
 I_s&=[\ell_s,u_s]\cap\mathbb Z,\qquad p_s=drs,\\
 H_s&=\{n\in I_s:d\mid n+f,\ r_0s\mid n\}.
 \end{split}
 \tag{F.3}\label{appL:eq3}
\end{equation}
Clipping a negative upper endpoint at zero has no effect as
\(\ell_s\ge1\). For \(c_s\ne0,\ (s,q)=1\), the period is
\(\operatorname{lcm}(d,r_0s)=p_s\). We must bound the signed excess
\(\#H_s-\#I_s/p_s\). Put \(b=t\bar r\bmod q\), a unit. Each hit
satisfies \(G\mid n\) and \(grs\mid n\), so \(n=Grs k\) since
\((h,rs)=1\). Thus \(rs k+t\equiv0\bmod q\) and
\begin{equation}
 e(-jn/p_s)=e_q(bj\bar s).
 \tag{F.4}\label{appL:phase}
\end{equation}

Write \(T_0=X/D^2\). For \(T_0\ge N\), a progression has excess at
most one, so the total is \(\ll MD^2X^{o(1)}\ll MX^{1+o(1)}/N\).
Suppose \(T_0<N\). Set
\[
 J=\lceil 100N^3/T_0\rceil,\quad
 x_z=(z-N)/J,\quad \Delta=L_0T_0/N,\quad \beta=1-4/N.
\]
We have \(100N^3\le JT_0\le101N^3\), \(J>2N+1\), and
\((N+1)/J\le \Delta\) for large \(X\).

\subsection{A discrete trigonometric majorant}

Use the Fejér kernel
\[
 K_J(x)=\frac1J\left|\sum_{j=1}^J e(jx)\right|^2
  =1+\sum_{j=1}^J \theta_j\Re e(jx),\qquad
 \theta_j=2(1-j/J).
\]
For \(x\ge0\) take the consecutive sample indices
\(Z(x)=\{\lfloor Jx\rfloor,\ldots,\lfloor Jx\rfloor+2N\}\).
Then
\[
 \sum_{z\in Z(x)} K_J(x_z-x)\ge J\beta .
\]
Indeed the sum over \(J\) consecutive indices equals \(J\) by
orthogonality. After the first \(2N+1\) samples, index the remaining
\(U=J-2N-1\) by \(i=0,\ldots,U-1\). For the corresponding arguments
\(v=x_z-x\), one has \(Jv\ge N+i\) and
\(J(1-v)\ge N+U-1-i\). The geometric sum bound
\(K_J(v)\le1/(J\|v\|^2)\) makes the loss at most
\(2J\sum_{k\ge N} k^{-2}\le4J/N\).

Group the integers \(s\sim S\) by \(i=\lfloor sN/S\rfloor\) and
denote each group by \(B_i\). For our fixed \(y\) take the union
\[
 P_i=\bigcup_{s'\in B_i}\ \bigcup_{n\in H_{s'}} Z(n/p_{s'}).
\]
There are at most \(3N\) groups. The lower bound \(p_s\ge D^2/L_0\)
follows from \(g p_s=dr_0s\).
Thus \(0\le n/p_s\le L_0T_0\) for \(0\le n\le X\), and every
selected index lies in \(0\le z<110L_0N^3\).

For every \(s\in B_i\), even if \(H_s\) or \(I_s\) is empty,
\begin{equation}
 \#P_i\le J\left(\#I_s/p_s+5\Delta\right).
 \tag{F.5}\label{appL:samplecount}
\end{equation}
To verify this choose a witness \(s',n\) for \(z\in P_i\).
Then \(|x_z-n/p_{s'}|\le(N+1)/J\), and
\[
 \left|n/p_{s'}-n/p_s\right|
   =(n/p_{s'})|s-s'|/s\le\Delta .
\]
The two endpoints involving \(r_0s'\) in \eqref{appL:eq3} become
independent of \(s'\) after division by \(p_{s'}\). The other
endpoints are fixed before division, so the second inequality
accounts for their effect. It follows that
\(\ell_s/p_s-2\Delta\le x_z\le u_s/p_s+2\Delta\).
A set of points spaced by \(1/J\) has at most one plus \(J\)
times its diameter in points. Use \(u_s-\ell_s\le\#I_s\)
and \(1\le J\Delta\) to obtain \eqref{appL:samplecount}.

For \(c_s\ne0,\ (s,q)=1\) and \(s\in B_i\) set
\[
 V_z(s)=\sum_{j=1}^J\theta_j\Re\big(e(jx_z)e_q(bj\bar s)\big).
\]
The quantity \(1+V_z(s)\) is a translate of \(K_J\), hence
nonnegative even without a hit. For any hit \(n\), it equals
\(K_J(x_z-n/p_s)\) by \eqref{appL:phase}. The windows of distinct
hits for the same \(s\) are disjoint because these hits are
spaced by at least \(p_s\). Consequently
\[
 J\beta\,\#H_s\le\#P_i+\sum_{z\in P_i}V_z(s).
\]
Using \(\#I_s/p_s\le L_0T_0\) in \eqref{appL:samplecount}, we get
\begin{equation}
 J\beta\big(\#H_s-\#I_s/p_s\big)
  \le 9J\Delta+\sum_{z\in P_i}V_z(s).
 \tag{F.6}\label{appL:signed}
\end{equation}

\subsection{The order of summation}

Fix \(i,z\) and use the coefficients
\[
 a_{j,s}=\mathbf1_{s\in B_i}\frac{c_s\theta_j}{1250}e(jx_z).
\]
They have modulus at most one and are independent of \(f,d,r_0\).
Let \(Z_{i,z}(q,b)\) be the sum of Appendix~D with these
coefficients and lengths \(J,2S\). Multiplying \eqref{appL:signed}
by \(c_s\) and summing over \(s\in B_i\) with \((s,q)=1\)
gives the correction \(1250\sum_{z\in P_i}\Re Z_{i,z}(q,b)\).
Only now take absolute values and extend to all sample indices.
Since \(\beta\ge1/2\), the total for this \(y\) is at most
\[
 22500 S\Delta +\frac{2500}J\sum_i\sum_{0\le z<110L_0N^3}
             |Z_{i,z}(q,b)|.
\]
For the constant contribution, sum with weight
\(w_f\gamma_d b_{r_0}\). The result is
\(\ll M X^{o(1)} DR S\Delta\ll M X^{1+o(1)}L_0/N\).

For fixed \(G,g\), the data \((q,b,t,r)\) recover the triple by
\[
 d=Gq,\qquad f=Gt,\qquad r_0=gr,\qquad br\equiv t\pmod q .
\]
Use the weight \(\mathbf1_{Gt\le X} w_{Gt}\) on \(1\le t\le X\).
Its sum is at most \(M\) and its maximum is at most \(M/m\).
After bounding \(\gamma_d b_{r_0}\ll X^{o(1)}\), we may enlarge
the remaining nonnegative incidence count to that in
\eqref{y:mult} with \(Q=4D,\ P=2R,\ V=2S\).

Writing \(w=u+v\), we have \(J\le101N^3X^{2w-1}\), hence
\(J/S\ll N^3 X^{-\sigma}\). In the fourth-power estimate
\eqref{y:shift} the four contributions are bounded by \(O(N^9)\)
times
\[
 X^{4w-v-2-a},\qquad X^{4w-2v-2},\qquad
 X^{4w+2v-3-a},\qquad X^{4w+v-3}.
\]
Each exponent is at most \(-\sigma\) by \eqref{appL:eq1}. Thus for
each \(G,g,i,z\) the weighted sum is \(\ll MD^2 X^{-\sigma/8}\)
for large \(X\). The factor \(J^{-1}\), the two divisor indices
and the two sampling indices together cost
\(O(L_0^3 N^4/J)\ll L_0^3 N T_0\). This gives
\(O(MX^{1-\sigma/8}L_0^3N)\). Together with the constant term,
the discarded large common divisors and the initial projections,
this proves \eqref{appL:main} with \(\delta=\nu/2\).

\section{Verification of the finite inequality}
\label{sec:finite}

\subsection{Data and exact replay}

The companion archive contains \path{numbers/certificate.json}, the
rational data of Appendix~A, and a standard-library Python verifier.
Run the following command in \path{numbers}.
\begin{center}
\texttt{python -B verify.py -j 4}
\end{center}
The number of workers only affects the running time. No optimizer,
floating-point solution or set of precomputed mass intervals is an
input to this command. Python must have assertions enabled.
The specifications use a common denominator for the knots, a second
one for the integer weights.
The verification builds the section from scratch. The code for
integer polytopes adapts routines from the solver distributed with
Wang's certificate, as included in the LXIX files. The error estimate
for cubature is the one of the 18 December draft. The oblique tests,
data, and Python implementation of the new certificate are supplied
in this archive.

\subsection{Partition and volume}

For degree \(k\) start with \(\mathcal T_k\). Its vertices have
\(i\) initial coordinates equal to \(s\) and the remaining coordinates
equal to \((1-is)/(k-i)\), for \(0\le i<k\). This follows by using
the nonnegative successive spacings starting at \(s\), subject to
their single weighted-sum equation.
Split by the consecutive knots in each coordinate, then by the
required subset thresholds \(1-h,h,y_0\) and the applicable
constant caps. Every pair used by the \texttt{details} refinement
has at least two positions outside it, one other mark and at least one
unmarked position. Its \(y_0\) test thus already occurs whenever
the sum can cross that threshold. The \(1-h\) tests use all proper
subsets. Subset tests on complementary positions may be merged
by replacing the threshold \(b\) by \(1-b\). A wall whose sign is
already fixed by the coordinate intervals and the sum constraint
does not require a cut.

For each remaining oblique test, each split either fails on the
interior by one of its linear inequalities, succeeds throughout
the interior, or has an unresolved sign. If some split succeeds,
count the label once. If every split fails, omit it. Otherwise cut
along an unresolved hyperplane and repeat for both children. Each
cut settles at least one sign on either child, so this terminates.
On a full-dimensional piece a nonconstant affine function that has
one weak sign at every vertex has that strict sign on the interior.
All the relevant hyperplanes are proper in the section. For the
oblique labels this also follows from the presence of an unmarked
coordinate. The implementation rechecks the count at an interior
point obtained by adding the homogeneous vertex vectors.

\paragraph{Exact clipping.}
Each vertex carries the set of supporting hyperplanes containing it,
initially those of the ordered simplex. Two distinct vertices are
adjacent precisely when the hyperplanes shared by both have no
third common vertex in the current polytope. Indeed, the smallest
face containing both is the intersection of their common supporting
facets with the polytope. An edge in dimension \(k-1\) requires at
least \(k-2\) shared supporting planes.
A cut keeps the appropriate old vertices and adds intersections of
the hyperplane with crossing edges. This is exhaustive since a new
vertex in the relative interior of an old face of dimension two or
more would still be on a nontrivial segment in the slice.
If the homogeneous values of the form at vectors \(p,q\) are
\(a>0,-b<0\), the intersection is represented by \(bp+aq\).
Its incidence set consists of the common planes and the cutting
plane. Old vertices on the cut also receive the new incidence.
Every facet of a child is supported either by an inherited plane
or by the new plane, so the procedure can continue.

\paragraph{Triangulation.}
In each face choose a vertex as apex and take the maximal proper
intersections with supporting hyperplanes avoiding it.
These are exactly the facets of that face avoiding the apex.
Cone to their triangulations, terminating on a simplex.
Every ray from the apex through the relative interior first exits
at one of those facets. The exit belongs to more than one such
facet only on a lower-dimensional set. Hence the projected volumes
add, with disjoint interiors. The clipping steps have the same
property. Writing a vertex as
\((u_1,\ldots,u_k,d)\) with \(\sum_i u_i=Hd\), its actual
coordinates are \(u_i/(Hd)\). A simplex has projected volume
\[
  \frac{|\det(u_1,\ldots,u_{k-1},d)|}
  {H^{k-1}(k-1)!\prod_{\rm vertices}d},
\]
where the displayed determinant has one row per vertex.
It is evaluated by fraction-free elimination. Positivity is checked
on every simplex. In each degree the sum is checked as an exact
rational number against
\[
 \operatorname{vol}(\mathcal T_k)
  =\frac{(1-ks)^{k-1}}{k!(k-1)!}.
\]
This volume follows by translating all coordinates by \(s\),
scaling, and dividing by the \(k!\) orders of the coordinates.

\subsection{Interval cubature}
\paragraph{Exact moments.}
Let \(s\) denote the index of a Grundmann--M\"oller rule in this
subsection. In layer \(0\le j\le s\), set \(B=k+2s-2j\).
Every tuple of nonnegative integers with \(\sum_i b_i=s-j\)
gives one node, with barycentric coordinates and normalized weight
\[
 \lambda_i=\frac{2b_i+1}{B},\qquad
 w_{j,b}=\frac{(-1)^j(k-1)!\,B^{2s+1}}{4^s j!(k+2s-j)!}.
\]
The implementation constructs the nodes by enumerating multisets of
\(s-j\) indices. It checks on the resulting lists that the weighted
sum of \(\lambda^\alpha\) equals
\[
 \frac{(k-1)!\prod_i\alpha_i!}{(k-1+|\alpha|)!}
 \qquad (|\alpha|\le 2s+1).
\]
This is the normalized simplex moment, obtained by repeated beta
integration. For a fixed rule permutation symmetry follows from listing every
multiset exactly once. It suffices to check a single monomial per
partition of \(2s+1\) into at most \(k\) parts. Lower degrees follow
by multiplying by a power of \(\sum\lambda_i=1\).
Here the integer \(s\) indexing a rule ranges from one to five.

\paragraph{A bound for the remainder.}
For the range \([l_i,u_i]\) of coordinate \(i\) on a simplex put
\[
 m_i=(l_i+u_i)/2,\qquad
 \rho_i=(u_i-l_i)/(u_i+l_i),\qquad z_i=x_i/m_i-1 .
\]
Let \(\lambda\) now be uniform on the barycentric simplex. For
\(\rho_i>0\) choose vertices \(a,b\) attaining the minimum and maximum
of \(x_i\). Since the normalized deviations at these vertices are
\(-1,1\), respectively, convexity gives
\[
 \frac{|z_i|}{\rho_i}\le 1-2\min(\lambda_a,\lambda_b).
\]
For \(0\le v\le1\), subtracting \(v/2\) at both indices and scaling
the remaining simplex gives
\(\Pr(2\min(\lambda_a,\lambda_b)>v)=(1-v)^{k-1}\).
The \(d\)-th moment of \(1-2\min(\lambda_a,\lambda_b)\) is therefore
\((k-1)/(k-1+d)\). Terms with a positive exponent on a
constant coordinate vanish. For the other terms with \(|\alpha|=d>0\),
weighted AM--GM gives
\[
 \mathbb E|z^\alpha|
 \le \rho^\alpha\sum_{\alpha_i>0}\frac{\alpha_i}{d}
        \mathbb E\left(\frac{|z_i|}{\rho_i}\right)^d
 \le \rho^\alpha\frac{k-1}{k-1+d}.
\]
At every cubature node all \(\lambda_i\ge1/(k+2s)\), giving
\(
 |z^\alpha|\le \rho^\alpha(1-2/(k+2s))^d
\).

\paragraph{Summing the tail.}
Expand \(\prod_i x_i^{-1}=(\prod_i m_i)^{-1}\prod_i(1+z_i)^{-1}\).
The series converges absolutely and uniformly since \(\rho_i<1\).
The terms of degrees below \(r=2s+2\) integrate exactly. Round
each \(\rho_i\) upward to a multiple \(p_i\) of \(2^{-40}\).
For \(h_d(p)=\sum_{|\alpha|=d}p^\alpha\),
\[
 (d+1)h_{d+1}(p)=\sum_{|\alpha|=d}p^\alpha
    \sum_i(\alpha_i+1)p_i
 \le(d+k)\max_i p_i\,h_d(p).
\]
Set \(q=(r+k)\max_i p_i/(r+1)\) and \(W=\sum_{j,b}|w_{j,b}|\).
The code checks \(q<1\). Since the ratio bound and both moment
bounds decrease with degree, the absolute error per unit volume is
bounded by the geometric sum
\[
 \boxed{\displaystyle
 \left(\frac{k-1}{k-1+r}
       +W\left(1-\frac{2}{k+2s}\right)^r\right)
 \frac{h_r(p)}{(1-q)\prod_i m_i}.}
\]
The first term controls the true integral and the second controls
the signed cubature sum. 

\paragraph{Rounding.}
With \(Q=10^{30}\) truncating the reciprocal product at a node to
a multiple of \(1/Q\) costs at most \(W/Q\) after summation with
the absolute weights. The code bounds this by \(\lceil W\rceil/Q\),
rounds the series remainder up at the same scale, then multiplies by
the exact volume and rounds the endpoints outward at this scale.
It may replace a negative lower endpoint by zero. The choice of rule
via an accuracy target affects only the width. Every rule used is
checked independently of this target. Products, sums, factorials
and determinants use integers of unrestricted precision.

\subsection{From intervals to the product integral}

The first program gives the following counts. A box is an initial
coordinate cell with nonempty interior. The leaves also incorporate
the subset cuts and the oblique tests. A row is a distinct vector
of label counts at fixed degree.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Degree & Boxes & Leaves & Simplices & Rows\\
\midrule
2 & 8 & 8 & 8 & 8\\
3 & 39 & 48 & 87 & 46\\
4 & 76 & 318 & 1\,528 & 232\\
5 & 65 & 2\,549 & 39\,246 & 804\\
6 & 27 & 2\,508 & 100\,354 & 1\,195\\
7 & 8 & 1\,715 & 41\,721 & 1\,146\\
8 & 2 & 9 & 41 & 9\\
\midrule
Total & 225 & 7\,155 & 182\,985 & 3\,440\\
\bottomrule
\end{tabular}
\end{center}
Including the prime atom gives 3441 rows. We evaluate
\(A,B,V,U,R,H_*\) on each row. At the prime atom we get
\(1,1,-3/10,0,0,0\), respectively. Their absolute values on
the full list are bounded by \(289,87,166,236,53,198\) in the same order.

Multiply each mass interval by the rational value on its row,
reversing the endpoints for negative values. Adding these intervals
and rounding outward gives the following bounds.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
Function \(D\) & Lower bound for \(10^{12}\mu(D)\) &
Upper bound for \(10^{12}\mu(D)\)\\
\midrule
\(A\) & 2\,155\,281\,472\,818 & 2\,155\,281\,503\,279\\
\(B\) & 1\,366\,324\,234\,635 & 1\,366\,324\,294\,140\\
\(V\) & 1\,401\,708\,969\,810 & 1\,401\,709\,124\,091\\
\(U\) & 1\,076\,854\,699\,860 & 1\,076\,854\,720\,921\\
\(R\) & 313\,665\,512\,909 & 313\,665\,556\,239\\
\(H_*\) & 4\,738\,031\,354 & 4\,738\,037\,409\\
\bottomrule
\end{tabular}
\end{center}
The program uses the unrounded endpoints in \eqref{y:mean}.
All three subtracted products have positive factors, so their upper
endpoints give the lower bound. After rounding outwards we obtain
\[
  \frac{12\,697\,845\,244\,359}{10^{16}}
  \ \le\ \kappa\ \le\
  \frac{12\,700\,199\,926\,537}{10^{16}} .
\]
In particular the integrated score exceeds \(\kbound>1/800\).

\section{A second verification of the signed mean}
\label{sec:cross}

We give a second way to check the finite part of the proof.
Both programs use the same specification and the mathematical
definitions in Appendix~A. The file \path{numbers/crosscheck.py} imports
no code from the first calculation. It constructs the initial pieces
directly, tests adjacency by rank, chooses a different order of
cuts and apices, and uses an integral identity in place of
Grundmann--M\"oller cubature. It then evaluates all the scores over
the rationals. The following command uses only the standard library,
the program and \path{certificate.json}. Run it in \path{numbers}.
\begin{center}
\texttt{python -B crosscheck.py -j 4}
\end{center}

\subsection{Building the cells from products of simplices}

Loop over the nondecreasing lists of \(k\) bands for which the sums of
the lower and upper endpoints straddle one strictly. Within a block
of \(m\) identical bands the ordered coordinates satisfy
\[
  a\le x_1\le\cdots\le x_m\le b .
\]
This is a simplex with vertices given by \(i\) copies of \(a\)
and \(m-i\) copies of \(b\), for \(0\le i\le m\).
Before imposing the sum constraint we have their Cartesian product.
All its vertices are tuples of these block vertices. Its edges vary
in exactly one block between any two different vertices there.
On cutting by the equation that the total sum is one, take every
vertex on the plane and every strict crossing of an edge. In the
latter case a single string of consecutive coordinates is set to the
same intermediate value determined by the sum. This is the entire
vertex list by the face argument of Appendix~G.

The code records the equations active at each resulting vertex,
eliminating the last coordinate. At later cuts it computes the rank
of the common active normals of two vertices in this projection.
A crossing pair lies on an edge precisely at rank \(k-2\). Indeed
their midpoint is strict on all other inequalities, so the common
equalities alone determine the local dimension of its face.
The intersection acquires the common equations and the cutting plane.
Ranks use integer row operations. The two programs retain different
redundant walls. In particular the second program may cut at \(y_0\)
even when the remaining positions cannot form two nonempty groups.
It enumerates the unordered splits by putting the first remaining
position into the first group. For constant caps it checks the actual
vertices of the rectangle of group sums clipped by \(u+v\le z\).

Triangulate by coning from lexicographically greatest stored vertices.
Compute the projected determinant after subtracting one vertex from
the others, using ordinary elimination with integer row multipliers.
Their product is divided out exactly. The projected volume is again
verified separately in each degree. No equality of the triangulations
is needed.

\subsection{Transposing the integral}

Use independent random vectors \(\lambda,u\), uniform on the
simplex of \(k\) nonnegative coordinates of sum one. For a positive
vector \(x\) one has
\[
 \mathbb E_u (u\cdot x)^{-k}=\prod_i x_i^{-1}.
\]
Indeed integrate \(\exp(-v\cdot x)\) on the positive orthant, first
one coordinate at a time and then by writing \(v=r u\).
The Jacobian \(r^{k-1}\) and the radial integral yield
\((k-1)!(u\cdot x)^{-k}\), giving the stated probability normalization.

On a geometric simplex let \(v_{ji}>0\) be coordinate \(i\)
of vertex \(j\), and set \(m_i=k^{-1}\sum_j v_{ji}\),
\(z_{ji}=v_{ji}/m_i-1\), \(z_j=\sum_i z_{ji}u_i\). Applying
the preceding identity twice and interchanging the expectations gives
\[
 \begin{aligned}
 \left(\prod_i m_i\right)
 \mathbb E_\lambda \prod_i\left(\sum_j\lambda_j v_{ji}\right)^{-1}
 &=\mathbb E_{u,\lambda}
    \left(\sum_{i,j} u_i\lambda_j v_{ji}/m_i\right)^{-k}\\
 &=\mathbb E_u\prod_j(1+z_j)^{-1}.
 \end{aligned}
\]
The advantage is that now \(\sum_j z_j=0\) identically.

Write \(p_a=\sum_j z_j^a\). Suppose \(\max|z_{ji}|\le0.26\).
Then with \(W=-\sum_j\log(1+z_j)\) we have
\[
 \begin{aligned}
 0\le W &\le \tfrac7{10}p_2<0.4,\\
 0\le W-p_2/2+p_3/3&\le \tfrac25p_4 .
 \end{aligned}
\]
To see this put \(D(x)=x-\log(1+x)\), \(C(x)=x^2/2-x^3/3\).
The functions \(D(x),\ 7x^2/10-D(x),\ D(x)-C(x)\) and
\(C(x)+2x^4/5-D(x)\) all vanish at zero. Each has derivative of
the sign of \(x\) on this interval, as follows from
\(D'(x)=x/(1+x)\) and \(D'(x)-C'(x)=x^3/(1+x)\).
Summing gives the displayed bounds since \(k\le8\).
Also \(0\le e^W-1-W\le(5/8)W^2\). For the upper bound differentiate
\(\log(1+W+5W^2/8)-W\), which is nondecreasing on \([0,2/5]\).
Since
\(p_2^2\le k p_4\), we obtain
\begin{equation}
 1+\tfrac12p_2-\tfrac13p_3
 \ \le\ \prod_j(1+z_j)^{-1}
 \ \le\ 1+\tfrac12p_2-\tfrac13p_3+3p_4 .
 \tag{Q.1}\label{cross:ineq}
\end{equation}
In fact the coefficient of \(p_4\) is at most
\(2/5+(5/8)\,8(7/10)^2=57/20<3\).

\subsection{Four scalar moments and rounding}

Round each \(z_{ji}\) down to the grid \(1/D\), \(D=10^{14}\).
The code uses \eqref{cross:ineq} only if the rounded coordinates
have modulus at most \(1/4\). The unrounded ones then meet the
\(0.26\) condition. In either polynomial bounding the product,
the derivative in any one variable has modulus at most two on
this range. With \(u\) fixed, each \(z_j\) changes by at most
\(1/D\), so we widen both sides by \(2k/D\).
All uses of \(\sum z_j=0\) precede rounding.

For a fixed row \(j\) let \(w_i\) be its rounded integers, and
\(s_a=\sum_i w_i^a\) for \(1\le a\le4\). The moment of degree \(a\)
of \(\sum_i w_i u_i/D\) is
\[
 \frac{M_a}{k(k+1)\cdots(k+a-1)D^a},\qquad
 \begin{aligned}
 M_1&=s_1,\qquad M_2=s_1^2+s_2,\\
 M_3&=s_1M_2+2s_1s_2+2s_3,\\
 M_4&=s_1M_3+3s_2M_2+6s_1s_3+6s_4 .
 \end{aligned}
\]
Indeed the simplex integral of a monomial gives
\(M_a=a!\,[z^a]\prod_i(1-w_i z)^{-1}\). Logarithmic differentiation
as a formal series gives the displayed recurrence.

The program bisects an edge when the range condition fails or the
sum of the rounded fourth moments times three exceeds the requested
precision. Each child has half the parent volume. Each accepted piece
contributes the bounds for its mean, divided by \(\prod_i m_i\)
and weighted by its fraction of the parent volume. Endpoints are
rounded outwards on a grid \(10^{-24}\) here and again after the
exact parent volume is inserted. A positive contribution smaller
than one grid step can have zero lower endpoint.
The precision targets affect only the subdivision. The depth
guard aborts the calculation if it is ever reached.

\subsection{Comparison}

The second program checks \eqref{y:sign} with rational arithmetic
and applies \eqref{y:mean}. It gives \(179\,200\) simplices before
bisection, \(433\,577\) after bisection and \(3441\) distinct rows
including the prime. Its enclosure is
\[
 \frac{12\,693\,417\,785\,243}{10^{16}}
 \ \le\ \kappa\ \le\
 \frac{12\,702\,753\,743\,842}{10^{16}}.
\]
Every count vector agrees, and every pair of corresponding mass
intervals has nonempty intersection. Both calculations include the
full set of ordered sections and do their own sign checks.

\subsection{Comparison with the formal input}
The integer tables for the formal argument are a third source of
mass intervals. To check the correspondence, first read the
coefficient vectors from \path{YoungWeights.lean}. Match each
integer column index to the label displayed next to it and compare
all four coefficients to the JSON file. The signed vectors agree
with the three columns of Table~\ref{y:weights} after duplicating
\(A\). Read the rows and mass intervals in \path{YCost1.lean}
through \path{YCost8.lean}, using a denominator of \(10^{30}\).
At a fixed degree, discard the zero-weight auxiliary totals
\texttt{J0} and \texttt{F} in the first numerical calculation.
The remaining vectors give a bijection with the rows of the Lean
catalogue. The prime atom is the singleton with mass one.

For each projected vector let \(I_1,I_2,I_L\) be the intervals
from Appendices~G, H and the Lean input. First form
\[
 [l,u]=I_1\cap I_L
   =[\max(\inf I_1,\inf I_L),\,\min(\sup I_1,\sup I_L)] .
\]
Require \(l\le u\) and pass these narrower endpoints with the
original complete vector to the second calculation. For
\(I_2=[l_2,u_2]\) that calculation checks \(l_2\le u\) and
\(l\le u_2\), with exact rescaling from \(10^{24}\) to \(10^{30}\).
Thus \(I_1\cap I_2\cap I_L\ne\varnothing\) on every row.
The code for this comparison is \path{audit/rows.py} together with
the optional comparison argument of \path{numbers/crosscheck.py}.
The second integration does not use any of the supplied intervals
to construct its own estimates.

Agreement of enclosures tests the transcription and the
correspondence of types. It cannot certify coverage of the
ordered sections. Each method must establish coverage separately.

\clearpage
\subsection{Reproducing the gain from the printed tables alone}\label{sec:printed}

Here is a separate calculation for the actual integrals \(\mu\). It
needs neither a list of types nor precomputed bounds on their masses.
Read the parameters, cuts and 115 coefficient triples of Appendix~A
and the 89 generators. Construct the rows by either integration above.
In the test for the triples in \eqref{rays:row}, replace \(T\) by
\[
             T_0=(2155281,1366324,1401709).
\]
This choice only guides the search. It retains 151 triples, of which
134 are used. Denote the resulting free factors by \(\widetilde Y\).
Nonnegativity and the equalities in \eqref{rays:row} suffice for the
sign, irrespective of how well the direction approximates \(\mu(G)\).

For reproducibility, in degrees two to eight the reciprocal precision
targets of the two calculations are
\[
\begin{array}{c|rrrrrrr}
 k&2&3&4&5&6&7&8\\ \hline
 \mathrm{G}&10^{11}&10^9&5\cdot10^7&5\cdot10^6&3\cdot10^5&10^5&10^5\\
 \mathrm{H}&10^{10}&10^9&10^7&4\cdot10^5&10^4&10^3&10^2 .
\end{array}
\]
In G take the first valid rule meeting the target for the tail times
\(\prod m_i\), or rule five if necessary. In H apply the target to
three times the sum of the rounded fourth moments. Each method
produces the same 3441 signatures after dropping auxiliary counts.

Write \(Q=10^{30}\) and \(S=10^{12}\). For a function \(D\) below
write \(SD_i=z/d\) on a row with mass in \([l,u]/Q\), with \(d>0\).
Accumulate \(\lfloor\min(lz,uz)/d\rfloor\) and
\(\lceil\max(lz,uz)/d\rceil\) separately, then divide both totals by
\(QS\). Both calculations give enclosures inside the following
outward rounded intervals.
\begin{center}
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}
\toprule
\(D\)&\multicolumn{2}{c}{Bounds on \(10^{10}\mu(D)\)}&
\(D\)&\multicolumn{2}{c}{Bounds on \(10^{10}\mu(D)\)}\\
\midrule
\(A\) & 21552814520 & 21552815300 & \(\widetilde Y_1\) & 6862236310 & 6862238510\\
\(B\) & 13663240690 & 13663243330 & \(\widetilde Y_2\) & -10768546830 & -10768546600\\
\(V\) & 14017089690 & 14017092730 & \(\widetilde Y_3\) & -45088240 & -45087820\\
\midrule
\(Y^0_1\) & 6863342910 & 6863345100 & \(Y^0_2\) & -10768547220 & -10768546990\\
\(Y^0_3\) & -47380690 & -47380250 & & & \\
\bottomrule
\end{tabular}
\end{center}
Taking extrema of the four endpoint products in each coordinate gives
\[
 10^{20} I_\mu(\widetilde Y)\ge135224691936582100,\qquad
 10^{20} I_\mu(Y^0)\le127026660730384400.
\]
Thus the gain for the actual integrals is over \(6.45\%\) even after
outward rounding. Theorem~\ref{thm:rays} allows independent choices
throughout the wider formal intervals. The program
\path{printed/recover.py} reconstructs this calculation from the TeX
sources and can check every pair directly.

\section{A projective large sieve}\label{app:proj}
\subsection{The estimate and its normalization}
Here we prove the positive-rational case of
\href{https://arxiv.org/pdf/2208.03358\#page=3}{Young's Theorem~1.3}
with a logarithmic loss. We use the idea of complementary divisors
discussed in \href{https://arxiv.org/pdf/2208.03358\#page=7}{Young,
\S1.4.2}. To handle denominators sharing a prime with the modulus,
we work on both charts of the projective line.

Let \(S\) be any set of coprime pairs \(v=(a,b)\) of positive integers
with \(ab\le N\), and \(Q,N\ge1\) integers. Put \(Y=Q^2+N\),
\(L=1+10\log(32Y)\). For arbitrary \(c_v\in\mathbb C\), we prove
\begin{equation}
 \sum_{q\le Q}\sum_{\chi\bmod q}^{*}
 \left|\sum_{v\in S}c_v\chi(a)\overline{\chi(b)}\right|^2
 \le C Y L^5 \sum_{v\in S}|c_v|^2,\qquad
 C=80\cdot10^6\cdot16(1+1/\log 2).
 \tag{I.1}\label{eq:pj}
\end{equation}
The star selects primitive characters, including the character at
conductor one. Characters vanish at nonunits.

Write \(K\preceq T\) when the matrix \(T-K\) is positive semidefinite,
and \(\circ\) for the entrywise product. The Schur product theorem
allows multiplication of an inequality by a positive semidefinite
kernel in this sense. Denote the all-ones matrix by \(J\).
For \(w=(a',b')\) put \(n=|ab'-a'b|\), and set
\[
 \psi(q)=q\prod_{p\mid q}(1+1/p),\quad
 \alpha(q)=q/\psi(q),\quad B_q(n)=\psi(q)\mathbf1_{q\mid n},
 \qquad A_q(n)=\sum_{d\mid q}\mu(q/d)B_d(n).
\]
Here and below products indexed by \(p\) are over primes. Regard
these functions of \(n\) as matrices indexed by \(v,w\).

We have \(B_q=\sum_{d\mid q}A_d\) and \(A_q\succeq0\), also for
lists with repetitions and with the auxiliary vectors \((x,1)\)
for \(0\le x<q\). Indeed the kernels are multiplicative in \(q\)
under \(\circ\). For a prime \(p\), use \(a/b\bmod p\) when
\(p\nmid b\), and a single symbol \(\infty\) otherwise. Then
\(A_p=(p+1)\mathbf1_{\rm equal}-J\) on this alphabet. This is a
Gram matrix by centering the coordinate vectors.

For \(p^j\), \(j\ge1\), use \(a/b\bmod p^j\) in the first chart and
\(b/a\bmod p^j\) in the second, retaining the chart label. Equality of
these codes is equivalent to \(p^j\mid n\). In a fixed parent class
the next residue is determined by one additional digit in
\(\{0,\dots,p-1\}\). Thus
\[
 A_{p^{j+1}}=B_{p^j}\circ
     (p\mathbf1_{\rm equal\ digit}-J)\succeq0 .
\]
This proves the assertion and \(0\preceq A_q\preceq B_q\).
The source files are \path{PPositive.lean} and its imports in
\path{finite1169}.

\newpage
\subsection{The primitive part and short denominator intervals}
For the auxiliary vectors \(u_x=(x,1)\), the block of \(B_q\) is
\(\psi(q)I\). Put \(F(x)=\sum_v c_v A_q(v,u_x)\).
In the enlarged matrix of \(A_q\), insert the vector
\((c,-F/\psi(q))\). Positivity and the upper bound on the auxiliary
block give
\[
 \sum_{x\bmod q}|F(x)|^2\le\psi(q)\,c^*A_qc .
\]
For a primitive character \(\chi\) we have
\[
 \sum_{x\bmod q}\chi(x)A_q(v,u_x)
   =\psi(q)\chi(a)\overline{\chi(b)} .
\]
In fact each term \(B_d\), \(d\mid q\), \(d<q\), depends only on
\(x\bmod d\). Primitivity supplies a unit \(z\equiv1\bmod d\) with
\(\chi(z)\ne1\), for otherwise \(\chi\) would factor through \(d\).
Multiplication by \(z\) annihilates this sum. At \(d=q\), a solution
of \(a\equiv xb\bmod q\) forces \((b,q)=1\) since \((a,b)=1\).
Then \(x\) is unique. By orthogonality on the unit group and
\(\varphi(q)\le q\), the left side of \eqref{eq:pj} is bounded by
\[
 c^*\mathcal A c,\qquad
 \mathcal A=\sum_{q\le Q}\alpha(q)A_q .
\]
See \path{PBlock.lean}, \path{PCharacter.lean} and
\path{PParseval.lean}.

Restrict for the moment to \(B\le b\le17B/16\) with \(B>0\). Put
\[
 R_v=b/B=1+z_v/8,\quad 0\le z_v\le 1/2,\qquad
 x_v=B^2a/b\in[0,N].
\]
We have \(n=R_v R_w|x_v-x_w|\). Define
\(g_{vw}=(1-z_vz_w)^{-1}\), \(G_{vw}=g_{vw}^9\). The geometric
series gives \(g\succeq J\), so \(G\succeq J\) by the Schur product
theorem, and \(G_{vw}\le16\). All powers of kernels below are
entrywise.

For \(k>0\) and a fixed real \(t\ge0\), the first key estimate is
\begin{equation}
 \left[\frac{g_{vw}}{k+R_vR_w t}\right]_{v,w}
        \succeq \frac{k}{(k+t)^2}\,g .
 \tag{I.2}\label{eq:pjshift}
\end{equation}
To see this put \(\Delta_{vw}=R_vR_w-1\), \(Z=\operatorname{diag}(z_v)\).
Whenever \(-2g\preceq K\preceq 2g\), one has
\(g\pm\Delta\circ K\succeq0\). For the plus sign expand
\[
 \begin{aligned}
 &\tfrac1{16}(I+Z)(2g+K)(I+Z)
 +\tfrac1{16}(I-Z)(2g-K)(I-Z)\\
 &\qquad+\tfrac1{64}Z(2g+K)Z+\tfrac{15}{32}g+\tfrac9{32}J .
 \end{aligned}
\]
It equals the claimed kernel by \(ZgZ=g-J\).
For the minus sign replace \(K\) by \(-K\).

\newpage
\subsection{Varying real distances}
Set \(a=t/(k+t)\) in this paragraph only. Starting with \(K_0=0\),
iterate \(K_{m+1}=g-a\Delta\circ K_m\). The preceding estimate gives
\((1-a)g\preceq K_{m+1}\preceq(1+a)g\). Since
\(0\le\Delta_{vw}<1\), taking the geometric limit and dividing by
\(k+t\) proves \eqref{eq:pjshift}. See \path{PReciprocal.lean}.

Take any real numbers \(y_v\) of diameter at most \(D\). Put
\(t_{vw}=R_vR_w|y_v-y_w|\). We claim
\begin{equation}
 \left[\frac{g_{vw}^3}{k+t_{vw}}\right]_{v,w}
   \succeq \frac{k}{(k+D)^2}\,g^3 .
 \tag{I.3}\label{eq:pjdist}
\end{equation}
Indeed, for \(T(s)_{vw}=g_{vw}^3/(k+R_vR_w s)\), the negative
divided differences are
\[
 V(r,s)_{vw}=\frac{R_vR_w g_{vw}^3}
 {(k+R_vR_w r)(k+R_vR_w s)} .
\]
For \(0\le r\le s\le t\), both \(V(r,s)\) and
\(V(r,s)-V(s,t)\) are positive semidefinite. For the latter the
numerator over the three denominators is
\((t-r)R_v^2R_w^2g_{vw}^3\). Apply \eqref{eq:pjshift} to each
factor and use the Schur product theorem.

Interpolate \(T\) linearly on the finite set of distances together
with \(0,D\), extending constantly after \(D\).
The interpolant minus \(T(D)\) is a sum of
\((s-u)_+\) at the knots \(s\) with matrix coefficients given by the
drops in negative slope, including the final drop to zero. At
\(u=|y_v-y_w|\) the triangular kernel is the Gram matrix of
interval indicators of length \(s\) starting at the \(y_v\).
Equivalently one can cut at all the finitely many endpoints.
Each term is therefore positive semidefinite. This gives
\eqref{eq:pjdist} by \eqref{eq:pjshift} at \(D\).
The finite argument is in \path{PTent.lean}, \path{PConvex.lean}
and \path{PSlope.lean}.

For \(K\ge0\) an integer and \(u\ge0\), define
\[
 \begin{aligned}
 S_K(u)&=\sum_{k=1}^K\frac{u}{(k+u)^2},\\
 S'_K(u)&=\sum_{k=1}^K\left(\frac1{k(k+1)}
             -\frac{k}{(k+u)^2(k+1+u)}\right).
 \end{aligned}
\]
Telescoping the differences \(k/(k+1+u)-(k-1)/(k+u)\) gives
\begin{equation}
 0\le S'_K(u)-S_K(u)=\frac{Ku}{(K+1)(K+1+u)}
      \le\frac{u}{K+1}.
 \tag{I.4}\label{eq:pjend}
\end{equation}
Both sums vanish at zero.

\newpage
\subsection{A quantitative saving and the divisor switch}
Put \(U(D)=\min(6D,1-1/(24D+4))\). For all \(K\) we have
\begin{equation}
 [G_{vw}S'_K(t_{vw})]_{v,w}\preceq U(D)G .
 \tag{I.5}\label{eq:pjmodel}
\end{equation}
In fact, taking three factors in \eqref{eq:pjdist}, twice for \(k\)
and once for \(k+1\), bounds the kernel of the subtracted fraction
times \(G\) below by
\[
 \left(\frac{k}{k+D}\right)^6\frac{G}{k(k+1)} .
\]
The power is at least \(1-6D/k\), giving the bound \(6D\).
For \(k>\lceil12D\rceil\) it is at least \(1/2\). The missing tail
of \(\sum 1/(k(k+1))\) beyond \(K\) can be counted in full as a
saving. Hence the saving is at least
\(1/(2(\lceil12D\rceil+1))\ge1/(24D+4)\), even for short sums.
See \path{PGap.lean} and \path{PEnvelope.lean}.

Choose \(P=(32Y)^{10}\), \(L_0=\sum_{m\le P}1/m\le L\) and
\(H=1000L_0\sqrt Y\). We have \(H^2\le P\), since for \(X=32Y\)
one has \(L_0\le10X\) and \(10^8 X^3\le X^{10}\).
Write
\[
 \begin{aligned}
 w(x)&=\sum_{m\le P}\frac{1}{m^3(1+x/m)^2},&
 T(n)&=\sum_{\substack{q\le P\\q\mid n}}q w(q/H),\\
 W_d&=\sum_{k\le P/d}\alpha(dk)w(dk/H),&
 T(n)&=\sum_{d\le P}W_d A_d(n).
 \end{aligned}
\]
The last equality expands \(B_q\). We have \(T(0)\le H^2L_0^2\)
by bounding each summand in the double sum by \(H^2/(qm)\).

For \(0<n\le P\) change \(q\) to \(r=n/q\) and impose \(rm\le P\).
In the resulting sum put
\[
 f(h)=\frac{H^2n}{h(n+hH)^2},\qquad
 T_1(n)=\sum_{\substack{r\le P\\r\mid n}} r^2\sum_{m\le P/r}f(rm).
\]
Indeed \(r^2 f(rm)=q/(m^3(1+q/(mH))^2)\).
The discarded terms have sum at most \(2n^2/P\), since
\(\sum_{m>K}m^{-2}\le2/(K+1)\) by comparison with \(2/(m(m+1))\).
For each \(r\mid n\) this costs at most \(2qr/P=2n/P\).

Put \(s_d(j)=\mathbf1_{(j,d)=1}\mu(j)\alpha(j)\). Euler products give
\[
 \alpha(dk)=\alpha(d)\sum_{j\mid k}s_d(j)/j,\qquad
 \beta_d(l)=\sum_{j\mid l}s_d(j)=\prod_{\substack{p\mid l\\p\nmid d}}\frac1{p+1}.
\]
Thus \(0\le\beta_d(l)\le1\) and \(\beta_d(1)=1\).

\newpage
\subsection{The matching arithmetic averages}
Write \(K_{dl}=\lfloor P/(dl)\rfloor\) and \(L_d=H/d\). We obtain
\begin{equation}
 T_1(n)=\sum_{d\le P} A_d(n)\alpha(d)L_d
 \sum_{l\le P/d}\frac{\beta_d(l)}{l^2}S_{K_{dl}}\left(\frac n{dlH}\right).
 \tag{I.6}\label{eq:pjswitch}
\end{equation}
To verify this identity substitute
\(r^2\mathbf1_{r\mid n}=r\alpha(r)\sum_{d\mid r}A_d(n)\).
For \(r=dk\), expand \(k\alpha(dk)\) as
\(\alpha(d)\sum_{ju=k}u s_d(j)\) and group by \(l=jm\).
The cutoff becomes \(dlu\le P\), independent of \(j\mid l\).
The identity follows on inserting \(f\). The factors of \(l\) in
\eqref{eq:pjswitch} explain the choice of dilations in \(w\).
See \path{PSwitch.lean} and \path{PBackward.lean}.

Let \(T_2\) be the right side with \(S'\) in place of \(S\).
We have \(T_2(0)=0\). For \(n>0\),
\(|A_d(n)|\le\sum_{e\mid n}\psi(e)\le n^3\) since \(\psi(e)\le e^2\).
By \eqref{eq:pjend} each replacement before multiplication by the
coefficient costs at most \(n/(PH)\). Since \(\sum_{l\ge1}l^{-2}\le2\),
\[
 |T_2(n)-T_1(n)|\le 2n^4L_0/P,\qquad
 |T_2(n)-T(n)|\le4n^4L_0/P \quad(1\le n\le P).
\]
No entrywise estimate on the diagonal is needed in this step.

We shall compare \(W_d\) with
\(M_d=L_d\sum_{l\le P/d}\beta_d(l)/l^2\).
The first term \(m=k=1\) gives one of the following bounds,
and the matching average gives the other, for \(1\le d\le P\),
\begin{equation}
 W_d\ge\alpha(d)\max\left(\frac{L_d^2}{(1+L_d)^2},
                      M_d-6L_0\right).
 \tag{I.7}\label{eq:pjcost}
\end{equation}
For details expand \(\alpha(dk)\) again, obtaining
\[
 \frac{W_d}{\alpha(d)}
 =\sum_{j\le P/d}\frac{s_d(j)}{j}
   \sum_{m\le P}\frac1{m^3}
   \sum_{u\le K_{dj}}\frac1{(1+u/y)^2},
 \qquad y=\frac{mH}{dj}.
\]
The innermost sum differs from \(y\) by at most
\(1+y^2/(K_{dj}+1)\). Indeed the terms \(y^2/(u+y)^2\)
are between the successive differences of \(y^2/(u+y)\) taken
on the right and on the left. Summation gives the assertion.

\newpage
\subsection{Closing the estimate}
Since \(1/(K_{dj}+1)\le dj/P\) and \(H^2\le P\), the total cost
of this approximation is at most
\(\sum_{j\le P/d}(2/j+L_0/(dj^2))\le4L_0\).
In the resulting main term restrict \(m\le K_{dj}\) at cost at
most \(\sum_{j\le P/d}2H/(jP)\le2L_0\). Grouping \(l=jm\)
gives \(M_d\) and proves \eqref{eq:pjcost}.
See \path{PSampleCost.lean} and \path{PCoeffLower.lean}.

Define the real scalars
\[
 V_d=\alpha(d)L_d\sum_{l\le P/d}
          \frac{\beta_d(l)}{l^2}U\left(\frac{N}{dlH}\right).
\]
Apply \eqref{eq:pjmodel} for \(y_v=x_v/(dlH)\) and multiply
entrywise by \(A_d\). Positivity and \eqref{eq:pjswitch} imply
\[
 G\circ(T-T_2)\succeq G\circ\sum_{d\le P}(W_d-V_d)A_d .
\]
If \(L_d\ge64L_0\), retain the saving for \(l=1\) to obtain
\[
 \frac{W_d-V_d}{\alpha(d)}
   \ge\frac{L_d}{24N/(dH)+4}-6L_0\ge L_0 .
\]
The last inequality follows from \(H^2\ge10^6 L_0^2 N\) and
\(H\ge64dL_0\). This range includes \(d\le Q\).
If \(L_d<64L_0\), use \(U(D)\le6D\) to get
\[
 V_d/\alpha(d)\le12N/d^2\le L_d^2/(1+L_d)^2 .
\]
Here \(12N(1+64L_0)^2\le H^2\). Thus every remaining coefficient is
nonnegative, and \(G\circ(T-T_2)\succeq\mathcal A\), since
\(G\succeq J\). See \path{PReserve.lean} and \path{PCombined.lean}.

In our box \(\#S\le N^2\), \(n\le N^2\), and \(n=0\) only on the
diagonal. The absolute row sums of \(G\circ(T-T_2)\) are at most
\(16H^2L_0^2+64N^{10}L_0/P\le80H^2L_0^2\).
This bounds the quadratic form by the same constant times
\(\sum|c_v|^2\). Partition each dyadic denominator interval into
sixteen equal subintervals. Each fits a box as above. Cauchy--Schwarz
costs at most \(16(1+\log(32Y)/\log 2)\) for the union. This proves
\eqref{eq:pj}, hence the claimed power bound since
\(\log x\le x^\delta/\delta\) for \(x\ge1,\ \delta>0\).
The last step is \path{PYoung.lean}.\hfill\(\square\)

\section{Lean verification at \texorpdfstring{\(0.1169\)}{0.1169}}
\label{sec:formal}

\subsection{Which integers are being counted?}
The file \path{GoldbachQuestion.lean} uses only Mathlib. It tests
primality by trial division and counts even integers \(n\) between
\(4\) and \(X\) for which no \(p\) between \(2\) and \(n\) makes
both \(p\) and \(n-p\) prime. In particular \(p=n-p\) is allowed.
The type \texttt{GoldbachQuestion.Improved} in \path{GoldbachImproved.lean} is
\[
  \exists C\in\mathbb N,\quad 0<C,\qquad
  \forall X\in\mathbb N,\quad E(X)^{10000}\le C X^{1169}.
\]
The results in \path{LiteralCount.lean} and
\path{Stronger.lean} identify the set being counted and the
power bound with their formulations in the transfer argument.
The second specification, \texttt{GoldbachQuestion.Many} in
\path{ManyQuestion.lean}, replaces \(E\) by \(B\).
In \path{ManyBound.lean} a bijection identifies the count by first
summand with the count of ordered pairs. The file also proves
\(E(Y)\le B(Y)\) for every \(Y\).

\subsection{The sign and the mean}
Unless a different directory is shown, Lean file names in this
appendix refer to \path{finite1169}. The check
\path{LXVIII.verified} in \path{CertCatalog.lean} evaluates the
integer conditions on the catalogue. The proof in
\path{Integer.lean} interprets the signs and the intervals over
the reals. An additional proof verifies the row minimum in
Appendix~A. The interval calculation in Lean can use a different
subdivision and precision from either of the independent programs
in Appendices~G and~H. Its bounds, in units of \(10^{-12}\), are
\[
\begin{array}{crr}
 \toprule
 \text{Score} &\text{Lower}&\text{Upper}\\
 \midrule
 A&2\,155\,281\,005\,100&2\,155\,283\,430\,100\\
 B&1\,366\,322\,494\,700&1\,366\,327\,880\,000\\
 V&1\,401\,707\,791\,100&1\,401\,714\,698\,500\\
 U&1\,076\,854\,362\,600&1\,076\,856\,308\,400\\
 R&313\,665\,300\,500&313\,666\,527\,500\\
 H_*&4\,738\,016\,500&4\,738\,104\,700\\
 \bottomrule
\end{array}
\]
The lower endpoint for \(A\) and upper endpoints in the three
subtracted products in \eqref{y:mean} give
\[
 \kappa\ge0.0012604678804238973>\kbound .
\]
The declaration \path{LXIX.price1169} proves the last threshold.

\paragraph{Taking the endpoints jointly.}
There is a sharper computation using the very same intervals for
the type masses. Write \(\mu_+\) for their upper endpoints, with
the prime mass still one. If a pair has at least one composite
argument, then \(K(i,j)\le0\) by \eqref{appA:kernel}. Increasing
either mass can only decrease that contribution. The prime pair
is fixed. Hence
\begin{equation}
 \kappa\ge (\mu_+\otimes\mu_+)(K)
 =\frac{N_+}{2\cdot 10^{72}}>\jointbound .
 \label{y:corner}
\end{equation}
The integer in this formula is
{\small\[
 N_+=2528426530059202648693450286560127370950675040940816531037211906435101 .
\]}
To reproduce it, take the integer upper mass in each row, multiply
it by each signed integer score, and sum by column. Evaluate
\eqref{y:mean} after dividing each column sum by
\(10^{30}\cdot601\cdot10^{24}\). The integral at these endpoints
is the exact minimum over the box of row masses. This says nothing
about whether the physical integrals can attain those endpoints
together. The proof of \path{G1169.Upper.sharp} in
\path{chains/UpperExact.lean} uses the finite sign check to justify
the comparison. The lower bound for the actual integrals also
requires the geometric witnesses below.

\subsection{Analytic proof obligations}
The statement \path{HG1196.Split.ProductEstimate} in
\path{TwoProducts.lean} applies to any subset of the short interval
in Appendix~E and two full integer intervals, with the cutoff
\(nvw\le X\). The declaration \path{match_products} collects the
marked coordinates of Appendix~B. The proof of the estimate runs
through the following steps.
\begin{itemize}
\item \path{WideBoxes.lean} controls the loss at the product boundary.
\path{TiltReduction.lean} reduces the rectangle bound to the averaged
sum along the displacements \(\beta_q\) of Appendix~E.
\item \path{DilationTerm.lean}, \path{Dilation.lean} and
\path{FlowBounds.lean} treat the derivative.
\path{HighFrequency.lean} and \path{TiltDiscard.lean} control the
frequencies outside the common rectangle.
\item \path{TiltSigned.lean} bounds the mixed sum.
\path{TiltResult.lean} proves the sampled estimate and
\path{TiltResolution.lean} supplies the sieve input, giving
\path{HG1196.Wider.product_estimate}.
\end{itemize}
The formal proof can use \(m\ge X^{\texponent}\) throughout.
It allows a loss \(R^{52}\) in the final exponent comparison of
Appendix~E, since \(1+2y-\texponent/2+52\cdot10^{-8}<1.49999\).
The long estimate \path{HG1196.Split.OrdinaryLong} is the first sum of
Appendix~F with the cutoff \(rsk\le X\). Both formal estimates remove
the arcs \(\|q\alpha\|\le\lfloor X^{1/30}\rfloor/X\) for
\(1\le q\le\lfloor X^{1/30}\rfloor\). For large \(X\) this leaves
a subset of the region in the corresponding paper estimate. Logarithms
and constants are absorbed by reducing the power saving.

\subsection{The multiplicative and additive sieves}

The endpoints \path{HG1196.Wider.product_from_bands} and
\path{HG1196.Dispersion.long_from_young} require the same sieve input.
Here \texttt{YoungBands} asserts the dyadic form of
\eqref{y:young} with loss \(X^\epsilon\) for each \(\epsilon>0\),
uniformly over all heights and denominator limits at most \(X\),
for sufficiently large \(X\). The source is
\path{YoungEstimate.lean}. In the accompanying proof the passage
to this additive estimate is proved from the multiplicative
inequality, including the exact induced Gauss sum and the
cofactor summation. More precisely \texttt{Young13} states that
for every \(\epsilon>0\) there is a \(C_\epsilon>0\) such that
for all positive integers \(Q,N\) and every finite set \(S\) of
positive coprime pairs with \(nd\le N\),
\[
 \sum_{r=1}^Q\sum_{\chi\bmod r}^{*}
 \left|\sum_{(n,d)\in S} c_{n,d}\chi(n)\overline{\chi(d)}\right|^2
 \le C_\epsilon(Q^2+N)^{1+\epsilon}
   \sum_{(n,d)\in S}|c_{n,d}|^2 .
\]
This is the positive part of Young's Theorem~1.3. See
\path{YoungThirteen.lean} and \path{YoungForm.lean}.
The proof in Appendix~I is formalized in the files leading to \path{PYoung.lean}.
The declaration \texttt{HG1196.Projective.theorem13} establishes
this proposition. Its stronger polylogarithmic version is
\texttt{HG1196.Projective.polylog\_sieve}.

\subsection{How the arithmetic is checked}

In \path{TwoAssembly.lean} the proof
\path{HG1196.Split.from_product_estimate} requires
\path{GridY.Accepted}, \path{Eval.ReadAll} and the short estimate.
\path{Weighted1169.lean} and \path{chains/UpperBoxes.lean} give
representation bounds conditional only on the two finite checks.
The checks concern the subdivision
and the seven entries of each score, using the same chart.
The third entry repeats the first and the last three entries vanish.

\subsection{Checking the cells in small pieces}
The constants
in \path{KShapes.lean} decode nonnegative vectors, signed integer
forms, and the indices of vertices. Neither the decoding program nor
the choice of the witnesses has to satisfy any external condition.
The following facts are proved about the resulting values.
\begin{itemize}
\item Every vertex lies on the required side of every cut on the
path to its leaf. For a subdivision into cones we check the supporting
sets, inequalities between the separating forms and containment
in the parent set. The file \path{KSplit.lean} proves that adding
the scores for independently verified children produces the same
score as checking their union.
\item In a simplex the absolute determinant, positivity, order,
normalization and interval bounds are checked by integer reduction.
Subdivision at midpoints gives a total of 138\,493 integration
simplices. The tolerance only controls when to subdivide. Each final
interval must pass the same proved remainder bound.
\item The vertex tests determine the signed sums for all marked
subsets. The tag at a leaf must give exactly these sums in the
catalogue. The file \path{KJoin.lean} combines the geometric and
arithmetic checks over the same binary tree. At its root the
total volume must exactly equal the volume of the ordered section,
and each accumulated interval must match its catalogue entry.
\end{itemize}
The geometric witnesses are divided into 1322 files. Several
pieces can be stored in a file, and a single large piece can be
split across several files. The counts in the construction are
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Degree & 2&3&4&5&6&7&8\\
\midrule
Leaves & 8&53&353&1793&2150&1715&9\\
Initial simplices & 8&96&1692&25\,464&70\,295&38\,654&41\\
Integration simplices & 69&1415&2525&25\,485&70\,295&38\,663&41\\
Files & 1&2&7&135&565&608&4\\
\bottomrule
\end{tabular}
\end{center}
For each degree the accepted total is wrapped in an existence
statement. The file \path{KAll.lean} combines the seven results,
including a separate check at the prime atom.
The statement \texttt{HG1196.Static.verified} supplies both premises.

\subsection{The statements compared}
The direct proof ends at \path{GoldbachQuestion.goldbach1169}
in \path{Goldbach1169.lean}. Passing to a real cutoff gives
\path{GoldbachResults.standard1169}. The comparison checks this
statement and \path{TensorTarget.via_tensor} against one specification.
Four further specifications cover the two statements of Appendix~K
both for the original column bounds and for the common upper endpoints.
The file \path{audit/Targets.lean} uses Mathlib alone and explicitly
mentions \path{Nat.Prime}, divisibility by two, the interval
\(\{4,\ldots,\lfloor Y\rfloor\}\) and the exponent \(1169/10000\).
The quantities in the representation counts are ordered pairs.
The comparison loads the environments separately, expands auxiliary
proofs for numerals, compares expressions and their dependencies
and tests the proof routes. It compares all hypotheses as well as the
conclusions.

The two specifications in \path{bands/WindowTests.lean} cover the
moving interval with the earlier kernel. The four in
\path{rays/FanTests.lean} cover Theorem~\ref{thm:moving} and the ordered
count in the original abstract, in both cases with and without the local factor.
They use only Mathlib. In particular, failure for \emph{some} real \(b\)
is inside the count and the implicit constant is outside the quantifier
for \(Y\). Each of the three checks compares 16\,352 declarations
on the specification side. There are twelve comparisons in all,
including two proofs of the same exceptional-set bound.

\subsection{Reproducing the proof}
The companion source archive \path{HG-1169-Full.zip} is separate from
the pdfLaTeX manuscript. It uses Lean 4.33.1 and pins Mathlib in
\path{lakefile.toml}.
The source manifest in \path{bridge/sources.py} covers Droll's
development and the release library for the zero theorem. Starting
from an empty build directory with the source archive unpacked,
inspect \path{audit/Targets.lean} and run
{\small
\begin{verbatim}
python -B hashes.py
lake update
lake exe cache get
lake env python -B check.py targets
python -B bridge/sources.py
python -B bridge/sources.py --verify
lake env python -B check.py all -j 1
lake env python -B bands/verify.py build
lake env python -B bands/verify.py compare
lake env python -B rays/verify.py build
lake env python -B rays/verify.py compare
\end{verbatim}
}
The core build comprises 2150 modules and seven further modules
for joint upper endpoints. The last two builds add eight and nineteen
proof modules respectively, plus the two files of questions.
The following commands require only Python with assertions enabled.
They test the finite calculations.
{\small
\begin{verbatim}
python -B check.py numbers -j 1
python -B rays/skew.py
python -B rays/check.py --pairs --tex hexagon/RayTable.tex
python -B rays/fromprint.py hexagon/RayTable.tex --pairs
\end{verbatim}
}
The last program reconstructs the nonnegative decompositions from
the printed generators. It can choose different decompositions from
the Lean proof. Each of the last two programs also tests all
5\,921\,961 pairs directly.
The command \texttt{lake env python -B check.py orders} isolates
the eleven files for Theorem~\ref{thm:delay}. This build and its
kernel replay require only Mathlib in addition to Lean and the
Python driver. They are also included in \texttt{check.py all}.
The commands \texttt{check.py rates} and \texttt{check.py chains}
likewise isolate the bounds on higher powers and the separation
theorems. The latter rebuilds 203 files including shared dependencies
and replays 31 statements. In particular \path{PathBundle.lean}
combines the eight cases with the induction on arbitrary sequences
and the explicit seven-stage construction of \path{PathSeven.lean}.

\subsection{Rechecking declarations}
The command \texttt{lake env python -B rays/verify.py replay}
traces the dependencies of 92 theorems down to their axioms, following
types and values. The roots are the 60 declarations in
\path{audit/roots.txt}, the nine in \path{bands/roots.txt} and the
23 in \path{rays/roots.txt}. This includes the roots of the shorter
\texttt{check.py replay}. The checks
exclude unsafe and partial declarations and compare the permitted
axioms \path{propext}, \path{Classical.choice} and \path{Quot.sound}
with \path{Init}. To distribute the work, groups of geometric
lemmas with their dependencies are replayed from empty environments.
There are 56 groups covering 5658 geometric lemmas in 1308 modules.
For each group the driver records the inputs, the log and their
hashes. The combined check verifies the matches with the imported
group declarations, separately rechecks shared dependencies that
were not reached by those groups and replays the remaining declarations
over the geometric imports. It compares all final types, including
the hypotheses. The checker uses the same Lean kernel. A reader
should inspect the specifications themselves for agreement with
the intended questions.

\subsection{Testing the comparator}
The core check uses 26 deliberately altered versions of the independent
formulas. Six concern ordinary exceptions and are tested against
both derivations. Five changes for each of the four representation
counts give a total of 32 negative controls. Each altered statement
must elaborate. The comparator must reject it specifically because
the resulting proposition differs from the theorem type. A missing
declaration, a failed import or a syntax error would fail this test.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Specification & Changes, one at a time\\
\midrule
Ordinary & Move the constant inside the quantifier over \(X\),
change the numerator of the exponent to \(1170\), reverse parity,
exclude equal summands, start at six or remove the last integer.\\
Few pairs & Count only \(p\le q\), allow equality at one prime
cutoff, increase the denominator \(1202\) or \(1199\) by one,
restrict \(\rho\) to \(1/5\)
or use a non-strict counting threshold.\\
Weighted & Change the ceiling on \(c\), reverse the divisibility
test, truncate the product one integer earlier, cube the logarithm
or omit one prime cutoff.\\
\bottomrule
\end{tabularx}
\end{center}

These are checks of exact expressions. They do not purport to
distinguish propositions up to logical equivalence. For example
an even \(n\ge4\) is composite, so removing \(n\) itself from the
range defining the prime product leaves its value unchanged.
The test still detects a change to the prescribed index set.
The interval and generator checks add 17 and 36 controls. These
include changing a quantifier, shifting an endpoint, admitting equal
primes and modifying the coefficient. In all, the comparators
accepted twelve prescribed matches and rejected 85 alterations.

\clearpage
\subsection{The lower bound on the number of products}
The proof of Theorem~\ref{thm:two} is separate. Its conclusion
concerns all kernels in the specified class, including kernels
chosen after the masses. The argument in Appendix~A is a written
proof with an exact finite calculation. No formal verification
of this minimum is claimed in this version. The lower bound
on the number of products supplies no input to the estimate for
\(E(Y)\) or to the representation counts.

\paragraph{Exact check.}
In the separate archive \path{HG-Tensor-Two.zip}, run
{\small
\begin{verbatim}
python -B hashes.py
python -B two/verify.py
\end{verbatim}
}
The second command reads the eight lists of rows, the two
separating measures, the boxes and the rational prices. In addition
to three boundary cases there are 1137 leaves and 1134 splits in
three trees. We verified coverage, all 233\,910 scalar moment
identities and all 10\,899\,792 directed edge inequalities.
The least excess over one for these 1016 pairs of price vectors
was
\[
  \frac{250020315861806911}{2\cdot 10^{24}} >
       \frac{125010}{10^{12}} .
\]
This check needs only integer and rational arithmetic.

\paragraph{Recovery.}
Section~\ref{sec:reconstructtwo} gives rules to recover solutions
from the printed subdivision. As a separate test, the program
\path{two/fromprint.py} read the 2192 cut digits and constructed
new prices for all 1140 cases without reading the stored price
vectors. Every resulting inequality and moment was checked exactly.
The search used a numerical optimizer. Acceptance did not depend on
its reported precision or on optimality of the prices.

\subsection{Verification record for version 1}
Lean accepted the main development and the proofs for the moving
interval and the three fixed columns. The comparisons and altered
statements above were checked. The additional replay procedure is
described for reproducibility. The results here do not rely on
completion of a second build or a repetition of the whole proof by
another checker.

The Zenodo DOI for the three archives accompanying version 1 is
\href{https://doi.org/10.5281/zenodo.25476577}{\texttt{10.5281/zenodo.25476577}}.
The following SHA-256 digests identify the separate computational
materials used here. The pdfLaTeX source contains no executable proof
files. The smaller archive \path{HG-1169-Tables.zip} checks the
calculation in Appendix~H directly from the printed data.
{\small
\begin{verbatim}
HG-1169-Full.zip
2115632c5548476e48d112acfeaedaa1425f71de7eba9e1a0dab463388431a74
HG-Tensor-Two.zip
bea3dda141d3b095dc37751d29158033bb70c485de5c5769dd9af069a62c1c27
HG-1169-Tables.zip
4b92b365d192d9e111f5d1f29cccb5eff5690fc12047fd5e8cbdd4d3f1195086
\end{verbatim}
}

\section{The local factor in the representation count}
\label{sec:local}

For a real number \(\rho<1/4\), let \(R_\rho(n)\) be the number of ordered
pairs of primes \(p,q\) with \(p+q=n\) and \(\min(p,q)>\rho n\).
For \(n\ge1\) set
\[
 b_p(n)=
 \begin{cases}
  (p-1)^{-1}&p\mid n,\\
  -(p-1)^{-2}&p\nmid n,
 \end{cases}
 \quad
 P_J(n)=\prod_{p\le J}(1+b_p(n)),\qquad S_*(n)=P_n(n).
\]
Here and throughout this appendix the letter \(p\) ranges over primes.
Our cutoffs are fixed fractions of \(n\). For results on summands in
intervals of sublinear length, see Aquila~[8] and Shaik~[9].

\begin{mainresult}\label{thm:local}
Let \(t=\texponent\) and \(\kappa_0=\jointbound\le\kappa\), by
\eqref{y:mean} and \eqref{y:corner}. For any fixed \(\rho<1/4\)
and \(0<c<\kappa_0/2\),
\[
 \#\left\{4\le n\le Y:2\mid n,\quad
 R_\rho(n)<c\,\frac{n S_*(n)}{(\log n)^2}\right\}
 \ll_{\rho,c}Y^t.
\]
Every positive even \(n\) satisfies
\(S_*(n)\ge\max\{1.3201,n/(2\varphi(n))\}\).
In particular, for every fixed \(\rho<1/4\) the same exceptional-set
estimate holds with the threshold \(n/(1199\log^2 n)\).
\end{mainresult}

\subsection{Uniform comparison with the truncated sum}

For \(1\le R\le J\), Appendix~C identifies \(S_R(n)\) with the portion
of the expansion of \(P_J(n)\) supported on squarefree \(d\le R\).
Every prime divisor of such a \(d\) is at most \(R\).
On multiplying the remaining terms by \(\sqrt R\le\sqrt d\) and
summing their absolute values we obtain
\begin{equation}
 \sqrt R\,|P_J(n)-S_R(n)|
 \le\prod_{p\le J}\bigl(1+\sqrt p\,|b_p(n)|\bigr)
 \le \tau(n)^2\exp\left(4\sum_{j\ge1}j^{-3/2}\right).
 \tag{K.1}\label{k:rankin}
\end{equation}
Indeed, for \(p\mid n\) the factor is at most \(4\), and
\(4^{\omega(n)}\le\tau(n)^2\) by counting squarefree divisors.
For \(p\nmid n\) use \(\sqrt p/(p-1)^2\le4p^{-3/2}\).
Here \(\tau(n)\) counts the positive divisors and \(\omega(n)\) counts
the distinct prime divisors. With \(R=\lfloor X^{1/30}\rfloor\) we
therefore have \(S_*(n)=S_R(n)+o(1)\) uniformly on the window
\(X\le n\le5X/4\), by the divisor bound \(\tau(n)\ll_\varepsilon n^\varepsilon\).

\subsection{An elementary lower bound for all even arguments}
For even \(n\ge2\) one has \(P_n(n)\ge P_n(2)\), factor by factor.
To prove a uniform lower bound for the latter we give an integer
calculation with downward rounding. Set \(z_2=2\cdot10^{14}\).
For \(2\le m<6146\) let \(p=m+1\) and define
\[
 z_{m+1}=
 \begin{cases}
  \lfloor z_m(m^2-1)/m^2\rfloor&
     \text{if }(p\le31\text{ and }p\text{ is prime})
                      \text{ or }(p>31\text{ and }(p,31!)=1),\\
  z_m &\text{otherwise.}
 \end{cases}
\]
Every prime in the range passes this test. Any extra factors from
composites and the downward rounding only decrease the result.
Inductively \(10^{-14}z_m\le P_m(2)\). The recurrence gives
\[
 z_{6146}=132\,032\,988\,235\,862,\qquad
 10^{-14}z_{6146}\ge \frac{13201}{10000}\frac{6146}{6145}.
\]
This check is split into 48 blocks of 128 transitions in
\path{finite1169/WheelPrefix.lean}. For \(m\ge6146\) use
\[
 P_{m+1}(2)\ge P_m(2)(1-m^{-2}),\qquad
 \frac{m}{m-1}(1-m^{-2})=\frac{m+1}{m}.
\]
Hence \(P_m(2)\ge1.3201\) for all \(m\ge2\), using monotonicity
for the initial segment. The factors at the primes dividing \(n\)
give \(n/\varphi(n)\) in total. The remaining factors have product
at least \(P_n(2)/2\ge1/2\), proving the other stated inequality.

Take \(c=6321/10^7=0.0006321<\kappa_0/2\). The exact comparison
\[
  1/1199 < 0.00083443521 = (13201/10000)c
\]
yields the threshold for this first kernel. Theorem~\ref{thm:moving}
below improves it with the same three controlled columns.

\subsection{Both orientations and the choice of blocks}

Fix \(c,\rho\) as in Theorem~\ref{thm:local}. Choose \(B,r\) with
\[
 c<B<\kappa_0/2,\qquad
 \max\{4/5,4\rho,c/B\}<r<1.
\]
Work in the shorter window \(X\le n\le X/r\), which is contained
in the window of Section~1. Each pair contributing to \(H_X\) lies
in \((X/4,X/2]\times(X/2,X]\) when its two arguments are read
in slot order. Both entries exceed \(\rho n\). The two slots are
disjoint, so at most one orientation of an unordered pair can lie
in this rectangle, and a diagonal pair never lies there. In the
normalization of Section~1 the sign bound for \(K\) thus gives
\[
 2H_X(n)\le(\log n)^2 R_\rho(n).
\]
The two orders of the tensor factors are already included in \(K\).
In the Lean files the physical sum and its model are \(2H_X\) and
\(2M_X\), since the symmetric kernel is stored there without division by two.

We next show uniformly for large \(X\) that
\[
 2M_X(n)\ge B X S_*(n).
\]
Choose \(d>0\) with \(B+3d\le\kappa_0/2\).
By the uniform expansion of Section~1 and \eqref{k:rankin}, for
sufficiently large \(X\) the two errors in \(2M_X\), inside and
outside \(S_R(n)\), are each at most \(dX\) in absolute value and
\(|S_*(n)-S_R(n)|\le d/B\). Thus
\[
 2M_X(n)\ge (B+2d)X S_R(n)-dX\ge B X S_*(n),
\]
using \(S_R(n)\ge1\). This estimate does not require the singular
factor to be bounded above.

At every exceptional \(n\) in the new window we get
\[
 2M_X(n)-2H_X(n)>(BX-cn)S_*(n)\ge(Br-c)X .
\]
If at least \(X^t\) such integers existed, the mean of the left hand
side over their set would be \(o(X)\), by the same uniform Fourier
estimate as in Section~1. This is impossible for sufficiently large
\(X\) since \(Br-c>0\).

For an integer \(Y\) put \(x=\lfloor rY\rfloor\) and \(X=x+1\).
Every integer of \((x,Y]\) lies in the shorter window. For large \(Y\)
the count over this interval is at most \(Y^t\).
Iteration sums the geometric series with ratio \(r^t<1\). Replacing a
real upper limit by its floor proves the stated bound. \hfill\(\square\)

\paragraph{Formal statements.}
The statements are \path{GoldbachResults.explicit_corner_weighted1169}
and \path{GoldbachResults.more1169} in \path{chains/UpperGoldbach.lean}.
The local estimates are \path{HG1196.Euler.product_lower} and
\path{HG1196.Euler.uniform_local}. Appendix~J specifies the checks on
the formulas for the cutoff, ordered pairs and the product.

\subsection{Relation to the earlier representation count}
The \href{https://hexagonmath.org/2612.04011v1}{18 December draft}
counts integers with \((\log n)^2R_{1/5}(n)<10^{-7}n\).
In this notation \(p+p\) contributes one pair and distinct primes
contribute two. For instance, \(R_{1/5}(22)=3\) counts
\((5,17),(11,11),(17,5)\). Only \((11,11)\) remains when
\(\rho=249999/10^6\).
For this choice of \(\rho\), write \(B_{\rm old}(Y)\) for the
earlier count, \(Q(Y)\) for the count with
\((\log n)^2R_\rho(n)<n/1199\), and \(W(Y)\) for the weighted
count in Theorem~\ref{thm:local} at \(c=6321/10^7\).
Then
\[
 E(Y)\le B_{\rm old}(Y)\le B(Y)\le Q(Y)\le W(Y)\ll Y^{\texponent}.
\]
Each comparison is an inclusion of sets. In particular
\(R_\rho(n)\le R_{1/5}(n)\) and \(1/1199>1/20000\) give the
third, and \(c S_*(n)>1/1199\) gives the fourth.
The formal statement \path{GoldbachResults.hierarchy1169}
uses the intermediate thresholds \(n/(1600\log^2 n)\) and
\(n/(1202\log^2 n)\) at the same prime cutoff.

\subsection{One exceptional set for a moving interval}
\label{sec:sliding}

The same convolution locates the smaller prime. Let
\[
  U_{a,b}(n)=\#\{p<q:\ p,q\in\mathbb P,\ p+q=n,\ an<p<bn\}.
\]
Thus every pair counted here contributes once and the diagonal is excluded.

\begin{mainresult}\label{thm:moving}
Fix \(\delta>0\). Outside a set of \(O_\delta(Y^{\texponent})\)
even integers \(n\in[4,Y]\), the following holds simultaneously
for every \(2/5+\delta\le b\le1/2\):
\[
 U_{b/2-\delta,b}(n)
 \ \ge\ \frac{1347}{2000000}\,\frac{bnS_*(n)}{(\log n)^2}
 \ \ge\ \frac{bn}{1125(\log n)^2}.
\]
\end{mainresult}

\begin{proof}
Use \(K_Y\) from Theorem~\ref{thm:rays} in place of
\eqref{appA:kernel}. Each summand still has a controlled factor
among \(A,B,V\). Each new free factor is a fixed real function
on the same finite types, so it has the same local density
expansion with its own mean. The convolution and local model below
use these six oriented terms. Put \(K_+=I_{\mu_+}(Y)>0.001347\).
First fix \(2/5<b\le1/2\), \(a<b/2\)
and \(0<A<bK_+/2\). Choose \(B,r\) with
\[
 A/b<B<K_+/2,\qquad
 \max\{4/5,4a,2A/B\}<r<2b .
\]
For \(rn\le X<2bn\), the interval \((X/4,X/2]\) is contained in
\((an,bn)\). In particular \(X<n\), so the argument in that slot
is strictly smaller than its partner. The bounds above give
\(2H_X(n)\le2(\log n)^2U_{a,b}(n)\) and
\(2M_X(n)\ge BX S_*(n)\) for sufficiently large \(X\).
If \(U_{a,b}(n)<AnS_*(n)/(\log n)^2\) then
\[
 2M_X(n)-2H_X(n)>(Br-2A)X.
\]
To cover a block \(Y\le n\le Y/q\), take \(r<v<2b\), then
\(\max\{4/5,r/v\}<q<1\) and \(X=\lfloor vY\rfloor+1\).
The inequalities \(rn\le X<2bn\) hold throughout this block
for large \(Y\). The mean estimate bounds the number of failures
there by \(X^t\le Y^t\). Starting at the upper limit \(Z\), take
\(Y=\lfloor qZ\rfloor+1\) and repeat with \(Z\) replaced by
\(\lfloor qZ\rfloor\). This gives \(O_{a,b,A}(Z^t)\) failures
up to \(Z\).

Set \(c=1347/2000000\) and choose \(c<D<K_+/2\). The open intervals
\[
 I_z=\left(z,\min\{z+\delta,Dz/c\}\right),\qquad 2/5<z\le1/2,
\]
cover \([2/5+\delta,1/2]\). For each \(b\) one may take
\(\max\{2/5,b-\delta,cb/D\}<z<b\).
Take a finite subcover. At each of its indices \(z\), use the fixed
estimate with endpoints \(z/2-\delta/2,z\) and coefficient \(Dz\).
For \(b\in I_z\) this interval lies in \((b/2-\delta,b)\)
and \(Dz>cb\). The union of the finitely many sets of failures
therefore suffices. Finally \(1.3201c>1/1125\).
\end{proof}

For example, with \(\delta=0.01\) the choices \(b=0.41\) and
\(b=0.50\) give the intervals \((0.195n,0.41n)\) and
\((0.24n,0.50n)\). At \(b=1/2\) and
\(0<\delta\le\min\{1/10,1/4-\rho\}\), counting both orders gives
at least \(n/(1125\log^2 n)\) ordered representations by
\emph{distinct} primes exceeding \(\rho n\).

The four statements in \path{rays/FanFinal.lean} cover the two
counts with and without the local factor. For the ordered count,
\path{HG1196.Fan.twice} includes the smaller prime in each slot
separately and proves that the two images are disjoint.
For moving intervals, the existential quantifier for a failing
endpoint is inside the count of exceptional integers. Using
\eqref{appA:kernel} instead gives the weaker constant \(2/2397\)
in place of \(1/1125\), as checked in \path{bands/WindowFinal.lean}.

\section{A check using a Kronecker product}
\label{sec:tensor}

Here we check which integers are counted. The alternative test uses
the prime factors of a determinant and, in a second description,
only products and counts in residue classes. Its equality with the
original set can be proved before using any analytic estimates.

\subsection{The determinant and its large prime factors}
For \(n\ge4\) put
\[
 I_n=\{p\in\mathbb P:p\le n-2\},\quad m_n=|I_n|,\quad
 D_n=\operatorname{diag}(n-p)_{p\in I_n},\quad
 P_n=\prod_{p\in I_n}(n-p).
\]
Write \(\otimes\) for the Kronecker product of integer matrices.
For \(k\ge1\) set \(d_{n,k}=k m_n^{k-1}\). Then
\begin{equation}
 T_{n,k}=|\det(D_n^{\otimes k})|=P_n^{d_{n,k}}.
 \tag{L.1}\label{tn:det}
\end{equation}
Indeed, for square matrices \(U,V\) of orders \(a,b\) the determinant
of \(U\otimes V\) is \((\det U)^b(\det V)^a\). This gives
\eqref{tn:det} by induction. Alternatively the diagonal entries are
products indexed by words in \(I_n^k\). For each \(p\) there are
\(m_n^{k-1}\) words with \(p\) in each of the \(k\) positions. The
two calculations are compared in \path{TensorTarget.two_computations}.

Call a prime \(q\) large if \(2q\ge n\). Since \(2\in I_n\), the
exponent \(d_{n,k}\) is positive. If \(q\) is large and divides
\(T_{n,k}\), it divides some \(n-p\). Then \(0<n-p<2q\), so
\(n-p=q\). Conversely, the larger prime of any representation
divides \(T_{n,k}\). In particular when \(n=2p\) and \(p\) is
prime, the boundary \(q=p\) is included. Each such \(q\) occurs
exactly once in \(P_n\), since the index \(p=n-q\) is unique.
For instance \(P_{10}=8\cdot7\cdot5\cdot3=840\). Its large factors
are \(5,7\), detecting \(5+5\) and \(3+7\).

Let \(F_k(X)\) be the set of even integers \(4\le n\le X\) for which
no large prime divides \(T_{n,k}\). For every integer \(X\ge0\),
\begin{equation}
 F_k(X)=\{4\le n\le X:2\mid n,\ n\notin\mathbb P+\mathbb P\}.
 \tag{L.2}\label{tn:set}
\end{equation}
In Lean, \path{finite1169/TensorTarget.lean} starts with an integer
diagonal matrix. It builds each successor using \path{Matrix.kronecker}
and a simultaneous reindexing of rows and columns. The file
\path{TensorDet.lean} proves \eqref{tn:det} and \eqref{tn:set} using
Mathlib alone. Neither file imports the proof of Theorem~1.
The restriction \(k\ge1\) is essential. The zeroth power has
determinant one even for \(n=4\).

\newpage
\subsection{Computing the small-prime part}
For \(u\ge1\) let
\(H_n(u)=\#\{p\in I_n:p\equiv n\bmod u\}\).
Put
\[
 B_n=\left\lfloor\frac{n-1}{2}\right\rfloor,\qquad
 L_n=\prod_{\substack{\ell\in\mathbb P\\ \ell\le B_n}}
           \ell^{\,\sum_{j=1}^{n-1} H_n(\ell^j)}.
\]
We have \(v_\ell(P_n)=\sum_{j=1}^{n-1}H_n(\ell^j)\) for every
prime \(\ell\). Indeed the sum counts all the prime powers dividing
each \(n-p\), and \(\ell^n>n\). This gives the factorization
\[
 P_n=L_n
 \prod_{\substack{p,q\in\mathbb P\\p\le q,\ p+q=n}} q.
\]
In particular the test \(n\in F_k(X)\), for even \(4\le n\le X\),
can be written as the equality
\begin{equation}
 L_n^{d_{n,k}}=T_{n,k}.
 \tag{L.3}\label{tn:low}
\end{equation}
The comparison between \eqref{tn:low} and the absence of a large
prime factor uses unique factorization alone. This is the lemma
\path{TensorTarget.small_test}. It does not go through the ordinary
exceptional set. Separately, \path{TensorTarget.same_by_residues}
identifies the set defined by \eqref{tn:low} with the trial-division
formulation of Appendix~J.

\subsection{A second derivation of the bound for ordinary exceptions}
Start with the estimate for \(B(X)\) in Theorem~1. At every
\(n\in F_k(X)\) even one central pair would give a large prime
divisor of \(T_{n,k}\). Hence \(R_*(n)=0\), so \(n\) is counted
by \(B(X)\). The same constant therefore works for every \(k\) in
\[
 \exists C\in\mathbb N,\quad 0<C,\qquad
 \forall k\ge1,\quad \forall X\in\mathbb N,\qquad
 |F_k(X)|^{10000}\le C X^{1169}.
\]
Transfer this bound to \eqref{tn:low} and take \(k=2\). The
factorization of \(P_n\) recovers the required bound for the
ordinary exception count. The proof in \path{finite1169/Tensor1169.lean}
uses this route. The separate comparison described in Appendix~J
checks the central-pair theorem, the determinant computation and
the residue steps in its dependencies. It rejects a dependency on
the direct bound for ordinary exceptions.

\subsection{Intersections with any family of tensor tests}
For each \(n\ge4\), take a nonempty index set \(I(n)\) and orders
\(k(n,i)\ge1\) for \(i\in I(n)\). Test the absence of a large factor
of \(T_{n,k(n,i)}\) simultaneously for every \(i\).
The resulting set \(F_{\rm all}(X)\) still equals the ordinary
exceptional set \(\mathcal E(X)\), since the individual test has
the same truth value for every positive order. In particular
\[
 \mathcal E(X)\cap F_{\rm all}(X)=\mathcal E(X).
\]
Nonemptiness lets us pass from the universal test to one test.
This proof in \path{finite1169/Intersection.lean} is pointwise
and has no growth restriction on the orders or on the family.

This checks the interpretation and the last implication in the
argument. Both derivations use the analytic estimate for central
pairs. Taking tensor powers leaves the exceptional set unchanged
and yields no further improvement of the exponent.

\section{How the number of factors affects the sign problem}
\label{sec:powers}
We now vary the number of variables. This isolates an algebraic issue
in the signed comparisons of Appendix~A. The argument for the binary
Goldbach problem uses two variables throughout.

\subsection{The optimal rate for a one-sided approximation}
Let \((\Omega,\mu)\) have finite measure. Let \(P\ge0\) be bounded and
measurable, and let \(\mathcal D\) be a real linear space of bounded
measurable functions containing the constants. We identify functions
equal almost everywhere. Put
\[
 m=\int P\,d\mu,\qquad d=\inf_{D\in\mathcal D}\|P-D\|_1 .
\]
Let \(\mathcal A_k\) consist of finite signed sums of products of
\(k\) integrable functions, one in each variable, with at least one
factor in \(\mathcal D\) in each term. Consider
\[
 e_k=\inf_{\substack{K\in\mathcal A_k\\K\le P^{\otimes k}}}
       \int_{\Omega^k}(P^{\otimes k}-K)\,d\mu^{\otimes k}.
\]
The condition is imposed almost everywhere. We allow \(K=0\).

\begin{mainresult}\label{thm:rate}
For \(k\ge1\) one has \(e_k\ge d^k\) and
\(\lim_{k\to\infty}e_k^{1/k}=d\).
A minorant of strictly positive integral exists at some positive order
if and only if \(d<m\). In this case it exists at every sufficiently
large order.
\end{mainresult}

\begin{proof}
A norming functional on the quotient of \(L^1\) by the closure of
\(\mathcal D\) lifts, by Hahn--Banach, to a functional \(L\) of norm
at most one, zero on \(\mathcal D\), with \(LP=d\). For any finite sum
\(H\) of products one has
\(\left|L^{\otimes k}H\right|\le\int |H|\).
Indeed, apply the one-variable estimate to sections and use Fubini's
theorem, one variable at a time. This also proves independence of
the chosen expansion. Apply the estimate to \(H=P^{\otimes k}-K\ge0\).
The left side equals \(d^k\).

For the upper bound fix \(D\in\mathcal D\), write \(q=P-D\),
\(\delta=\|q\|_1\) and take \(C=\|q\|_\infty\). One extra product suffices. Define
\[
 K_k=P^{\otimes k}-q^{\otimes k}
        - C\,\mathbf1\otimes |q|^{\otimes(k-1)} .
\]
The first difference telescopes into \(k\) products, each containing
\(D\). The last product has a constant first factor. The inequality
\(q(x_1)\cdots q(x_k)\ge-C\prod_{i=2}^k|q(x_i)|\) gives the sign.
The integral of the defect equals
\[
 \left(\int q\,d\mu\right)^k+C\mu(\Omega)\delta^{k-1}
 \le (\delta+C\mu(\Omega))\delta^{k-1}.
\]
Given any \(r>d\), choose \(\delta<r\). The defect is then less
than \(r^k\) for all sufficiently large \(k\). This proves the
limit and the assertions about positivity.
\end{proof}

The proof also works for the \(L^1\)-closure of \(\mathcal A_k\),
by continuity of the lower estimate. All factors used for the upper
estimate are bounded. Permutation averaging allows one to require
symmetry. The Lean results are \path{G1169.Power.exact_rate},
\path{G1169.Power.positive_criterion} and \path{G1169.Power.propagation}
for the finite sums defined above.

\clearpage
\subsection{A strict gap between two and three variables}
\label{sec:gap}
Here is a finite example with exact optima. On \(0,1,2,3\) take the
masses \(w=(1,1,1,6)\), put \(P=\mathbf1_{\{0\}}\) and let
\(\mathcal D=\operatorname{span}\{\mathbf1,D\}\) with \(D=(4,1,-2,0)\).
The two functions
\[
  X=(1,-2,1,0),\qquad Y=(0,2,1,-1/2)
\]
are orthogonal to \(\mathcal D\) with respect to \(w\).
Here \(m=1\) and \(d=3/4\). For the upper estimate use \(D/4\).
The matching lower estimate follows by integration against
\(3X/4+Y/4\), whose supremum norm is one.

\begin{mainresult}\label{thm:gap}
For these data the greatest possible integrals of minorants in
\(\mathcal A_2\) and \(\mathcal A_3\) are respectively \(0\) and \(1/8\).
\end{mainresult}

\begin{proof}
Multiplication of the product measure by
\(B=\mathbf1^{\otimes2}-X^{\otimes2}+Y^{\otimes2}\)
preserves the integral of each member of \(\mathcal A_2\).
Every entry of \(B\) is nonnegative, and \(B_{00}=0\).
Integrating the sign condition proves the binary upper bound.
The zero kernel attains it.

For three variables let \(A,R\) be symmetric matrices whose only
nonzero entries on and above the diagonal are
\[
 A_{12}=-2,\qquad R_{00}=24,\quad R_{01}=-3,\quad R_{12}=-1.
\]
The following cyclic sum gives the required kernel.
\[
 F(i,j,k)=\frac{A_{ij}+R_{ij}D_k}{288},\qquad
 K(i,j,k)=F(i,j,k)+F(j,k,i)+F(k,i,j).
\]
The last coordinate of \(F\) belongs to \(\mathcal D\) at each fixed
pair \(i,j\). Expanding the other coordinates in point indicators
therefore gives an admissible sum. The nonzero entries of
\(P^{\otimes3}-K\) are as follows, including permutations.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Representative & \(002\) & \(011\) & \(112\) & \(123\)\\
\midrule
Orbit size & 3 & 3 & 3 & 6\\
Mass of each triple & 1 & 1 & 1 & 6\\
Defect in units of \(1/144\) & 24 & 3 & 3 & 1\\
\bottomrule
\end{tabular}
\end{center}
The total defect is \(126/144=7/8\). For the reverse inequality use
\[
 U=\mathbf1^{\otimes3}-\frac18
 \left(7 X^{\otimes3}+\sum_{\rm cyc}X\otimes X\otimes Y
        -3\sum_{\rm cyc}X\otimes Y\otimes Y-7Y^{\otimes3}\right).
\]
The 64 entries are nonnegative, \(U_{000}=1/8\), and multiplying
the product measure by \(U\) preserves the integral of every member of
\(\mathcal A_3\). This proves optimality. The exact finite comparison
is formalized as \path{G1169.Four.gap}.
\end{proof}

The obstruction to a binary comparison can therefore survive even
when \(d<m\). A higher-order comparison would need its own arithmetic
transfer to give a conclusion for a sum of two primes. For related
norms on ordered spaces see
\href{https://arxiv.org/abs/1811.02450}{Janson}.
The quantity here measures a one-sided error modulo sums with a
constrained factor.

\clearpage
\subsection{The first successful order can be arbitrarily large}
\label{sec:delay}
The rate in Theorem~\ref{thm:rate} determines whether the sign will
eventually change. How long can the change take? Even the number of
atoms, the function space, the target and the ratio \(d/m\) together
do not bound the first successful order.

\begin{mainresult}\label{thm:delay}
Keep \(P,\mathcal D\) from Section~\ref{sec:gap}. For any integer
\(k\ge1\) assign the four atoms masses
\[
  (1,1,1,M),\qquad M=\frac{3k\,2^k}{4}.
\]
Then \(m=1\) and \(d=3/4\). For every \(1\le n\le k\) the greatest
integral of a minorant in \(\mathcal A_n\) is zero. At order \(k+1\)
there exists a minorant in \(\mathcal A_{k+1}\) with integral at least
\(k/(8(k+1))\).
\end{mainresult}

\begin{proof}
The approximation \(D/4\) and the function
\((3/4,-1,1,-3/(4M))\) give the two bounds for \(d\). The latter
has supremum norm one, annihilates both generators of \(\mathcal D\)
and integrates against \(P\) to \(3/4\).

\textbf{Exclusion through order \(k\).}
Write \(r=3/M\) and use the two functions
\[
  \phi=(1,0,2,-r),\qquad \psi=(0,2,1,-r).
\]
Both annihilate \(\mathcal D\). On words of length \(n\), put
\[
 a=\prod_i\phi(x_i),\qquad
 b=\sum_j\psi(x_j)\prod_{i\ne j}\phi(x_i),\qquad Q=a-b.
\]
Thus \(Q\) integrates to zero against every member of \(\mathcal A_n\),
and equals one on the all-zero word. We check that \(Q\le1\) when
\(n\le k\). Appending a letter \(x\) replaces \((a,b)\) by
\[
   (\phi(x)a,\ \phi(x)b+\psi(x)a).
\]
Without the last type \(3\) we have \(a,b\ge0\), starting from
\((1,0)\). The three possible new values of \(Q\) are
\(Q,-2a,Q-b\), all at most one by induction.

If the word contains a \(3\), move one such letter to the end.
The new \(Q\) is \(r b\) on the preceding word of length \(p=n-1\).
It vanishes if \(p=0\). Otherwise \(k\ge2\) and \(r\le1\).
For arbitrary words of length \(p\) the recurrence gives
\[
  |a|\le2^p,\qquad 2|b|\le(p+1)2^p.
\]
Indeed, \(|\phi|\le2\) and \(|\psi|\le1\) except at \(1\), where
the new \(b\) is \(2a\). Hence \(r b\le(p+1)2^{p+1}/(k2^k)\le1\).
Multiplication of the product measure by \(1-Q\) preserves the
integral on \(\mathcal A_n\) and kills the target. The zero minorant
attains the resulting bound.

\clearpage
\textbf{Construction in order \(k+1\).}
Absorb the product of the masses into each entry of a tensor.
Integration becomes summation. The constrained factors now span
\((1,1,1,M)\) and \((4,1,-2,0)\). Write \(Z,U,V,T\) for the four
unit vectors. In one slot we have the two congruences modulo that span
\[
   Z-V\equiv (M/3)T,\qquad V-2Z\equiv U/2.
\]
They remain valid in products with arbitrary other slots, modulo
the corresponding space of admissible tensors.

Write \([F]_c\) if there is an entrywise nonnegative \(H\) of sum
at most \(c\) such that \(F-H\) is admissible. We may add such
statements and multiply by nonnegative scalars. Let \(W_S\) be the
unit tensor with \(V\) in the slots in \(S\) and \(Z\) elsewhere.
Thus \(W_\varnothing\) is the target. For distinct slots \(i,u\)
outside \(S\), write \(S+i=S\cup\{i\}\), and similarly for \(u\).
The congruences above give
\begin{align*}
 & [W_S-W_{S+i}]_{M/3},\\
 & [W_{S+i+u}-2W_{S+u}-2W_{S+i}+4W_S]_{1/4}.
\end{align*}
For the second line replace \(V-2Z\) by \(U/2\) in each of two slots.
The replacement in each slot separately has admissible difference.

For \(j=|S|\) define
\begin{align*}
 X_i(S)&=W_{S+i}-2W_S+2^{j+1}W_\varnothing,
   & c_j&=(5\cdot 2^j-1)/4,\\
 Y(S)&=W_S+(j-1)2^j W_\varnothing,
   & b_j&=((5j-2)2^j+2)/8 .
\end{align*}
Then \([X_i(S)]_{c_j}\) and \([Y(S)]_{b_j}\).
For the first assertion the initial tensor is the unit tensor
\(W_{\{i\}}\), and \(X_i(S+u)-2X_i(S)\) is the second expression
above. For the other, \(Y(\varnothing)=0\) and
\(Y(S+i)=X_i(S)+2Y(S)\). These recurrences give the stated bounds
since \(c_{j+1}=1/4+2c_j\) and \(b_{j+1}=c_j+2b_j\).

Take \(S\) to be all \(k\) slots other than \(i\). Adding the bounds
for \(W_S-W_{S+i},X_i(S),Y(S)\) gives
\[
  \big[(k+1)2^k W_\varnothing\big]_{M/3+(5k+8)2^k/8}.
\]
Division by \((k+1)2^k\) yields a nonnegative defect of mass at most
\((7k+8)/(8(k+1))\). Subtracting it from the target proves the claim.
\end{proof}

The proof uses labelled slots throughout. The result is formalized
as \path{G1169.Delay.delay} in \path{orders/DelayFinal.lean}.
The lower bound at order \(k+1\) need not be sharp. For \(k=2\)
it gives \(1/12\), while Theorem~\ref{thm:gap} gives the optimum \(1/8\).

\clearpage
\subsection{How many slots give half the integral on the 3441 types?}
\label{sec:window}
Return to the 115 labels of Table~\ref{y:weights}. At each type
write \(c_i\) for the row of label counts and take
\(\mathcal D=\{i\mapsto c_i v:v\in\mathbb R^{115}\}\).
Write \(\mu_i\) for the mass of type \(i\), with \(\mu_\pi=1\).
We allow each composite mass to vary independently in the corresponding
interval of \path{YCost2.lean} through \path{YCost8.lean}.
The target is \(P=\mathbf1_{\{\pi\}}\). Require the comparison
at every tuple, including tuples of mass zero.

\begin{mainresult}\label{thm:window}
For all these choices of masses, \(0.993768\le d<0.993774\).
Every minorant in \(\mathcal A_n\) has integral at most
\(1-0.993768^n\). In particular the binary integral is at most
\(0.012425162176\), independently of the number of products.
For \(n\ge2\) there is a minorant of integral at least
\[
  1-1.005\,(0.993774)^{n-2}.
\]
The least order at which a minorant has integral at least \(1/2\)
therefore belongs to \(\{111,112,113,114\}\).
\end{mainresult}

\begin{proof}
We first describe the construction, then give integer certificates
for all its bounds. For \(s=\pm1\), seek
\(H_s\ge0\) with \(sP^{\otimes n}-H_s\in\mathcal A_n\).
Suppose the respective integrals of these two functions are at most
\(b_+,b_-\). Take \(D\in\mathcal D\) and write
\(P-D=F-G\) using the positive and negative parts. At the next order
we may take
\[
  H'_s = F\otimes H_s+G\otimes H_{-s},\qquad
  b'_s = \mu(F)b_s+\mu(G)b_{-s}.
\]
Indeed, subtracting \(H'_s\) from \(sP^{\otimes(n+1)}\) gives
\(sD\otimes P^{\otimes n}\) and the two old differences multiplied
by \(F\) and \(G\). A common bound is multiplied by \(\|P-D\|_1\).
For a small initial bound it pays to treat the two signs separately.

Let the vectors \(v,a,b\) be as on page~\pageref{tab:rates}.
Use the three functions
\[
  D_i=c_i v/72,\qquad A_i=c_i a/5000,\qquad B_i=c_i b/624.
\]
Each is 1 at \(\pi\). We verify below that \(A\ge P\) and
\(\mu(A-P)\le1.070\). At order one use \(P\) and \(A-P\) for the
two residuals. At order two use \(P\otimes P\) for the positive sign.
For the negative sign apply the recursion with \(B\) in place of \(D\).
Its cost is at most
\[
 \sum_{i\ne\pi}\mu_i\big(1.070\,(-B_i)_++(B_i)_+\big)\le1.005.
\]
For every subsequent step use \(D\), with \(\|P-D\|_1<0.993774\).
This gives the construction. The general upper bound on the integral
follows from the lower certificate for \(d\) and
Theorem~\ref{thm:rate}. Direct powering gives
\(1-0.993768^{110}<0.497252\) and
\(1-1.005(0.993774)^{112}>0.500678\).
\end{proof}

\clearpage
\paragraph{Three checks by summation.}
Put \(Q=10^{30}\) and write \(\ell_i,u_i\) for the integer endpoints
of \(Q\mu_i\). All sums on this page run over the 3440 composite types.
Let \(p_i=c_i v\), \(r_i=c_i a\), \(t_i=c_i b\).
All \(r_i\) are nonnegative. The sums needed above are
\[
\begin{aligned}
 \sum u_i |p_i| &= 71551658144348447445239740000000,\\
 \sum u_i r_i &= 5349473701259397892824415030000000,\\
 \sum u_i\big(1000(t_i)_++1070(-t_i)_+\big)
  &= 626802113701260242252668530080000000 .
\end{aligned}
\]
Divide by \(72Q,5000Q,624000Q\), respectively.
The first sum gives the required upper bound on \(d\).

\paragraph{A short certificate for the lower bound.}
We give rational numbers \(z_i\) satisfying
\[
 |z_i|\le\ell_i,\qquad
 \sum z_i c_i=\lambda Q c_\pi,\qquad
 \lambda=\frac{35775648248421119047775483}{36000000000000000000000000}
         >0.993768 .
\]
Then \(\sum\mu_i|c_i w|\ge\lambda |c_\pi w|\) for every \(w\).
Adding \(|1-c_\pi w|\) gives the claimed lower bound on the distance.

Use the same numbering as in \eqref{y:prices}. Sort the composite
rows in increasing lexicographic order of
\((k,c_{i,1},\ldots,c_{i,115})\), starting with row~1.
Set \(z_i=0\) when \(\ell_i\le10^{19}\). This leaves 2538 active rows.
On these set \(z_i=\ell_i\operatorname{sgn} p_i\) whenever
\(p_i\ne0\), except at row~2016, where \(p_i=-188\).
For the 368 active rows with \(p_i=0\) read the following string
in order. The signs specify \(+\ell_i\) or \(-\ell_i\).
Each zero designates an unknown.
\begingroup\small
\begin{verbatim}
00000000 0000000- 0--00000 -00-0-0- 000000+0 ++00000+ 00++000+ 0+++00+0
+00000++ +00+-000 000000+0 +++0++++ 0000++0+ 0000++00 +0000000 +-+++-++
+----+-+ ++++---+ +0------ -------+ +-++--++ +--+-+-- ++------ ------+-
---+-+-+ ---++--- -++---0+ ++--++-- -++++-++ +-++--++ 0-0----+ -----++-
----+++- --+++-++ +--+++-+ -++++++- ----++-- +0++-+-- +---+-+- --++0+-0
0------- 00--++0+ 0-0+++-- --+0---0 -000++-- ---0----
\end{verbatim}
\endgroup

Together with row~2016 this gives 102 unknowns. Solve the 114
equations \(\sum_i z_i c_{i,j}=0\) for \(2\le j\le115\).
Rational elimination gives rank 102, zero residual and
\(1000|z_i|<999\ell_i\) for every solved entry. Summation gives
\(\sum_i z_i=\lambda Q\). The routine \path{rates/compact.py}
checks all these statements by elimination over the rationals,
including the ordering of the coefficients and signs when given
the manuscript sources.

\paragraph{Interpretation.}
The threshold \(1/2\) refers to the integral of the prime tensor,
which is one at every order. The binary problem already has positive
integral by Appendix~A. The interval for the first order attaining
half places no restriction on the exponent of the Goldbach
exceptional set outside this fixed comparison.

\clearpage
\noindent\textbf{Three vectors for Theorem~\ref{thm:window}.}\label{tab:rates}
The index \(j\) starts at one and follows the label order in
Table~\ref{y:weights}. The integer columns \(v,a,b\) have respective
divisors \(72,5000,624\).

\begin{center}
\begingroup
\fontsize{8.85}{10.5}\selectfont
\renewcommand{\arraystretch}{1.01}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{\qquad}rrrr@{}}
\toprule
\(j\) & \(v_j\) & \(a_j\) & \(b_j\) & \(j\) & \(v_j\) & \(a_j\) & \(b_j\) &
\(j\) & \(v_j\) & \(a_j\) & \(b_j\)\\
\midrule
1 & $72$ & $5000$ & $624$ & 40 & $-36$ & $-1557$ & $-4128$ & 79 & $-144$ & $-3064$ & $-416$ \\
2 & $-72$ & $-4198$ & $-624$ & 41 & $-72$ & $-1461$ & $-3168$ & 80 & $-198$ & $-3159$ & $-608$ \\
3 & $-72$ & $-3948$ & $-544$ & 42 & $0$ & $-1953$ & $-3540$ & 81 & $-144$ & $-3008$ & $-416$ \\
4 & $-72$ & $-3430$ & $-528$ & 43 & $-36$ & $-1857$ & $-2580$ & 82 & $-144$ & $-1255$ & $-384$ \\
5 & $-72$ & $-3320$ & $-624$ & 44 & $12$ & $-1813$ & $-1806$ & 83 & $0$ & $-2344$ & $-160$ \\
6 & $-72$ & $-1977$ & $-336$ & 45 & $-21$ & $-1035$ & $-919$ & 84 & $0$ & $-2193$ & $0$ \\
7 & $-6$ & $-1045$ & $-144$ & 46 & $-48$ & $0$ & $-2322$ & 85 & $0$ & $-1973$ & $0$ \\
8 & $-54$ & $-1045$ & $-144$ & 47 & $0$ & $0$ & $0$ & 86 & $0$ & $-220$ & $0$ \\
9 & $0$ & $-447$ & $24$ & 48 & $54$ & $3692$ & $-1290$ & 87 & $-48$ & $0$ & $0$ \\
10 & $120$ & $4722$ & $1040$ & 49 & $72$ & $611$ & $-1342$ & 88 & $0$ & $0$ & $0$ \\
\addlinespace[2.5pt]
11 & $0$ & $0$ & $0$ & 50 & $42$ & $-321$ & $-1470$ & 89 & $-342$ & $-3272$ & $-864$ \\
12 & $0$ & $-176$ & $0$ & 51 & $90$ & $-321$ & $-1470$ & 90 & $-198$ & $-2878$ & $-448$ \\
13 & $0$ & $0$ & $0$ & 52 & $0$ & $0$ & $0$ & 91 & $0$ & $-1843$ & $0$ \\
14 & $0$ & $305$ & $0$ & 53 & $87$ & $3933$ & $1567$ & 92 & $-48$ & $0$ & $0$ \\
15 & $0$ & $0$ & $-360$ & 54 & $60$ & $4748$ & $356$ & 93 & $0$ & $0$ & $0$ \\
16 & $-33$ & $0$ & $-312$ & 55 & $60$ & $1668$ & $336$ & 94 & $126$ & $933$ & $576$ \\
17 & $120$ & $4526$ & $520$ & 56 & $30$ & $735$ & $176$ & 95 & $96$ & $0$ & $384$ \\
18 & $87$ & $3490$ & $536$ & 57 & $54$ & $3933$ & $2422$ & 96 & $144$ & $0$ & $384$ \\
19 & $0$ & $3182$ & $832$ & 58 & $27$ & $4749$ & $1211$ & 97 & $162$ & $933$ & $768$ \\
20 & $96$ & $1839$ & $544$ & 59 & $27$ & $1668$ & $1223$ & 98 & $96$ & $0$ & $576$ \\
\addlinespace[2.5pt]
21 & $120$ & $4329$ & $0$ & 60 & $-3$ & $1167$ & $1031$ & 99 & $126$ & $535$ & $192$ \\
22 & $87$ & $3293$ & $16$ & 61 & $0$ & $5564$ & $0$ & 100 & $60$ & $0$ & $0$ \\
23 & $0$ & $2985$ & $312$ & 62 & $36$ & $2483$ & $12$ & 101 & $108$ & $1289$ & $288$ \\
24 & $0$ & $2258$ & $0$ & 63 & $72$ & $87$ & $24$ & 102 & $0$ & $482$ & $192$ \\
25 & $0$ & $0$ & $0$ & 64 & $-342$ & $-4655$ & $-1184$ & 103 & $108$ & $1039$ & $208$ \\
26 & $180$ & $97$ & $576$ & 65 & $-198$ & $-3880$ & $-768$ & 104 & $-36$ & $521$ & $-192$ \\
27 & $144$ & $195$ & $-3216$ & 66 & $-198$ & $-3660$ & $-768$ & 105 & $-36$ & $411$ & $-288$ \\
28 & $108$ & $291$ & $-2880$ & 67 & $-126$ & $-3419$ & $-576$ & 106 & $-36$ & $1013$ & $1590$ \\
29 & $72$ & $162$ & $-1920$ & 68 & $-54$ & $-2405$ & $-384$ & 107 & $36$ & $-96$ & $-960$ \\
30 & $64$ & $-96$ & $-960$ & 69 & $-234$ & $-1907$ & $-608$ & 108 & $-24$ & $-294$ & $-136$ \\
\addlinespace[2.5pt]
31 & $0$ & $0$ & $0$ & 70 & $-144$ & $-1756$ & $-512$ & 109 & $9$ & $-812$ & $-1007$ \\
32 & $96$ & $548$ & $-1234$ & 71 & $-54$ & $-1553$ & $-256$ & 110 & $36$ & $-1737$ & $300$ \\
33 & $63$ & $-400$ & $-379$ & 72 & $-234$ & $-2057$ & $-800$ & 111 & $-24$ & $-662$ & $-208$ \\
34 & $36$ & $-4428$ & $-5418$ & 73 & $-144$ & $-2110$ & $-640$ & 112 & $0$ & $-304$ & $0$ \\
35 & $0$ & $-4813$ & $-4458$ & 74 & $-54$ & $-2034$ & $-416$ & 113 & $-24$ & $-716$ & $232$ \\
36 & $24$ & $-3120$ & $-3612$ & 75 & $-60$ & $-621$ & $64$ & 114 & $9$ & $-198$ & $200$ \\
37 & $-12$ & $-3505$ & $-2652$ & 76 & $-60$ & $-1102$ & $-384$ & 115 & $96$ & $0$ & $0$ \\
38 & $-9$ & $-2593$ & $-2725$ & 77 & $-342$ & $-4279$ & $-1024$ &  & & &  \\
39 & $-45$ & $-2497$ & $-1765$ & 78 & $-198$ & $-3379$ & $-608$ &  & & &  \\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\paragraph{An independent integer check of the moments.}
The Lean proof uses a second certificate with a different charge
on the same rows. For \(N=216\cdot10^{20}\) it gives integers
\(z'_i\) with \(Q|z'_i|\le N\ell_i\) and
\(\sum_i z'_i c_i=T c_\pi\), where \(T/N=0.993768\).
To check 115 identities in a single calculation, put \(B=2^{96}\).
The kernel verifies
\[
  \sum_i z'_i \sum_{j=1}^{115} c_{i,j}B^{j-1}=T,\qquad
  T+\sum_i |z'_i|\sum_j c_{i,j}
    =451859377054281765907896 <B .
\]
Each coefficient of the difference has absolute value less than \(B\).
Its constant coefficient is a multiple of \(B\) and hence zero.
Divide by \(B\) and repeat. This works with signed digits.
The proof of this step is in \path{rates/RateArith.lean}.
The distance bounds, the binary obstruction and the order interval
are in \path{RateInterval.lean}, \path{RateCeiling.lean} and
\path{RateWindow.lean} in the same directory.

\section{Five products on a new set of types}\label{new:kernel}
Throughout Appendices~N--Q the parameters are
\[
 \begin{gathered}
 t=573/5000,\qquad \xi=10^{-8},\qquad a=t-\xi,\quad s=t-2\xi,\\
 h=(1+s)/2=0.55729999,\qquad y_0=h/2=0.278649995,\qquad l=1-h .
 \end{gathered}
\]
We have \(1/9<s<a<t<1/8\) and \(1+a-4y_0=\xi>0\).
For a large integer \(X\) put \(Z=\lceil(2X)^s\rceil\).
Use the squarefree integers \(1<m\le X\) with all prime factors
at least \(Z\). Call them eligible. A prime has type \(\pi\).
For \(m=p_1\cdots p_k\) with increasing primes and \(k\ge2\),
put \(x_i=\log(p_i)/\log m\). Since \(Z^9>X\), at most eight
prime factors can occur. The measure \(\mu\) has mass one at \(\pi\)
and is given elsewhere by
\[
 d\mu=\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k},
 \qquad s\le x_1\le\cdots\le x_k,\qquad \sum_i x_i=1,\quad 2\le k\le8 .
\]
This is the measure on the ordered simplices, with no further
factor \(1/k!\). Write \(P=\mathbf1_{\{\pi\}}\).
A proper rational affine wall can be ignored in integration.
An eligible integer of degree at least two cannot lie on such
a wall, since clearing denominators and using \(\sum_i x_i=1\)
would give a nontrivial multiplicative relation between distinct
primes. On the prime atom all tests are specified separately.

\subsection{Which information may be used?}
Choose a proper subset of the prime factors as marks. Write \(w\)
for the sum of their shares. Divide the complement into one or two
nonempty groups. A test sums the same function of the ordered
marked shares and the sums of the complementary groups over all
choices. The function cannot depend on the factors inside a group.
For two groups we use both orders with weight \(1/2\) for symmetric
functions. The functions we use are bounded and constant on finite
partitions by rational affine walls in the visible variables.
The following choices give the ordinary columns.
\begin{description}[style=unboxed,leftmargin=1em,labelwidth=0.6em,labelsep=0.4em]
 \item[One group, short range.] \(w<h\), including the constant
 column from the empty choice of marks.
 \item[Two groups.] \(w<y_0\). The data use one or two marks.
 \item[One group, long range.] \(w>h\) with two to four marks.
 A split into two nonempty parts with sums \(u,v\) must satisfy
 \(2u+v<1-2\xi\) and at least one of the two rows below.
\end{description}
\begin{align}
 4u+3v&<2+a-4\xi,\qquad 4u+6v<3+a-4\xi,
       \tag{N.1}\label{new:y}\\
 96u+202v&<96-13(1-a)-192\xi,\qquad
 192u+480v<185+64a-384\xi .
       \tag{N.2}\label{new:w}
\end{align}
The split only certifies admissibility. A marked subset is counted
once even if several splits work. In \eqref{new:y} we also have
\(4u+5v<3-\xi\) since \(v\ge s\) and \(a-s=\xi\).
A free column can read the entire type on any such finite
partition. In each product one column will be ordinary and the
other free.

\subsection{Reconstructing the table}
The numerical data are in \path{qubo/KS1146.json} of the
classical companion archive described in Appendix~Y.
The field \path{spec.method} is \texttt{s6}. The legacy field
\path{spec.moment} alone does not determine the tests.
Divide the integer endpoints \path{spec.bands} by
\(H=\texttt{spec.H}=570000000000\) to obtain the 32 bands.
Their indices start at zero. A suffix lists, in nondecreasing
order and separated by dots, the band indices of the marks.
Start each row with \texttt{1} of multiplicity one. On the prime
atom this is the whole row. For each nonempty proper subset of
marks in a composite type apply the following rules.
\begin{enumerate}
 \item For \(w<h\) increment \texttt{I} for one mark. With at
 least two marks use \texttt{I0} if \(w<l\) and \texttt{I1}
 otherwise. Attach the suffix in each case.
 \item For \(w>h\) increment \texttt{L} with its suffix if
 the label occurs in the 1545 names in \path{spec.slopes} and
 a split satisfies the long-range test.
 \item For either of the preceding rules, if there are at least
 three marks, append an at-sign and three dot-separated counts.
 Among proper subsets of the marks count pairs with sum below
 \(y_0\), pairs with sum above \(l\), and subsets of size at least
 three with sum above \(l\), respectively.
 \item Independently, for \(w<y_0\) enumerate unordered splits of
 the complement into two nonempty groups. Increment \texttt{V0x0},
 \texttt{V0x1} or \texttt{V0x2} with the suffix of the marks as
 the larger group sum lies in \((0,l),(l,h)\) or \((h,1)\).
 For sorting only, add \texttt{J0} for their sum and \texttt{F}
 for twice that sum, with the same suffix and omitting zeros.
\end{enumerate}
Merge cells of the same degree having identical rows. Sort first
by degree and then lexicographically by the sorted list of
(label, positive multiplicity) pairs including the auxiliary
labels. The numbers of rows from degrees one through eight are
\[
       1,\ 31,\ 516,\ 5006,\ 21376,\ 47156,\ 69945,\ 92 .
\]
With the auxiliary labels discarded the resulting multiplicity
matrix \(D\) has \(144\,123\) rows and \(2316\) columns.
The row numbers \(i\) start at zero. Each indicator of a row is
a permissible free function, since the decision list uses only
finitely many rational affine comparisons.

\subsection{The sign certificate}
Divide the arrays \texttt{ordinary}, \texttt{local} and
\texttt{skew} by \(T=10^{12}\). Multiplication of \texttt{ordinary}
on the left by \(D\) yields four functions, denoted by \(a_i\)
and the three components of \(v_i\). The subscript distinguishes
\(a_i\) from the fixed parameter \(a\). Let \(f_i\ge0\) denote
the three free values in row \(i\) of \texttt{local}. Write
\(c_1=1.53\). The entries satisfy
\[
 a_0=1,\qquad f_0=0,\qquad v_0=(1,1,1-c_1)^{\mathsf T},\qquad
 J=\texttt{skew}/T=
 \begin{pmatrix}0&-1&-1\\1&0&-c_1\\1&c_1&0\end{pmatrix}.
\]
Put \(B_\alpha=\max_i (f_i)_\alpha\), \(r_0=0\) and, for \(i>0\),
\[
 r_i=\max\left\{0,\ a_i-v_0^{\mathsf T} f_i,\
      \sum_{\alpha=1}^3 B_\alpha(Jf_i-v_i)_{\alpha,+}\right\}.
\]
All these corrections are multiples of \(T^{-3}\). Define
\begin{equation}
 L_{ij}=a_i P_j-v_i^{\mathsf T}f_j-r_j,\qquad
 K_{ij}=\tfrac12(L_{ij}+L_{ji}).
 \tag{N.3}\label{new:k}
\end{equation}
The fifth product uses the ordinary constant function.
We have \(K_{00}=1\), and \(2K_{0i}=a_i-v_0^{\mathsf T}f_i-r_i\le0\)
for \(i>0\). For \(i,j>0\), skew symmetry gives
\[
 2K_{ij}=(Jf_i-v_i)^{\mathsf T}f_j-r_i
        +(Jf_j-v_j)^{\mathsf T}f_i-r_j\le0
\]
since \(0\le f_i\le B\) componentwise. Consequently \(K\le P\otimes P\).
The sign also holds for every pair of eligible integers, including
the case of a repeated type. No optimization hypothesis is needed.

\subsection{An example separating this kernel from the earlier tests}
We make a limited comparison about \emph{this} kernel. It does
not preclude a different successful kernel in an earlier range.
Keep the same domain and measure, and enlarge the earlier tests
as follows. Allow any bounded measurable function of the visible
variables with one group up to \(w=9/16\) or two groups up to
\(w=9/32\), including empty marks. For longer one-group terms
allow all splits with \(2u+v\le1\) and either
\[
 \begin{array}{ll}
 \mathrm Y^+:& 4u+3v\le17/8,\quad 4u+6v\le25/8,\\
 \mathrm B^+:& 2u+5v\le2,\quad
      2u+5v\le31/16\ \text{if }v\le1/4 .
 \end{array}
\]
The marks may be sorted. This comparison covers the tests of
Appendix~A on this domain. It even contains the extra region
\eqref{w:four} for \(1/9<a<1/8\). Indeed the last inequality
there gives \(2u+5v<(121+32a)/64<2\), and when \(v\le1/4\)
the other one gives
\(2u+5v<(192-23\cdot7/8+50/4)/96<31/16\).

\begin{prop}\label{new:separate}
The kernel \eqref{new:k} is outside the \(L^1(\mu\otimes\mu)\)
closure of finite sums of products with a test from the comparison
class in at least one slot of each product and a bounded measurable
function in the other.
\end{prop}
\begin{proof}
Put \(z=(0.1763,0.1887,0.2420,0.3930)\). For a partition
\(\mathcal Q\) of the four positions write \(z_{\mathcal Q}\)
for the sorted list of block sums, taking the one-block case to
be the prime atom. Define
\[
 \mathcal A_z(G)=\sum_{\mathcal Q}(-1)^{|\mathcal Q|-1}
      \prod_{B\in\mathcal Q}(|B|-1)!\,G(z_{\mathcal Q}) .
\]
This is a pointwise calculation until we average it below.
In particular \(\mathcal A_z(P)=6\).

For a test from the comparison class, fix its marked blocks and
the original positions used by each complementary group. Its
value is unchanged by refining a partition within any group.
For a group of \(j\) original positions the sum over its internal
partitions has a factor
\[
 \sum_{\mathcal B\ {\rm partition\ of}\ [j]}
             (-1)^{|\mathcal B|}\prod_{B\in\mathcal B}(|B|-1)!
     =(-1)^j\sum_{\sigma\in S_j}\operatorname{sgn}(\sigma).
\]
Indeed each block admits \((|B|-1)!\) cycles. This vanishes for
\(j\ge2\). Thus every surviving complementary group consists of
one original position.

Two such groups leave \(w\ge0.365>9/32\). A single one gives
\(w\ge0.607>9/16\). Unless the last position is left over,
\(w\ge0.758\). Adding twice the common inequality to the second
test in \(\mathrm Y^+\) gives \(8w\le41/8\). Adding three times
the common inequality to the first test in \(\mathrm B^+\)
gives \(8w\le5\). Both exclude \(w\ge0.758\). For \(w=0.607\)
we need \(v\ge0.214\). As a subset sum of the first three
positions, \(v\) must equal \(0.242\) or be at least \(0.365\).
In the first case \(4u+3v=2.186>17/8\) and
\(2u+5v=1.940>31/16\). In the second,
\(4u+6v\ge3.158>25/8\) and \(2u+5v\ge2.309>2\).
This proves \(\mathcal A_z(G)=0\) for each comparison test, also
in a neighbourhood of \(z\).

For the 15 partitions, the row numbers of Appendix~N are as follows.
\begin{center}
\begin{tabular}{@{}rl@{\qquad}rl@{}}
\toprule
Weight & Rows & Weight & Rows\\
\midrule
 \(6\) & 0                  & \(-2\) & 5, 20, 27, 28\\
 \(1\) & 176, 177, 199, 377, 393, 415 & \(-1\) & 17, 22, 23, 3648\\
\bottomrule
\end{tabular}
\end{center}
The resulting combination of ordinary labels is
\texttt{L.12.23} minus \texttt{L.5.6.12@0.0.0}.
These distinguish merging the first two positions from keeping
them separate. Write \(a_\bullet,v,f\) for the corresponding
functions on the type space. The integer calculation in
\path{joint26/witness.py} gives
\[
\begin{aligned}
 T\mathcal A_z(a_\bullet)&=33146994543,\\
 T\mathcal A_z(v)&=(5116139988295,\,33146993866,\,-3936369278037),\\
 T\mathcal A_z(f)&=(-6753539325689,\,883859967262,\,0).
\end{aligned}
\]
Using \(\mathcal A_z(1)=0\), we obtain
\[
 (\mathcal A_z\otimes\mathcal A_z)K=
 6\mathcal A_z(a_\bullet)-\mathcal A_z(v)^{\mathsf T}\mathcal A_z(f)
  =34.721637273025106177995363.
\]

All relevant label decisions are locally constant here, by the
strict comparisons in the same calculation. Average the functional
over a small three-dimensional ball in the simplex around \(z\).
For a partition with \(j\) blocks the map to the unsorted block sums
has rank \(j-1\) on the section of total mass one. Its pushforward
has bounded density by integration over bounded fibres, and sorting
only adds finitely many such densities. The one-block case is
covered by the atom. The averaged functional is consequently bounded
on \(L^1(\mu)\). Its tensor square has the displayed nonzero value
on \(K\), by local constancy in both variables, and annihilates
all the indicated products and their \(L^1\) limits.
\end{proof}

\section{Positive mean for the new kernel}\label{new:integration}

Write \(\mu_i\) for the mass of row \(i\), with \(\mu_0=1\).
The sign in \eqref{new:k} makes upper bounds on these masses
sufficient. If \(b_0=1\) and \(b_i\ge\mu_i\) for all \(i>0\),
write \(b(g)=\sum_i b_i g_i\). Then
\begin{equation}
 \kappa=\iint K\,d\mu\,d\mu\ \ge\
 \sum_{i,j}b_i b_j K_{ij}
 = b(a_\bullet)-b(v)^{\mathsf T}b(f)-b(1)b(r).
 \tag{O.1}\label{new:mean}
\end{equation}
It is important to use the same vector \(b\) throughout the
right-hand side. Individual terms there can have either sign.

\begin{lem}\label{new:positive}
The kernel of Appendix~N has \(\kappa\ge0.001040287383851>\kappa_0\).
\end{lem}
\begin{proof}
We give the finite procedure, the bounds on the integration error,
and the results of its execution. The files are identified in
Appendix~Y. The single calculation called G with full quadrature
below suffices. We also give the shorter calculation used for the
conditional Lean result and a separate check H.

\par\medskip\noindent\textbf{Subdivision.}
Begin in degree \(k\) with the ordered section in Appendix~N.
Intersect with the bands of the individual coordinates. Within
the resulting boxes split wherever the comparisons in the rules
of Appendix~N have yet to be decided. These include the subset
sums in the suffixes and the possible splits in \eqref{new:y}
and \eqref{new:w}. A branch of a Boolean condition can be
discarded once its value is forced. A comparison is constant in
the relative interior if all vertices satisfy the corresponding
weak inequality and at least one satisfies it strictly.
To cut by a wall, retain the vertices on the required side and
add the intersections of the wall with the crossing edges.
A new vertex must occur on an old edge, by counting independent
active equalities. Work on both sides and discard lower-dimensional
pieces. Record at a leaf the row of its relative interior.
Cutting and coning from a chosen vertex to the triangulations
of the facets missing it preserve coverage and disjoint interiors.
The projections deleting the last coordinate give total volume
\[
             \frac{(1-ks)^{k-1}}{k!(k-1)!}
\]
by translation and symmetry. The programs check this identity
in each degree, using rational arithmetic.

\par\medskip\noindent\textbf{Quadrature in G.}
In each \((k-1)\)-simplex use normalized volume and barycentric
coordinates \(\lambda_1,\ldots,\lambda_k\). For \(1\le j\le5\)
the rule has the following layers, indexed by \(0\le i\le j\).
For \(m=k+2(j-i)\) and each nonnegative integer vector
\(|\beta|=j-i\) take the node and weight
\[
  \lambda_\nu=\frac{1+2\beta_\nu}{m},\qquad
  w=\frac{(-1)^i(k-1)!\,m^{2j+1}}{4^j\,i!\,(k+2j-i)!}.
\]
The rule is checked directly on representatives under permutation
of all monomials of degree \(2j+1\), using
\[
 \mathbb E(\lambda^\alpha)=
 \frac{(k-1)!\prod_\nu\alpha_\nu!}{(k-1+|\alpha|)!}.
\]
The lower degrees follow by homogenizing with \(\sum\lambda_\nu=1\).

Write \([l_i,u_i]\) for the range of \(x_i\) on this simplex,
\(m_i=(l_i+u_i)/2\), \(z_i=x_i/m_i-1\).
Round \((u_i-l_i)/(u_i+l_i)\) up to a multiple \(p_i\)
of \(2^{-40}\). Set \(U=\sum|w|\) over all nodes,
\(r=2j+2\), \(q=(r+k)\max_i p_i/(r+1)\), and
\(h_d(p)=\sum_{|\alpha|=d}p^\alpha\).
Use only rules with \(q<1\). Before truncating the node values,
the error for the normalized integral of \(g(x)=1/\prod_i x_i\)
is at most
\begin{equation}
 \left(\frac{k-1}{k-1+r}+U\left(1-\frac2{k+2j}\right)^r\right)
 \frac{h_r(p)}{(1-q)\prod_i m_i}.
 \tag{O.2}\label{new:quad}
\end{equation}

Indeed, if \(p_i>0\) the vertices \(A,B\) attaining the endpoints
give \(|z_i|/p_i\le1-2\min(\lambda_A,\lambda_B)\). The \(r\)-th
moment of the right-hand side is \((k-1)/(k-1+r)\), since the
fraction of volume with both coordinates at least \(t/2\) is
\((1-t)^{k-1}\) for \(0\le t\le1\). At every node all coordinates
are at least \(1/(k+2j)\). Apply H\"older's inequality to the
mixed monomials in the expansion of \(\prod_i(1+z_i)^{-1}\).
For degrees \(d\ge r\) the two moment bounds at degree \(r\)
still hold and
\[
 (d+1)h_{d+1}(p)\le(d+k)\max_i p_i\,h_d(p).
\]
This follows by removing one coordinate unit and counting with
multiplicity. Summing the geometric majorant proves \eqref{new:quad}.
Truncating each \(g\) at a node to a multiple of \(10^{-30}\)
adds at most \(10^{-30}U\) to the error. Multiply by projected
volume and round outwards. The implementation in
\path{sum26/check/quadrature.py} does this using integers.

\par\medskip\noindent\textbf{Fast calculation for the last two degrees.}
For a simplex \(\Delta\) with vertices \(z_1,\ldots,z_k\),
\[
 k^k\le |\Delta|^{-1}\int_\Delta g(x)\,dx
   \le k^{-1}\sum_{i=1}^k g(z_i).
\]
The lower bound is AM--GM. The upper one follows by convexity
of \(\log g\), hence of \(g\), and the barycentric first moments.
In degrees seven and eight the following version of G uses these
inequalities. Multiply the first \(r=k-1\) coordinates of all
vertices in a cell by a common denominator \(D_0\).
For a face \(F\) of dimension \(j\), write the exterior product
of the edge vectors of a simplex \(\sigma\) in its triangulation
as \(\pm c_\sigma w_F\). Here \(w_F\) is the common primitive
integer vector in the line of \(\bigwedge^j\mathbb Z^r\) determined
by the direction of \(F\), with first nonzero coordinate positive.
Use \(c_\sigma=w_F=1\) for a point. Put \(p(z)=\lceil10^{30}g(z)\rceil\)
in the original coordinates and sum
\[
 C_F=\sum_\sigma c_\sigma,\qquad
 P_F=\sum_\sigma c_\sigma\sum_{z\in{\rm Vert}(\sigma)}p(z).
\]
When coning to vertex \(v\), a facet \(G\) missing \(v\) has
\(w_G\wedge(v-z_0)=\pm d_Gw_F\) in integer coordinates, for
any vertex \(z_0\) of \(G\). Changing \(z_0\) adds a vector
in the direction of \(G\) and leaves this expression unchanged.
The gcd of its coordinates is \(d_G\). Thus
\[
 C_F=\sum_G d_G C_G,\qquad
 P_F=\sum_G d_G(P_G+p(v)C_G).
\]
At the top the volume is \(C_F/(r!D_0^r)\), and a mass upper
bound is \(P_F/(10^{30}k\,r!D_0^r)\). This yields the set of
caps stored in the Lean data.

\par\medskip\noindent\textbf{Check H.}
The second subdivision uses intersections of boxes with the
sum hyperplane and its own cuts. In degrees two through six
it uses the fourth-order calculation of Appendix~H with
denominator \(10^{24}\). In the last two degrees it uses the
same convexity bound with a different volume recurrence.
In a nonsingular coordinate projection of a \(j\)-face, sum
the absolute determinants \(V\) of the scaled simplices and
their products \(U\) with the sum of the vertex values
\(p(z)=\lceil10^{24}g(z)\rceil\). For a point use \(1,p(z)\).
For a facet \(a\cdot x=b\) missing the cone vertex \(v\), drop
coordinate \(i\) with \(a_i\ne0\) in the facet projection.
Writing \(V',U'\) for the child sums, add to \(V,U\) respectively
\[
 \frac{|a\cdot v-b|}{|a_i|}\,V',\qquad
 \frac{|a\cdot v-b|}{|a_i|}\,(U'+p(v)V').
\]
This follows by replacing column \(i\) of the edge determinant by
the linear combination with coefficients \(a\). Divide out the
scale and \(r!\), and also \(k\,10^{24}\) for the upper bound.
H recomputes the positive-part maximum for \(r_i\) by evaluating
the linear form at the eight corners of the box \(0\le f\le B\).
It then uses \eqref{new:k} directly, with denominator \(2T^3\),
on all \(10\,385\,791\,626\) pairs \(i\le j\), doubling the
off-diagonal contributions. The largest value outside the pair
of prime atoms is zero.

\par\medskip\noindent\textbf{Results.}
The three reconstructions give identical lists of signatures.
Each calculation uses its own upper bounds in \eqref{new:mean}.
The results below are rounded down.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Run & Integration method & Lower bound for \(\kappa\)\\
\midrule
G & Exterior products in degrees 7 and 8 & \(0.001040287383851\)\\
G, full & Quadrature in every degree & \(0.001040651319219\)\\
H & Second subdivision and direct pair sums & \(0.001040335160418\)\\
\bottomrule
\end{tabular}
\end{center}
In particular the least of the three proves the lemma.
\end{proof}

\section{Transfer and proof of Theorem~\ref{thm:new}}\label{new:transfer}

\subsection{The average to be estimated}
Fix \(0<b<1/2\) and \(0<\lambda<\min(b,1/4)\). Take
\[
 I=(bX,X/2],\qquad J=(X/2,X],\qquad
 A\subset [X,(1+\lambda)X]\cap2\mathbb Z,\qquad m=|A|\ge X^t .
\]
Use the parameters of Appendix~N, \(L=1+\log(2X)\), \(\ell=\log X\)
and \(p=\mathbf1_A/m\). For \(R_0=\lfloor X^{1/30}\rfloor\) put
\[
 c_q(n)=\sum_{\substack{d\bmod q\\(d,q)=1}}e(dn/q),\qquad
 g(n)=\sum_{q\le R_0}\frac{\mu_{\rm M}(q)}{\varphi(q)}c_q(n),\qquad
 S_{R_0}(n)=\sum_{q\le R_0}\frac{\mu_{\rm M}(q)^2}{\varphi(q)^2}c_q(n),
\]
where \(\mu_{\rm M}\) is the M\"obius function.
Write \(\overline S\) for the mean of \(S_{R_0}\) on \(A\).
Appendices~C and K give \(S_{R_0}(n)\ge1\) for large \(X\) and
\(S_{R_0}(n)=S_*(n)+o(1)\) uniformly on these even integers.
In particular, if \(1+b_p(n)\) is a factor of the product
in Section~2, the absolute tail is at most
\[
 R_0^{-1/2}\prod_{p\le n}\bigl(1+\sqrt p\,|b_p(n)|\bigr)
 \ll R_0^{-1/2}4^{\omega(n)}=o(1)
\]
by convergence of \(\sum_p\sqrt p/(p-1)^2\) for the factors
with \(p\nmid n\).

\begin{lem}\label{new:transferlem}
Place an ordinary column \(D\) of Appendix~N and a free column
\(C\) in the two slots \(I,J\) in either order. Define \(W,V\)
to equal \(\ell D,\ell C\) respectively on the eligible integers
in their slots, zero elsewhere. Uniformly in \(A\),
\begin{equation}
 \frac1m\sum_{n\in A}(W*V)(n)
   =X\overline S\bigl((1/2-b)\,\mu(D)\mu(C)+o(1)\bigr).
 \tag{P.1}\label{new:average}
\end{equation}
\end{lem}

\begin{proof}
\textbf{The free column.}
Appendix~C uses the zero theorem of Section~1 for all Dirichlet
characters, including imprimitive characters and modulus one.
Specifically we use statements 4 and 3 of the
\href{https://math.mit.edu/~drew/grh/}{MIT verification record},
including nonvanishing on \(\Re z=1\) away from the pole.
The prime-sum estimate (P) in Appendix~C is uniform in the twist.
The scores are fixed step functions on finite rational
arrangements and \(1/9<s<1/8\), as required.

Here are the changes in the window estimates of Appendix~C.
Use \(bX\) in place of the lower slot endpoint \(X/4\).
The density and its variation estimates apply down to \(bX/2\),
with constants depending on \(b\). In the argument for additive
windows take \(h'\le bX/16\) and starting scales
\(bX/2\le Y_0\le 2X\). Then \(2h'/Y_0\le4h'/(bX)\),
so the upper integration limit may use \(c_0=4/b\).
Split longer windows of length at most \(X\) into at most
\(32/b+1\) pieces for large \(X\). Those meeting the output
slot start above \(bX/2\), and Cauchy--Schwarz introduces only
a constant. The remaining Fourier estimates are unchanged.

Denote the real density for \(C\), integrated over the unit
cells as in Appendix~C, by \(\varrho\). On its slot
\(\varrho=\mu(C)+O_b(1/\ell)\). Now \(n-I\subseteq J\)
apart from endpoints. In either orientation the intersection
has length \((1/2-b)X\). Consequently \eqref{appP:B} becomes
\[
 (W*(\varrho g))(n)
 = S_{R_0}(n)\bigl((1/2-b)X\mu(D)\mu(C)+O_b(X/\ell)\bigr)+o(X).
\]
The error outside \(S_{R_0}\) is small since \(s/2>1/30\).

\par\medskip\noindent\textbf{Reduction on the circle.}
Set \(\eta=L^{-5},\ \Sset=\{|\widehat p|\ge\eta\}\),
\(F=\widehat{V-\varrho g}\), \(G=\widehat W\).
By Parseval, \(\int(|F|^2+|G|^2)\ll XL^2\).
It suffices as in \eqref{appB:mix} to prove
\begin{equation}
 \int_{\Sset}\min(|F|^2,|G|^2)=o(XL^{-5}).
 \tag{P.2}\label{new:small}
\end{equation}
Indeed, use Cauchy--Schwarz on \(\Sset\) with the smaller and
larger moduli, and \(|\widehat p|<\eta\) off \(\Sset\). This
gives \(\int|FG\widehat p|=o(X)\), so Fourier inversion yields
\eqref{new:average}.

Choose measurably \(\alpha=l/q+\beta\) with \((l,q)=1\),
\(q\le\sqrt X,\ q|\beta|\le X^{-1/2}\). Write \(B=q(1+X|\beta|)\).
On \(B<X^{1/60}\) Appendix~C.6 saves a power in the integral of
\(|F|^2\). On the remaining set \(\Sset'\) use \eqref{appS:geom}
with threshold \(X^{1/60}\), obtaining
\[
 |\Sset'|\le \eta^{-2}/m,\qquad
 \int_{\Sset'}(X/B)^2
 \ll\eta^{-2}X^{1+o(1)}(m^{-1}+X^{-1/60}).
\]
Remove also the set where \(|F|\) is at most twice the common
error bound \(X^{o(1)}X/B\) in \eqref{appP:E}. Its contribution
to \eqref{new:small} saves a power. On the retained set
\(\mathcal U\), for all \(1\le d\le X\) simultaneously, we have
\[
 |F|\le2|F_d|,\qquad F_d=\widehat{V-\varrho u_d},\quad
 u_d(n)=\frac{d}{\varphi(d)}\ind_{(d,n)=1}.
\]
By \eqref{appP:D}, for \(d/X\le w\le1/2\),
\[
 \int_{\|d\alpha\|\le w}|F_d|^2\ll XL^{C_0}(w+X^{-s}).
\]

\par\medskip\noindent\textbf{Expansion of the ordinary column.}
Apply the procedure of Appendix~B.3 to one column. Fix the
order of the marked primes by inequalities in logarithms, so each
marked subset occurs once. For two complementary groups use both
orders with coefficient \(1/2\). Dropping squarefreeness affects
\(O(X/Z)\) integers by summing \(X/q^2\) over \(q\ge Z\).
The multiplicity is \(X^{o(1)}\), so the squared norm of the
error is \(O(X^{1-s+o(1)})\).

Let \(\Phi_z(u)=\ind_{P^-(u)\ge z}\), with \(P^-(1)=\infty\),
and \(z=L^{D_0}\). Isolating the least prime factor gives
\[
  \Phi_Z(u)=\Phi_z(u)-\sum_{\substack{p'\mid u,\ p'\ {\rm prime}\\z\le p'<Z}}
   \Phi_{p'}(u/p').
\]
With two groups telescope the difference of products so each
error term has one distinguished prime \(p'\). Expand the product
of the \(\Phi_z\)'s by M\"obius inversion. The divisor \(q_i\)
in each complement may be restricted to \(q_i\le X^{r_0}\).
For fixed \(r_0>0\) the Rankin argument of Appendix~B gives
squared error \(O_B(XL^{-B})\) for any fixed \(B>0\), since
\[
 X^{-r_0/\log z}\prod_{p'<z}(1+O(1)(p')^{-1+1/\log z})
\]
beats any fixed power of \(L^{-1}\). Keep the restriction \(u\ge Z\)
on each original complementary variable throughout.

In the short one-group range, including the constant column, the
multiplier after adjoining \(q_1\) has size \(O(X^{h+r_0})\).
For a fixed multiplier factorization the remaining variable is
restricted to a bounded union of intervals. The geometric sum
of Appendix~E.3 and the measure estimates above therefore give
a contribution to the squared norm bounded by
\[
 \ll\eta^{-2}X^{o(1)}
       (X^{1+s+2r_0-t}+X^{1-t}+X^{1-1/60}).
\]
Here \(2r_0<a-s\) suffices.

\par\medskip\noindent\textbf{Rectangles and the choice of a split.}
For two complements and for long marks, divide the variables
into intervals of natural logarithmic length \(X^{-\gamma}\).
Retain primality of the marks and the conditions \(q_i\mid u_i\).
For a proper wall, fix all but a variable of nonzero coefficient
at scale \(U\). The discarded strip has \(O(1+UX^{-\gamma})\)
possible values of that variable. Before division by the \(q_i\)
we have \(U\ge Z/2\). Discard the strips independently of those
divisors and use the divisor bound for multiplicities. This costs
\(O(X^{1-\gamma+o(1)})\) in squared norm for \(0<\gamma<s\).
On each retained rectangle the lower scales have product
\(\asymp_b X\), and we can fix one admissible split.

With two complements, join \(q_1q_2\) to the marks. The lower
scale \(Y\) satisfies \(Y\le X^{y_0+2r_0}\). Take
\[
 y=y_0+(1+a-4y_0)/8,\qquad 2r_0<y-y_0.
\]
Then \(1+a-4y=\xi/2>0\). There are at most two marked primes,
so for fixed divisors the coefficients are bounded. Apply
\eqref{new:complement} of Appendix~Q with \(\rho=1/60\).

With long marks, join \(q_1\) to the first group. All prime
factors in the second are at least \(Z\). Exponents of the
two lower scales differ from the shares by
\(O_b(1/\log X)+O(r_0)\), which we may take to be at most
\(\xi/16\) in each coordinate. The margins in Appendix~N
place the exponents in compact subsets of the required regions.
In fact the margin for \(2u+v<1\) remains at least \(\xi\).
Those for the two inequalities of \eqref{new:y} remain at least
\(2\xi\) before the additional check \(4u+5v<3\), which follows
by subtracting \(v\ge s-\xi/16\). Those for \eqref{new:w}
remain at least \(96\xi,192\xi\), respectively.
The fixed M\"obius signs and label coefficients can be extracted.
The remaining coefficients are nonnegative and at most
\(4!\le625\), by counting orderings.

For \eqref{new:y} apply \eqref{appL:main} of Appendix~F.
The lower endpoint \(DA_0\) is at most \(X\) for a nonempty
rectangle, and the ratio of upper to lower endpoints is
\(1+O(X^{-\gamma})\). The final exponents in that proof, with
\(w=u+v\), are
\[
  4w-v-2-a,\qquad 4w-2v-2,\qquad 4w+2v-3-a,\qquad 4w+v-3.
\]
All are negative by \eqref{appL:eq1}. The height condition with
\(\rho=1/120\) holds on \(\Sset'\) by Appendix~F.1.

\par\medskip\noindent\textbf{Sharp endpoints in the sixth-moment range.}
For \eqref{new:w} apply Theorem~\ref{thm:shifts}, that is,
\eqref{newR:main} with region \eqref{w:six}. Take
\(c_*=s\ge a-10^{-4}\) and sufficiently small \(\rho<1/60\).
After removing \(q_1\) from the complement its integer variable
\(j\) is in an interval at scale \(D_1\), where \(UVD_1\asymp_b X\)
and \(U,V\) are the two marked scales.

For \(0<2\zeta<\omega\) smooth the intervals in \(j/D_1\) and
\(rdj/X\) at width \(X^{-\zeta}\), writing \(r,d\) for the two
outer variables. The product endpoints affect \(O(1+X^{1-\zeta})\)
integers. The \(j\)-endpoints affect \(O(UV(1+D_1X^{-\zeta}))\)
triples. Parseval bounds the squared error by
\(X^{o(1)}O(X^{1-\zeta}+UV)\), saving a power because \(u+v<1\)
with a margin. In logarithmic coordinates the smoothed \(j\)-weight
has bounded \(L^1\) norm and variation. Its Fourier transform
has \(L^1\) norm \(O(\log X)\) and negligible tail beyond
\(|\theta|\le X^{2\zeta}\), by repeated integration by parts.
Write
\[
 (j/D_1)^{i\theta}=(rdj/X)^{i\theta}(X/D_1)^{i\theta}
                         r^{-i\theta}d^{-i\theta}.
\]
Outer coefficient moduli are unchanged and the product weight
now has \(k\)-th derivatives \(O_k(X^{2k\zeta})\).
Minkowski and \eqref{newR:main} give the required saving.

First fix the compact subsets, the smoothing loss and a common
positive lower bound \(\delta_0\) for the savings in squared
norm on the retained rectangles. Then choose \(r_0,\gamma>0\)
so small that the margins hold and
\[
  2r_0<\min(a-s,y-y_0),\qquad \gamma<s,\qquad
  4r_0+12\gamma<\delta_0 .
\]
There are at most \(X^{2r_0+6\gamma+o(1)}\) rectangles with
divisors, using at most six variables. Even after the triangle
inequality for the second norm a power saving remains.

\par\medskip\noindent\textbf{The distinguished prime.}
At fixed remaining variables the conditions on \(p'\) cut out a
bounded union of intervals, including \(p'\le P^-(u/p')\).
On \(N\le p'<2N\) use the finite Fourier expansion modulo \(2N+1\)
with total coefficient cost \(O(L)\). As in Appendix~B.5 we
obtain bilinear sums at scales \(MN\le X,\ z/2<N<Z\), with
norms \(\le\sqrt M L^{C_0}\) in \(\ell^2\) and \(\le L^{C_0}\)
in \(\ell^\infty\), respectively. Choose \(C_0\) before \(D_0\),
including the number of blocks and the Fourier costs. Use (2a)
of Appendix~B with threshold \(\nu=\eta^2 L^{-(20C_0+20)}\).
The zero mode is
\[
 N\,|\mathbb P\cap[N,2N)\cap[z,Z)|/m \le NZ/m
       \ll N X^{s-t}=o(\nu N).
\]
For a nonzero difference \(h'\), only \(p'\mid h'\) remain.
Write \(d=|h'|/p'\le X/N\) and \(D_N(x)=\sum_{N\le j<2N}e(jx)\).
Starting at width \(1/N\ge d/X\) and doubling, \eqref{appP:D}
gives
\[
 \int_{\mathcal U}|F|^2|D_N(d\alpha)|\,d\alpha
 \ll XL^{C_0}(\log(2N)+Nd/X+NX^{-s}).
\]
Each difference has \(O(L)\) prime divisors and the weights
\(\sum_x p(x)p(x+h')\) sum to one over differences.
Take \(D_0=40C_0+60\). Summing (3) of Appendix~B and dividing
by \(\nu N\) gives the bound on the integral of \(|F|^2\) over
the union of the high-row sets
\[
 \ll XL^{2C_0+2}\nu^{-1}(2L^{-D_0}+X^{-s})=o(XL^{-5}).
\]
Off that union (2a) of the same appendix gives total second
norm at most \(2\sqrt X\,L^{-6C_0-10}\) for these terms.
This proves \eqref{new:small} and \eqref{new:average}.
\end{proof}

\subsection{The exceptional set}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:new}]
Choose \(b>\rho\) sufficiently close to \(\rho\), and then
\(\lambda>0\) sufficiently small, that
\[
 b<1/2,\qquad \lambda<\min(b,1/4),\qquad
 b>\rho(1+\lambda),\qquad 2(1/2-b)\kappa_0>c(1+\lambda).
\]
For \(x\in I,\ y\in J,\ x+y=n\in A\) we have
\(\min(x,y)>\rho n\). Write \(U(n)\) for the sum of \(K\)
over such pairs with both integers eligible. Since \(I,J\)
are disjoint, the primes counted are distinct, and reversing
their order gives a second representation. Thus by Appendix~N
\(2U(n)\le R^\ne_\rho(n)\). Sum \eqref{new:average} over the
fixed expansion \eqref{new:k} to obtain
\[
  \ell^2\,\frac1m\sum_{n\in A} U(n)
    =X\overline S\bigl((1/2-b)\kappa+o(1)\bigr).
\]
If all \(n\in A\) violate the representation lower bound,
the left side is at most \(c(1+\lambda)X(\overline S+o(1))/2\),
since \(\log n\ge\ell\). This contradicts the choice of parameters,
Lemma~\ref{new:positive} and \(\overline S\ge1\). There are
therefore fewer than \(X^t\) violations in each such block.

For integer \(Y\) put \(X=1+\lfloor Y/(1+\lambda)\rfloor\).
The block covers every integer from \(X\) to \(Y\).
Iterate with \(X-1\) in place of \(Y\), down to a fixed threshold,
and sum a geometric series with ratio \((1+\lambda)^{-t}\).
For real \(Y\) take the integer part. Every exception is counted
by the displayed set in Theorem~\ref{thm:new}.
\end{proof}

\section{Two complements with variable exponents}\label{new:two}
Here we give the version of Appendix~E needed in Appendix~P.
We use smooth Poisson summation in both variables and the fourth
moment \eqref{y:fourth} of Appendix~D. All notation is local to
this appendix.

\subsection{Statement}
Let \(1/9<a<1/8,\ 0<y<(1+a)/4,\ 0<\rho<1/10\).
Let \(A\subset [X,2X]\cap\mathbb Z\), \(m=|A|\ge X^a\)
and \(0<\eta\le1\). Choose measurably a reduced approximation
\[
 \alpha=l/q+\beta,\qquad q\le\sqrt X,\quad
 q|\beta|\le X^{-1/2},\qquad B=q(1+X|\beta|).
\]
Write \(\mathcal E\) for the set where \(B\ge X^\rho\) and
\(|\widehat A|\ge\eta m\). Fix \(0<b_0<1\). Take
\(YD_1D_2\asymp X,\ 1\le Y\le X^y,\ D_i\ge1\) and intervals
\(I_0,I_1,I_2,I\) contained respectively in \([Y,2Y]\),
\([D_1,2D_1]\), \([D_2,2D_2]\) and \([b_0X,2X]\).
For \(|c_n|\le1\) define
\[
 T_0(\alpha)=\sum_{\substack{n\in I_0,\ v\in I_1,\ w\in I_2\\nvw\in I}}
                     c_n e(nvw\alpha).
\]
Uniformly for fixed exponents and fixed constants in the scale
conditions, there exists \(\delta>0\) such that
\begin{equation}
 \int_{\mathcal E}|T_0|^2\,d\alpha\ll\eta^{-2} X^{1-\delta}.
 \tag{Q.1}\label{new:complement}
\end{equation}

\subsection{Small ranges and the axes}
For arbitrary displacements \(\beta_q\) held fixed in the sum
over \(l\), orthogonality gives
\[
 \sum_{Q\le q<2Q}\sum_{l\bmod q}
       \frac{|\widehat A(l/q+\beta_q)|^2}{m^2}
 \ll Q^2/m+Q X^{o(1)}.
\]
Only divisors of a nonzero difference contribute off the diagonal.
As in \eqref{appS:geom}, integration over the windows
\(|\beta|\ll B_0/(QX)\) on \(B\asymp B_0\) gives
\[
 |\mathcal E|\le\eta^{-2}/m,\qquad
 \int_{\mathcal E}(X/B)^2
 \ll\eta^{-2}X^{1+o(1)}(X^{-a}+X^{-\rho}).
\]
Sum the variable in the longer complementary range and use the
geometric-sum bound of Appendix~E.3 on the remaining product,
which has at most divisor multiplicity. We obtain
\[
 |T_0|\ll X^{o(1)}\big(Y\min(D_1,D_2)+X/B\big).
\]
If \(\min D_i\le X^{1/4}\) the squared contribution from the
first term is \(\ll\eta^{-2}X^{2y+1/2-a+o(1)}\).
We always have \(Y\min D_i\ll\sqrt{XY}\). For \(q\le X^{3/10}\)
integrate the orthogonality bound in intervals of length
\(O(1/(Q\sqrt X))\). The measure is at most
\(\eta^{-2}X^{-1/2+o(1)}(1+X^{3/10-a})\) up to a constant.
Both cases save a power since \(2y+1/2-a<1\) and \(y-1/5-a<0\).

Now \(D_i>X^{1/4}\) and \(q>X^{3/10}\). Take \(R=X^\epsilon\)
for a sufficiently small fixed \(\epsilon>0\). Smooth the three
intervals in \(v/D_1,w/D_2,nvw/X\) by convolution with a smooth
unit-mass cutoff at scale \(R^{-1}\). At fixed \(n\) we obtain
a function \(W_n(u,v)\) supported in \([1/2,3]^2\) with derivatives
of order \(j\) bounded by \(O_j(R^j)\), independent of \(q,l,\beta\).
The individual endpoints affect \(O(X/R+X/D_1+X/D_2)\) triples.
The product endpoints affect \(O(1+X/R)\) integers with at most
\(X^{o(1)}\) representations each. Parseval bounds the squared
norm of the error by \(X^{1-\epsilon+o(1)}\) for \(\epsilon<1/4\).
The \(n\)-interval remains sharp.

For \(Q\le q<2Q\) use dyadic ranges with
\[
 \gamma=q^2\beta,\qquad T\asymp 1+X|\gamma|/Q^2,\quad
 QT\ll\sqrt X,\quad T\ge1.
\]
Use one central range for \(\gamma\) near zero. In the bound above
we can take \(\beta_q=\gamma/q^2\) with common \(\gamma\).
Write \(g=(q,n),\ q=gh,\ n=gs,\ (h,s)=1\) and put
\[
 \begin{aligned}
 \lambda&=\frac{\gamma nD_1D_2}{g^2h^2},\qquad
 \xi=\frac{iD_1}{h},\qquad \zeta=\frac{jD_2}{h},\\
 I_h(i,j)&=\iint W_n(u,v)e(\lambda uv-\xi u-\zeta v)\,du\,dv.
 \end{aligned}
\]
Poisson summation in two variables in residue classes modulo \(h\)
gives for fixed \(n\), apart from \(c_n\),
\begin{equation}
 \frac{D_1D_2}{h}\sum_{i,j\in\mathbb Z}
 I_h(i,j)\, e_h(-\overline{ls}\,ij),\qquad e_h(t)=e(t/h),
 \tag{Q.2}\label{new:poisson}
\end{equation}
since the complete double sum is \(h\,e_h(-\overline{ls}\,ij)\).
Sum each axis before taking absolute values. For \(i=0\) the
sum over \(j\), with its prefactor, is
\[
 D_1\sum_{w\in h\mathbb Z}\int W_n(u,w/D_2)e(\lambda u w/D_2)\,du .
\]
There are \(O(D_2/h)\) positive multiples of \(h\) in the support,
and the integral is \(O(R/T)\) by one integration by parts or the
trivial bound. Apply the same argument to the other axis. The
origin, subtracted once, is \(O(D_1D_2 R/(hT))\) with its prefactor.
Since \(\sum_{Y\le n\le2Y}(n,q)\ll Y\tau(q)\), the total contribution
of the axes is pointwise \(\ll R X^{1+o(1)}/B\), as required.

\subsection{Dependence on the modulus}
Fix \(\gamma,g\) and put \(H=2Q/g\), so \(H/2\le h\le H\).
For \(ij\ne0\) restrict to
\begin{equation}
 0<|i|\le H T R^3/D_1,\qquad 0<|j|\le H T R^3/D_2.
 \tag{Q.3}\label{new:rectangle}
\end{equation}
If \(M=\max(|\xi|,|\zeta|)>T R^3\), repeated integration by parts
gives \(O_j((TR/M)^j)\) for any fixed \(j\). There are at most
quadratically many points in a shell as a function of its radius,
times a fixed power of \(X\). Taking the order large enough
in terms of \(1/\epsilon\) makes the total discarded error
\(O(X^{-10})\).

Uniformly for real \(H/2\le h\le H\) at fixed \(g,s,i,j,\gamma\)
in the retained ranges,
\begin{equation}
 |I_h(i,j)|+|h\,\partial_h I_h(i,j)|\ll R^8/T .
 \tag{Q.4}\label{new:derivative}
\end{equation}
For \(X|\gamma|/Q^2\le1\) differentiate directly, since \(T\asymp1\)
and \(|\xi|+|\zeta|\ll R^3\).
Otherwise \(|\lambda|\asymp T\). Write
\(\widetilde W_n(u,z)=\int W_n(u,v)e(-zv)\,dv\), and substitute
\(z=\zeta-\lambda u\). This gives
\[
 I_h=\frac{e(-\xi\zeta/\lambda)}{|\lambda|}
       \int_{\mathbb R}
       \widetilde W_n\!\left(\frac{\zeta-z}{\lambda},z\right)
       e(\xi z/\lambda)\,dz .
\]
The phase \(\xi\zeta/\lambda=ijg^2/(\gamma n)\) is independent
of \(h\). This is the reason for holding \(\gamma\) fixed.
The derivatives \(h\partial_h\) of \((\zeta-z)/\lambda,\xi z/\lambda\)
are \(O(R^3(1+|z|))\). Four integrations by parts in \(v\) give
\[
 |\partial_u^b\widetilde W_n(u,z)|\ll R^{4+b}(1+|z|)^{-4},
 \qquad b=0,1 .
\]
The resulting integrable bound, including the derivative of
\(1/|\lambda|\), proves \eqref{new:derivative}.

\subsection{The fourth moment and integration}
For \(|a_{k,s}|\le1\) independent of \(h,b\), the estimate
\eqref{y:fourth} gives
\[
 \sum_{h\le H}\sum_{b\bmod h}^{*}
 \left|\sum_{\substack{s\le V\\(s,h)=1}}\sum_{k\le J}
      a_{k,s} e_h(b k\bar s)\right|^4
 \ll X^{o(1)}(H^2+JV^3)J^2V(V+J).
\]
Separate the signs of \(ij\), grouping by \(k=|ij|\), with at
most \(2\tau(k)\) pairs for each sign. For a nonempty rectangle
\eqref{new:rectangle} take \(V=2Y/g\) and \(J\) the product of
the floors in that display. Then
\[
 1\le J\le\frac{H^2T^2 R^6}{D_1D_2}\ll \frac{R^6 Y}{g^2},
 \qquad V+J\ll R^6 V .
\]
Including \(c_{gs}\), the condition \(gs\in I_0\), the factor
\(D_1D_2/h\) and the integrals, the grouped coefficients and
their \(H\partial_h\) derivatives are bounded by
\[
 M_0\ll X^{o(1)}R^8\frac{D_1D_2}{HT}.
\]
Keep the coprimality condition in the fourth moment. Write a
coefficient as its value at \(H/2\) plus the integral of its
derivative over \(r\in[H/2,H]\) with the indicator \(h\ge r\).
At fixed \(r\) this indicator only restricts the rows.
Minkowski in the second norm costs \(O(M_0)\), since the
derivative is \(O(M_0/H)\).

The number of selected pairs \((q,l)\) for fixed \(\gamma\)
is \(\ll\eta^{-2} X^{o(1)}Q^2 X^{-a}\) by orthogonality and
\(Q\gg X^{3/10}\). At fixed \(g\) there are at most \(g\)
lifts of a pair \((h,b)\) with \(b=-\bar l\bmod h\).
Cauchy--Schwarz and the fourth moment bound the sum of squares
on the selected pairs for this \(g\) by
\[
\begin{aligned}
 &\ll \eta^{-1}X^{-a/2+o(1)} Q\sqrt g\,M_0^2
 \big((H^2+JV^3)J^2V(V+J)\big)^{1/2} \\
 &\ll \eta^{-1}X^{1-a/2+o(1)} R^{28} Q^2g^{-3/2}
   \left(1+\frac{TY^2}{\sqrt X\,g^{3/2}}\right).
\end{aligned}
\]
Indeed \(JV(D_1D_2/(HT))^2\ll R^6 X/g\),
\((1+J/V)^{1/2}\ll R^3\), and
\((H^2+JV^3)^{1/2}\ll HR^3(1+TY^2/(\sqrt X\,g^{3/2}))\).
Before summing over \(g\) apply Cauchy--Schwarz only to divisors
of \(q\) for each row. This costs \(X^{o(1)}\), and the sum over
\(g^{-3/2}\) converges.

Since \(d\beta=d\gamma/q^2\) and a block in \(\gamma\) has length
\(O(Q^2T/X)\), integration costs \(O(T/X)\).
Using \(Q^2 T^2\ll X\) and summing the blocks gives
\[
 \ll \eta^{-1}R^{28} X^{1-a/2+o(1)}
                 (1+X^{2y-1/2}).
\]
Take \(40\epsilon<\min\{\rho,a/2,(1+a-4y)/2\}\).
This saves a power for every term, proving \eqref{new:complement}.
\hfill\(\square\)

\section{The fourth moment for two groups of marked primes}
Write \(e(z)=\exp(2\pi iz)\). In this appendix constants in upper
bounds are uniform over each fixed compact set of exponents.
All Kloosterman sums are classical and have trivial character.
The proof gives the trace bounds needed for a single shift before
we take account of the distribution of shifts in Appendix~W.
\label{sec:newlong}

\subsection{The admissible region}
We follow the initial dispersion argument of
\href{https://hexagonmath.org/pdf/2612.00686v1}{Wang, Lemma~5.1 and Proposition~5.2}
and the second Poisson summation in the \href{https://hexagonmath.org/2612.04011v1}{18 December draft}.
The gain comes after the second summation.
Hecke inversion moves the common shift away from the long vector.
A fourth moment then pairs the short vector with the mean square at a single Fourier index.
This also accounts for the non-coprime indices of the short vector.
For the determinant vector, a large sieve of Pascadi supplies the
extra weight needed for the exceptional eigenvalues.

Write \(\vartheta=7/32\) and, for \(0<a\le 13/100\), put
\[
\begin{aligned}
 E_1(a,v)&=\frac{\vartheta}{2}(1-a)+
                 \left(\frac{1-a}{4}-v\right)_+,\\
 E_2(a,u,v)&=\frac{\vartheta}3(4-2u-9v)+
     (1/4-\vartheta/2)(1-a-4v)_+ .
\end{aligned}
\]
Here \(r_+=\max(r,0)\), and \(a\) is the exponent in the size condition on the set.
In this appendix \(R=X^u,\ S=X^v,\ D=RS\).
Fix a compact subset of the open region
\begin{equation}
 u,v>0,\quad 2u+v<1,\quad
 2u+5v+E_1(a,v)<2 .
 \tag{R.1}\label{newR:eq1}
\end{equation}
These inequalities imply \(2u+5v+E_2(a,u,v)<2\).
In fact, writing \(b=1-a\), the two linear tests for this last
assertion are \(178u+417v<164\) and
\(356u+726v<328-27b\). The left sides are bounded above by
\[
 89+82(1-7b/64),\qquad 178+137(1-7b/64),
\]
respectively, by taking positive linear combinations of
\(2u+v<1\) and \(2u+5v<2-7b/64\).
Both bounds suffice since \(87/100\le b<1\).
Include the margin in the inequality for \(E_2\) when taking
the minimum of the margins below.
Write \(r\sim R\) for \(R<r\le2R\), and similarly for the other indices.
Let \(b_r,c_s\) have moduli \(\le1\).
Assume \(c_s=0\) unless every prime divisor of \(s\) is at least \(X^{c_*}\)
for some fixed \(c_*>0\). There is no roughness condition on \(r\).
We may multiply the coefficient bounds by \(X^{o(1)}\) if we decrease
the final saving.
Let \(\psi\) be smooth, supported in a fixed compact subset of \((0,\infty)\), with
\(\|\psi^{(j)}\|_\infty\ll_j X^{j\omega}\) for every \(j\ge0\). Define
\[
 T(\alpha)=\sum_{r\sim R,\ s\sim S} b_rc_s
 \sum_{k\ge1}\psi(rsk/X)e(rsk\alpha).
\]
Choose measurably any reduced fraction \(b/q\) with \(q\le\sqrt X\) and
\(\|\alpha-b/q\|\le2/(q\sqrt X)\), where \(\|\cdot\|\) denotes distance to the nearest integer.
Put \(B_X(\alpha)=q(1+X\|\alpha-b/q\|)\).

For every sufficiently small fixed \(0<\rho<1/60\) there exist \(\omega,\delta>0\)
such that for every \(A\subset[X,2X]\cap\mathbb Z\) with \(m=|A|\ge X^a\)
and every \(0<\eta\le1\), the estimate in question is
\begin{equation}
 \int_{\{|\widehat A(\alpha)|\ge\eta m,\ B_X(\alpha)\ge X^\rho\}}
 |T(\alpha)|^2\,d\alpha\ll \eta^{-2}X^{1-\delta},
 \qquad \widehat A(\alpha)=\sum_{n\in A}e(n\alpha).
\tag{R}\label{newR:main}
\end{equation}
Integration is on \(\mathbb R/\mathbb Z\) with total mass one.
The implied constants may depend on the compact set, \(c_*\), \(\rho\) and the derivative bounds.

\subsection{Removing the zero frequency}

Let \(\sigma>0\) be a common lower bound for the margins in \eqref{newR:eq1},
decreased if necessary so that \(\sigma\le\min(c_*,1/10)\). Then \(D\le X^{1-\sigma}\).
Fix
\[
 \rho<\sigma/4,\qquad 0<\tau<\min(a,\sigma)/1000,\qquad
 0<\nu<\min(\rho,\tau,\sigma)/100.
\]
We choose the remaining parameters smaller still, in particular \(\omega<\rho/4\).

Partition the interval into consecutive blocks of \(\lfloor X^{1-a+\tau}\rfloor\) integers,
allowing a shorter final block. Denote the nonempty intersections with \(A\) by \(A_i\)
and put \(m_i=|A_i|\). By Cauchy--Schwarz,
\[
 W(\alpha)=\frac{1}{\eta^2 m}\sum_i\frac{|\widehat A_i(\alpha)|^2}{m_i}
 =\sum_f w_f e(-f\alpha)\ge\frac{|\widehat A(\alpha)|^2}{\eta^2m^2}.
\]
The coefficients \(w_f\) are even in \(f\) and nonnegative.
Their sum is \(M=\eta^{-2}\). Counting the blocks gives \(w_0\ll M X^{-\tau}\),
and \(w_f=0\) for \(|f|>X^{1-a+\tau}\).
Write \(\gamma_d=\sum_{rs=d}b_rc_s\), retaining the original ranges.
Then \(\gamma_d\ll X^{o(1)}\), with support on \(d\) in \(D<d\le4D\).
The divisor bound also gives \(O(X^{o(1)})\) for the Fourier coefficients of \(T\).

In \(\int W|T|^2\), the term \(f=0\) contributes \(O(MX^{1-\tau+o(1)})\)
by Parseval's identity. For fixed \(f\ne0\) we must solve \(d_1k_1-d_2k_2=f\).
Writing \(g=(d_1,d_2)\), we necessarily have \(g\mid f\).
The contribution of \(g>X^\nu\), before multiplication by \(w_f\), is \(O(X^{1-\nu+o(1)})\).
Indeed, \(d_1k_1\ll X\) is a multiple of \(g\) and determines the second product,
and \(|f|\) has \(X^{o(1)}\) divisors.

For \(g\le X^\nu\) write \(d'_i=d_i/g\), \(x=X/g\) and \(F=f/g\).
Set \(\Psi_f(y)=\psi(y)\overline{\psi(y-f/X)}\), with the Fourier convention
\(\widehat\Psi(\xi)=\int\Psi(y)e(-y\xi)\,dy\).
After factoring out \(\gamma_{d_1}\overline{\gamma_{d_2}}\), Poisson summation
in the class \(k_1\equiv F\overline{d'_1}\pmod{d'_2}\) gives
\begin{equation}
 \frac{x}{d'_1d'_2}\sum_{j\in\mathbb Z}
 \widehat\Psi_f\!\left(\frac{jx}{d'_1d'_2}\right)
 e\!\left(\frac{jF\overline{d'_1}}{d'_2}\right).
\tag{R.2}\label{newR:eq2}
\end{equation}
A bar over an integer in a phase denotes the modular inverse.
The support forces both \(k_i\) to be positive.
Let \(\mathcal P(f)\) denote the sum of the terms \(j\ne0\), including the coefficients
and the restriction \(g\le X^\nu\).

For \(j=0\) we may restore the larger divisors \(g\mid f\) at a cost of \(O(X^{1-\nu+o(1)})\).
There are \(O((D/g)^2)\) pairs of multiples of \(g\), each with weight \(O(Xg/D^2)\)
apart from the coefficients. Defining
\[
 c_q(f)=\sum_{\substack{b\bmod q\\(b,q)=1}}e(bf/q)
 \quad\text{and using}\quad
 \sum_{q\mid g}c_q(f)=g\mathbf 1_{g\mid f},
\]
we obtain
\[
 X\widehat\Psi_f(0)\sum_{q\ge1}c_q(f)|H_q|^2,
 \qquad H_q=\sum_{d:\,q\mid d}\frac{\gamma_d}{d}\ll X^{o(1)}/q.
\]
The tail \(q>X^\nu\) costs the same. Möbius inversion gives
\(|c_q(f)|\le\sum_{h\mid(q,f)}h\), so that
\[
 \sum_{q>X^\nu}\frac{|c_q(f)|}{q^2}
 \le\sum_{h\mid |f|}\frac1h\sum_{k>X^\nu/h}k^{-2}\ll X^{-\nu+o(1)}.
\]
For \(q\le X^\nu\) we also include \(f=0\).
Since \(c_q(0)\le q\), the weighted cost is \(O(MX^{1-\tau+o(1)})\).

Up to an error smaller than any prescribed negative power of \(X\) times \(M\),
the retained terms give the integral over the disjoint arcs
\[
 \alpha=b/q+\beta,\qquad (b,q)=1,\qquad q\le X^\nu,\qquad
 |\beta|\le X^{-1+\rho/2}.
\]
Indeed, distinct centres are separated by at least \(X^{-2\nu}\).
Any other reduced fraction with denominator \(q'\le\sqrt X\) satisfying the wider
approximation condition would imply
\(1\le 2q/\sqrt X+qq'X^{-1+\rho/2}=o(1)\).
On these arcs \(B_X<X^\rho\).
For any fixed \(B>0\), Poisson summation in \(k\) gives
\[
\begin{aligned}
 T(b/q+\beta)
 &=X\sum_d\frac{\gamma_d}{d}\sum_{\ell\in\mathbb Z}
 \widehat\psi\!\left(X(\ell/d-b/q-\beta)\right)\\
 &=XH_q\widehat\psi(-X\beta)+O_B(X^{-B}).
\end{aligned}
\]
Unless \(\ell=db/q\), the argument has modulus \(\gg X/(Dq)\gg X^{\sigma-\nu}\),
and successive arguments are spaced \(X/d\) apart.
Integration by parts gives decay of order \((1+|\xi|/X^\omega)^{-k}\) for arbitrary \(k\).
By the same decay, after taking the squared modulus of the main term
and multiplying by \(W\le M\), we may integrate over the entire real line
with a total error \(O_B(MX^{-B})\). Plancherel's identity gives
\[
 X^2\int_{\mathbb R}|\widehat\psi(-X\beta)|^2e(-f\beta)\,d\beta
 =X\widehat\Psi_f(0).
\]
Summing over \(b\) gives \(c_q(-f)=c_q(f)\).
Subtracting the integral over these arcs and using \(W|T|^2\ge0\),
we bound the left-hand side of \eqref{newR:main} by
\begin{equation}
 \sum_{0<|f|\le X^{1-a+\tau}}w_f|\mathcal P(f)|+O(MX^{1-\nu+o(1)}).
\tag{R.3}\label{newR:eq3}
\end{equation}

\subsection{Cauchy--Schwarz and the determinant}

Fix \(f\ne0\) in \eqref{newR:eq3}.
In the factorization \(d_2=rs\) omit those terms for which
\((s,f)>1\). This affects only the estimation of \(\mathcal P(f)\),
after the arc subtraction. To bound the deleted part, first include
all Poisson modes. For each prime \(p\mid f\) that can divide \(s\),
the product \(d_2k_2\ll X\) is a multiple of \(p\ge X^{c_*}\)
and determines \(d_1k_1\). Divisor bounds give a total
\(O(X^{1-c_*+o(1)})\), including all choices of \(p\).
For the deleted zero mode at a fixed \(g\mid f,\ g\le X^\nu\),
there are \(O(D/g)\) choices of \(d_1\) and \(O(D/p)\) choices
of \(d_2\), with weight \(O(X^{1+o(1)}g/D^2)\) per pair.
Summation over \(p,g\) gives the same bound. Subtracting these
two estimates therefore controls the omitted nonzero modes.
In this section and the next we absorb the restriction \((s,f)=1\)
into \(c_s\) for this fixed shift.

Fix \(g\mid f\) with \(g\le X^\nu\). Since \((s,f)=1\),
the condition \(g\mid rs\) is exactly \(g\mid r\).
Replace \(r\) by \(gr'\), then denote \(d'_1,r'\) by \(d,r\).
The scales become
\[
 P=R/g,\qquad V=S,\qquad H=PV=D/g.
\]
Put \(J=\lfloor X^\kappa H^2/x\rfloor\), where \(0<\kappa<\min(a,\sigma)/1000\) and \(\omega<\kappa/2\).
We discard \(|j|>J\) in \eqref{newR:eq2} with error \(O_B(X^{-B})\) for every \(B>0\).
For such \(j\) we have \(|j|x/H^2>X^\kappa\), and the decay from \S R.2
gives a summable tail in \(j\) with only polynomially many remaining indices.
If \(J=0\), there is nothing further to estimate. Otherwise,
\[
 J/V\le X^\kappa P^2V/x=X^\kappa R^2 S/(g X)\le X^{\kappa-\sigma}.
\]
After extracting \(x/H^2\), the amplitude for \(s,j\), in the variables
\(z=d/H\), \(w=r/P\) and \(\ell_s=s/V\), is
\[
 A_{s,j}(z,w)=\frac{1}{zw\ell_s}
 \widehat\Psi_f\!\left(\frac{jx}{H^2zw\ell_s}\right).
\]
Thus the truncated sum is exactly
\[
 \frac{x}{H^2}
 \sum_{H<d\le4H,\ r\sim P}
 \gamma_{gd}\overline{b_{gr}}
 \sum_{\substack{s\sim V,\ (d,rs)=1\\0<|j|\le J}}
 \overline{c_{s}} A_{s,j}(d/H,r/P)
 e\!\left(\frac{jF\bar d}{rs}\right).
\]

Let \(\chi(z,w)\ge0\) be a fixed smooth function, independent of the parameters,
with compact support in the positive quadrant and \(\chi\ge1\) on \([1,4]\times[1,2]\).
Apply Cauchy--Schwarz in the pair \((d,r)\).
The sum of the squared moduli of \(\gamma_{gd}\overline{b_{gr}}\) is at most \(HPX^{o(1)}\),
so the part of \(\mathcal P(f)\) under consideration has modulus at most
\[
 X^{o(1)}\frac{x\sqrt{HP}}{H^2}\sqrt{\Sigma}
 =X^{o(1)}\frac{x}{PV^{3/2}}\sqrt{\Sigma},
\]
where
\[
 \Sigma=\sum_{d,r\ge1}
 \chi(d/H,r/P)
 \left|\sum_{\substack{s\sim V,\ (d,rs)=1\\0<|j|\le J}}
 \overline{c_{s}} A_{s,j}(d/H,r/P)
 e\!\left(\frac{jF\bar d}{rs}\right)\right|^2.
\]
The nonnegative square allows us to extend both outer variables
to all positive integers. The coprimality conditions inside the square remain.

After expansion, put \(g_0=(s,s')\in[G,2G)\) for dyadic \(1\le G\le2V\),
and write \(s=g_0\ell\), \(s'=g_0\ell'\), \((\ell,\ell')=1\) and \(U=V/G\ge1/2\).
Then \(\ell,\ell'\asymp U\) and \(Q=g_0\ell\ell'\asymp V^2/G\), with \(Q\) odd.
Each of \(s,s'\) is coprime to \(f\) on the support of the
modified coefficients, so \((Q,F)=1\).
The combined phase is \(e(Fn\bar d/(rQ))\), where \((d,rQ)=1\) and
\(n=j\ell'-j'\ell\). Indeed, \(\operatorname{lcm}(rs,rs')=rQ\), so the inverse of \(d\)
modulo \(rQ\) reduces to the inverse modulo either smaller modulus.
The ratios \(rQ/(rs)\) and \(rQ/(rs')\) are \(\ell'\) and \(\ell\), respectively.

For \(n=0\), the pair \((j,j')=k(\ell,\ell')\) has \(O(J/U)\) possible values with \(k\ne0\).
Each block therefore contains \(O(GU^2 J/U)=O(JV)\) quintuples \((g_0,\ell,\ell',j,j')\).
Summing over \(d,r,G\) gives the bound for the zero determinant
\[
 \frac{|\Sigma_0|}{P^2V^3}
 \ll X^{o(1)}\frac{HPJV}{P^2V^3}=X^{o(1)}J/V.
\]

\subsection{Separation of the amplitude and the precise spectral input}

For \(n\ne0\) we separate the two signs of \(n\) and split the range of \(Q\)
into a bounded number of intervals \((Z,2Z]\) with \(Z\asymp V^2/G\).
We need the coefficients indexed by \((|n|,Q)\) to be independent of \(d,r\).
To this end, apply a smooth partition of unity to the product
\[
 \chi(z,w)A_{s,j}(z,w)\overline{A_{s',j'}(z,w)}
\]
on a fixed number of rectangles, each with closure contained in some
\((z_\circ,2z_\circ)\times(w_\circ,2w_\circ)\), where \(z_\circ,w_\circ\asymp1\).
On each rectangle introduce the variables \(\log z,\log w\).
Every derivative of total order \(k\) in these variables is \(O_k(X^{k\kappa})\).
Indeed, \(|jx|/H^2\le X^\kappa\), and each derivative of \(\widehat\Psi_f\)
is bounded, up to a constant depending on its order, by a uniformly bounded absolute moment of \(\Psi_f\).

The Fourier transform in these two variables is therefore \(O(1)\),
and at frequency \((\xi,\lambda)\) it is also
\(O_k(X^{k\kappa}(1+|\xi|+|\lambda|)^{-k})\).
We retain \(|\xi|,|\lambda|\le X^{2\kappa}\), a region of measure \(O(X^{4\kappa})\).
After all summations the tail contributes \(O_B(X^{-B})\) for any \(B>0\),
since the number of terms is polynomial in \(X\).
Before truncating, multiply the Fourier inversion formula by a second smooth cutoff
equal to one on the support of the given piece and still supported inside the indicated rectangle.
Thus at each fixed frequency all quintuples share a single function of \(d,r\),
given by this cutoff times
\[
 e\bigl(\xi\log(d/H)+\lambda\log(r/P)\bigr).
\]
The original coefficient of each quintuple is multiplied by the value of the corresponding Fourier transform,
so its modulus is \(X^{o(1)}\).

Choose the second cutoff above to be a product of one-variable cutoffs.
Fix \(G\), the sign of the determinant, the block \(Q\sim Z\), the rectangle
and the two Fourier variables. Put
\[
 A_0=|F|,\qquad N_0=JU,\qquad Z\asymp V^2/G,\qquad U=V/G.
\]
We conjugate the whole sum if necessary and now write \(n\) for the absolute
value of the determinant. Collect the coefficients of the quintuples giving
the same \(n,Q\) into \(B_{n,Q}\). We have to bound
\[
 \sum_{Q\sim Z}\sum_{1\le n\le4N_0} B_{n,Q}
 \sum_{\substack{r,d\ge1\\(d,Qr)=1}}
 \Psi(r/P)\Phi(d/H)\,e\!\left(\frac{A_0 n\bar d}{Qr}\right).
\]
Here \(\Psi,\Phi\) are smooth, supported on fixed compact subintervals of
\((0,\infty)\), with \(j\)-th derivatives \(O_j(X^{2j\kappa})\).
The removal in \S R.3 ensures \((A_0,Q)=1\) whenever \(B_{n,Q}\ne0\).
We impose no coprimality between \(A_0\) and \(r\).

\paragraph{Counting on a dyadic determinant interval.}
For a given \(Q\) there are \(X^{o(1)}\) choices of
\(g_0,\ell,\ell'\) with \(g_0\ell\ell'=Q\). For each such choice,
two solutions at the same signed determinant differ by a multiple of
\((\ell,\ell')\), since \((\ell,\ell')=1\). Thus
\(\lvert B_{n,Q}\rvert\ll X^{o(1)}(1+J/U)\).
For \(N<n\le2N\) and \(h\ge1\) we also have
\begin{equation}
 \sum_{Q\sim Z}\sum_{\substack{n\sim N\\ h\mid n}} |B_{n,Q}|^2
 \ll X^{o(1)}\frac{J^2V^2}{h}\frac{N}{N_0}.
 \tag{R.4}\label{newR:eq4}
\end{equation}
Indeed, choose \(g_0,n,\ell,j'\) in \(O(G(N/h)UJ)\) ways, using
the fact that \(n\) is a positive multiple of \(h\).
The nonzero integer \(j'\ell\pm n=j\ell'\) has \(X^{o(1)}\)
factorizations. Cauchy--Schwarz on each fibre multiplies the resulting
count by at most \(X^{o(1)}(1+J/U)\). This proves \eqref{newR:eq4}
because \((1+J/U)/G=1/G+J/V\ll1\).

\paragraph{Completion of the inverse phase.}
Use the notation
\[
 S(a,b;c)=\sum_{\substack{x\bmod c\\(x,c)=1}} e((ax+b\bar x)/c).
\]
Poisson summation in \(d\) modulo \(Qr\) gives
\begin{equation}
 H\sum_{Q\sim Z}\sum_n B_{n,Q}
 \sum_{m\in\mathbb Z}\sum_{r\ge1}
 \frac{\Psi(r/P)}{Qr}
 \widehat\Phi\!\left(\frac{mH}{Qr}\right) S(m,A_0n;Qr).
 \tag{R.5}\label{newR:eq5}
\end{equation}
For \(m=0\) the Ramanujan sum has modulus at most
\((Q,A_0n)(r,A_0n)\). For positive \(b\ll X^{O(1)}\) the divisor bound gives
\(\sum_{j\asymp W}(j,b)\ll W X^{o(1)}\) by summing \(d\) over
\(d\mid b,\ d\mid j\). Hence the zero mode costs at most
\[
 X^{o(1)}H(1+J/U)N_0
 = X^{o(1)}H(JV/G+J^2)\ll X^{o(1)}P^2V^3/P .
\]

Since \(Qr/H\asymp U\), repeated integration by parts removes
\(|m|>C X^{3\kappa}U\) at cost \(O_B(X^{-B})\) for arbitrary \(B\)
and a fixed \(C>0\). For example, integrate \(j\) times to obtain
\(O_j((X^{2\kappa}U/|m|)^j)\) and sum over the tail.
For \(n=1\) and \(m\ne0\) apply the Weil bound directly.
Summing \((m,Qr)^{1/2}\) over the remaining \(m\) costs
\(O(X^{3\kappa+o(1)}U)\) by the same divisor argument.
This bounds the singleton contribution, divided by \(P^2 V^3\), by
\[
 X^{3\kappa+o(1)}
 \frac{H(1+J/U)U\sqrt{PZ}}{P^2V^3}
 \ll X^{3\kappa+o(1)}
 \frac{1+JG/V}{\sqrt P\,G^{3/2}}
 \ll X^{3\kappa+o(1)}P^{-1/2}.
\]
Thus all subsequent determinant blocks have \(N\ge1\).

\subsection{The spectral estimate at a single level and summation over levels}

Split the remaining sum into signs and dyadic blocks
\(|m|\sim M,\ n\sim N\), where \(M\ge1/2\) now denotes the dual
length. Use \(S(-m,A_0n;c)=S(m,-A_0n;c)\) for \(m>0\).
At level \(Q\) with trivial character take both cusps to be infinity.
The positive moduli are exactly \(Qr\) for all \(r\ge1\).
Use the signed-index version of Kuznetsov in
\href{https://arxiv.org/pdf/1504.05549v4}{Drappeau, Lemma~4.5,
(4.13)--(4.19)}. The scaling matrix at infinity is the identity. Both signs
use the signed formula there with the same scaling matrix. In particular there is no separate
diagonal in this direction of the formula. The scales satisfy
\[
 \frac M Q\ll\frac{X^{3\kappa}}V,\qquad
 \frac N Q\ll\frac JV,\qquad
 \Delta=\frac{4\pi\sqrt{A_0MN}}{QP},\qquad
 \Delta^2\ll\frac{X^{3\kappa}A_0J}{P^2V^2}
 \ll X^{4\kappa-a+\tau}=o(1).
\]
The last step uses \(A_0/x=|f|/X\). Both \(P\) and \(V\)
are at least \(X^{\sigma-\nu}\).

\paragraph{Separation in the trace formula.}
Put \(x_1=|m|/M,\ x_2=n/N,\ z=\sqrt{x_1x_2}P/r\).
The geometric argument is \(t=4\pi\sqrt{|m|A_0n}/(Qr)=\Delta z\).
Choose \(\chi_0\in C_c^\infty((0,\infty))\) equal to one on \([1,2]\).
With \(\epsilon_m\) the fixed sign of \(m\), take the Fourier transform
in \(x_1,x_2\) of
\[
 \chi_0(x_1)\chi_0(x_2)\,
 \Psi\!\left(\frac{\sqrt{x_1x_2}}z\right)
 \widehat\Phi\!\left(
   \frac{\epsilon_m MH x_1 z}{QP\sqrt{x_1x_2}}\right).
\]
This is supported on \(x_1,x_2,z\asymp1\).
Each derivative of \(\widehat\Phi\) is bounded by an absolute
moment of \(\Phi\), and \(MH/(QP)\ll X^{3\kappa}\).
Thus derivatives up to total order six cost at most \(O(X^{18\kappa})\).
Write the transform at frequency \((\mu,\zeta)\) as \(f_{\mu,\zeta}(t)\)
after setting \(z=t/\Delta\). Two integrations by parts in each
variable whose frequency exceeds one in modulus give
\[
 |(t\partial_t)^i f_{\mu,\zeta}(t)|
 \ll W_0,\qquad
 W_0=\frac{X^{18\kappa}}{(1+\mu^2)(1+\zeta^2)},\qquad 0\le i\le2 .
\]
Fourier inversion leaves the vectors
\(e(|m|\mu/M)\) and \(B_{n,Q}e(n\zeta/N)\), allowing conjugation
as required by the sign convention. Formula~\eqref{newR:eq5} already
contains the weight \(1/(Qr)\).

The power series argument at the end of this appendix applies with these fixed support
constants, since \(t\asymp\Delta=o(1)\). After division by \(W_0\)
the Bessel transforms cost \(O(1+|\log\Delta|)\) at real height at most
one, \(O(T^{-5/2})\) on dyadic heights \(T\ge1\), and
\[
 O\bigl((1+|\log\Delta|)\Delta^{-2\theta_j}\bigr)
 \quad\text{at }t_j=-i\theta_j,\qquad
 0<\theta_j\le7/64=\vartheta/2.
\]
The logarithm gives uniformity as \(\theta_j\) tends to zero.
Both signs are covered. The opposite sign has no holomorphic contribution.

\subsection{Hecke inversion and the short fourth moment}
\label{sec:fourth}

We give the spectral step in detail. At level \(Q\), write \(d\omega_j\)
for the harmonic weights of the chosen family, matching
\href{https://arxiv.org/pdf/2404.04239}{Pascadi, Proposition~E and Lemma~H}.
Use \((k-1)!/(4\pi)^{k-1}\) in weight \(k\) for the holomorphic
basis, and ordinary integration in the Eisenstein parameter for
each singular cusp. Absolute normalizing constants are immaterial
and absorbed in the transforms. In this subsection \(j\) indexes the spectrum.
Write \(\rho_j(n)\) for the corresponding normalized Fourier coefficient
at infinity, absorbing into it any normalizing factor depending only on the form.
Use the weight \((\cosh\pi t_j)^{-1}\) for Maass forms and write
\(\beta_j=|\Im t_j|\) for an exceptional form, with \(\beta_j=0\) otherwise.
For holomorphic forms the factor \(n^{-(k-1)/2}\) belongs to the coefficient,
and for Eisenstein series the factor \(n^{it}\) belongs to the coefficient.
All estimates below apply separately to a regular family up to
height \(T\ge1\) and to the exceptional family with \(T=1\).

We use the following results in the notation of
\href{https://arxiv.org/pdf/2404.04239}{Pascadi, arXiv version,
Theorem~A and Lemmas~G and~H}. In the notation of that paper
\(\mu(\infty)=1/Q\). For any coefficients on \(n\sim D_0\), \(D_0\ge1/2\),
\begin{equation}
 \int Y^{2\beta_j}
   \left|\sum_{n\sim D_0} b_n\rho_j(\pm n)\right|^2\,d\omega_j
 \ll_\epsilon X^\epsilon (T^2+D_0/Q)\|b\|_2^2,
 \quad 1\le Y\le\max(1,Q/D_0).
 \tag{R.6}\label{newR:di}
\end{equation}
The negative sign is only used for families with negative indices.
At a single positive index \(b\) we also use
\begin{equation}
 \int Y^{2\beta_j}|\rho_j(b)|^2\,d\omega_j
 \ll_\epsilon X^\epsilon\left(T^2+\frac{\sqrt{(b,Q)b}}Q\right),
 \quad 1\le Y\le\max\left(1,\frac{Q^2}{(b,Q)b}\right).
 \tag{R.7}\label{newR:single}
\end{equation}
See (1.4)--(1.5), (3.28) and Lemma~H of the cited version.
All arithmetic parameters here are bounded by fixed powers of \(X\).
The \(\epsilon\)'s in the source bounds may be reduced, and any extra
\(T^\epsilon\) is harmless in the convergent dyadic sum below.

Choose a basis diagonalizing the Hecke operators away from \(Q\).
Such unitary basis changes preserve both the trace formula and the norms,
also on each continuous spectral fibre.
For the continuous spectrum one can take the Hecke decomposition in
\href{https://arxiv.org/pdf/1207.0617}{Fouvry, Kowalski and Michel,
\S3.1.1}. For \((b,Q)=1\) and any \(n\ge1\) we have
\[
 \lambda_j(b)\rho_j(\pm n)
   =\sum_{d\mid(b,n)}\rho_j(\pm bn/d^2),\qquad
 |\lambda_j(b)|\ll_\epsilon b^{\vartheta/2+\epsilon}.
\]
See (3.4), (3.8)--(3.11) of the same reference and
\href{https://doi.org/10.1090/S0894-0347-02-00410-1}{Kim--Sarnak,
Appendix~2 to Kim's paper}. In the Maass expansion the conversion from
\(|n|^{-1/2}W_{0,it}(4\pi |n|y)\) to the \(K\)-Bessel convention
introduces a constant independent of \(n\).
The relation at negative indices follows also by reflecting the
Fourier expansion. For the holomorphic and continuous spectrum the
unramified bound \(|\lambda_j(b)|\le \tau(b)\) suffices.
We use this identity on the entire space, including oldforms.

By Möbius inversion, since \((A_0,Q)=1\),
\begin{equation}
 \rho_j(\pm A_0 n)
 =\sum_{d\mid(A_0,n)}\mu(d)\lambda_j(A_0/d)\rho_j(\pm n/d).
 \tag{R.8}\label{newR:inv}
\end{equation}
Indeed, on expanding the right side the coefficient for a combined
divisor \(r\mid(A_0,n)\) is \(\sum_{d\mid r}\mu(d)\).
\paragraph{The Fourier transform of the determinant coefficients.}
Fix \(d\mid A_0\) and put \(A'=A_0/d\).
We need the spectral norm of the coefficients
\[
 b_i=B_{di,Q}e(di\zeta/N),\qquad i\sim N/d .
\]
They arise after \eqref{newR:inv}, with the multiplier
\(\lambda_j(A')\) left for the other vector. We first prove that there
is a complex measure \(\mu_Q\) on the circle such that
\begin{equation}
 b_i=\int e(i\alpha)\,d\mu_Q(\alpha),\qquad
 \|\mu_Q\|_{\rm TV}\ll X^{2\kappa+o(1)}(1+J/U).
 \tag{R.9a}\label{newR:tv}
\end{equation}
The bound is uniform in \(d,\zeta\). In defining the measure we extend
the determinant to all of \(\mathbb Z\), with its sign fixed by the
choice of phase, dropping the dyadic restriction on the determinant
and including zero. This does not change any needed coefficient.

For each of \(X^{o(1)}\) choices of \(g_0,\ell,\ell'\) at a given
level, undo the Fourier integration that produced the amplitude
coefficient in \S R.4. At fixed \(z,w\) the two weights in \(j,j'\)
are separate. Each is bounded and has total variation
\(O(X^\kappa)\) on \(0<|j|\le J\), extended by zero.
Indeed the argument of \(\widehat\Psi_f\) changes by
\(O(x/H^2)\) in one step and \(Jx/H^2\le X^\kappa\).
The common cutoffs and Fourier characters in \(z,w\) have bounded
modulus and the region of integration has bounded measure in logarithmic
coordinates. By partial summation, before restriction to multiples of
\(d\), the absolute value of the Fourier series is bounded by
\[
 X^{2\kappa+o(1)}
 \min(J,\|\ell\alpha\|^{-1})\min(J,\|\ell'\alpha\|^{-1})
\]
per choice, with the phase \(e(n\zeta/N)\) temporarily omitted.
For \(0<A,B\le1\) the two conditions
\(\|\ell\alpha\|\le A,\ \|\ell'\alpha\|\le B\) have joint measure
\(O(AB+\min(A,B)/U)\).
To see this, lift \(\alpha\) to \([0,1]\) and take the nearby integers
\(i,i'\). Then \(|\ell'i-\ell i'|\ll U(A+B)\).
Coprimality gives \(O(1)\) pairs for each value of the difference,
and each pair gives length \(O(\min(A,B)/U)\).
Dyadic summation down to \(1/J\) gives the bound in
\eqref{newR:tv} for the integral of the absolute value of the series.
Translation by \(\zeta/N\) and reflection as needed preserve this norm.
Finally push the measure forward by \(\alpha\mapsto d\alpha\).
This selects the required multiples and cannot increase total variation.

\paragraph{Weighted large sieve for the second vector.}
Define
\[
 Y_n=\frac QN\max\left(1,\frac{J^{4/3}}{V^{2/3}G^{1/3}}\right).
\]
Since \(N/Q\ll J/V=o(1)\), we have \(Y_n\ge1\).
We claim
\begin{equation}
 \sum_{Q\sim Z}\int Y_n^{2\beta_j}
 \left|\sum_{i\sim N/d} b_i\rho_j(\pm i)\right|^2\,d\omega_j
 \ll_\epsilon X^{4\kappa+\epsilon+o(1)}T^2 J^2 V^2 .
 \tag{R.9}\label{newR:b}
\end{equation}
Empty vectors can be omitted. Otherwise \(N'=N/d\ge1/2\).
For \(N'<2\) one can also use \eqref{newR:single} at the at
most three remaining indices, since \(Y_n\ll Q^{4/3}\) by
\(J\le V\) and \(Q\asymp V^2/G\).
For the regular families this follows from \eqref{newR:di} with weight
one and \eqref{newR:eq4}. For the exceptional family we use
\href{https://arxiv.org/pdf/2404.04239}{Pascadi, Theorem~13,
(5.2)--(5.5)}, at the cusp infinity, with scalar one and smooth
factor one. In the notation here that result allows a bound
\(X^\epsilon\mathcal A_Q^2\) per level when \(N'\le Q\),
\[
 \mathcal A_Q\gg \|b\|_2+(N'/\sqrt Q)\|\mu_Q\|_{\rm TV},
 \qquad
 Y_n\ll \frac Q{N'}\max\left(1,
 \frac{\mathcal A_Q^2}{(N')^{2/3}\|\mu_Q\|_{\rm TV}^2}\right).
\]
We used \(I_{N'}(\mu_Q)\ll(N')^{2/3}\|\mu_Q\|_{\rm TV}^2\).
For a negative index take a parity basis or reflect the forms.
These estimates of squared norms are invariant under a unitary change
of basis on each eigenspace.

Choose \(\mathcal A_Q=\|b\|_2+X^{2\kappa+\epsilon_0}J\sqrt G\)
with \(\epsilon_0>0\) arbitrarily small. The first requirement follows
from \eqref{newR:tv} and
\[
 \frac N{\sqrt Q}(1+J/U)\ll J(U+J)\sqrt G/V \ll J\sqrt G.
\]
For the second, \(N'\le4JU\) and
\[
 \frac{J^2G}{(JU)^{2/3}(1+J/U)^2}
 \gg \frac{J^{4/3}}{V^{2/3}G^{1/3}},
\]
using \(J/U\le G\) for large \(X\).
The arbitrarily small factor \(X^{\epsilon_0}\) absorbs the
subpower losses in \eqref{newR:tv}. Since \(Z\asymp V^2/G\),
summing the squares of the chosen bounds over the levels uses only
\eqref{newR:eq4}. Reducing \(\epsilon_0\) and the large sieve exponent
gives \eqref{newR:b}.

\paragraph{Fourth moment at a fixed level.}
Let \(|a_m|\le1\) on \(m\sim M\), where \(M\ll X^{3\kappa}U\).
Write \(m=h l\), with \(h\mid Q^\infty\) and \((l,Q)=1\).
Here \(h\mid Q^\infty\) means that each prime factor of \(h\) divides \(Q\).
As \(Q\) is composed of factors of \(s,s'\), its prime divisors are
at least \(X^{c_*}\), and there are only \(X^{o(1)}\) possible \(h\le2M\).
The Hecke relation gives
\[
 \sum_{\substack{m\sim M\\m=h l,\ (l,Q)=1}}a_m\rho_j(m)
 =\rho_j(h)U_{j,h},\qquad
 U_{j,h}=\sum_{\substack{l\sim M/h\\(l,Q)=1}}a_{hl}\lambda_j(l).
\]
If \(M/h<1/2\) the corresponding sum is empty.
We claim
\begin{equation}
 \int |\rho_j(h)|^2 |U_{j,h}|^4\,d\omega_j
 \ll_\epsilon X^{6\kappa+\epsilon}T^2(M/h)^2 .
 \tag{R.10}\label{newR:four}
\end{equation}
In fact \(\rho_j(h)U_{j,h}^2=\sum_b e_b\rho_j(hb)\).
Multiplying the Hecke eigenvalues for \(l,l'\) groups the coefficients
by \(b=ll'/k^2\) for \(k\mid(l,l')\).
For a given \(b\) the pair \(l/k,l'/k\) has at most \(\tau(b)\) choices
and \(k\le2M/(h\sqrt b)\).
Consequently \(\sum_b |e_b|^2\ll_\epsilon X^\epsilon(M/h)^2\).
The indices \(hb\) are at most \(4M^2/h\ll X^{6\kappa}Q\), since
\(U^2\ll Q/G\). Dyadic subdivision and \eqref{newR:di} with weight one
give \eqref{newR:four}. This argument never divides by a Fourier coefficient.

\paragraph{Cost of the multiplier.}
Since \((h,A')=1\), we have
\(\lambda_j(A')\rho_j(h)=\rho_j(hA')\).
For the exceptional family in \eqref{newR:single} we can take
\[
 Y_h=\max(1,Q^2/(h^2A')),
\]
because \((Q,hA')\le h\).
Set
\[
 D_*=\Delta^{-2}/Y_n=\frac{P^2Q}{16\pi^2 M A_0\mathcal D},
 \qquad
 \mathcal D=\max(1,J^{4/3}V^{-2/3}G^{-1/3}).
\]
We estimate the squared norm remaining after assigning \(Y_n^{\beta_j}\)
to the vector in \eqref{newR:b}.
Using the pointwise bound on one copy of \(\lambda_j(A')\), we get
\begin{align*}
 &\int D_*^{2\beta_j}|\lambda_j(A')\rho_j(h)U_{j,h}|^2\,d\omega_j\\
 &\quad\ll_\epsilon X^\epsilon(A')^{\vartheta/2}
 \max(1,D_*/\sqrt{Y_h})^\vartheta
 \left(\int Y_h^{2\beta_j}|\rho_j(hA')|^2\,d\omega_j\right)^{1/2}
 \left(\int |\rho_j(h)|^2|U_{j,h}|^4\,d\omega_j\right)^{1/2}\\
 &\quad\ll_\epsilon X^{3\kappa+\epsilon}T^2\frac{M}{h}
 (A')^{\vartheta/2}
 \left(1+\frac{h\sqrt{A'}}Q\right)^{1/2}
 \max(1,D_*/\sqrt{Y_h})^\vartheta .
\end{align*}
For clarity, split the integrand into
\[
 Y_h^{\beta_j}|\rho_j(hA')|\ \cdot\
 |\rho_j(h)|\,|U_{j,h}|^2\ \cdot\
 |\lambda_j(A')|(D_*/\sqrt{Y_h})^{2\beta_j}.
\]
The product identity holds even at a vanishing Fourier coefficient.
Cauchy--Schwarz on the first two factors and \(2\beta_j\le\vartheta\)
on the last give the first inequality.
The second uses \eqref{newR:single} and \eqref{newR:four}.

Put \(Z\asymp V^2/G\) as in the determinant decomposition and define
\[
 {\cal E}(M,Z)=
 A_0^{\vartheta/2}\left(1+\frac{\sqrt{A_0}}Z\right)^{1/2}
 +\left(\frac{P^2}{M\mathcal D}\right)^\vartheta
      \left(1+\frac{\sqrt{A_0}}Z\right)^{1/2-\vartheta}.
\]
The last display is \(\ll X^{3\kappa+\epsilon}T^2 M{\cal E}(M,Z)\).
For the first part of the maximum use \(A'\le A_0\) and \(h\ge1\).
For the second, put \(z=h\sqrt{A'}/Q\), so that
\(1/\sqrt{Y_h}=\min(1,z)\ll z/(1+z)\).
The factors outside \(M(P^2/(M\mathcal D))^\vartheta\) then cost at most
\[
 h^{\vartheta-1}(A'/A_0)^\vartheta(1+z)^{1/2-\vartheta}
 \le h^{-1/2}\left(1+\sqrt{A_0}/Q\right)^{1/2-\vartheta}.
\]
This handles every common divisor of the short index and the level.
Summing the squared norm over \(Q\sim Z\) and using the triangle inequality
over \(h\) at each level gives
\[
 \ll_\epsilon X^{3\kappa+\epsilon+o(1)}T^2 ZM{\cal E}(M,Z).
\]

\subsection{Completion of the fourth-moment estimate}
Now apply Cauchy--Schwarz in the spectrum and in \(Q\) to the preceding
bound and \eqref{newR:b}. The logarithm in the exceptional transform
costs \(X^{o(1)}\), since the indices are polynomially bounded and
\(\Delta\gg X^{-O(1)}\). For regular heights we sum
\(T^{-5/2}T^2\) over dyadic \(T\).
The sum over \(d\mid A_0\) costs \(X^{o(1)}\).
With the factor \(H\) in \eqref{newR:eq5} and the integral of \(W_0\),
each block contributes at most
\[
 X^{22\kappa+\epsilon+o(1)}
 H\sqrt{ZM}\,JV\,{\cal E}(M,Z)^{1/2}
\]
up to a constant. The remaining Fourier integration in \S R.4
costs \(O(X^{4\kappa})\).
Let \(\Sigma_*\) denote the part of \(\Sigma\) with nonzero determinant,
\(n>1\) and \(m\ne0\) after completion, with the negligible tails removed.
Since \(M{\cal E}(M,Z)\) is a positive sum of multiples of \(M\) and \(M^{1-\vartheta}\), we can replace \(M\)
by \(U\) at an additional cost \(O(X^{3\kappa})\) in the squared estimate.
Summing the logarithmically many blocks gives
\begin{equation}
 \left(\frac{|\Sigma_*|}{P^2V^3}\right)^2
 \ll X^{55\kappa+2\epsilon+o(1)}
 \max_G\frac{J^2 V}{P^2G^2}{\cal E}(U,Z).
 \tag{R.11}\label{newR:end}
\end{equation}
Here \(H^2 ZU J^2 V^2/(P^4V^6)\asymp J^2V/(P^2G^2)\).
Recall that \(P=R/g,\ V=S,\ x=X/g,\ A_0\le X^{1-a+\tau}\).
Consequently
\[
 \frac{J^2 V}{P^2}\le X^{2\kappa}P^2V^5/x^2
       =X^{2\kappa+2u+5v-2}.
\]
For \(J\ge1\) the floor in its definition gives
\(J\gg R^2V^2/(gX)\). Hence
\[
 \frac{P^2}{U\mathcal D}
 \ll\frac{G^{4/3}}{g^{2/3}}\,
 X^{(4-2u-9v)/3}.
\]
Also \(1+\sqrt{A_0}/Z\ll G(1+X^{(1-a+\tau)/2-2v})\).
In the first summand of \({\cal E}\) this costs \(G^{1/2}\).
In the second the total power of \(G\) is
\(4\vartheta/3+1/2-\vartheta<1\). Both are covered by \(G^{-2}\).
Apart from these powers, the two summands contribute exponents at most
\(E_1(a,v)+\tau\) and \(E_2(a,u,v)+\tau\), respectively.
By \eqref{newR:eq1}, the right hand side of \eqref{newR:end} is
\(\ll X^{-\sigma+57\kappa+\tau+2\epsilon+o(1)}\).
Choose \(\epsilon<\sigma/100\).
The earlier estimates for the zero determinant, \(m=0\) and \(n=1\)
give a saving of at least \(\sigma/4\) in \(\Sigma/(P^2V^3)\),
including the \(X^{4\kappa}\) separation cost where needed.
The square root in \S R.3 gives \(O(xX^{-\sigma/8+o(1)})\).
Summing over \(g\mid f\), restoring the products omitted in \S R.3
and using \eqref{newR:eq3} prove \eqref{newR:main}, for instance with
\(\delta=\min(\nu/4,\sigma/16)\).

\subsection{Direct bounds for the Bessel transforms}
Take \(W=W_0\) and a smooth \(f\) supported where \(x\asymp\Delta\)
with \(|(x\partial_x)^j f(x)|\ll W\) for \(0\le j\le 2\).
Here \(\Delta=o(1)\).
To avoid any need for uniform constants in an infinite family of
derivative estimates, we use the bound \(x\le1\) for large \(X\)
on the support. For \(|\operatorname{Re}\nu|\le7/32\) the two power
series in the \href{https://dlmf.nist.gov/10.2}{DLMF, 10.2.2} and \href{https://dlmf.nist.gov/10.25}{10.25.2} can be written together as
\[
 \bigl(J_\nu(x),I_\nu(x)\bigr)=
 \frac{(x/2)^\nu}{\Gamma(1+\nu)}
 \sum_{l\ge0}\frac{(x^2/4)^l\bigl((-1)^l,1\bigr)}
 {l!\prod_{p=1}^l(p+\nu)}.
\]
The series after the prefactor and its first two derivatives with
respect to \(\log x\) are uniformly bounded, since
\(|p+\nu|\ge(25/32)p\). On the compact range
\(|\operatorname{Im}\nu|\le2\) we can also differentiate in \(\nu\).
For the series this costs at most a factor \(O(\log(2+l))\) per
term. Including the prefactor gives
\[
 |\partial_\nu J_\nu(x)|+|\partial_\nu I_\nu(x)|
 \ll (1+|\log x|)x^{\operatorname{Re}\nu}.
\]

Up to absolute constants, the same-sign kernel is
\((J_{2it}(x)-J_{-2it}(x))/\sinh(\pi t)\), and the opposite-sign
kernel is \(\cosh(\pi t)K_{2it}(x)\), where
\[
 K_\nu(x)=\frac{\pi\bigl(I_{-\nu}(x)-I_\nu(x)\bigr)}
                      {2\sin(\pi\nu)} .
\]
To bound the difference in each numerator we integrate the derivative
along the segment joining the two orders. Both quotients have a limit
at zero. Consequently either transform against \(f(x)\,dx/x\) is
\[
 \ll W(1+|\log\Delta|)
 \begin{cases}
  1, & t\in\mathbb R,\quad |t|\le1,\\
  1+\Delta^{-2\theta},&
      t=\pm i\theta,\quad 0<\theta\le7/64 .
 \end{cases}
\]
The second line uses \(|\sin(2\pi\theta)|\asymp\theta\) and the bounded
upper endpoint of the support. Retaining the logarithm makes the bound
uniform as \(\theta\to0\).

For real \(t\) with \(|t|\ge1\),
\[
 |\Gamma(1+2it)|^{-1}\ll e^{\pi|t|}|t|^{-1/2}.
\]
The factors \(1/|\sinh(\pi t)|\) and
\(\cosh(\pi t)/|\sinh(2\pi t)|\) each cancel the exponential growth.
Isolate \((x/2)^{\pm2it}\) in the series and integrate by parts twice
in \(\log x\). The interval in this variable has bounded length, and
the required derivatives of the remaining factors were bounded above.
This gives \(O(W|t|^{-5/2})\). For the holomorphic forms the series
for \(J_{k-1}\), together with the bounded support, gives
\(O(W(1+k)^{-5/2})\) by the factorial in the denominator. The argument
requires only two derivatives of \(f\).

\section{Spectral conventions and external inputs}\label{new:conventions}

\subsection{Basis and measure at the cusp at infinity}
At a positive integer level \(d\) we use the trivial character on
\(\Gamma_0(d)\), the identity scaling matrix at infinity, and the
hyperbolic area measure \(dx\,dy/y^2\) in weight zero.
For positive \(n\), if \(\rho^{\rm Wh}(n)\) multiplies
\(W_{0,it}(4\pi ny)e(nx)\), our coefficient is
\(\rho(n)=\sqrt n\,\rho^{\rm Wh}(n)\).
Thus \(E(bz,1/2+it)\) has coefficients
\(\sqrt b\,\ind_{b\mid n}\rho(n/b)\) before normalization.
The analogous assertion for holomorphic forms follows by
including \(n^{-(k-1)/2}\) in the coefficient and using the
dilation \(b^{k/2}f(bz)\).

For fixed real \(t\ne0\) the continuous family admits a change
of basis from the cusps to primitive pairs and their dilations.
Use \href{https://arxiv.org/pdf/1710.03624\#page=19}{Young,
Theorem~8.1 and Proposition~8.2}, with the inner products of
Lemma~8.3. We can work one oldclass at a time. If the columns
have Gram matrix \(G\), their values at two indices give the
projector \(VG^{-1}V^*\), since \(VG^{-1/2}\) corresponds to
orthonormal columns. The principal part in Appendix~T consists of
the dilates of the level-one Eisenstein series. Its normalized
Gram matrix is real. For trivial central character the two
primitive characters have the same conductor. At a prime dividing
both conductors the coefficient at any positive power of that prime
vanishes, as noted after (8.20) of Young.

\paragraph{The two transforms.}
For the same Eisenstein series, compare
\href{https://arxiv.org/pdf/1609.06740\#page=6}{Humphries, Theorem~2.3}
with \href{https://arxiv.org/pdf/1504.05549v4\#page=12}{Drappeau,
(4.10) and (4.16)}. At two positive indices \(m,n\) the factors of
\(\rho(m)\overline{\rho(n)}\,dt\), up to interchanging the
conjugates, are respectively
\[
 \frac{h(t)}{\cosh(\pi t)},\qquad
 \frac{1}{4\pi\cosh(\pi t)}
 \frac{2\pi i}{\sinh(\pi t)}
       \int_0^\infty \phi(x)
              \{J_{2it}(x)-J_{-2it}(x)\}\,\frac{dx}{x}.
\]
Both integrals use the entire real line.
Relative to the first measure the second kernel is therefore
\(i\{J_{2it}(x)-J_{-2it}(x)\}/(2\sinh(\pi t))\).
Interchanging the conjugates after projection gives the same
answer on the principal space. This is the only space where
we compare terms with opposite signs in the two applications.
On the other families we use Cauchy--Schwarz and quadratic bounds.
Appendices~T and U verify the required inversion with these constants.

\subsection{Range of the standard estimates}
The following points are relevant to the exceptional spectrum
and to levels with square factors.
\begin{itemize}
\item In the notation of \href{https://arxiv.org/pdf/2404.04239}{Pascadi},
the cusp parameter is \(1/Q\). The weight is \(Y^{2\beta_j}\),
with \(\beta_j=|\Im t_j|\) and \(2\beta_j\le7/32\).
Theorem~A and Lemma~H give \eqref{newR:di} on a full dyadic interval.
Lemma~G, including (3.28), gives \eqref{newR:single} with
\((b,Q)\) retained. These bounds apply to arbitrary positive
indices. Reflection gives the corresponding bounds at negative
indices where required. For Theorem~13 we take scalar one and
the measure constructed in \eqref{newR:tv}. Its argument permits
a constant smooth factor. Formula \eqref{w:det} checks the two
size conditions again after restriction to multiples of \(d\).
\item In the Hecke relation of
\href{https://arxiv.org/pdf/1207.0617\#page=19}{Fouvry, Kowalski
and Michel, (3.10)}, the first argument is prime to the level
and the second may be arbitrary. In \eqref{newR:inv} the first
argument is \(A_0/d\), with \((Q,A_0)=1\). On a primitive form
the extended formula inserts the principal character on the
divisors. Applying it with second argument one gives
\(\rho_j(1)\lambda_j(n)=\rho_j(n)\) at every \(n\).
Appendix~T keeps the ramified factors formal when multiplying
three sums at an oldform.
\item The analytic input in \eqref{eq:lowtwo} is the completed
functional equation of a primitive degree-two \(L\)-function
and the absolute coefficient estimate
\href{https://arxiv.org/pdf/math/0305299\#page=12}{of Molteni,
as stated by Harcos, Theorem~1.2}. For any fixed distance
to the right of one, partial summation of (1.8) with a smaller
exponent gives the required absolute convergence bound.
For primitive Dirichlet pairs this follows by absolute convergence
of each factor. The principal pair is dealt with separately in
Appendix~T, because of its poles.
\end{itemize}

In particular the sixth-moment estimate \eqref{eq:m6raw} and
the simultaneous average \eqref{w:sixcost} are conclusions to
be proved here. The cited large sieves supply specific quadratic
estimates in their proofs.

\section{The third power of a short sum by a change of level}\label{sec:m6}
The new estimate needed for the joint shift argument is a level
average. The proof here uses a second moment of standard
\(L\)-functions and pointwise convexity at the complementary levels.
It does not require a separate sixth moment assumption.
All Fourier coefficients are normalized as in Appendix R.
A dilation by \(b\) replaces \(\rho(n)\) by
\(\sqrt b\,\ind_{b\mid n}\rho(n/b)\) before normalizing the vector
at the new level. The character is trivial throughout.
The argument in this appendix does not use any zero hypothesis.

\subsection{Statement and strategy}
For \(d\ge1\) write \(\int_d\) for the sum and integral with the
positive harmonic weights of the spectral large sieve \eqref{newR:di}.
Such integrals below may be restricted to a subfamily.
The principal Eisenstein space at level \(d\) is spanned by the
dilations by divisors of \(d\) of the Eisenstein series of level one.
Use \(\mathcal M\) for the Maass spectrum including the continuous
part, and \(\mathcal P\) for this principal space.
We use both signs of the real spectral parameter in the continuous
integral with the conventional factor \(1/(4\pi)\).
All estimates allow fixed constant factors in these conventions.

Write \(X\ge 3\). All size parameters are bounded by a fixed power of
\(X\) and \(\epsilon>0\) in estimates with \(X^\epsilon\) is arbitrary.
Test functions at scale \(L\) have the form \(w(n/L)\) with supports
in fixed compact subsets of \((0,\infty)\).
A smoothness parameter \(B\ge2\) allows
\(\|w^{(j)}\|_\infty\ll_j B^j\).
We display harmless losses \(B^C\), with an absolute exponent
independent of \(\epsilon\). In the application \(B\) can be a
sufficiently small fixed power of \(X\).

\begin{lem}\label{lem:prod}
Let \(L_i\gg1\) for \(1\le i\le3\), \(N=L_1L_2L_3\ge 1\),
\(Z\ge1\), \(N\ll Z^{3/2}\).
The conclusion also holds for \(N\ll B^3 Z^{3/2}\) by increasing
the absolute power of \(B\).
For integers \(c_i\ge1\) bounded by a fixed power of \(X\), put
\[
 b_n=\sum_{l_1l_2l_3=n}\prod_{i=1}^3
              \ind_{(l_i,c_i)=1} w_i(l_i/L_i).
\]
Then, including the exceptional eigenvalues,
\begin{equation}
 \sum_{Z<q\le 2Z}
 \int_{\substack{q,\ \mathcal M\setminus\mathcal P\\ |t_j|\le B}}
       \left|\sum_n b_n\rho_j(n)\right|^2\,d\omega_j
       \ll_\epsilon X^\epsilon B^C ZN .
 \tag{T.1}\label{eq:m6raw}
\end{equation}
A bounded change in the endpoints of the dyadic ratios is allowed.
\end{lem}

We will use \(\int_{q,\mathcal M\setminus\mathcal P}\) to indicate
the level as well as the restriction on the family.
Three features of the estimate matter. The coefficients are common
to the levels. The principal continuous spectrum must be removed,
as it can carry a component of size \(N/\sqrt q\). Finally, one can
apply Kuznetsov a second time with the complementary level \(d=c/q\)
in the sum over moduli \(c\). On the scale \(c\asymp N\) these levels
have size \(D\asymp N/Z\). A squared cost \(N d\) at level \(d\)
will suffice since \(N D^2\ll ZN\). The extra heights when
\(c<N\) will be accounted for below. The low principal terms
in the two formulas cancel to leading order by Bessel inversion.

\subsection{Oldclasses and the principal term}
We give the local details used at arbitrary, possibly nonsquarefree,
levels. Use \href{https://arxiv.org/pdf/1609.06740}{Humphries, Lemma~3.13}
for cusp forms and \href{https://arxiv.org/pdf/1710.03624}{Young,
Theorem~8.1 and Lemma~8.3} for the continuous spectrum. An oldclass
at level \(d\) comes from a primitive form or a primitive Eisenstein
pair of conductor \(r\mid d\). In the latter case the characters
giving trivial central character have the same conductor, whose
square is \(r\). At primes dividing \(r\), the local standard
factor for this pair is one. The calculations with dilation
inner products apply to holomorphic cusp forms as well, using
the weight-normalized dilation. For the latter point we spell out
the unfolding, which also verifies the normalization in the cusp
case. Write \(f_b(z)=b^{k/2}f(bz)\) in holomorphic weight \(k\)
and \(f_b(z)=f(bz)\) in weight zero. Use the same basis for
each oldclass throughout the argument. The index by which the squared
norm of the undilated vector changes from \(r\) to \(d\) is
\[
         \frac{I(d)}{I(r)},\qquad I(d)=d\prod_{p\mid d}(1+1/p).
\]
For the continuous spectrum this follows also from the local
diagonal values of the inner product in Young, \S8.4.
Indeed in his (8.14)--(8.15), for \(p^l\Vert d/r\)
and undilated inputs, a prime \(p\nmid r\) contributes the factor
\[
  1+(1-1/p)\sum_{j=1}^{l-1}p^{-j}+p^{-l}=1+1/p
\]
in addition to the ratio of levels. When \(p\mid r\), both
primitive characters vanish at \(p\), so only the term with
local shift zero remains. Its factor \(1-1/p\) is already present
at the primitive level and cancels in the ratio.
For the dilates \(b\mid d/r\), after division by this common
squared norm the Gram matrix is a tensor product over primes.
At \(p\nmid r\) its local matrix is the finite Toeplitz section
with constant diagonal one and \(j\)-th off-diagonal
\[
 a_j=p^{-j/2}\frac{\lambda(p^j)-p^{-1}\lambda(p^{j-2})}{1+1/p}
 \quad(j\ge1),\qquad \lambda(p^{-1})=0.
\]
At \(p\mid r\) the off-diagonal is
\(a_j=p^{-j/2}\lambda(p)^j\), with \(\lambda(p)=0\) allowed.
To check these assertions for cusp forms at the level \(d\), unfold
the inner product of \(f_{b_1},f_{b_2}\) against the Eisenstein
series of the cusp at infinity (with the factor \(y^k\) in
holomorphic weight). Divide by the same integral for \(b_1=b_2=1\)
and take the limit at its simple pole \(s=1\). This gives the
normalized Gram entry, since the residue is a common nonzero
constant. The equal frequencies in the numerator are the multiples
of \(l=\operatorname{lcm}(b_1,b_2)\). The archimedean factors cancel
and the quotient before taking the limit is
\[
  \frac{\sqrt{b_1b_2}}{l^s}
  \frac{\sum_{n\ge1}\lambda(nl/b_1)\lambda(nl/b_2)n^{-s}}
       {\sum_{n\ge1}\lambda(n)^2n^{-s}} .
\]
This follows in both weights by changing variable from \(y\) to
\(lny\) in the \(n\)-th summand. In weight zero, reflection of the
negative frequencies gives a common factor. The eigenvalues are
real for trivial character. At a prime where the two valuations
differ by \(j\), write \(S_j=\sum_{i\ge0}\lambda(p^{i+j})
\lambda(p^i)p^{-i}\). The local factor at the pole is
\(p^{-j/2}S_j/S_0\). At a good prime \(S_1(1+1/p)=\lambda(p)S_0\)
and \(S_j=\lambda(p)S_{j-1}-S_{j-2}\) for \(j\ge2\).
At a bad prime \(S_j=\lambda(p)^j S_0\). This proves the claimed
formulas. For the Eisenstein case the same local entries are
given by Young's equation (8.12).

For the first formula the Fourier series of these diagonals is
a positive constant times
\[
       |1-\lambda(p)p^{-1/2}e(x)+p^{-1}e(2x)|^{-2}.
\]
Indeed \(a_1=p^{-1/2}\lambda(p)/(1+1/p)\), and \(a_j\) satisfies
the order-two Hecke recurrence for \(j\ge2\).
Multiplication by the polynomial and its conjugate cancels
all nonconstant coefficients. The constant is fixed by the
integral one. The second formula gives the ordinary Poisson kernel.
By the local bound for Satake parameters \(p^{7/64}\), each density
is bounded above and bounded away from zero, uniformly in the matrix
size for each fixed \(p\). For large \(p\) both bounds are
\(1+O(p^{-1/2+7/64})\). Integrating against the square of a
trigonometric polynomial proves that both the Gram matrix and its
inverse have operator norm \(\ll_\epsilon d^\epsilon\).
Thus for an upper bound one may sum the squares for the individual
dilates at cost \(X^\epsilon\), including the factor \(I(r)/I(d)\)
for comparison with the primitive level.

For the principal space write \(\tau_t(n)=\sum_{ab=n}(a/b)^{it}\)
for real \(t\). The spectral projector in a fixed pair of
positive indices \(m,n\) is
\begin{equation}
        C(t)\frac{F_d(m,n;t)}{d}\,dt,\qquad
        C(t)\ll_\epsilon (2+|t|)^\epsilon .
 \tag{T.2}\label{eq:principal}
\end{equation}
Here \(C(t)\) is the common level-one scalar, a constant times
\(|\zeta(1+2it)|^{-2}\) in harmonic normalization. This follows
from the Fourier expansion at level one and projection with the
inverse Gram matrix. For \(p^j\Vert d\), \(a=\operatorname{ord}_p(m)\),
\(b=\operatorname{ord}_p(n)\), let \(G_j\) be the matrix just described
on \(0,\ldots,j\), with \(\lambda=\tau_t\). The local factor of \(F_d\)
at \(p\) is
\[
 f_j(a,b)=(1+\ind_{j>0}/p)^{-1}
           u_j(a)^{\mathsf T}G_j^{-1} u_j(b),\qquad
 u_j(a)_l=\ind_{l\le a}p^{l/2}\tau_t(p^{a-l}).
\]
For \(j=0\) this also specifies the factors at \(p\nmid d\).

Define \(A_r(m,n;t)=\sum_{d\mid r}\mu_{\rm M}(r/d) F_d(m,n;t)\),
where \(\mu_{\rm M}\) denotes the Möbius function. We claim,
for each \(\delta>0\), uniformly in \(t\),
\begin{equation}
 \sum_{m,n\asymp N}|b_m b_n|\sum_{r\ge1}
       \frac{|A_r(m,n;t)|}{r^\delta}
          \ll_{\epsilon,\delta} N^2 X^\epsilon .
 \tag{T.3}\label{eq:projerr}
\end{equation}
Indeed, \(|b_n|\ll \tau_3(n)\), the ternary divisor function.
In the local factors of \(A_r\) use \(f_j-f_{j-1}\) for \(j\ge1\)
and \(f_0\) otherwise. When \(a=b=0\), the difference is
\(O(1/p)\). To see this, the off-diagonal part of the level-one
Gram matrix at \(p\) has norm \(O(p^{-1/2})\), and its diagonal
vanishes, so its inverse correction on the diagonal starts with
the second power. Small primes are covered by the uniform
fixed-prime bounds. For \(a+b=1\), the difference is \(O(1)\),
using the off-diagonal inverse bound \(O(p^{-1/2})\).
For \(a+b\ge2\), use \(O((1+a)^2(1+b)^2p^{(a+b)/2})\).
Weighting the \(m,n\) sums by \(m^{-1-\epsilon'}n^{-1-\epsilon'}\),
the resulting Euler product converges for every \(\epsilon'>0\).
The \(j=0\) part contributes \(1+O(p^{-1-\epsilon'})\)
at a prime, and the \(j\ge1\) part \(O_{\delta,\epsilon'}(p^{-1-\delta})\).
This proves \eqref{eq:projerr} after decreasing \(\epsilon'\).

For a smooth function \(g\) with compact support in \((0,\infty)\),
partial summation, or the Riemann sum on each progression, gives
\begin{align}
 \sum_{d\ge1} g(d/D)\frac{F_d}{d}
   &= \left(\int_0^\infty g(y)\frac{dy}{y}\right)
                 \sum_{r\ge1}\frac{A_r}{r}
      +O_g\left(D^{-1+\delta}\sum_{r\ge1}\frac{|A_r|}{r^\delta}\right).
 \tag{T.4}\label{eq:projavg}
\end{align}
Here \(D>0,\ 0<\delta<1\). In fact put \(f(y)=g(y)/y\),
extended by zero at the origin. Choose \(R\ge1\) such that
\(g\) and \(g(1/y)\) vanish outside \((1/R,R)\). If \(B_0,L_0\)
bound the absolute value and the Lipschitz constant of \(f\), then
for \(u>0\)
\[
 \left|u\sum_{1\le k\le R/u} f(ku)-\int_0^R f(y)\,dy\right|
 \le \max(L_0R+B_0,2B_0R)\min(1,u).
\]
For \(u\le1\) each full interval has error at most \(L_0u^2\)
and the final interval contributes at most \(B_0u\). For \(u>1\)
bound both terms separately. Insert \(d=rk\) after writing
\(F_d=\sum_{r\mid d}A_r\). The error for \(r\) is bounded by the
displayed right side with \(u=r/D\), multiplied by \(|A_r|/r\).
Since \(\min(1,u)\le u^{1-\delta}\), we obtain \eqref{eq:projavg}.
This also covers \(r>RD\), when the finite sum is empty.
For \(g(D/d)\) use \(g(1/y)/y\) in place of \(f\), with the same
integral by the change of variable \(y\mapsto1/y\).

\subsection{The estimate at a smaller level}\label{sec:small}
Let \(d,T\ge1\) and put \(C_d=dT^2\). Allow any family up to
height \(T\), including holomorphic cusp forms up to weight
\(O(T)\). We claim
\begin{equation}
 \int_{d,\ \mathrm{outside}\ \mathcal P}
 \left|\sum_n b_n (n/N)^{i\alpha}\rho_j(n)\right|^2\,d\omega_j
 \ll_\epsilon X^\epsilon (B+|\alpha|)^C
                T^2 C_d N .
 \tag{T.5}\label{eq:low}
\end{equation}
Here \(d,T\) are polynomial in \(X\). We also need this estimate
on the principal family at sufficiently large real heights,
as specified below.

\paragraph{A second moment and convexity.}
For a primitive vector \(j\) of conductor \(r\mid d\) outside
\(\mathcal P\), let \(L_j(s)\) be its standard degree-two function,
with Dirichlet coefficients \(\lambda_j(n)\). This includes a pair
of primitive nonprincipal Dirichlet functions with opposite shifts
on the continuous spectrum. Let \(C_r=rT^2\),
\(s=\sigma+i\tau\), \(\sigma=1/2+\eta_0\) and
\(0<\eta_0<1/20\). We use
\begin{align}
 |L_j(s)|&\ll_{\eta_0,\epsilon}
 X^\epsilon (2+|\tau|)^C C_r^{1/4},\notag\\
 \int_{r,\ \mathrm{primitive},\ \mathrm{outside}\ \mathcal P}
   |\rho_j(1)L_j(s)|^2\,d\omega_j
 &\ll_{\eta_0,\epsilon} X^\epsilon (2+|\tau|)^C T^2 .
 \tag{T.6}\label{eq:lowtwo}
\end{align}
Here the heights in the integral are at most \(T\).
The completed primitive functions satisfy the standard functional
equations of modulus-one root number. The gamma factors are
\(\Gamma_\mathbb R(s+\delta_j\pm it_j)\), \(\delta_j\in\{0,1\}\),
or \(\Gamma_\mathbb C(s+(k-1)/2)\) in holomorphic weight \(k\).
The exceptional parameters have \(|\Im t_j|\le7/64\).
On \(1+\eta_0+i\mathbb R\) use the absolute bound \(O(X^\epsilon)\)
from \href{https://arxiv.org/pdf/math/0305299\#page=12}
{Molteni's estimate as stated by Harcos, Theorem~1.2 and (1.9)}.
For a Dirichlet pair absolute convergence suffices.
At \(-\eta_0+iv\) the functional equation and Stirling's formula
therefore give \(O(X^\epsilon C_r^{1/2+\eta_0}(2+|v|)^C)\).
The functions are entire and of finite order in this strip.
Convexity between these lines gives the first assertion of
\eqref{eq:lowtwo}. The exponent is
\((1/2+\eta_0)(1+\eta_0-\sigma)/(1+2\eta_0)=1/4\).

For the second assertion integrate
\(L_j(s+z)e^{z^2} C_r^z/z\) on the line \(\Re z=2\) with
measure \(dz/(2\pi i)\). The left boundary estimate just
given permits moving to \(\Re z=-\sigma-\eta_0\). Thus
\[
 L_j(s)=\sum_{n\ge1}\lambda_j(n)n^{-s}V(n/C_r)
            +O_{\eta_0,\epsilon}\big(X^\epsilon (2+|\tau|)^C\big),
 \qquad
 V(x)=\frac{1}{2\pi i}\int_{(2)} e^{z^2}x^{-z}\frac{dz}{z}.
\]
Indeed \(C_r^{1/2+\eta_0-\sigma-\eta_0}\le1\), and the only pole
encountered is the one at zero. Contour shifting gives
\(V(x)\ll_A(1+x)^{-A}\) for each fixed \(A\).
At primitive level \(\rho_j(1)\lambda_j(n)=\rho_j(n)\), also for
indices sharing factors with \(r\). Apply \eqref{newR:di} on a
block \(n\asymp U\), extending the positive norm to the full family.
The squared cost of the block is at most
\[
  X^\epsilon(T^2+U/r)\, U^{-2\eta_0}(1+U/C_r)^{-4}.
\]
These bounds sum in norm with the required cost because
\(C_r=rT^2\). For instance terms past \(C_r X^2\) may first be
removed pointwise by the rapid decay and the Hecke bound.
The error term uses \eqref{newR:di} at index one.
This proves \eqref{eq:lowtwo}. In particular for any three
ordinates \(\tau_i\),
\begin{equation}
 \int_{r,\ \mathrm{primitive},\ \mathrm{outside}\ \mathcal P}
 |\rho_j(1)|^2\prod_{i=1}^3 |L_j(\sigma+i\tau_i)|^2\,d\omega_j
  \ll_{\eta_0,\epsilon} X^\epsilon
     (2+\max_i|\tau_i|)^C T^2 C_r .
 \tag{T.7}\label{eq:prodthree}
\end{equation}
Use the pointwise bound twice and the second moment once.

\paragraph{Three Mellin variables.}
Consider a dilate by \(b\mid d/r\) of a primitive form \(j\).
Apart from \(\sqrt b\,\rho_j(1)\), the multiple Dirichlet series is
\[
 \sum_{\substack{b\mid l_1l_2l_3\\(l_i,c_i)=1}}
 \frac{\lambda_j(l_1l_2l_3/b)}{\prod_{i=1}^3 l_i^{s_i}}.
\]
At a prime outside \(br c_1c_2c_3\), write \(x_i=p^{-s_i}\).
The local factor is exactly the product of the three local
\(L_j(s_i)\) factors times
\[
       1-x_1x_2-x_2x_3-x_1x_3+\lambda_j(p)x_1x_2x_3 .
\]
This follows by summing the recurrence for the Hecke coefficients,
or by using the two Satake roots and continuity at equality.
Consequently, throughout \(\Re s_i\ge\sigma\), the continuation is
\begin{equation}
          L_j(s_1)L_j(s_2)L_j(s_3)\,H_j(s_1,s_2,s_3),
 \qquad |H_j|\ll_{\eta_0,\epsilon} X^\epsilon b^{-\sigma}.
 \tag{T.8}\label{eq:tridir}
\end{equation}
Indeed, the sum of absolute errors at the good primes converges
by \(2\sigma>1\), \(3\sigma-7/64>1\). At each remaining prime
let \(v\) be the valuation of \(b\). Sum over the triples of
valuations of total \(v+l\), \(l\ge0\), using
\(|\lambda_j(p^l)|\le(l+1)p^{7l/64}\). Including the inverse
local factors of the three functions gives
\(O((1+v)^2 p^{-v\sigma})\) per prime. The product of these
constants apart from \(b^{-\sigma}\) is \(O_\epsilon(X^\epsilon)\)
by the divisor bound. The correction \(H_j\) is holomorphic
in this region and may have zeros.

Apply Mellin inversion to the three weights after inserting
the constraint \(b\mid l_1l_2l_3\) for the dilate. The twist
\((n/N)^{i\alpha}\) translates all three ordinates by \(\alpha\)
in the same direction. Shift all three contours to \(\Re s_i=\sigma\).
For the nonprincipal families there are no poles to cross.
The \(L^1\) norms of the Mellin transforms with polynomial weights
of fixed degree are bounded by a fixed power of \(B\), by repeated
integration by parts. Apply Minkowski's inequality and
\eqref{eq:prodthree} after taking out the uniform bound on \(H_j\).
The resulting squared estimate for the dilate, including its
normalizing factor, is
\[
  \ll_{\eta_0,\epsilon}
 X^\epsilon(B+|\alpha|)^C T^2 C_r\,N^{1+2\eta_0}
               b^{1-2\sigma}\frac{I(r)}{I(d)}.
\]
Use \(b^{1-2\sigma}\le1\), the inverse Gram estimate above and
the divisor bound for the choices of \(r,b\). Choosing \(\eta_0\)
and then the auxiliary losses sufficiently small in terms of the
desired exponent proves \eqref{eq:low}. The polynomial powers
of \(B\) and \(2+|\alpha|\) here can be chosen independently
of \(\eta_0\).

\paragraph{The principal family at large height.}
At primitive level one \(L_j(s)=\zeta(s+it)\zeta(s-it)\).
On the line \(\Re s=\sigma\), ordinary convexity for \(\zeta\)
bounds each factor by
\(O_{\eta_0,\epsilon}((2+|\Im s|)^C(2+|t|)^{1/4+\epsilon})\).
The squared product of three degree-two functions thus costs
at most \(T^{3+O(\epsilon)}\) times polynomial factors in their
ordinates. The harmonic density at index one is
\(O_\epsilon((2+|t|)^\epsilon)\) by \eqref{eq:principal}.
Including the length \(O(T)\) gives the bound \(T^2 C_1\)
of \eqref{eq:prodthree} up to the allowed losses.
To avoid poles when moving contours, take
\(B_1=B^2 X^{\epsilon_1}\) and assume \(|t|>10 B_1\),
\(|\alpha|\le B_1\), with \(\epsilon_1>0\) arbitrarily small.
Truncate each original Mellin integral at height \(2B_1\) before
translating. There are no poles in the resulting rectangles,
and the horizontal parts and the truncation errors are
\(O_A(X^{-A})\) for any fixed \(A\), using sufficiently many
derivatives and polynomial bounds. Thus \eqref{eq:low} holds
also for this part of the continuous spectrum, up to negligible
errors. If larger auxiliary frequencies are needed, \(B_1\)
can be increased to any polynomial bound at least \(B^2 X^{\epsilon_1}\).

\subsection{Two applications of Kuznetsov}\label{sec:twoK}
Take a nonnegative smooth \(g\) supported in a compact subinterval
of \((0,\infty)\), at least one on \([1,2]\).
Let \(h(t)\) be a positive constant times
\[
 e^{-t^2/B^2}\prod_{\nu=0}^{11}\left(t^2+(\nu+1/2)^2\right).
\]
Choose the constant large enough for \(h\ge1\) on the real
segment \(|t|\le B\) and on the exceptional parameters.
On the rest of the real line \(h\) is nonnegative. We bound the positive expression
\[
  \mathcal L(Z)=\sum_q g(q/Z)
    \int_{q,\mathcal M\setminus\mathcal P}
       h(t_j)\left|\sum_n b_n\rho_j(n)\right|^2\,d\omega_j.
\]
Use \href{https://arxiv.org/pdf/1609.06740\#page=6}{Humphries,
Theorem~2.3}, with both indices positive and no coprimality
condition, for the full Maass and continuous spectrum. With
the convention of that theorem absorb \(\sqrt n\) into each
Fourier coefficient and \(4\pi/\cosh\pi t\) into the measure,
with the extra \(dt/(4\pi)\) in the continuous part. The
geometric transform is
\[
       H(x)=2i\int_{\mathbb R}
             J_{2it}(x)\frac{t h(t)}{\cosh\pi t}\,dt .
\]
The diagonal costs \(O(X^\epsilon B^C ZN)\) since
\(\sum|b_n|^2\ll X^\epsilon N\).
Before subtracting the original principal space, the remaining
geometric expression, with \(d=c/q\), is
\begin{equation}
 \sum_{m,n} b_m\overline{b_n}
 \sum_{d\ge1}\sum_{d\mid c}
 \frac{S(m,n;c)}{c}
 H\left(\frac{4\pi\sqrt{mn}}c\right)
 g\left(\frac{c}{dZ}\right).
 \tag{T.9}\label{eq:switch}
\end{equation}
The new level is \(d=c/q\). The sum over \(d\mid c\) here
means the sum over positive multiples \(c\) of each fixed \(d\).

Apply geometric-to-spectral Kuznetsov at this level, as in
\href{https://arxiv.org/pdf/1504.05549v4}{Drappeau, Lemma~4.5},
to the compactly supported test
\[
  H(x)\,g\left(\frac{4\pi\sqrt{mn}}{dZx}\right).
\]
For weight zero at infinity this expresses the geometric sum as
a sum over Maass forms, Eisenstein series and holomorphic cusp forms.
There is no extra diagonal for a compactly supported test in this
direction. We use \eqref{eq:low} for the nonprincipal families.
We will match the low principal terms using the same spectral weights in the two formulas.

\paragraph{Estimates for the transforms.}
Here are details of the bounds needed in this second use of the
formula. Write \(d\asymp D\), \(\Delta=N/(DZ)\), and let
\(y_1=m/N,y_2=n/N\). Include fixed cutoffs in the \(y_i\) equal
to one on their required supports and supported in compact
positive intervals. If \(K_t(x)\) denotes the same-sign Bessel
kernel (or the holomorphic kernel) in the second formula,
the transformed weight is an integral with measure \(dx/x\).
On \(x\asymp\Delta\), it satisfies, for fixed \(A\ge1\),
\begin{equation}
 \left|\int_0^\infty H(x)g\left(\frac{4\pi N\sqrt{y_1y_2}}{dZx}\right)
                 K_t(x)\frac{dx}{x}\right|
 \ll_A B^{C_A}
 \begin{cases}
  \Delta^{10}(1+T)^{-A}, & \Delta\le1,\\
  \Delta^{-1}(1+T/\sqrt\Delta)^{-A}, & \Delta>1 .
 \end{cases}
 \tag{T.10}\label{eq:trans}
\end{equation}
Here \(T\asymp1+|t|\) or the holomorphic weight, with \(T=1\)
on the exceptional spectrum. Any fixed number of derivatives
in \(\log y_i\) is allowed, with the exponent \(C_A\) unchanged,
since these only differentiate \(g\) or the fixed cutoffs.

For small \(x\), move the line in \(H\) to \(\Im t=-10\).
The polynomial in \(h\) cancels the crossed poles.
The series for \(J_{2it}\) and Stirling's formula give
\(H(x)\ll B^C x^{20}\) with the same power of \(x\) after
any fixed number of logarithmic derivatives. Combine this with
the small-argument bounds at the end of Appendix R. For arbitrary
decay in real height one can repeat the integrations by parts there.

For \(x\ge1\), the same-sign imaginary-order kernel is
\(O(x^{-1/2})\) uniformly for real \(t\), and also for the
exceptional parameters. Indeed \(v(x)=\sqrt x J_\nu(x)\) satisfies
\(v''+qv=0\) with \(q=1+(1/4-\nu^2)/x^2\).
For imaginary \(\nu=2it\) divide by \(\cosh\pi t\).
For real \(|\nu|\le 7/32\) no divisor is needed.
In both cases the energy \(|v|^2+|v'|^2/q\) of the normalized
solution is increasing and is bounded at infinity by an absolute
constant from the fixed-order asymptotic
\href{https://dlmf.nist.gov/10.17}{DLMF, \S10.17}.
Thus \(J_\nu\) after normalization is \(O(x^{-1/2})\), and its
logarithmic derivative in \(x\), meaning \(xJ_\nu'(x)\) with the
same normalization, is \(O((1+|\nu|)x^{1/2})\).
Near order zero the quotient in the kernel uses a difference.
Uniform bounds for the order derivative follow by Cauchy's formula
on compact sets of orders. On such sets Gronwall's inequality
for \(|v|^2+|v'|^2\) uses the integrable perturbation \(O(x^{-2})\).
For holomorphic weight \(k\) the bound \(O(x^{-1/2})\) holds if
\(x\ge 2(k-1)\) since \(q\ge3/4\) and
\(q|v|^2+|v'|^2\) is increasing there. Otherwise use
\(|J_{k-1}(x)|\le1\) from its integral representation.

With \(\partial=x\,d/dx\), the operator \(\mathcal B=\partial^2+x^2\)
is symmetric for \(dx/x\), and \(\mathcal B J_\nu=\nu^2 J_\nu\).
For \(x\asymp\Delta\ge1\) and any smooth cutoff \(\psi(x/\Delta)\)
with bounded derivatives,
\[
 \left|\mathcal B^l\{\psi(x/\Delta)H(x)\}\right|
       \ll_l B^{C_l}\Delta^{l-1/2}.
\]
In fact acting on \(P J_\nu+Q\partial J_\nu\) yields coefficients
\[
 \partial^2P+\nu^2P+2(\nu^2-x^2)\partial Q-2x^2 Q,\qquad
 2\partial P+\partial^2Q+\nu^2Q.
\]
At step \(l\) the coefficients and their fixed logarithmic
derivatives are bounded by \(\Delta^l,\Delta^{l-1}\), respectively,
times polynomials in \(|\nu|\), by induction starting with \(Q=0\).
Integrate over the Gaussian defining \(H\).
Moving powers of \(\mathcal B\) from the kernel to the test therefore
gains \(\Delta/T^2\) per step for large \(T\).
In the holomorphic range \(k\gg\Delta\) one more step absorbs
the possible loss \(\Delta^{1/2}\) in the elementary Bessel bound.
This proves \eqref{eq:trans}.

\paragraph{The normalization and the inversion needed for the principal term.}
Both cited formulas use the coefficients of the Whittaker expansion
at the cusp at infinity. For positive indices, in the spectral measure
of the first formula, the kernel for a real parameter in the second
formula is
\[
  K_t(x)=\frac{i}{2\sinh(\pi t)}D_t(x),\qquad
  D_t(x)=J_{2it}(x)-J_{-2it}(x).
\]
Indeed the transform in Drappeau (4.10) has factor
\(2\pi i/\sinh(\pi t)\), while the measure in (4.16)--(4.17)
has \(1/(4\pi)\) times the weights of Humphries, Theorem~2.3.
The order of the conjugates is immaterial here, since the principal
projector at fixed \(t\) is real symmetric. We need the identity
\begin{equation}
       \int_0^\infty H(x)K_t(x)\frac{dx}{x}=h(t)
               \qquad (t\in\mathbb R\setminus\{0\}).
 \tag{T.10a}\label{eq:invprincipal}
\end{equation}
We give a verification to fix the constants. It suffices to take
\(t>0\). Set \(F(r)=r h(r)/\cosh(\pi r)\), so that
\(H(x)=2i\int_0^\infty D_r(x)F(r)\,dr\).
Integrate first on \(\delta\le x<\infty\), with \(0<\delta<1\).
The Gaussian and the Bessel bounds justify interchanging integrals.
For \(r,t>0,\ r\ne t\), Bessel's equation gives
\[
 \int_\delta^\infty D_r D_t\frac{dx}{x}=
 \frac{(\partial D_r)(\delta)D_t(\delta)-
             D_r(\delta)(\partial D_t)(\delta)}{4(r^2-t^2)}.
\]
At infinity the boundary term vanishes since both functions have
a constant times \(x^{-1/2}\sin(x-\pi/4)\) as leading term, with
the differentiated expansion as well.

Write \(L=2\log(2/\delta)\), \(\gamma_r=1/\Gamma(1+2ir)\),
\(U_r=\gamma_r e^{-irL}\).
At the lower endpoint the two leading terms are
\(D_r=U_r-\overline U_r\) and
\(\partial D_r=2ir(U_r+\overline U_r)\).
The errors in both substitutions are
\(O(\delta^2(1+r)|\gamma_r|)\) from the power series.
They give \(o(1)\) after integration in \(r\) against \(F\).
In a fixed neighbourhood of \(t\) the error numerator vanishes
at \(r=t\) and its order derivative is \(O_t(\delta^2(1+L))\),
by differentiating the same series. Elsewhere use the Gaussian.
The resulting leading quotient is
\[
 \frac i2\frac{U_r U_t-\overline U_r\,\overline U_t}{r+t}
   +\frac i2\frac{\overline U_r U_t-U_r\overline U_t}{r-t}.
\]
The first term tends to zero after integration.
In the second, replace the smooth amplitudes near \(t\) by their
values there, using a smooth compact cutoff equal to one near \(t\).
The remainders tend to zero by the Riemann--Lebesgue lemma.
The sine integral gives the limit
\(-\pi|\gamma_t|^2 F(t)\), since the remaining kernel is
\(-\sin((r-t)L)/(r-t)\). Multiplying by
\(2i\cdot i/(2\sinh(\pi t))\) and using
\(|\gamma_t|^2=\sinh(2\pi t)/(2\pi t)\) gives \eqref{eq:invprincipal}.
The full integral there converges absolutely by the bounds on \(H\)
and \(K_t\). The single parameter zero is immaterial to the
continuous integral.

\paragraph{Matching the two low principal contributions.}
Take \(|t|\le10B_1\) and put
\[
  M_{m,n}(t)=C(t)
     \left(\int_0^\infty g(y)\frac{dy}{y}\right)
                 \sum_{r\ge1}\frac{A_r(m,n;t)}r .
\]
In the original spectral sum the projector summed over \(q\)
with weight \(g(q/Z)\) is \(M_{m,n}(t)\,dt\) up to the
error in \eqref{eq:projavg}. Including the factor \(h(t)\)
and the coefficients, the integrated error is
\(\ll X^\epsilon B_1^C N^2/Z\) by \eqref{eq:projerr}, taking
the small \(\delta\) in \eqref{eq:projavg} sufficiently small.
In \eqref{eq:switch} apply \eqref{eq:projavg} to the principal
projector at fixed \(m,n,t,x\), now with the reversed argument
and \(D=4\pi\sqrt{mn}/(Zx)\). The main term before integration
against \(H K_t\) is again \(M_{m,n}(t)\,dt\). Hence its
integral equals the original main term by \eqref{eq:invprincipal}.
The new error is bounded by
\[
 X^\epsilon B_1^C N^2
  \left(\frac{Z}{N}\right)^{1-\delta}
  \sup_{|t|\le10B_1}\int_0^\infty
         |H(x)K_t(x)|x^{1-\delta}\frac{dx}{x}
       \ll_{\delta,\epsilon} X^{2\epsilon} B_1^{C'} ZN .
\]
Here \(H K_t\ll B^C/x\) above one and the small-argument estimate
for \(H\) controls the origin. These absolute bounds together
with \eqref{eq:projerr} also justify integrating the expansion
of the projector. The two main terms have opposite signs in
the expression for \(\mathcal L(Z)\). We can omit the remaining
subtraction of the high principal term on the original side
in an upper bound because its total quadratic form is nonnegative.

\paragraph{All other terms.}
Expand the two cut-off variables in \eqref{eq:trans} by Fourier
inversion in their logarithms. Its bound is then multiplied by
\((1+|\alpha_1|+|\alpha_2|)^{-J}\) for any fixed \(J\).
At each level the two sums have coefficients \(b_n(n/N)^{i\alpha}\)
or their conjugates. Use Cauchy--Schwarz and \eqref{eq:low} on each
height block. The restriction \(|\alpha|\le B_1\) for the high
principal family is harmless. Outside this range use the ordinary
spectral large sieve \eqref{newR:di} with the squared coefficient
bound \(O_\epsilon(X^\epsilon N)\) and take \(J\) sufficiently
large in terms of \(\epsilon_1\). This makes the tail negligible,
without changing the fixed power of \(B\) in \eqref{eq:trans}.
Only polynomial ranges of \(d,T\) are necessary here.
For example, choose \(C_0\) sufficiently large in terms of the
fixed powers bounding \(N,Z,B\). For \(d>X^{C_0}\) the
small-\(\Delta\) estimate and the ordinary sieve give a convergent
negligible tail, and for \(T>X^{C_0}\) one uses \eqref{eq:trans}
with \(A=10\) as in Appendix~X. These tail estimates also apply to any
subfamily by positivity of the large sieve.

The cost for a block \(d\asymp D\) and height \(T\), up to a
factor \(X^\epsilon B^C\), is at most
\[
 N D^2 T^4
 \begin{cases}
  \Delta^{10}(1+T)^{-10},&\Delta\le1,\\
  \Delta^{-1}(1+T/\sqrt{\Delta})^{-10},&\Delta>1 .
 \end{cases}
\]
Indeed \eqref{eq:low} costs \(N d T^4\) at one level, and the
factor from the transform is paid once. Summing over dyadic
\(T\) leaves \(N D^2\) multiplied by \(O(\Delta^{10})\) or
\(O(\Delta)\), respectively. Since \(D=N/(Z\Delta)\), the two
dyadic sums over \(D\) converge with total cost
\[
                   \ll N (N/Z)^2\ll B^6 ZN .
\]
The last comparison uses \(N\ll B^3 Z^{3/2}\), which also implies
\(N^2/Z\ll B^3 ZN\) in the original projection error.
Choose \(\epsilon_1\) small enough to absorb the fixed powers of
\(X^{\epsilon_1}\) into the final loss, and shrink the other
auxiliary exponents. Positivity on the original side now proves
\eqref{eq:m6raw}.\qed

\subsection{Hecke products and indices sharing factors with the level}
For positive integers \(m_1,m_2,m_3\) use the following formal
product of basis symbols \([n]\).
\[
 [m_1]\star[m_2]\star[m_3]
       =\sum_{d\mid(m_1,m_2)}
          \sum_{e\mid(m_1m_2/d^2,m_3)}
             [m_1m_2m_3/(de)^2].
\]
This is the unramified Hecke multiplication as an abstract
commutative associative algebra. For example its prime factors
are the polynomial algebras with basis \(U_a(T/2)\) for
\([p^a]\), where \(U_a\) is the Chebyshev polynomial of the
second kind. The two-factor multiplication follows directly
from the recurrence \(U_{a+1}(x)=2xU_a(x)-U_{a-1}(x)\).
This definition is applied to \emph{all} primes independently
of the level. It does not assert an unramified relation at a
prime dividing the actual level.

Take \(a_m=w(m/M)\), \(1\ll M\ll B\sqrt Z\), with the conventions
of Lemma~\ref{lem:prod}. Let \(\beta_n\) be the coefficients of
\((\sum a_m[m])^{\star3}\) and put
\[
                    L_j^*=\sum_n\beta_n\rho_j(n).
\]
We have
\begin{equation}
 \sum_{q\sim Z}\int_{\substack{q,\ \mathcal M\setminus\mathcal P\\ |t_j|\le B}}
        |L_j^*|^2\,d\omega_j
         \ll_\epsilon X^\epsilon B^C ZM^3 .
 \tag{T.11}\label{eq:m6hecke}
\end{equation}
Indeed, for given \(d,e\) in the multiplication put
\(e_1=(e,m_1/d)\), \(e_2=e/e_1\). The exact substitution
\[
 m_1=de_1 l_1,\qquad m_2=de_2 l_2,\qquad m_3=e_1e_2 l_3,
 \qquad (l_1,e_2)=1
\]
is reversible. The resulting index is \(l_1l_2l_3\).
For this triple \(d,e_1,e_2\), Lemma~\ref{lem:prod} has
\(N=M^3/(de_1e_2)^2\), with bounded changes in scale allowed for
nonempty sums at the lower endpoints. Summing the norms uses only
\(\sum 1/(de_1e_2)\ll(1+\log X)^3\).

Fix a level \(q\sim Z\) whose prime factors are at least \(X^{c_*}\).
Take a basis diagonalizing the Hecke operators away from \(q\).
For each \(h\mid q^\infty\), set
\[
 W_h=\sum_{(l,q)=1}a_{hl}\lambda_j(l),\qquad W=W_1 .
\]
There are \(X^{o(1)}\) nonempty \(h\)'s. An exact identity is
\begin{equation}
 L_j^*=\rho_j(1)W^3+
   \sum_{k=1}^3 \binom3k W^{3-k}
      \sum_{\substack{h_i\mid q^\infty,\ h_i>1\\1\le i\le k}}
         W_{h_1}\cdots W_{h_k}
         \sum_{[h]\ {\rm in}\ [h_1]\star\cdots\star[h_k]}\rho_j(h).
 \tag{T.12}\label{eq:bad}
\end{equation}
The innermost sum includes multiplicities. In fact one first
separates the ramified factors in each integer in the abstract
product. On evaluating at \(\rho_j\), their product stays formal,
while multiplication away from \(q\) acts by the eigenvalues.
This proves the identity without dividing by any coefficient.

From \eqref{eq:bad},
\(|\rho_j(1)W|^2\) is bounded by \(X^{o(1)}\) times the sum of
the following nonnegative quantities:
\[
 |\rho_j(1)|^{4/3}|L_j^*|^{2/3},\qquad
 |\rho_j(1)|^{2-2/k}|\rho_j(h)|^{2/k}
                      \prod_{i=1}^k|W_{h_i}|^{2/k}.
 \tag{T.13}\label{eq:split6}
\]
If \(\rho_j(1)W=0\) the bound is immediate.
Otherwise compare \(|\rho_j(1)W^3|\) with the largest of the terms
on the other side after rearranging \eqref{eq:bad}, then divide
by the appropriate power of \(|W|\). Each \(h\) divides
\(H'=h_1\cdots h_k\).

For use with the multiplier in Appendix R, put
\[
 B_{j,k}=|\rho_j(1)|^{1-2/k}|\rho_j(h)|^{2/k}
                    \prod_{i=1}^k|W_{h_i}|^{2/k}\quad (k=2,3).
\]
For \(k=2\) the exponent zero is interpreted as the constant one.
At a fixed level and for \(|t_j|\le B\),
\begin{equation}
                \int_q B_{j,k}^2\,d\omega_j
                 \ll_\epsilon X^\epsilon B^C M^2 X^{-c_*}.
 \tag{T.14}\label{eq:badbound}
\end{equation}
For two distinct positions \(i,l\) and \(b\mid q^\infty\),
the two-factor Hecke identity and \eqref{newR:di} imply
\[
  \int_q |\rho_j(b) W_{h_i}W_{h_l}|^2\,d\omega_j
   \ll_\epsilon X^\epsilon B^C \frac{M^2}{h_i h_l}
                               \left(1+\frac b{h_i h_l}\right).
\]
In this formula the integral is restricted to the displayed height.
The grouped coefficients have squared norm
\(\ll_\epsilon X^\epsilon M^2/(h_i h_l)\), by the divisor
count as follows. In the product of the two eigenvalues let
\(n=uv/e^2\) with \(e\mid (u,v)\). There are at most \(\tau(n)\)
choices for \(u/e,v/e\) and
\(e\ll M/\sqrt{n h_i h_l}\). Squaring this bound and summing
over \(n\ll M^2/(h_i h_l)\) gives the assertion.
The indices are \(\ll b M^2/(h_i h_l)\). For \(k=2\)
use this inequality with \(b=h\le h_1h_2\).
For \(k=3\) take the geometric mean of the three bounds for
pairs \((1,2),(1,3),(2,3)\), using \(b=h,h,1\), respectively.
Hölder gives a cost, apart from \(X^\epsilon B^C M^2\), of at most
\[
 O\left((H')^{-2/3}(h_3 h_2)^{1/3}\right)
   \ll (H')^{-1/3}\le X^{-c_*}.
\]
This proves \eqref{eq:badbound}. The case \(k=1\) of
\eqref{eq:split6} is simply \(|\rho_j(h_1) W_{h_1}|^2\), already
treated in Appendix R.

\section{A check of the principal contribution}\label{new:principalcheck}
This appendix gives a second derivation of \eqref{eq:projerr},
with a bound for each pair of indices. It then verifies the
constant in \eqref{eq:invprincipal} by a different integral.

\subsection{Local differences at each prime}
Write \(a=\operatorname{ord}_p(m)\), \(b=\operatorname{ord}_p(n)\),
\(\lambda=\tau_t(p)\), \(\lambda_i=\tau_t(p^i)\) for \(i\ge0\),
\(\lambda_i=0\) for \(i<0\), and set
\[
  \eta=\lambda/\sqrt p,\qquad z=1/p,\qquad
  c=\eta/(1+z),\qquad d_1=1-c^2,\quad d_2=(1-z^2)d_1.
\]
We have \(d_1\ge1/9,\ d_2\ge1/12\) since
\(|\lambda|\le2\) and \(4p/(p+1)^2\le8/9\).
For \(p^j\Vert d\) the matrix in Appendix~T is
\(G_j=(a_{|i-l|})_{0\le i,l\le j}\) with
\(a_0=1,\ a_1=c,\ a_l=\eta a_{l-1}-z a_{l-2}\) for \(l\ge2\).
Use the triangular matrix \(P_j\) acting on columns \(u\) by
\[
 (P_j u)_0=u_0,\quad
 (P_j u)_1=u_1-cu_0,\quad
 (P_j u)_l=u_l-\eta u_{l-1}+zu_{l-2}\quad(l\ge2)
\]
up to row \(j\). Directly,
\[
     P_jG_jP_j^{\mathsf T}=\operatorname{diag}(1,d_1,d_2,\ldots,d_2).
\]
Indeed in row \(l\ge2\) of \(P_jG_j\) the entries at \(i\le l-2\)
vanish by the recurrence and the next by \((1+z)c=\eta\).
At \(i=l\) we get \(1-\eta c+z(\eta c-z)=(1-z^2)(1-c^2)\).
The first two rows are immediate.

Set \(U_l(a)=p^{l/2}\lambda_{a-l}\) and
\(V_l(a)=(P_j U(a))_l\) for \(j\ge l\), independent of \(j\).
Invert the identity for \(G_j\) and include the change in index
at the first power of \(p\). The factors of Appendix~T satisfy
\begin{align*}
 f_0 &= \lambda_a\lambda_b,\\
 f_1-f_0 &=\frac{V_1(a)V_1(b)/d_1-z\lambda_a\lambda_b}{1+z},\\
 f_j-f_{j-1} &=\frac{V_j(a)V_j(b)}{(1+z)d_2}\qquad(j\ge2).
\end{align*}
For \(l\ge1\) use \(|\lambda_i|\le i+1\) for \(i\ge0\) to obtain
\[
 |V_l(a)|\ll (a+1)p^{l/2-(l-a)_+}\ind_{l\le a+2}.
\]
For \(l\le a\) bound the terms individually.
At \(l=a+1\) the first vanishes and the others have size
\(O(p^{l/2-1})\). At \(l=a+2\) only \(p^{l/2-2}\) remains.
All higher entries vanish. Consequently
\[
 |f_j-f_{j-1}|\ll
  (a+1)(b+1)p^{\min(a,b)}\ind_{j\le\min(a,b)+2}
 \quad (j\ge1).
\]
If \(a=b=0\), the difference at \(j=1\) is \(O(p^{-1})\)
and at \(j=2\) it is \(O(p^{-2})\).

\begin{lem}
For every pair of positive indices \(m,n\), each \(\delta>0\)
and real \(t\), the coefficients \(A_r\) of Appendix~T satisfy
\[
 \sum_{r\ge1}\frac{|A_r(m,n;t)|}{r^\delta}
     \ll_{\delta,\epsilon} (mn)^\epsilon (m,n).
\]
\end{lem}
\begin{proof}
The local factor for the absolute sum is
\(
 |f_0|+\sum_{j\ge1}|f_j-f_{j-1}|p^{-j\delta}.
\)
For \(p\nmid mn\) it is \(1+O(p^{-1-\delta})\).
For \(p\mid mn\) it is at most \(C(a+1)^2(b+1)^2p^{\min(a,b)}\)
with an absolute constant \(C\). The product of the polynomial
and constant factors over \(p\mid mn\) is bounded by a fixed
power of \(\tau(m)\tau(n)\). This argument also allows zeros
of \(\lambda_a,\lambda_b\).
\end{proof}
Since \(|b_m|\ll\tau_3(m)\) and
\[
 \sum_{m,n\le C N}(m,n)
 \le \sum_{d\le C N} d\lfloor C N/d\rfloor^2
 \ll_C N^2\log(2N),
\]
we recover \eqref{eq:projerr} uniformly in \(t\).

\subsection{Averaging the projector inside the integral}
Use \(H,K_t,g,B_1\) as in Appendix~T and set
\(D=4\pi\sqrt{mn}/(Zx)\). Substituting \(F_d=\sum_{r\mid d} A_r\)
in the second formula gives for \(d=rk\) the inner sum
\(\sum_{k\ge1} k^{-1}g(D/(rk))\).
For \(D/r\ge1\) the Riemann sum for \(u^{-1}g(1/u)\) has
error \(O_g(r/D)\) by bounded variation. For \(D/r<1\)
both the sum and the integral are bounded. After multiplication
by \(1/r\) the error is at most
\[
 O_g\big(\min(1/r,1/D)\big)
        \ll_g D^{-1+\delta}r^{-\delta},\qquad 0<\delta<1.
\]
The same argument with \(u^{-1}g(u)\) at scale \(Z\) applies
to the first formula. Both integrals equal
\(\int_0^\infty g(u)\,du/u\).

After summing over \(m,n\) and integrating over \(|t|\le10B_1\),
the two errors, apart from \(B_1^C X^\epsilon\), are bounded by
\[
 N^2 Z^{-1+\delta},\qquad
 N^2(Z/N)^{1-\delta}
 \left(\int_0^1 x^{20-7/32+1-\delta}(1+|\log x|)\,\frac{dx}{x}
       +\int_1^\infty x^{-1-\delta}\,dx\right).
\]
Both integrals converge. Take \(\delta\) so small that
\(Z^\delta,(N/Z)^\delta\) cost arbitrarily small powers of \(X\).
The first error is admissible by \(N\ll B^3 Z^{3/2}\) and
the second directly. This justifies integrating the error also
when \(D<1\). In the remaining term \(\sum A_r/r\) converges
absolutely by the lemma, and \(H K_t\) is integrable for \(dx/x\).
Thus \eqref{eq:invprincipal} changes the second main term into
the first before absolute values are taken.

\subsection{A second calculation of the inversion constant}\label{sec:weber}
For an independent check of \eqref{eq:invprincipal} we can dispense
with the Wronskian limit. Fix \(t>0\). We keep \(D_r,F,H,K_t\)
from Appendix~T and insert \(x^{2\delta}\) in the integral in
\eqref{eq:invprincipal}, with \(0<\delta<1/4\). Set
\[
  C_\delta(u,v)=
  \frac{2^{2\delta-1}\Gamma(1-2\delta)\Gamma(\delta+iu)}
       {\Gamma(1-\delta+iu)\,|\Gamma(1-\delta+iv)|^2}.
\]
The equal-argument Weber--Schafheitlin formula
\href{https://dlmf.nist.gov/10.22\#E57}{DLMF 10.22.57}
with the two orders \(2ir,\pm2it\), scale one and
\(\lambda=1-2\delta\), gives
\[
 \int_0^\infty D_r(x)D_t(x)x^{2\delta}\frac{dx}{x}
     =2\Re\{C_\delta(r+t,r-t)-C_\delta(r-t,r+t)\}.
\]
Indeed the two products with reversed signs of both orders are
complex conjugates. The convergence condition is \(0<1-2\delta<1\).
At fixed \(\delta\), Fubini against \(F(r)\,dr\) follows from the
series at zero, the real-order-parameter bounds of Appendix~T at
infinity and the Gaussian in \(F\).

We can take the real part before passing to the limit.
Write \(\operatorname{sinc} x=\sin(x)/x\), with value 1 at zero.
For \(z=\delta+iu\), the
\href{https://dlmf.nist.gov/5.5\#E3}{reflection formula}
gives
\[
  \frac{\Gamma(z)}{\Gamma(1-\bar z)}
      =|\Gamma(z)|^2\,\frac{\sin(\pi\bar z)}{\pi}.
\]
Thus, by the recurrence of \(\Gamma\), we have the exact factorization
\[
 \Re C_\delta(u,v)=\frac{\delta}{\delta^2+u^2}Q(\delta,u,v),\qquad
 Q(\delta,u,v)=2^{2\delta-1}\Gamma(1-2\delta)
  \operatorname{sinc}(\pi\delta)\cosh(\pi u)
  \frac{|\Gamma(1+\delta+iu)|^2}{|\Gamma(1-\delta+iv)|^2}.
\]
The function \(Q\) is continuous up to \(\delta=0\). Uniformly for
\(0<\delta<1/4\) we have
\[
 |Q(\delta,u,v)|\ll e^{\pi |u|+2\pi |v|}.
\]
Indeed \(|\Gamma(w)|\le\Gamma(\Re w)\) for \(\Re w>0\) by Euler's
integral. Apply reflection once more with \(w=\delta-iv\), using
\(|\sin z|\le |z| e^{|z|}\) from the exponential series, to get
\[
 \frac{1}{|\Gamma(1-w)|}
   =|\Gamma(1+w)|\,\frac{|\sin(\pi w)|}{\pi |w|}
   \ll e^{\pi |v|}.
\]

For each \(b=\pm t\) change variables to \(r=b+\delta y\). This gives
\[
 \begin{split}
 \int_{\mathbb R}F(r)\Re C_\delta(r-b,r+b)\,dr
 &=\int_{\mathbb R}
     \frac{F(b+\delta y)Q(\delta,\delta y,2b+\delta y)}{1+y^2}\,dy\\
 &\longrightarrow\frac{\pi F(b)}{2|\Gamma(1+2ib)|^2}.
 \end{split}
\]
The numerator is bounded independently of \(\delta,y\), since
\(|F(r)|e^{3\pi |r|}\) is bounded. Dominated convergence therefore
applies with a constant multiple of \((1+y^2)^{-1}\).

Finally \(H(x)=i\int_{\mathbb R}D_r(x)F(r)\,dr\) and
\(K_t=iD_t/(2\sinh \pi t)\). The regularized integral in
\eqref{eq:invprincipal} is the difference of the two integrals above,
in the order \(b=t,-t\), divided by \(\sinh(\pi t)\).
Since \(F\) is odd, both terms contribute equally.
We may remove \(x^{2\delta}\) by dominated convergence, using
\(H(x)=O_B(x^{20})\) near zero and \(H(x)K_t(x)=O_{B,t}(x^{-1})\)
at infinity. From
\href{https://dlmf.nist.gov/5.4\#E3}{DLMF 5.4.3} and the recurrence
we recover
\[
 \int_0^\infty H(x)K_t(x)\frac{dx}{x}
   =\frac{\pi\, t h(t)}{\sinh(\pi t)\cosh(\pi t)}
          \frac{\sinh(2\pi t)}{2\pi t}=h(t).
\]
This checks the sign and the factor of two in the cancellation
of the low principal terms by a second method.

\section{Using the same short sum at different levels}\label{new:short}
The estimate in Appendix~T is for a single short sequence, with the
sum over the levels taken outside the moment. The coefficients in
Appendix~R were separated before the single-level estimate.
Here we specify the separation that permits summation over \(Q\).
In particular, a phase chosen separately at each level would not
be justified by the moment estimate. All dyadic parameters in this
appendix have the meanings of Appendix~R. The analogous separation
in the presence of the shift variable is made in Appendix~W.

\paragraph{Choice of the short vector.}
After Poisson summation use a smooth partition of unity in
\(|m|>0\) instead of the sharp dyadic intervals in Appendix R.
Only \(M\ll X^{3\kappa} U\) is needed, with a fixed enlargement
of the endpoint. Upon Fourier separation in \S R.5 the coefficients
in this vector are \(a_m=w(m/M)e(m\mu/M)\) for \(m>0\).
Here \(w\) belongs to a fixed finite set of compactly supported smooth
cutoffs, and \(M\) denotes the dyadic scale. The phase parameter
is independent of the level \(Q\). Equivalently after separation
one integrates over the same frequency variables at all the
levels. The transforms may still depend on \(Q\) and on the
spectral parameter. All bounds below use their absolute values.

We may restrict \(|\mu|,|\zeta|,T\le X^{10\kappa}\).
For the frequencies this follows by arbitrarily many integrations
by parts with derivative cost \(O_j(X^{3j\kappa})\).
For \(T\) use the last subsection of Appendix R with an arbitrary
number of logarithmic derivatives. Each such derivative costs
\(O(X^{3\kappa})\) in the sense of the corresponding order of
differentiation. The series proof gives arbitrary power decay
in regular height beyond \(X^{10\kappa}\), including the
holomorphic terms. In bounding the discarded ranges it suffices
to have polynomial growth of the spectral norms, as given by
\eqref{newR:di} at the two original vectors. All remaining
scales are bounded by fixed powers of \(X\).
Take \(B=C X^{10\kappa}\) with a sufficiently large absolute
constant \(C\). In the rest of the proof \(X^{O(\kappa)+\epsilon}\)
allows a fixed implied coefficient of \(\kappa\), independent of
the margins and of \(\epsilon\). Choose \(\kappa>0\) sufficiently
small after fixing the margins, and then choose \(\omega<\kappa/2\).
We have \(M\ll B\sqrt Z\) and \(a_m\) satisfies the smoothness
hypotheses of Appendix~\ref{sec:m6}. The determinant coefficients may remain unsmoothed.

\paragraph{Summation convention.}
For clarity, let \(H_Q(\theta)\) be the spectral integral for a
fixed common frequency \(\theta\), after taking absolute values
of the transforms, and let \(g_Q(\theta)\) be the remaining
coefficient. If \(H_Q\ge0\), the estimate in this step is simply
\[
  \sum_Q\int |g_Q(\theta)|H_Q(\theta)\,d\theta
   \le \int \sup_Q |g_Q(\theta)|
                  \left(\sum_Q H_Q(\theta)\right)d\theta .
\]
An integrable majorant uniform in \(Q\), with the power costs
recorded in Appendix~X, follows from the derivative estimates.
For a subset of levels the positive bound on the right can use
all levels in the dyadic range. The dependence of the long
determinant vector on the level is retained in its separate
quadratic estimate. We use this argument after Cauchy--Schwarz,
when the short side is a nonnegative spectral moment.

\section{Averaging the shifts in the dispersion estimate}\label{app:shifts}

In Appendix R the nonzero shift \(f\) was estimated separately
before summation against \(w_f\). Here we keep the weights when
estimating the short vector. Doing so costs a larger upper limit
for the shifts. It also brings in a second parameter, the largest
mass of a single shift. We balance these two effects.

\begin{thm}\label{thm:shifts}
Use the notation and hypotheses of Appendix R with
\(1/9<a<1/8\). The conclusion \eqref{newR:main} holds on compact
subsets of the following region:
\[
 u,v>0,\quad 2u+v<1,\quad
 192u+430v<192-23(1-a),\quad 128u+320v<121+32a .
 \tag{\(\mathrm R_{4,\Sigma}\)}\label{w:four}
\]
This assertion does not require the sixth moment. With
\(c_*\ge a-10^{-4}\), using the estimate \eqref{eq:m6raw} of
Appendix T and its consequences there, the conclusion also holds
on compact subsets of
\[
 u,v>0,\quad 2u+v<1,\quad
 96u+202v<96-13(1-a),\quad 192u+480v<185+64a .
 \tag{\(\mathrm R_{6,\Sigma}\)}\label{w:six}
\]
\end{thm}

\subsection{A norm depending on two sizes of the coefficients}

We first give the estimate needed for the average over shifts.
At level \(q\), use the Maass spectrum including the continuous
part, with the normalization of \eqref{newR:di}.
Let \(A,Y,B\ge1\) with all arithmetic and size parameters bounded
by fixed powers of \(X\). Let \(h\) have all its prime factors in \(q\),
allowing \(h=1\). For complex \(b_l\) supported on
\(A\le l<2A,\ (l,q)=1\) we claim
\begin{equation}
 \int_{q,\ |t_j|\le B}
 Y^{2\beta_j}\left|\rho_j(h)\sum_l b_l\lambda_j(l)\right|^2
 d\omega_j
 \ll_\epsilon X^\epsilon (2+B)^C
 \left(\sum_l|b_l|^2+\frac{h\sqrt{YA}}q
                     \left(\sum_l|b_l|\right)^2\right).
 \tag{W.1}\label{w:trace}
\end{equation}
We will use \eqref{w:trace} only with \(B\ge2\).
By the unramified Hecke identity we may replace
\(\rho_j(h)\lambda_j(l)\) by \(\rho_j(hl)\).
Use spectral-to-geometric Kuznetsov, in the form of
\href{https://arxiv.org/pdf/1609.06740\#page=6}{Humphries, Theorem~2.3},
at infinity, with positive indices \(hl,hl'\). In particular there is
no condition of primality to the level on either index. Choose as the
spectral test a sufficiently large positive constant times
\[
        e^{-t^2/B^2}(t^2+1/4)\bigl(3+2\cos(2t\log Y)\bigr).
\]
It is nonnegative on the spectrum and majorizes \(Y^{2\beta_j}\)
in the required range. Indeed \(t^2+1/4\ge1/4-(7/64)^2\)
on the exceptional spectrum by the bound used in Appendix R,
and \(2\cos(2t\log Y)=Y^{2\beta_j}+Y^{-2\beta_j}\) there.
The diagonal gives the first term in \eqref{w:trace}.
The geometric transform, a constant times the integral of the test
against \(tJ_{2it}(x)/\cosh(\pi t)\), is
\[
             \ll (2+B)^C\min(1,(Yx)^2).
\]
For \(x\le1\) use the Bessel series on the real line for the first
bound. Moving to \(\Im t=-1\) gives the second, since the polynomial
cancels the crossed pole. Indeed the Bessel series there starts
at order two in \(x\), Stirling's formula bounds the normalized
series by a polynomial in \(1+|\Re t|\) times \(x^2\), and the
cosine costs \(O(Y^2)\).
For \(x\ge1\) use the imaginary-order bound on the real line.
For instance \(z=\sqrt x J_{2it}(x)/\cosh(\pi t)\) satisfies
\(z''+p z=0\) with \(p=1+(1/4+4t^2)/x^2\).
Then \(|z|^2+|z'|^2/p\) is nondecreasing and its limiting value
is bounded uniformly in real \(t\), by the fixed-order asymptotic
\href{https://dlmf.nist.gov/10.17}{DLMF, \S10.17}.

For each pair \(l,l'\) the Weil bound for the Kloosterman sum
at modulus \(qr\) gives the majorant
\[
 \sum_{r\ge1}\frac{\tau(qr)\sqrt{(hl,qr)}}{\sqrt{qr}}\,
            \min\left(1,\left(\frac{8\pi YhA}{qr}\right)^2\right)
       \ll_\epsilon X^\epsilon\frac{h\sqrt{YA}}q.
\]
To see this, \((hl,q)\le h\) and for \(R\ge1\) the sum of
\(\sqrt{(hl,r)}\) over \(r\le R\) is at most \(R\tau(hl)\),
by summing over divisors. Use dyadic intervals on either side of
\(8\pi YhA/q\), retaining the quadratic decay even on the first
interval when this quantity is below one. This proves \eqref{w:trace}.
All constants from normalizing the spectral weights are absolute.
In particular the bound is valid for a subfamily by positivity.

The same estimate holds in holomorphic weights \(2\le k\le B\),
with \(\beta_j=0\). Use the
\href{https://arxiv.org/pdf/1604.03224\#page=8}{Petersson formula,
Proposition~2.1} with its full basis. Its normalization in (2.12)
differs in the square from ours by a factor \(k-1\).
The estimate \(|J_{k-1}(x)|\ll\min(1,x)\), from the integer-order
integral and the small-argument series, gives the same dyadic
summation with first power in the tail. Summing over the weights
costs a fixed power of \(B\). If the index one occurs it can also
be treated on its own by \eqref{newR:di} with weight one and the
triangle inequality.

\subsection{Blocks of the original set and a common short sum}
Write \(b=1-a\), \(r_*=b+\tau\), where \(0<\tau<a\).
For now suppose
\begin{equation}
                   b+3\tau\le4v .
 \tag{W.2}\label{w:balance}
\end{equation}
The parameters \(\tau,a-\tau\) are bounded below by fixed
positive constants on the region to which the argument is applied.
This \(\tau\) replaces the very small block parameter of Appendix R.
The auxiliary parameters \(\nu,\kappa,\omega\) of Appendix R
will be taken sufficiently small compared with these constants
and the other strict margins.

In \S R.2 take blocks of length \(\lfloor X^{r_*}\rfloor\).
Normalize \(\widetilde w_f=\eta^2w_f\). Then
\[
 \sum_f\widetilde w_f=1,\quad 0\le\widetilde w_f\le
 \widetilde w_0\ll X^{-\tau},\quad
 \widetilde w_f=0\quad(|f|>X^{r_*}).
\]
The bound at zero follows by counting the blocks and the general
bound follows by Cauchy--Schwarz inside each block. In particular
the cost at shift zero is still acceptable. The other changes in
\S\S R.2--R.5 are as follows. In the Bessel argument
\(\Delta^2\ll X^{4\kappa-a+\tau}\), so we require
\(4\kappa<a-\tau\), with a fixed margin. For each nonzero \(f\)
the terms with \(g>X^\nu\) and \((s,f)>1\) are removed as before,
with the same saving. All splittings before the estimate of the
multiplier only use \(u,v>0,\ 2u+v<1,\ u+v<1\) and the inequalities
on the small parameters. Here \(u+v<1\) follows from \(2u+v<1\).
In particular \(J/V\le X^{\kappa-\sigma}\) with a suitable
margin \(\sigma>0\). The choice of \(\tau\) in \S R.2 was also
used in \S R.7, which we replace below.

Fix \(g\le X^\nu\) and the sign of \(f\). The dispersion inequality
of \S R.3 contains \(\sqrt{\Sigma(f)}\) with the common factor
\(X^{o(1)}x/(PV^{3/2})\). Thus
\[
 \sum_{g\mid f,\ f\ne0}\widetilde w_f\sqrt{\Sigma(f)}
 \le\left(\sum_{g\mid f,\ f\ne0}\widetilde w_f\Sigma(f)\right)^{1/2}.
\]
It is the \emph{expanded} square on the right that will be estimated
with the \(f\)-average retained. The zero determinant, the dual
zero frequency and the singleton \(n=1\) all have uniform bounds
in Appendix R. For all other terms use the notation \(M,N,P,V,G,U,
Z,Q,\mathcal D,Y_n\) of \S\S R.4--R.6. In particular \(M\)
is now the length of the short vector and \(Z\asymp V^2/G\).
We write \(A_0=|f|/g\) and, after Hecke inversion
\eqref{newR:inv}, write
\[
       d\mid A_0,\quad d\mid n,\qquad A'=A_0/d,\qquad
       A\le A'<2A
\]
with dyadic \(A\ge1\). Here and below \(A\) in these formulas is a
length, not the original set. Define
\[
  m_d(A)=\sum_{A\le l<2A}\widetilde w_{\pm gdl},
  \qquad 0\le m_d(A)\le1,\qquad
             \sum_{d,A}m_d(A)\ll X^{o(1)}.
\]
Only \(d A\le X^{r_*}/g\) is needed. The last bound is the
divisor bound applied to each fixed shift.

\paragraph{Independence of the vectors.}
The restriction on \(s,s'\) introduced in \S R.3 is precisely
\((Q,f)=1\) after expansion. It can be imposed after the coefficients
of the signed determinant have been formed, by requiring
\((Q,gd)=1\) and then \((Q,A')=1\). No other divisibility condition
on the \(s\)'s depends on \(f\). In the amplitude of \S R.4 the
dependence on \(f\) left before the trace formula is through
\(\Psi_f(y)=\psi(y)\overline{\psi(y-f/X)}\).
We separate this variable by a smooth Fourier integral.

At the Fourier separation of \S R.4 insert a smooth cutoff
in \(t=|f|/X^{r_*}\) supported in a fixed bounded real interval
and equal to one on \([0,1]\). Extend the formula for the amplitude
using \(f=\pm X^{r_*}t\).
Each derivative of order \(j\) in \(t\) costs \(O_j(X^{j\omega})\)
in addition to the stated bounds for the other derivatives, since
\(X^{r_*-1}\le1\). Fourier inversion in this extra variable,
also truncated at \(X^{2\kappa}\), now leaves only a phase in \(f\)
of modulus one. The truncation errors are negligible to any prescribed
power of \(X\) by taking sufficiently many derivatives. In the
proof of \eqref{newR:tv} undo the extra integration in just the
same way as the two previous integrations. For fixed real \(t\)
the two \(j,j'\) weights still separate, each with variation
\(O(X^\kappa)\), and the cutoff has bounded integral. Consequently
\eqref{newR:eq4} and \eqref{newR:tv} apply with coefficients
independent of \(f\).

Use the smooth dyadic subdivision and Fourier separation in \(m\)
of Appendix V, also for the fourth-moment version. This uses only
the Poisson and transform estimates of R. In particular the short
vector \(a_m\), including the phase, is common to the levels.
We give a simultaneous separation of the two indices and the shift
in the spectral transform. It is important that the cutoff used in
the short vector be independent even of the level.
For each fixed \(f,m,n,Q\), first apply Kuznetsov as in \S R.5.
Keep the transform in integral form. Use \eqref{newR:inv}
on the Fourier coefficient with index \(\pm A_0 n\).
Now fix a divisor \(d\) occurring in that identity and a block
\(A\le A'=|f|/(gd)<2A\). Put
\[
 \begin{gathered}
  x_1=|m|/M,\quad x_2=n/N,\quad x_3=A'/A,\quad
  Y=\frac{X^{r_*}}{A}\ge1 ,\\
  \Delta_0=\frac{4\pi\sqrt{d A M N}}{QP},\qquad
  D_0=\frac{\Delta_0^{-2}}{Y_n}
      =\frac{P^2 Q}{16\pi^2 M d A\mathcal D}.
 \end{gathered}
\]
Use \(t\) for the argument in the geometric test of Kuznetsov,
\(y=t/\Delta_0\) and \(p=\sqrt{x_1x_2x_3}\).
The identities \(y=pP/r\) and
\(|m|H/(Qr)=(MH/(QP))x_1 y/p\) determine the weight exactly.
With \(\varepsilon_m\) the sign of \(m\), take the Fourier transform
in all three \(x_i\) of
\[
    \prod_{i=1}^3 \chi_i(x_i)\,
    \Psi(p/y)\,
    \widehat\Phi\!\left(\varepsilon_m
                  \frac{MH}{QP}\frac{x_1y}{p}\right).
\]
Here the fixed smooth cutoffs are supported in compact positive
intervals. They are one on the required ranges, including the
support of the dyadic cutoff in the first variable. The latter
cutoff stays on the short vector. The displayed product is
supported on \(y\asymp1\) and \(MH/(QP)\ll X^{3\kappa}\).
For each total order \(j\) in \(x_i,y\) the derivatives are
\(O_j(X^{3j\kappa})\). Thus the Fourier transform at frequencies
\((\mu,\zeta,\xi)\) and its first two logarithmic derivatives
in \(t\) are
\[
 \ll \frac{X^{24\kappa}}
 {(1+\mu^2)(1+\zeta^2)(1+\xi^2)} .
\]
This follows by at most two integrations by parts in each variable.
Use the bounds of \S R.5 with \(\Delta_0\) as scale and extract
\(\Delta_0^{-2\beta_j}=D_0^{\beta_j}Y_n^{\beta_j}\).
The remaining transform may depend on \(Q\), the spectral parameter,
the block data and the three frequencies. It is independent of the
indices \(m,n,A'\). In particular we need no differentiation of a
Bessel function with respect to the shift.

In inversion the new characters are
\(e(\mu |m|/M)\), \(e(\zeta n/N)\) and \(e(\xi |f|/(gdA))\),
up to conjugation. The first is common to all levels. The second
acts on the determinant vector, now restricted to \(d\mid n\).
The last one belongs with the shift weights and the phase from
the earlier separation in \(f/X^{r_*}\).
All level restrictions from \(f\) are exactly
\((Q,gd)=1\) and \((Q,A')=1\).
We integrate using the same real frequencies for every level.

As in Appendix V we may restrict all three frequencies and the
heights to \(B=C X^{10\kappa}\). For the discarded tails increase
the orders of integration by parts. Each extra derivative costs
at most \(O(X^{3\kappa})\) at the corresponding order, and the
large sieve gives polynomial growth of the spectral norms.
We may sum the resulting negligible tails absolutely over shifts
and divisors. This also justifies the interchanges with spectral
summation. On the retained ranges the displayed integrable
majorant costs \(O(X^{24\kappa})\) before the logarithmic losses.

It follows that, at each fixed choice of the auxiliary frequencies,
the multiplier to be used in place of \(\lambda_j(A')\) is
\begin{equation}
 \Lambda_j=\sum_{\substack{A\le l<2A\\(l,Q)=1}}
               b_l\lambda_j(l),\qquad |b_l|\le\widetilde w_{\pm gdl}.
 \tag{W.3}\label{w:average}
\end{equation}
The coefficients contain only the shift weights and separated
phases. All transforms outside this sum have the uniform majorants
just proved. The restrictions on \(Q\) are the original roughness
and \((Q,gd)=1\). In particular \(\Lambda_j\) is allowed to
depend on the level. It is the vector \(a_m\) that must be common.
Multiplicities of the dyadic blocks other than the divisor \(d\)
will be absorbed by \(X^{o(1)}\).

\subsection{The norms of the two vectors}
As usual \(X^{O(\kappa)+\epsilon}\) absorbs all smoothing costs,
with an absolute implied coefficient of \(\kappa\), after reducing
the smaller losses. For the determinant vector the following more
precise version of \eqref{newR:b} retains the divisor \(d\):
\begin{equation}
 \sum_{Q\sim Z}\int_Q Y_n^{2\beta_j}
 \left|\sum_{i\sim N/d} B_{di,Q}e(di\zeta/N)\rho_j(\pm i)\right|^2
               d\omega_j
   \ll X^{O(\kappa)+\epsilon} J^2 V^2/d .
 \tag{W.4}\label{w:det}
\end{equation}
Here and for the rest of the proof the spectra have height at
most \(B=C X^{10\kappa}\). To verify \eqref{w:det}, use
\eqref{newR:eq4} with \(h=d\). In the exceptional estimate of
\S R.6 take
\(\mathcal A_Q=\|b_i\|_2+X^{2\kappa+\epsilon_0}J\sqrt{G/d}\),
where \(b_i\) denotes the determinant coefficients of that
subsection. Put \(N'=N/d\). When \(N'\ge2\), the two
comparisons in the application of Pascadi's Theorem~13 are
\[
 \begin{split}
 \frac{N'}{\sqrt Q}\|\mu_Q\|_{\rm TV}
   &\ll X^{2\kappa+o(1)}J\sqrt G/d
       \le X^{2\kappa+o(1)}J\sqrt{G/d},\\
 \frac{\mathcal A_Q^2}{(N')^{2/3}\|\mu_Q\|_{\rm TV}^2}
   &\gg d^{-1/3}\frac{J^2G}{(JU)^{2/3}(1+J/U)^2}
    \gg d^{-1/3}\frac{J^{4/3}}{V^{2/3}G^{1/3}}.
 \end{split}
\]
The second line is needed only for a nonzero measure. It uses
\(U=V/G\), \(N\le4JU\), \(1+J/U\ll G\), and the factor
\(X^{2\epsilon_0}\) to cover the losses in \eqref{newR:tv}.
The first factor \(Q/N'=dQ/N\) in the admissible weight thus
more than compensates for \(d^{-1/3}\), since
\(d\max(1,d^{-1/3}z)\ge\max(1,z)\) for \(z\ge0\).
For \(1/2\le N'<2\) there are at most three indices, all bounded.
Since \(J\le V\), we have \(Y_n\ll Q^{4/3}\).
Estimate \eqref{newR:single} applies to each of these indices with
this weight for large \(Q\), with reflection at negative indices.
If \(N'<1/2\) the sum is empty. On the regular spectra use
\eqref{newR:di} with weight one throughout.
Finally \eqref{newR:eq4} bounds \(\sum_Q\|b\|_2^2\) by
\(X^{o(1)}J^2V^2/d\), and summing the additional squared term
over the \(O(V^2/G)\) levels costs
\(O(X^{4\kappa+2\epsilon_0}J^2V^2/d)\), as required.

In the estimates for the short vector put \(m_0=m_d(A)\)
and \(\vartheta=7/32\) as in R. For \(h\mid Q^\infty\)
we have by \eqref{w:trace} and \eqref{w:balance}
\begin{align}
 |\Lambda_j|&\ll_\epsilon X^\epsilon m_0 A^{\vartheta/2},\notag\\
 \int_Q Y^{2\beta_j}|\rho_j(h)\Lambda_j|^2\,d\omega_j
     &\ll X^{O(\kappa)+\epsilon}
         \left(m_0 X^{-\tau}+\frac{hX^{r_*/2}}Q m_0^2\right)
      \ll X^{O(\kappa)+\epsilon} hG m_0 X^{-\tau}.
 \tag{W.5}\label{w:save}
\end{align}
We used \(Q\asymp V^2/G\), \(m_0\le1\) and
\(r_*/2-2v\le-\tau\). On the continuous and holomorphic
spectra one may omit \(A^{\vartheta/2}\).

For \(j=2,3\) define the following costs, using \(j\) here
only as an integer, and using \(Q\) in \(D_0\) up to a constant
factor within its block:
\[
  C_j(M)=G^{1-1/j}X^{-\tau(1-1/j)} A^{\vartheta/j}
                       \max(1,D_0/Y^{1-1/j})^\vartheta .
\]
Let \(\mathcal N(M)\) denote the squared norm
\[
  \sum_{Q\sim Z}\int_Q D_0^{2\beta_i}
       \left|\Lambda_i\sum_m a_m\rho_i(m)\right|^2\,d\omega_i
\]
with the stated level restrictions and with \(i\) a spectral
index. We obtain
\begin{align}
 \mathcal N(M)&\ll X^{O(\kappa)+\epsilon} Z M\,m_0^{4/3} C_2(M),
                  \tag{W.6}\label{w:fourcost}\\
 \mathcal N(M)&\ll X^{O(\kappa)+\epsilon} Z M\,m_0^{4/3}
     \left(C_3(M)+X^{-c_*/2}C_2(M)+G^{1/2}X^{-\tau/2}\right).
                  \tag{W.7}\label{w:sixcost}
\end{align}
The second estimate is the one using Appendix T.

For \eqref{w:fourcost} split \(m=hl\), \(h\mid Q^\infty\),
\((l,Q)=1\) as in \S R.6. For fixed \(h\) factor the integrand as
\[
   Y^{\beta_i}|\rho_i(h)\Lambda_i|\ \cdot\
   |\rho_i(h)|\,|U_{i,h}|^2\ \cdot\
   |\Lambda_i|(D_0/\sqrt Y)^{2\beta_i}.
\]
Cauchy--Schwarz with \eqref{w:save} and \eqref{newR:four} on the
first two factors and the pointwise bound on the third yields at
one level a cost
\(X^{O(\kappa)+\epsilon} M\,m_0^{3/2} h^{-1/2} C_2(M)\).
In particular \(h>1\) gives the extra \(X^{-c_*/2}\).
Only \(X^{o(1)}\) such \(h\)'s occur at each level.
Use \(m_0^{3/2}\le m_0^{4/3}\) and sum over levels.
For holomorphic and continuous vectors this argument also gives
the last term in \eqref{w:sixcost}, since they have
\(\beta_i=0\) and the better pointwise bound.

In the remaining case of \eqref{w:sixcost} apply
\eqref{eq:split6} to Maass cusp forms with \(h=1\).
The first integrand after multiplication by the weight and
\(|\Lambda_i|^2\) is
\[
       \left(Y^{2\beta_i}|\rho_i(1)\Lambda_i|^2\right)^{2/3}
        |L_i^*|^{2/3}|\Lambda_i|^{2/3}
                         (D_0/Y^{2/3})^{2\beta_i}.
\]
Use Hölder with exponents \(3/2,3\) in both the levels and the
spectrum, applying \eqref{w:save} at \(h=1\) and
\eqref{eq:m6hecke} to the two factors, respectively. We may
extend the latter positive norm to all levels. The pointwise
bound and \(2\beta_i\le\vartheta\) on the last factors give
exactly \(m_0^{4/3} C_3(M)\) after division by
\(ZM X^{O(\kappa)+\epsilon}\).
The \(k=1\) error of \eqref{eq:split6} has already been bounded
by the calculation for \(h>1\). For \(k=2,3\) the integrand of
that error is
\[
       Y^{\beta_i}|\rho_i(1)\Lambda_i|\ \cdot\
       B_{i,k}\ \cdot\ |\Lambda_i|(D_0/\sqrt Y)^{2\beta_i}.
\]
Now use \eqref{eq:badbound} instead of the short fourth moment,
and \eqref{w:save} with \(h=1\). This gives
\(X^{-c_*/2}C_2(M)\) in \eqref{w:sixcost}. This accounts for
all terms, including indices not coprime to the level.

\subsection{Summing the divisors and checking the region}
Combining \eqref{w:det} and either estimate for \(\mathcal N(M)\)
introduces the factor \(m_d(A)^{2/3}/\sqrt d\) in the unsquared
bound. Uniformly for each \(g\) and sign we have
\[
  \sum_{d,A}\frac{m_d(A)^{2/3}}{\sqrt d}
  \le \left(\sum_{d,A}m_d(A)\right)^{1/2}
      \left(\sum_{d,A}1/d\right)^{1/2}\ll X^{o(1)} ,
\]
where we bounded \(m_d(A)^{2/3}\le m_d(A)^{1/2}\) and used
Cauchy--Schwarz. Here \(A\) runs through powers of two up to \(X^{r_*}/(gd)\).
Here it is important to use the gain in \eqref{w:det}.
After this summation the analogue of \eqref{newR:end} for the
weighted sum of the nonzero determinant terms is
\begin{equation}
 \left(\frac{\left|\sum_{g\mid f,\ f\ne0}
               \widetilde w_f \Sigma_*(f)\right|}{P^2V^3}\right)^2
 \ll X^{O(\kappa)+O(\epsilon)+o(1)}
       \max_{G,d,A}\frac{J^2V}{P^2G^2}\,\mathfrak C(U).
 \tag{W.8}\label{w:last}
\end{equation}
Here \(\mathfrak C\) is \(C_2\) in the fourth-moment calculation,
and the parenthesis in \eqref{w:sixcost} in the sixth-moment
calculation. Indeed the remaining factors before squaring are
\(H\sqrt{ZM}\,JV\) as in R, apart from the square root of the
cost. Each product \(M\mathfrak C(M)\) is increasing, with growth
at most linear, so replacing \(M\) by \(U\) in this product costs
only \(X^{O(\kappa)}\).

Write
\[
    L=2u+5v,\qquad
    B_*=\frac{4-2u-3v}{3},\qquad
    E_j=\frac{\vartheta r_*}{j}-\tau(1-1/j)\quad (j=2,3).
\]
Using \(P^2/(U\mathcal D)\) from the end of Appendix R gives
\[
 D_0\big|_{M=U}\ll \frac{G^{1/3}}{d A}X^{B_*},
 \qquad
 C_j(U)\ll G^{1-1/j+\vartheta/3}
           X^{E_j}\big(1+X^{\vartheta(B_*-r_*)}\big).
\]
Indeed \(A\le X^{r_*}\) bounds the first branch. In the second,
the power \(A^{\vartheta/j}\) cancels against
\((A^{-1}A^{1-1/j})^\vartheta\), and \(d^{-\vartheta}\le1\).
The powers of \(G\) are covered by \(G^{-2}\) in \eqref{w:last}.
The other prefactor satisfies \(J^2V/P^2\le X^{2\kappa+L-2}\).
For the sixth moment the two secondary savings suffice since
\[
 E_2-E_3=\frac{7r_*}{192}+\frac{\tau}{6}
     \le\frac7{192}+\frac a6 <\frac{c_*}{2},
 \qquad E_3+\frac\tau2=\frac{7r_*}{96}-\frac\tau6>0 .
\]
The first strict inequality follows from \(a>1/9\) and
\(c_*\ge a-10^{-4}\). In the second use \(r_*\ge7/8\) and
\(\tau\le1/8\). Thus a sufficient pair of tests in each case is
\[
          L+E_j<2,\qquad L+E_j+\vartheta(B_*-r_*)<2 .
 \tag{W.9}\label{w:tests}
\]

First suppose \(v>b/4\). Take the limiting choice
\[
                   \tau_0=\min(a,(4v-b)/3)>0.
\]
At this value, \(L+E_2<2\) is exactly the last two inequalities
in \eqref{w:four}, and \(L+E_3<2\) is exactly the last two in
\eqref{w:six}, since
\[
  E_2=(7b-25\tau_0)/64,\qquad
  E_3=(7b-57\tau_0)/96 .
\]
The second test in \eqref{w:tests} follows from the first.
Indeed \(3B_*=4-L+2v\), and the left side of the second test
is increasing in \(L\) at fixed \(v,\tau_0\). At \(L=2-E_j\)
it suffices that \(2+E_j+2v<3r_*\).
If \(\tau_0=(4v-b)/3\) then \(3r_*=2b+4v\), and
\(2b+2v>5b/2>2+7/64\ge 2+E_j\).
If \(\tau_0=a\), then \(3r_*=3\) and
\(2+E_j+2v<14/5+3E_j/5<3\), using \(5v<L<2-E_j\).
We can now decrease \(\tau_0\) slightly to obtain an admissible
\(\tau\) satisfying \eqref{w:balance}, both strict tests, and
\(\tau<a\).

If \(v\le b/4\), use Appendix R directly. In fact \(2u+v<1\)
gives \(2u+5v<1+b<2-7b/64\) and
\(2u+4v<1+3b/4<2-23b/64\) since \(71b<64\).
This also treats a neighbourhood of each point with \(v=b/4\).
The other regions admit a fixed \(\tau\) in a neighbourhood
of each point by the strict margins after its decrease. A finite
subcover gives uniform choices of all the small losses on each
compact set.

Consequently \eqref{w:last} gives a power saving after
\(\kappa,\epsilon\) are made sufficiently small relative to
the margins. Include the terms treated uniformly before that
estimate. Taking the square root in the dispersion bound costs
another fixed fraction of the saving and gives a bound
\(O(xX^{-\delta_1})\) for the normalized weighted contribution
at \(g\), for some \(\delta_1>0\). Recall that \(x=X/g\).
Summation over \(g\le X^\nu\) therefore costs only a logarithm.
Restoring the factor \(\eta^{-2}\), the omitted terms in \S R.3
and the arc projection \eqref{newR:eq3} proves
Theorem~\ref{thm:shifts}.\qed

\section{Simultaneous choices of the small parameters}\label{new:losses}

\subsection{Margins in the exponent tests}
Write \(\xi=10^{-8},\ b_*=1-a,\ \vartheta=7/32\) and use
\(s,a,t\) from Appendix~N. Let \(0<r_0\le\xi/128\) and
\(y=y_0+\xi/8\). Then \(y-y_0-2r_0\ge7\xi/64\),
\(t-s-2r_0\ge127\xi/64\), and \(1+a-4y=\xi/2\).
The three differences from exponent one in Appendix~Q are
\[
  \frac12+a-2y=\frac{22919999}{400000000},\qquad
  \frac15+a-y=\frac{5751999}{160000000},\qquad
  \frac12+\frac a2-2y=\frac1{400000000}.
\]
Thus we can take \(\epsilon=\xi/400\) in that appendix.

After passing from shares to the lower scales in Appendix~P
the change in each exponent is at most \(r_0+O_b(1/\log X)\le\xi/16\)
for sufficiently large \(X\). We need only the following two
closed polygons. In both require
\[
  u,v\ge s-\xi/16,\qquad 2u+v\le 1-\xi .
\]
In the first add
\[
  4u+3v\le 2+a-2\xi,\qquad 4u+6v\le 3+a-2\xi .
\]
These imply \(4u+5v\le 3-15\xi/16\) and suffice for Appendix~F.
In the second add
\[
 96u+202v\le96-13b_*-96\xi,\qquad
 192u+480v\le185+64a-192\xi .
\]
For example, the last left-hand side changes by at most
\(672\xi/16\) against the original margin \(384\xi\).

\paragraph{Choice of block lengths.}
On the second polygon put \(L_*=2u+5v\),
\(v_0=b_*/4+\xi\) and \(v_1=(b_*+3a)/4\).
For \(v\le v_0\) use Appendix~R. For \(v\ge v_0\) take
\[
 \tau=\min\{a,(4v-b_*)/3\}-\xi/2,\qquad
 r_*=b_*+\tau,\qquad B_*=(4-2u-3v)/3 .
\]
Then \(\tau\ge5\xi/6,\ a-\tau\ge\xi/2\) and
\(4v-b_*-3\tau\ge3\xi/2\). In particular we avoid the endpoint
\(\tau=a\).

Write \(E_j^*=\vartheta r_*/j-(1-1/j)\tau\).
After absorbing the powers of \(G\) in \eqref{w:last}, the
three costs in \eqref{w:sixcost} lead to
\[
 \begin{aligned}
 P_3 &= L_*+E_3^*+\vartheta(B_*-r_*)_+,\\
 P_2 &= L_*+E_2^*-s/2+\vartheta(B_*-r_*)_+,\\
 P_0 &= L_*-\tau/2 .
 \end{aligned}
\]
The following lower bounds hold on the entire indicated pieces.
In the first row \(E_1,E_2\) have the meanings of Appendix~R.1.
\begin{center}
\begin{tabular}{@{}lcl@{}}
 \toprule
 Range & Vertices & Lower bounds\\
 \midrule
 \(v\le v_0\)&4&
       \(2-L_*-\max(E_1,E_2)>1/100\)\\
 \(v_0\le v\le v_1\)&5&
       \(\min_{j=0,2,3}(2-P_j)\ge109/6400000000\)\\
 \(v_1\le v\)&3&
       \(\min_{j=0,2,3}(2-P_j)\ge109/6400000000\)\\
 \bottomrule
\end{tabular}
\end{center}
Each function being minimized is a minimum of affine functions
on that piece, including the switch in the positive part.
It is concave, so checking the vertices suffices.
The program \path{joint26/margins.py} intersects every pair of
nonparallel boundary lines and tests feasibility and the bounds
with exact fractions. For example without the positive part,
at the limiting value \(\tau+\xi/2\) the last two sides of the
second polygon give \(2-L_*-E_3^*\ge2\xi\) at that value.
Decreasing the block exponent by \(\xi/2\) costs \(57\xi/192\),
leaving \(109\xi/64\).

\subsection{Accounting for the powers of the smoothing parameters}
In this subsection \(\kappa\) is the auxiliary parameter in
Appendices~R and W, unrelated to the mean in \eqref{new:mean}.
An \(X^{o(1)}\) loss permits \(O_\varepsilon(X^\varepsilon)\)
for every fixed \(\varepsilon>0\).

\paragraph{Cost of \(B\) in Appendix~T.}
In \eqref{eq:m6raw} and \eqref{eq:m6hecke} we may use \(B^{500}\).
Here are bounds with room to spare.
\begin{enumerate}
\item In \eqref{eq:lowtwo} the powers of \(2+|\tau|\) can be taken
to be 4 and 8. On the left boundary in the functional equation
a power of 2 already suffices. Indeed the gamma ratio with conductor
factor is \(O_{\eta_0}(C_r^{1/2+\eta_0}(2+|\tau|)^{1+2\eta_0})\)
for \(0<\eta_0<1/20\). Near a pole of a denominator gamma
factor use the entire reciprocal gamma function. For interpolation
divide by \((3+s)^2\). The approximation of the Dirichlet series
introduces integrals of polynomial factors against a Gaussian.
For the zeta pair on \(\Re s=1/2+\eta_0\) the pointwise power 4
also suffices.
\item Thus in \eqref{eq:prodthree} use power 24 of
\(2+\max_i|\tau_i|\). Taking a square root in Minkowski, use
weights \((1+|v|)^{12}\) on each Mellin transform and
\((1+|\alpha|)^{12}\) on the shift. Fourteen integrations by
parts bound the weighted \(L^1\) norm by \(O(B^{14})\).
The three variables followed by squaring cost at most
\(B^{84}(1+|\alpha|)^{24}\) in \eqref{eq:low}.
The same cost suffices on the high principal family. In the
tails each further integration by parts gains a factor \(O(B/B_1)\)
with \(B_1=B^2X^{\epsilon_1}\). The number of these operations
may depend on \(\epsilon_1\).
\item In \eqref{eq:trans} we may sum with \(A=10\) and \(B^{64}\).
For \(x\ge1\) use up to six applications of \(\mathcal B\).
Five give the stated power and the sixth covers the loss
\(\Delta^{1/2}\) when \(k\gg\Delta\). The coefficients of
\(J_\nu,\partial J_\nu\) at step \(l\) have degree at most \(2l\)
in \(\nu\), and the differentiated Bessel function costs one
more power. The polynomial including \(t\) in the definition
of \(H\) has degree 25. Thus \(B^{25+12+1+1}\) already covers
the integral. For \(0<x\le1\) the line \(\Im t=-10\) and the
series permit the same powers for up to twelve logarithmic
derivatives. The reciprocal gamma factor of real part 21 costs
at most a constant after cancellation of the exponential factors.
Derivatives in \(\log y_i\) only affect fixed cutoffs.
\end{enumerate}

After Cauchy--Schwarz the two norms together cost one squared-norm
estimate. In the integrals over \(\alpha_1,\alpha_2\) take the
decay exponent \(J>60\), increasing it as needed for the tails.
The change of scale in summing over \(D\) costs at most \(B^6\).
Hence \(B^{84+64+6}\) suffices outside the low principal part.
Use these estimates for levels and heights bounded by \(X^{C_0}\)
for a sufficiently large fixed \(C_0\). Beyond that use
\eqref{newR:di} with weight one and \eqref{eq:trans} directly.
Choose \(C_0\) large in terms of the polynomial bounds on \(N,Z,B\).
The sieve costs \(D(T^2+N)\) apart from the coefficient norm
and arbitrarily small powers, while the decay factors are
\(\Delta^{10}\) and \((1+T/\sqrt{\Delta})^{-10}\) in the
corresponding ranges. On the low principal part \(B^{64}\)
suffices for \(H\) or \(h\) and \(O(B_1^2)\) for integration in
\(t\), by \eqref{eq:principal} and the bounds for \(K_t\).
Thus the two errors of Appendix~U cost at most
\(B^{64+4+3}X^{2\epsilon_1+o(1)}\) in addition to \(ZN\).
Take \(\epsilon_1\) arbitrarily small. The summation of norms
to obtain \eqref{eq:m6hecke} costs only powers of the logarithm.

\paragraph{From the norms to the shift average.}
In \eqref{w:trace} the power \(B^{10}\) suffices for \(B\ge2\).
The transform has a cubic polynomial against a Gaussian.
On the shifted line the factor \(Y^2\) accompanies \(x^2\) and
is already included in the sum over moduli. For the holomorphic
case use \(\sum_{k\le B}(k-1)\le B^2\).
With \(B=C X^{10\kappa}\) in Appendix~W we have the following
upper bounds for the extra exponents in units of \(\kappa\),
omitting \(X^{o(1)}\).
\begin{center}
\begin{tabular}{@{}lr@{}}
 \toprule
 Source & Cost\\
 \midrule
 Three integrations in R.4 and W.2 & 6\\
 Second Fourier separation in W.2 &24\\
 Squared norm in \eqref{w:det} & 4+20\\
 Squared norm in \eqref{w:save} & 100\\
 Fourth moment \eqref{newR:four} or error \eqref{eq:badbound} & 6+20\\
 Squared norm in \eqref{eq:m6hecke} & 5000\\
 Replacing \(M\) by \(U\) and estimating \(J^2V/P^2\) &3+2\\
 \bottomrule
\end{tabular}
\end{center}
For \eqref{eq:badbound} use \(M^2/Z\ll X^{6\kappa}\) directly,
including in the pair sums. The second row bounds the integral
because the three-frequency majorant is integrable. The first
two rows enter twice upon squaring. In the products of norms
in \eqref{w:sixcost} the exponents have weights summing to one
by H\"older. Even adding all the rows and repeating the first
two gives
\[
  2(6+24)+24+100+26+5000+5=5215 <10^4 .
\]
Thus \(X^{10^4\kappa+o(1)}\) covers these losses in the squared
bound \eqref{w:last}, with its prefactor. The factors depending
on \(G,d,A\) are included in Appendix~W.4.

\subsection{One choice for the application}
In Appendices~R and W put
\[
 \sigma=\xi/2,\qquad \rho=10^{-10},\qquad \nu=10^{-15},\qquad
 \kappa=10^{-16},\qquad \omega=10^{-17}.
\]
In R for \(v\le v_0\) take \(\tau=10^{-12}\).
In W for \(v\ge v_0\) take the \(\tau\) of Appendix~X.1.
Here \(\rho\) denotes the height threshold. In both cases
\(\nu<\min(\rho,\tau,\sigma)/100\), \(\omega<\kappa/2\),
and \(4\kappa<a-\tau\). In the first case the two margins
involving \(E_1,E_2\) exceed \(1/100\). In the second,
\[
  \frac{109}{6400000000}-10^4\kappa>10^{-8}.
\]
The normalized zero determinant costs \(X^{\kappa-\sigma+o(1)}\).
For \(m=0\) and \(n=1\) use \(X^{9\kappa+o(1)}P^{-1/2}\)
with \(P\ge X^{\sigma-\nu}\). Here \(6\kappa\) comes from
the first separation and \(3\kappa\) from truncating \(m\).
After both square roots there is more than \(\nu/2\) saving
on the retained terms. The removals in R.2 and R.3 cost
\(O(\eta^{-2}X^{1-\nu+o(1)})\). Thus \(\delta=\nu/4\)
suffices in \eqref{newR:main}.

Use \(\sigma=\xi/2,\ \nu=10^{-15}\) in Appendix~F, which gives
\(\delta=\nu/2\). In Appendix~Q take \(\epsilon=\xi/400\).
In Appendix~P take \(\zeta=10^{-18}\), so \(2\zeta<\omega\).
We can now use a common saving \(\delta_0=10^{-19}\) in the
squared norms on rectangles after the fixed powers of logarithms.
Finally take \(r_0=\gamma=10^{-22}\). We have
\(4r_0+12\gamma<\delta_0\). Removing strips around the walls
gives a separate \(O(X^{1-\gamma+o(1)})\) error.
The remaining arguments in Appendix~P need only a sufficiently
large logarithmic saving. The program \path{joint26/losses.py}
checks the numerical inequalities given these estimates. This
calculation does not determine the implied constant in the final
bound or an effective threshold for \(X\).

\section{Status of the Lean proof at \texorpdfstring{\(0.1146\)}{0.1146}}\label{new:formal}

\subsection{The statement checked by Lean}
The formal proof for \(0.1169\) remains as described in Appendix~J.
For \(0.1146\) the declaration \path{Port1146.Strata.integer}
in \path{HG1146Stage.lean} proves the following implication,
where \(E\) counts even integers without any representation by
two primes, allowing equality:
\[
  \mathsf A\ \Longrightarrow\ \mathsf B\ \Longrightarrow\
  \mathsf C\ \Longrightarrow\
  \exists D\in\mathbb N,\quad 0<D\ \land\
  \forall Y\in\mathbb N,\quad E(Y)^{5000}\le D Y^{573}.
\]
The three propositions are explicit arguments of the theorem.
AI developed and checked classical proofs of all three, including
the finite computations for \(\mathsf A,\mathsf B\). We give
the correspondence below. This check by the system that produced
the proofs does not constitute independent review. Formal proofs
of the three inputs are still in preparation.

The Lean development checks, among other things, the sign
inequality for every pair of rows, the mean bound given the
mass caps, the incidence matrix and its projection onto the four
ordinary coefficients. It proves the covering and integral bounds
in degree two. It also proves the reduction to the remaining
spectral estimate. The axiom report for \path{Strata.integer}
lists \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. An axiom report does not discharge the
hypotheses of an implication.

For a separate statement of the targets using Mathlib alone, see
\path{HG1146Question.lean}. In \path{HG1146Answers.lean},
\path{Goldbach1146Question.implications} proves the integer
and real bounds in that file from the same three hypotheses.
It checks the definitions of the exceptional set, the local
factor and the count of distinct ordered prime pairs.

\subsection{Classical proofs of the three inputs}

\paragraph{\(\mathsf A\). Coverage after degree two.}
The proposition \path{Strata.AfterTwo} concerns degrees
\(3\le k\le8\). The coordinates \(s<x_1<\cdots<x_k\) have sum
one and do not annihilate any nonzero integral linear form.
We must find a row of degree \(k\) matching all \(2316\)
test values. Every proper comparison wall of Appendix~N becomes
the zero set of such a form on clearing denominators and
replacing 1 by the coordinate sum. Thus the point belongs to
a full-dimensional leaf of the subdivision of Appendix~O,
away from all decision boundaries.

To identify its row in the code, use \texttt{test\_iff} and
\texttt{height\_eq} in \path{HG1146Tests.lean}. They convert the
rescaled tests into the inequalities with right-hand side \(N/H\)
of Appendix~N, including those for \texttt{splitOK}. All their
integer thresholds are at most \(512H\).
In \path{HG1146Layout.lean} the sorted list of marked positions
selects the marked coordinates in increasing order. Every subset
is considered once. The additional condition on \texttt{singleScore}
admits every short term because the upper limit is \((1+s)/2\).
A long term needs existence of a split and the two orders of an
unordered complementary split receive weight \(1/2\) each.
The label encoding has two octal digits for family and arity,
four base-32 digits for the bands, and three octal digits for
the extra counts. At most four marks occur, since \(5s>h\)
and the long labels have arity at most four. The extra counts
are bounded by \(6,6,4\), so there are no carries.

The companion program \path{compare_tables.py} reads the literal
integers back from the Lean source. We compared the 33 band edges,
all \(2316\) distinct label codes and their coefficient vectors,
and every one of the \(144\,122\) composite rows with the G data.
For each row this includes the sparse incidence vector, the four
ordinary scores, three free scores and the upper mass endpoint.
The incidence vectors within each degree are pairwise distinct
even after removing the auxiliary labels \texttt{F} and \texttt{J0}.
These checks use the G subdivision with exterior products.
The row at the leaf is therefore a witness, and the choice in
\path{Strata.read} is unique. The index of a composite leaf in
Lean is one less than the index in Appendix~N.

\paragraph{\(\mathsf B\). Upper bounds for the masses.}
For each of those rows \path{Strata.AfterTwoMass} bounds the
value of \texttt{sliceAt} on its indicator. The operation
\texttt{closeAt} supplies the last coordinate by subtraction
from one. The function \texttt{sortedScore} vanishes on unordered
tuples. Thus \texttt{relativeSlice} integrates the indicator
against \(1/\prod_i x_i\) in the first \(k-1\) coordinates of
the ordered section, with no additional factor. The excluded
points in \(\mathsf A\) form a null set by countable subadditivity
over nonzero integral forms. On all remaining points, the lemma
\texttt{point\_read} and the uniqueness in \(\mathsf A\) identify
the indicator with the assignment in G. The G upper bound in
Appendix~O, with the fast calculation in degrees seven and eight,
agrees exactly with \texttt{hi}, the low 100 bits of the packed
row divided by \(10^{30}\). This proves \(\mathsf B\).

\paragraph{\(\mathsf C\). A power saving on the remaining region.}
The proposition \path{Split.SixthRemaining} asks for a
\(\delta>0\) such that uniformly for all sufficiently large
integers \(X\) one has
\[
 \int_{\mathrm{far}(X,A)}
 \left|\sum_{\substack{R\le r\le2R,\ S\le d\le2S\\
                      J\le j\le J',\ rdj\le X}}
 b_r c_d\,e(rdj\alpha)\right|^2\,d\alpha\ \le X^{1-\delta}.
\]
Here \(0<J\le J'\le2J,\ X/4<RSJ\le X\), the coefficients lie
in \(\{0,\ldots,625\}\), and every prime factor of a \(d\) with
\(c_d\ne0\) is at least \(Z\). The exponents \(u=\log_X R\)
and \(v=\log_X S\) satisfy \texttt{Common}, \texttt{Rcond}
and a further restriction in \path{HG1146Narrow.lean}.
The first two alone place \((u,v)\) in a compact subset of
\eqref{w:six}, with margins \(\xi,96\xi,192\xi\) and
\(u,v\ge s-\xi/16\).

We have \(A\subset[X,5X/4]\), \(|A|\ge X^t\) and on
\(\mathrm{far}(X,A)\) we have
\(|\widehat A|\ge |A|(1+\log(2X))^{-5}\).
Writing \(P_0=\lfloor X^{1/30}\rfloor\), no \(1\le q\le P_0\)
satisfies \(\|q\alpha\|\le P_0/X\). If the chosen denominator
in Appendix~R exceeds \(P_0\), then \(B_X>P_0\).
Otherwise \(B_X\ge X\|q\alpha\|>P_0\).
Thus the height condition of Theorem~\ref{thm:shifts} holds.
Use \(c_*=s\) and divide both coefficient sequences by 625.
First remove \(r=R\) and \(d=S\) at a cost of
\(X^{o(1)}(X/R+X/S)\) in squared norm, by Parseval and the
divisor bound. Handle the two sharp restrictions on \(j\) and
\(rdj\) by the smoothing argument in Appendix~P, taking the
scale of \(j\) to be \(J\) and the lower product endpoint to
be \(X/5\). All savings are uniform. Decreasing \(\delta\)
absorbs the logarithms and fixed constants, proving \(\mathsf C\).

\paragraph{Related implications.}
The alternative \path{Port1146.Local.integer} in
\path{HG1146Discrete.lean} replaces \(\mathsf C\) by a finite
weighted discrepancy estimate \path{Local.Joint}.
Lean checks \(\texttt{Joint}\Rightarrow\mathsf C\). We make no
claim to have proved \texttt{Joint} classically.
Under \(\mathsf A,\mathsf B,\mathsf C\), the theorem
\path{Port1146.Strata.distinct} in \path{HG1146Distinct.lean}
also bounds the exceptional set for \(R^\ne_\rho\) with the
threshold of Theorem~\ref{thm:new} for
\(0\le\rho<1/4,\ 0<c<0.001040287383851/2\).
The two slots satisfy \(2x\le X<2y\) in one of the two orders,
so equality of the primes is impossible on their support.
The theorem \path{Strata.conditional} counts pairs allowing
equality.

\paragraph{Variable cutoff in Lean.}
Under exactly the same three hypotheses, the theorem
\path{Port1146.Strata.all_distinct} in \path{HG1146CutTarget.lean}
gives the bound for distinct ordered pairs throughout the range
\[
  0\le \rho<1/2,\qquad
  0<c<\bigl(1-2\max\{\rho,1/4\}\bigr)\,0.001040287383851.
\]
See \path{Goldbach1146Question.extended} in
\path{HG1146CutAnswers.lean} for the comparison with the
statement in \path{HG1146CutQuestion.lean}. The classical
argument allows \(0<c<(1-2\rho)\kappa_0\). The thresholds differ.

Here is the extra step needed in the formal proof. Choose a lower
cutoff \(\beta>\max\{\rho,1/4\}\) and \(w<1\) close enough to one
that \(\rho<w\beta\) and \(c/w<(1-2\beta)\,0.001040287383851\).
In the shorter slot keep just the integers greater than
\(\lfloor\beta X\rfloor\). For the ordinary factor the new test
is monotone in each coordinate of a product, and can be added to
the tuple of Boolean tests before summing over boxes. On the free
side one needs the progression estimate of Appendix~C after a cut.
Fix an integer \(d\ge1\). For a real sequence \(v\) supported on \([0,X]\), let
\(P_H(v)\) be the sum over integer endpoints \(n\) of
\(\left|\sum_{0\le j<H}v(n-dj)\right|^2\).
If \(P_H(v)\le A(H+H^2z)\) for \(1\le dH\le X\), \(A,z\ge0\),
then for \(v_L=v\mathbf1_{(L,\infty)}\),
\[
 P_H(v_L)\le(r+1)^2A(H+H^2z)\qquad(1\le H\le 2^r,\ dH\le X).
\]
Indeed, split a sum at \(K=\lfloor H/2\rfloor\). Whenever
the second block survives, the first is uncut. For \(r\ge1\)
this gives
\[
 rP_H(v_L)\le(r+1)\big(P_K(v_L)+P_{H-K}(v_L)\big)
                   +r(r+1)P_K(v).
\]
Induct on \(r\), with \(H=1\) immediate.
Thus the cut costs at most a squared logarithm. The code
in \path{HG1146CutAP.lean} and \path{HG1146CutBound.lean}
proves this with the exact finite ranges.

\subsection{A separate check of the principal contribution}
Lean also verifies the arithmetic bound \eqref{eq:projerr}, the
level average in \eqref{eq:projavg} and the cancellation after
reversing the weight. These calculations are independent of
the exponent \(573/5000\). They start from the matrix formula
for \(F_d\), with the real local coefficients
\[
  \tau_t(p^i)=\sum_{l=0}^i\cos((2l-i)t\log p).
\]
The cosine expression follows by pairing \(l\) with \(i-l\).
The identification of \(F_d/d\) with the spectral projector
up to the scalar in \eqref{eq:principal} is classical.

The proof of \path{HG1146.Projector.pointwise} in
\path{HG1146PrincipalTotal.lean} follows Appendix~U.
It diagonalizes the Gram matrix at every size and proves
the local estimates on its inverse differences. The divisor
sum is a product of local sums with all primes dividing \(mn\)
retained even at exponent zero. In particular no argument
divides by \(\tau_t(p^a)\) or \(\tau_t(p^b)\). Before absorbing
the divisor function, the bound is
\[
 \sum_{r\ge1}\frac{|A_r(m,n;t)|}{r^\delta}
 \le \exp\left(49\sum_{k\ge1} k^{-1-\delta}\right)
                 \tau(mn)^{13}(m,n),\qquad \delta>0.
\]
With \(b_n=\sum_{ijk=n}w(i,j,k)\), \(|w|\le A\), and \(T\)
an integer upper endpoint for both indices,
\path{HG1146.Projector.double_sum} proves
\[
  \sum_{1\le m,n\le T}|b_m b_n|
       \sum_{r\ge1}\frac{|A_r(m,n;t)|}{r^\delta}
    \ll_{\delta,\epsilon,A} T^{2+\epsilon}.
\]
This covers \eqref{eq:projerr} by taking \(T\ll N\)
and decreasing \(\epsilon\).

For a fixed pair \(m,n\) and fixed \(t\), suppress those arguments
in \(F_d\). Write
\[
 P_g(D)=\sum_{d\ge1}\frac{F_d}{d}g(d/D),\qquad
 \check g(y)=g(1/y),\qquad
 U_\delta=\sum_{r\ge1}|A_r|/r^\delta .
\]
Given \(U_\delta<\infty\), \(0<\delta<1\), the theorem
\path{HG1146.Level.Cutoff.cancellation} in
\path{HG1146ProjectionMatch.lean} proves
\[
 \left|\int k(x)P_{\check g}(D(x))\,d\nu(x)
       -\left(\int k\,d\nu\right)P_g(Z)\right|
 \ll_g U_\delta\!
 \left(\int |k(x)|D(x)^{\delta-1}\,d\nu(x)
             + Z^{\delta-1}\left|\int k\,d\nu\right|\right).
\]
Here \(Z>0\), \(D\) is measurable and positive almost everywhere,
and \(k\) is real and integrable with and without the displayed
weight. The constants for the two cutoffs in the code are upper
bounds on the supports, suprema and Lipschitz constants of
\(g(y)/y,\check g(y)/y\), with supports separated from zero.
The proof includes M\"obius inversion, the progression error
and the change of variables for the two main terms.
For \(D=D_{m,n}\), if the expression in parentheses is at most
\(M\) on the support of the two indices, the theorem
\path{HG1146.Projector.cancellation_sum} sums the absolute
errors with weights \(|b_m b_n|\). The resulting bound is
\(O_{g,\delta,\epsilon,A}(M T^{2+\epsilon})\).
The absolute values are taken after subtracting the two
averages for each pair.

In Appendix~T take \(d\nu=dx/x\), \(k(x)=H(x)K_t(x)\)
and \(D(x)=4\pi\sqrt{mn}/(Zx)\). The kernel is real at real
\(t\). For \(t>0\), the theorem \path{HG1146.Weber.weber_limit}
in \path{HG1146WeberFinal.lean} proves the following limit for
the polynomial times Gaussian in Appendix~T, with arbitrary
real multiplier and \(B>0\):
\[
 \lim_{\delta\downarrow0}\frac{1}{\sinh(\pi t)}
 \int_{\mathbb R}F(r)
    \Re\{C_\delta(r-t,r+t)-C_\delta(r+t,r-t)\}\,dr=h(t).
\]
This theorem uses the gamma ratio of Appendix~U.3 directly.
The proof includes the real-part factorization, both limits
under the integral sign and the normalization.

The theorem \path{HG1146.Weber.inversion} in
\path{HG1146WeberBridge.lean} derives \eqref{eq:invprincipal}
given the product identity of Appendix~U.3 and absolute
integrability for the interchange and the removal of the weight.
In the code \(D(r,x)\) denotes the real function \(D_r(x)/i\).
The sign in the product identity changes because \(i^2=-1\).
The hypotheses specify integrability of \(k(x)\) and
\(x^{1/2}k(x)\) for \(d\nu\), and of
\(F(r)D(r,x)D(t,x)x^{2\delta}\) for \(dr\,d\nu\).
The proof covers any \(\sigma\)-finite measure on the positive
half-line satisfying these hypotheses and the identity.

Finally \path{HG1146.Projector.matched} in
\path{HG1146PrincipalWeber.lean} combines the two calculations.
For indices \(N_0\le m,n\le T\), \(N_0>0\), one can replace
\(\int k\,d\nu\) by \(h(t)\) in the signed difference and use
\[
 M=(Z/N_0)^{1-\delta}\int |k(x)|x^{1-\delta}\,d\nu(x)
                   +|h(t)|Z^{\delta-1},
\]
assuming the displayed absolute integral is finite.
The Bessel product formula, the kernel bounds and the spectral
identifications still require formal proofs. In particular these
calculations do not yet establish \(\mathsf C\) in Lean.

\subsection{Reproducing the checks}
Select software release~2.0.0 in the
\href{https://doi.org/10.5281/zenodo.25476576}{Zenodo series 10.5281/zenodo.25476576}.
The series DOI covers all releases. The two filenames and SHA-256
digests below identify the files for \(0.1146\). The Lean build
also uses \path{HG-1169-Full.zip} from
\href{https://doi.org/10.5281/zenodo.25476577}{release~1.0.0, DOI 10.5281/zenodo.25476577}.
The instructions distinguish checks of stored data, recomputation
of the integrals and a rebuild of the conditional Lean proof.
The coefficient tables are distributed separately from the TeX sources.

From the root of \path{HG-1146-Certificates}, with Python 3.11
or later and assertions enabled, the following commands reproduce
the three runs of Appendix~O. The third uses full quadrature.
\begingroup\small
\begin{verbatim}
python -B sum26/runG.py qubo/KS1146.json cache/s1146d -j 4
python -B sum26/fast26/runH.py qubo/KS1146.json cache/s1146d -j 4
python -B sum26/granica26/check_cache.py qubo/KS1146.json cache/s1146d --full G -j 4
\end{verbatim}
\endgroup
The default \path{check_cache.py} run without \texttt{--full G}
assumes the stored caps. The separate script
\path{joint26/witness.py} checks the partition calculation of
Appendix~N. From the root of \path{HG-1146-Lean}, with both
archives unpacked side by side, use
\begin{verbatim}
python -B compare_tables.py ../HG-1146-Certificates
\end{verbatim}
To rebuild the Lean development, use \path{check1146.py} with
the version~1 sources, their pinned dependencies and Lean 4.33.1
as detailed in the companion instructions. The data comparison
is external to Lean.

The companion files used in this verification have the following
names and SHA-256 digests.
\begingroup\small
\begin{verbatim}
HG-1146-Certificates.zip
24b5cc7b9cc5679839e05c29a460d9af5c1c7f5c109931ae8bee7843e188f906
HG-1146-Lean.zip
2a430a07d34c63ad1b85b0665b0ede676beb3ac2590ea7d81c64011af0102acf
\end{verbatim}
\endgroup

\section*{References and formal sources}
\phantomsection
\addcontentsline{toc}{section}{References and formal sources}
\begingroup\small
\subsection*{The exceptional set}
\begin{enumerate}[label={[\arabic*]},itemsep=6pt]
\item A.\,D.~Droll.
\href{https://hexagonmath.org/2611.01394v1}{\emph{Goldbach's conjecture
holds for all but \(O(X^{0.129})\) even numbers up to \(X\)}}.
Hexagon 2611.01394v1 (2026). See also the
\href{https://github.com/2batsloverandomartifactromps-dotcom/goldbach-frontier/tree/b9a1090c996159da138958e0939535a836e49d63}{Lean development},
revision \texttt{b9a1090c99}.
\item Y.~Wang.
\href{https://hexagonmath.org/2612.00686v1}{\emph{Exact Endpoint Bounds
and Uniform Growing-Order Additive Energy for the Binary Goldbach
Exceptional Set}}. Hexagon 2612.00686v1 (2026). See Theorem~1.1 and
Sections~2--5 and~7 for the comparison and the analytic setting.
\item M.~Wroński (project sponsor).
\href{https://hexagonmath.org/2612.04011v1}{\emph{A signed-kernel
reduction for the binary Goldbach exceptional set}}.
Hexagon 2612.04011v1 (18 December 2026).
The starting point of this preprint. Theorem~1 there is conditional.
\end{enumerate}

\subsection*{Sieve and integration}
\begin{enumerate}[label={[\arabic*]},start=4,itemsep=6pt]
\item M.\,P.~Young.
\href{https://doi.org/10.4064/aa230213-1-1}{\emph{The large sieve
for self-dual Eisenstein series of varying levels}}.
Acta Arith.\ \textbf{214} (2024), 39--88.
See also \href{https://arxiv.org/abs/2208.03358}{arXiv:2208.03358},
Theorem~1.3. We give our own proof of the positive-rational estimate
in Appendix~I.
\item A.~Grundmann and H.\,M.~M\"oller.
\href{https://doi.org/10.1137/0715019}{\emph{Invariant integration
formulas for the \(n\)-simplex by combinatorial methods}}.
SIAM J.\ Numer.\ Anal.\ \textbf{15} (1978), no.~2.
Appendix~G checks the moments needed for each rule.
\end{enumerate}

\subsection*{Zeros of Dirichlet \(L\)-functions}
\begin{enumerate}[label={[\arabic*]},start=6,itemsep=6pt]
\item L.~Alpöge, with Claude.
\href{https://alpo.ge/remark.pdf}{Announcement of the proof} (2026).
For the statements and checks of the original formalization, see
A.~Sutherland's \href{https://math.mit.edu/~drew/grh/}{verification
record at MIT}. Our build uses 481 files from the
\href{https://github.com/leanprover-community/riemann-hypothesis/tree/40e56bab026552e089d7afcfeff08d2defb9c005}{original library}
for the explicit formula and zero counts.
\item \href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact}{\emph{GRH for Dirichlet \(L\)-functions,
compact Lean edition}} (2026), revision \texttt{72fead102f}.
The proof of the zero theorem comes from the backport to Lean 4.33.1
in [1]. The file \path{finite1169/ZeroTheorem.lean} applies
\texttt{LFunction\_eq\_zero\_re} from this development.
\end{enumerate}

\subsection*{Small prime summands}
\begin{enumerate}[label={[\arabic*]},start=8,itemsep=4pt]
\item W.~Aquila (contributor).
\href{https://hexagonmath.org/2612.01859v1}{\emph{Small prime summands in
binary Goldbach representations}}. Hexagon 2612.01859v1 (2026).
\item I.\,A.~Shaik (contributor).
\href{https://hexagonmath.org/2612.03609v1}{\emph{Goldbach representations
with a summand at most \(X^{0.37+\varepsilon}\) for almost all even
integers in \((X,X+X^{3/4}]\)}}. Hexagon 2612.03609v1 (2026).
\end{enumerate}

\clearpage
\subsection*{Spectral inputs for the revision}
References to numbered results below use the linked preprint versions.
\begin{enumerate}[label={[\arabic*]},start=10,itemsep=5pt]
\item S.~Drappeau.
\href{https://arxiv.org/abs/1504.05549v4}{\emph{Sums of Kloosterman sums
in arithmetic progressions, and the error term in the dispersion method}}.
Lemma~4.5, especially (4.10), (4.13)--(4.19).
\item P.~Humphries.
\href{https://arxiv.org/abs/1609.06740}{\emph{Density Theorems for
Exceptional Eigenvalues for Congruence Subgroups}}.
Theorem~2.3 and Lemma~3.13.
\item A.~Pascadi.
\href{https://arxiv.org/abs/2404.04239}{\emph{Large sieve inequalities
for exceptional Maass forms and the greatest prime factor of \(n^2+1\)}}.
Theorem~A, Proposition~E, Lemmas~G and H and Theorem~13.
See also the \href{https://www.cambridge.org/core/journals/forum-of-mathematics-pi/article/large-sieve-inequalities-for-exceptional-maass-forms-and-the-greatest-prime-factor-of-n21/DC9B30CB4824955671C7B018C473863A}{journal version}, Theorem~5.2.
\item \'E.~Fouvry, E.~Kowalski and Ph.~Michel.
\href{https://arxiv.org/abs/1207.0617}{\emph{Algebraic twists of
modular forms and Hecke orbits}}. Section~3.1, especially (3.10).
\item H.\,H.~Kim.
\href{https://doi.org/10.1090/S0894-0347-02-00410-1}{\emph{Functoriality for
the exterior square of \(\mathrm{GL}_4\) and the symmetric fourth of
\(\mathrm{GL}_2\)}}. Appendix~2 by H.\,H.~Kim and P.~Sarnak.
\item M.\,P.~Young.
\href{https://arxiv.org/abs/1710.03624}{\emph{Explicit calculations
with Eisenstein series}}. Section~8, including the inner products
at arbitrary level and the observation following (8.20).
\item G.~Harcos.
\href{https://arxiv.org/abs/math/0305299}{\emph{New bounds for
automorphic \(L\)-functions}}. Theorem~1.2 and (1.8)--(1.10).
\item O.~Barrett, P.~Burkhardt, J.~DeWitt, R.~Dorward and S.\,J.~Miller.
\href{https://arxiv.org/abs/1604.03224}{\emph{One-Level density for
holomorphic cusp forms of arbitrary level}}. Proposition~2.1.
\item NIST Digital Library of Mathematical Functions.
\href{https://dlmf.nist.gov/10.2}{\S10.2},
\href{https://dlmf.nist.gov/10.17}{\S10.17},
\href{https://dlmf.nist.gov/10.25}{\S10.25} and
\href{https://dlmf.nist.gov/10.22\#E57}{10.22.57}.
\end{enumerate}

\subsection*{Verification record}
The version 1 companion archive identifies the Lean toolchain, Mathlib revision
and external sources in \path{lean-toolchain}, \path{lakefile.toml}
and \path{bridge/sources.py}. See \path{bridge/NOTICE} for the dependency
history. The verification record in [6] concerns the original zero
theorem. The formal checks at \(0.1169\) are described in Appendix~J.
The conditional formalization at \(0.1146\) is described in Appendix~Y.
\endgroup

\end{document}